\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem,needspace,calc}
\usepackage{booktabs,array,longtable}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\setlist[enumerate,1]{label=\arabic*.,leftmargin=2.2em}
\setlist[itemize]{leftmargin=1.6em}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\newcommand{\real}[1]{#1}
\allowdisplaybreaks

\hypersetup{pdftitle={Strictly bound Coulomb molecules have positive densities and Kohn--Sham potentials},pdfauthor={Victor Amin}}
\title{Strictly bound Coulomb molecules have positive densities and Kohn--Sham potentials}
\author{Victor Amin\thanks{Correspondence: \href{mailto:victor.amin@ncis.org}{victor.amin@ncis.org}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Kohn--Sham theory replaces the interacting electrons of a molecule by noninteracting electrons with the same density. The replacement is exact only if a local potential gives them this density. We prove that such a potential exists for every strictly bound molecule with fixed nuclei and Coulomb interactions, including every neutral molecule and positive ion. Every ground-state density, pure or mixed and summed over spin, is continuous and positive at every point, and a Kohn--Sham ground ensemble in a scalar potential reproduces it. The potential is unique up to a constant among locally integrable potentials with semibounded, closable energy forms, a class that extends \(L^{3/2}+L^\infty\). It equals the attraction of the bare nuclei plus a locally bounded remainder, and it is smooth away from the nuclei.

The core of the positivity proof is a descent. If the density had a zero, following the wavefunction far from the nuclei would lead through a sequence of localized ionic states, until a single electron with the same zero remained. The levels of this electron accumulate at zero energy and carry the zero to the continuum. The field of a nucleus then raises the order of the zero without end, which is impossible. To find the potential, we vary the density in proportion to itself at the least kinetic energy of noninteracting electrons. This gives the equations of the orbitals, a ground ensemble, and the uniqueness of the potential. The main theorem and its three supporting results on ground states are verified in Lean.
\end{abstract}
\section{1\enspace Introduction}

Kohn--Sham density-functional theory rests on the premise that the ground-state density of interacting electrons can be reproduced by noninteracting electrons moving in a common local potential (Kohn and Sham 1965). Even an exact exchange--correlation functional requires such a potential. Kohn (1983) left open whether every physical density has one. For molecules the question turns on whether the density can vanish anywhere, and on which potentials the exact theory must admit.

We prove that for every strictly bound Coulomb molecule, including every neutral molecule and positive ion (Zhislin 1960): (i) every pure or mixed ground-state density is continuous and positive everywhere; (ii) it is reproduced by a scalar Kohn--Sham ground ensemble whose potential lies in a class \(\mathcal C\) larger than the usual Lieb class, preserving the bare nuclear poles and remaining smooth away from the nuclei; and (iii) this potential is unique in \(\mathcal C\) up to an additive constant. The exact density of a strictly bound molecule therefore always belongs to independent electrons in one well-defined potential, even where the usual restrictions on the potential fail.

\subsection{1.1\enspace The theorem}

A molecule consists of \(N\ge1\) electrons that move in the field of nuclei, fixed at distinct points \(R_a\) with charges \(Z_a>0\). In atomic units its Hamiltonian is
\[H_N=\sum_{j=1}^{N}\Bigl(-\tfrac12\Delta_j-V(x_j)\Bigr)+\sum_{j<k}\frac1{|x_j-x_k|},\qquad V(x)=\sum_a\frac{Z_a}{|x-R_a|}. \tag{1}\]

Let \(E_N\) be the least energy of \(N\) electrons, allowing every arrangement of their spins, and let \(E_0=0\). We call a molecule \emph{strictly bound} if removing an electron costs energy:
\[E_N<E_{N-1}. \tag{2}\]

Strict binding gives a nonzero, finite-dimensional ground eigenspace, and its states decay exponentially (Zhislin 1960; Deift, Hunziker, Simon, and Vock 1978).

For noninteracting electrons, we require that the potential give each orbital \(f\) an energy
\[q_v(f)=\tfrac12\int|\nabla f|^2+\int v\,|f|^2, \tag{3}\]
and define a Hamiltonian. The class \(\mathcal C\) consists of the real potentials satisfying three conditions:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Local integrability.} Every smooth orbital of compact support has a finite energy.
\item
  \textbf{A lower energy bound.} The energies (3) of normalized smooth orbitals of compact support are bounded below.
\item
  \textbf{Closability.} A sequence of these orbitals that goes to zero in \(L^2\) and is Cauchy in the energy norm has energy tending to zero. Here the norm is obtained by adding a constant to the potential so that \(q_v\) is positive.
\end{enumerate}

The closure of the energy form (3) defines a self-adjoint Hamiltonian, written \(-\tfrac12\Delta+v\).

A noninteracting ensemble is specified by orthonormal spatial orbitals \(\varphi_i\) and their occupations \(n_i\). Its density is
\[\rho=\sum_in_i|\varphi_i|^2,\qquad 0\le n_i\le2,\qquad\sum_in_i=N. \tag{4}\]

We say that \(v\) \emph{represents} \(\rho\) if an ensemble of finite kinetic energy with this density almost everywhere minimizes the energy of this closed form among all trace-\(N\) density matrices. The orbitals can be chosen to diagonalize the Hamiltonian. Only orbitals at the highest occupied energy may be partly filled; if that energy is degenerate, the electrons may be distributed among its orbitals. This is ensemble \(v\)-representability.

\medskip\noindent \textbf{Theorem 1.} Let a molecule be strictly bound, and let \(\rho\) be the spin-summed density of a ground state or any mixture of ground states. The density has a continuous representative that is positive at every point. A real scalar potential \(v\) in \(\mathcal C\) represents \(\rho\), and every representing potential in \(\mathcal C\) equals \(v\) up to an additive constant almost everywhere. The sum \(v+V\) is locally essentially bounded, and \(v\) is smooth away from the nuclei.

In other words, the Kohn--Sham potential of a molecule is the attraction of its bare nuclei plus a remainder that stays bounded near each nucleus. Figure 1 illustrates the theorem.

\begin{figure}[tbp]\centering\includegraphics[width=1.0\textwidth]{figures/fig1-theorem.png}\par\medskip\begin{minipage}{0.97\textwidth}\small

\emph{Figure 1: What Theorem 1 says (schematic).} (a) A molecule with two nuclei (filled) and five electrons (open), which repel one another. (b) Its density on the line through the nuclei, on a logarithmic scale. It has a cusp at each nucleus and decays far away. A hypothetical zero (dashed) plunges down off the scale. (c) The potential in which five noninteracting electrons have the same density, with their occupied levels. At nucleus \(R_a\) it falls like \(-Z_a/r\), where \(r=|x-R_a|\).

\end{minipage}\end{figure}

The class \(\mathcal C\) includes the nuclear attraction \(-Z/r\), the repulsive barrier \(1/r^2\), and potentials that grow at infinity. An attraction \(-c/r^2\) with \(c>1/8\) violates its lower-bound condition, and distributions such as a delta function are outside its local-integrability condition.

The usual class \(L^{3/2}+L^\infty\) is contained in \(\mathcal C\). The difference matters for molecules, because the potential is found by dividing by a density that becomes small far from the nuclei. Physical ground-state densities for which the usual class is too narrow are known (OpenAI 2026).

\subsection{1.2\enspace Relation to previous work}

Fournais, Hoffmann-Ostenhof, Hoffmann-Ostenhof, and Sørensen (2008, Theorem 1.2) proved that atomic ground-state densities are positive after averaging over spheres about the nucleus. More recently, Cancès and coauthors (2026) conjectured that the density of every neutral molecule is positive. They give an instructive counterexample to a more general statement: two same-spin electrons in a smooth potential, with an interaction that is not repulsive, have a triplet ground state whose density vanishes on a line. A proof for molecules must therefore use more than the Schrödinger equation and the Pauli principle.

Positivity is also the criterion for molecular inversion. Oldenburg (2026) proves that the ground-state density of an interacting Coulomb system has an admissible Kohn--Sham ensemble potential if and only if it is positive everywhere. The positivity theorem in Section 3 supplies the hypothesis of Oldenburg's inverse theorem for every strictly bound molecule, giving a Kohn--Sham potential with a locally Lipschitz remainder and analyticity away from the nuclei. We give a complementary construction in Section 4. By working with the noninteracting orbitals, we can identify the contributions to the potential, establish ground-state occupation directly, and prove uniqueness without assuming that \(\int v\rho\) is finite.

On a three-dimensional torus, every positive \(W^{2,p}\) density of prescribed mass with \(2<p<3\) has a unique representing ensemble potential modulo constants (FormalChem Collaboration 2026). Su and Liu (2026) establish a local real-analytic inverse modulo constants near a potential with a positive Fermi gap on a smooth, closed, connected manifold. In both settings, the space is compact. The density of a molecule tends to zero at infinity, and the inverse construction must work without a positive lower bound on the density.

The choice of potential class matters even for a three-electron Coulomb ground-state density: such a density has been shown to have no Kohn--Sham potential in \(L^{3/2}+L^\infty\) (OpenAI 2026). Haycraft (2026) constructs a Friedrichs Hamiltonian with this density. Its potential lies outside the Lieb class. For noninteracting ground states, Carvalho Corso (2026) proves quasi-everywhere positivity and uniqueness for Laplace form-bounded distributional potentials. That class and \(\mathcal C\) are different: one permits distributions, the other permits potentials outside the global kinetic-energy form bound.

An ideal crystal also has a Kohn--Sham potential (Amin 2026a), but the positivity argument there uses the infinitely many nuclei in the other cells. A molecule may have only one nucleus besides a possible zero, or none. Unlike a crystal, a molecule has empty space into which electrons can be removed, and we can use the wavefunction there to learn about the density near the nuclei. This is the starting point of the proof.

\subsection{1.3\enspace Guide to the proof}

Section 2 explains why a zero of the density is very different from a node of the wavefunction. In Section 3 we follow a hypothetical zero through a series of ions down to a single electron, and use the Coulomb spectrum to rule it out. In Section 4 we show that positivity and the local regularity of the density suffice to construct a Kohn--Sham potential. The two arguments are independent. A reader interested mainly in density-functional theory can follow Sections 1, 2, 4, and 6. The main text explains each step and its key equation, and Appendices A to G give the full proofs. Section 5 relates the theorem to its formal proof in Lean.

\section{2\enspace A zero of the density is more than a node of the wavefunction}

For one electron, the density gives the potential directly. The orbital of the ground state can be chosen nowhere negative, so it is \(\sqrt\rho\). Solving Schrödinger's equation for the potential gives \emph{the one-electron formula} (Kohn 1983), in which \(\varepsilon\) is the energy of the electron:
\[v-\varepsilon=\frac{\Delta\sqrt\rho}{2\sqrt\rho}. \tag{5}\]

For hydrogen, the density \(\rho=e^{-2r}/\pi\) gives back \(v=-1/r\) and \(\varepsilon=-\frac12\). The attraction comes entirely from the cusp of the density at \(r=0\), and in this sense the cusp is the nucleus (Figure 2a).

A zero can instead give rise to a barrier. The density \(\rho=r^2e^{-2r}/(3\pi)\) has the same energy, \(-\frac12\), but its potential is \(v=1/r^2-2/r\) (Figure 2b). This is the density of the \(2p\) shell of the ion He\(^+\), averaged over angles: \(-2/r\) is the attraction of its nucleus, and \(1/r^2\) is the centrifugal barrier of a \(p\) electron.

This potential is in \(\mathcal C\), so the class alone does not exclude a zero. But no nucleus supplies a repulsive \(1/r^2\) pole. Theorem 1 rules out both the density zero and the repulsive pole in the ground state of a strictly bound molecule.

\begin{figure}[tbp]\centering\includegraphics[width=0.68\textwidth]{figures/fig2-one-electron.png}\par\medskip\begin{minipage}{0.97\textwidth}\small

\emph{Figure 2: A cusp is a nucleus, and a zero is a barrier (exact, one electron, atomic units).} Top, the density on a line, divided by its maximum; bottom, the potential that the one-electron formula (5) returns. The dashed line is the energy, \(-\frac12\) in both cases. (a) Hydrogen. (b) The density \(r^2e^{-2r}/(3\pi)\), whose zero gives a barrier that grows like \(1/r^2\).

\end{minipage}\end{figure}

For many electrons, nodes are common. The wavefunction vanishes whenever two electrons with the same spin meet. The density at a point \(p\), however, adds up the probabilities of everything that the other electrons can do while one electron is at \(p\). It is \emph{a sum of squares},
\[\rho(p)=\sum_k|d_k(p)|^2, \tag{6}\]
where \(d_k\) is the amplitude for finding an electron at \(p\) when the other \(N-1\) electrons are in state \(k\) (including spin and the electron-number normalization). The sum gives the density at almost every point, and the density itself is continuous (Appendix A).

The density is zero at \(p\) only if every one of these amplitudes is zero there. The electrons then avoid the point \(p\) whatever the others do. Near such a point, \emph{the zero condition} holds for each ground state in the mixture: the probability of finding an electron within the distance \(s\) of \(p\) falls faster than the volume,
\[\int_{|x_1-p|<s}|\Psi|^2=o(s^3)\quad\text{as }s\to0. \tag{7}\]

Neither the Coulomb repulsion nor the Schrödinger equation alone rules out such a point. Excited states can have one. In the lowest even triplet \(P\) state of helium (\(2p^2\;{}^3P\)), the wavefunction is a component of \(x_1\times x_2\) times a function of the three distances. It vanishes whenever one electron is at the nucleus, so the density is zero there. A proof must therefore use the least energy, at least when the only nucleus is at \(p\).

Known theorems say that a solution of the Schrödinger equation is zero everywhere if it vanishes on a large enough set. The arrangements with one electron at \(p\) are too few: they fill a space with three dimensions fewer than all arrangements.

For one and two electrons the argument is simpler. The absolute value of a one-electron ground state has the same energy, so it is also a ground state. A solution that is nowhere negative and vanishes at \(p\) in the sense of (7) is zero everywhere. Two electrons with opposite spins can share a symmetric wavefunction without nodes, and the same argument applies. With three electrons this argument ends, because the absolute value of an antisymmetric wavefunction is not antisymmetric. Table 1 lists what takes its place.

\needspace{10\baselineskip}\medskip\noindent \emph{Table 1: What excludes a zero of the density at a point \(p\).}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1400}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1700}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.5700}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1200}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Electrons
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Nuclei
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What excludes the zero
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Section
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
One & Any & The ground state has no nodes & 2 \\
Two & Any & The same, for two electrons with opposite spins & 2 \\
Three or more & One, at \(p\) & The pull of the nucleus on the electrons would have to balance in every arrangement & 3.1 \\
Three or more & At least one away from \(p\) & Electrons are removed until one is left, and the nucleus away from \(p\) does not allow its zero & 3.2 to 3.6 \\
\end{longtable}

\section{3\enspace The ground-state density of a molecule has no zeros}

Suppose that the density vanishes at a point \(p\). We remove electrons until one is left, show that the zero survives each removal, and show that a single electron in the field of the nuclei cannot have it (Figure 3).

To remove electrons, we follow the wavefunction far from the nuclei, in the directions in which it decays most slowly. The removal uses only how a single stationary wavefunction decays in space. The Hamiltonian of the last electron is \(h=-\frac12\Delta-V\), whose bound states are known well enough to finish the proof.

\begin{figure}[tbp]\centering\includegraphics[width=1.0\textwidth]{figures/fig3-descent.png}\par\medskip\begin{minipage}{0.97\textwidth}\small

\emph{Figure 3: The proof that the density has no zeros (schematic).} Filled circles are nuclei, open blue circles are electrons, and the open black circle is the supposed zero \(p\). The blue shading in (a) and (b) represents electron density vanishing at \(p\). (a) The wavefunction decays most slowly where some of the electrons are far away; the shaded cone and aligned arrows indicate the directions in which they leave. (b) The electrons that stay form an ion, whose density has the same zero. (c) When one electron is left, its zero passes from one energy level to every other (arrows), and because the levels accumulate at zero energy, to the continuum. (d) The size of an eigenfunction \(u\) of the last electron near \(p\): because of a nucleus away from \(p\), the order of its zero must be 1, then 2, then 3, and so on, and only the function zero allows this.

\end{minipage}\end{figure}

\subsection{3.1\enspace If the only nucleus is at the zero, its pull would have to balance}

We begin with an atom whose density vanishes at its nucleus. We shift all the electrons together by each of the six vectors \(a=\pm re_i\) along the coordinate axes. The kinetic energy and the repulsion stay the same, and only the attraction to the nucleus changes. Because the density vanishes at the nucleus, and because \(1/|x|\) is harmonic everywhere else, the six changes add up to only \(o(r^2)\). No shifted state has less energy than the ground state, so each of the six shifts costs only \(o(r^2)\).

The excess of the energy over \(E_N\) is a quadratic form that is never negative. By the Cauchy--Schwarz inequality, a state with an excess of only \(o(r^2)\) has a mixed form of only \(o(r)\) with every state of bounded excess. We take the mixed form of a shifted ground state with the same shift of \(m\Psi\), where \(m\) is any smooth bounded function, symmetric in the electrons, that is zero when an electron is near the nucleus. Because \(\Psi\) is a ground state, this form is the integral of \(m|\Psi|^2\) against the change of the attraction, and to first order in \(r\) this change is the total pull of the nucleus along the shift. We divide by \(r\) and let it go to zero: the integral of \(m|\Psi|^2\) against the pull is zero for every \(m\). The pull therefore vanishes wherever the wavefunction does not, which is \emph{the balance at the nucleus},
\[\sum_{j=1}^{N}\frac{x_j-p}{|x_j-p|^3}=0\quad\text{for almost every configuration where }\Psi\ne0. \tag{8}\]

This is impossible for a nonzero wavefunction: for fixed positions of the other electrons, at most one position of the first balances the pulls. The pulls therefore balance almost nowhere.

From here on, at least one nucleus lies away from \(p\).

\subsection{3.2\enspace When some electrons leave, the zero stays with the others}

Every strictly bound ground state decays exponentially far from the nuclei, and so does the state of every ion that we obtain below. Let \(D\) be the slowest rate of this decay. There is an open cone of directions in which \(m\) electrons, at the positions \(X=(x_1,\dots,x_m)\), move far away at the critical rate \(D\), while the remaining \(q=N-m\) electrons stay exponentially localized near the nuclei.

We measure the decay by weighted \(L^2\) norms. Let \(\epsilon>0\). Over every compact set of directions in the cone, the wavefunction multiplied by \(e^{(D-\epsilon)|X|}\) is in \(L^2\), even with an additional exponential weight for the electrons that stay. Multiplied by \(e^{(D+\epsilon)|X|}\), it is not in \(L^2\) over any smaller open cone, even if the electrons that stay are kept within \(c|X|\) of the nuclei for a small \(c>0\). Section 3.3 shows that \(q\) cannot be zero.

We prove this with a single identity for the wavefunction multiplied by a growing weight. The repulsion helps: in the identity it has the same sign as the terms to be controlled.

The electrons that stay are in a bound state of their own, with the same zero. We divide the wavefunction by its size near \(X\) and let \(X\) go to infinity along a suitable sequence in the cone. The quotients then have a limit, an eigenstate \(w\) of the \(q\) remaining electrons in the field of the nuclei. Its energy \(L\) satisfies \emph{the energy balance}
\[L=E+\tfrac12D^2, \tag{9}\]
where \(E\) is the energy of the state that we started from. The limit preserves the zero condition (7), so \(w\) vanishes at \(p\) as well.

The state \(w\) need not be the ground state of the ion, and the simple argument for two electrons is no longer available. For this reason we carry out the whole argument for all \emph{localized eigenstates}, those that decay exponentially.

\subsection{3.3\enspace At least one electron always stays}

The nuclei hold on to the slowest electron. Suppose that all \(n\ge2\) electrons of a localized eigenstate leave, so that \(X=(x_1,\dots,x_n)\). Seen from far away, the nuclei are a single charge \(Z=\sum_aZ_a\), and the wavefunction has \emph{the leading term}
\[\begin{aligned}\Psi&\approx e^{-D|X|}\,|X|^{-\gamma(X)}A(X),\\ \gamma(X)&=\frac{3n-1}2+\frac{|X|}D\Bigl(-\sum_i\frac Z{|x_i|}+\sum_{i<k}\frac1{|x_i-x_k|}\Bigr).\end{aligned} \tag{10}\]

Both \(\gamma\) and \(A\) depend only on the direction of \(X\).

The attraction makes \(\gamma\) smaller, and most of all for an electron that lags behind the others. If the others are \(\kappa\) times farther away, then the leading term gains a power of the distance that grows in proportion to \(\kappa\).

The wavefunction extends to complex values of \(\kappa\) with positive real part. After we divide out the leading growth, a weighted estimate shows that the continued function decays like \(e^{-\alpha|\kappa|}\), with \(\alpha=Z/D\), in all directions of the half-plane, even close to the imaginary axis. An analytic function on a half-plane that decays at the same exponential rate in every direction is zero, and hence \(A=0\).

Without its leading term, the wavefunction would decay faster than \(e^{-D|X|}\) in the cone, which contradicts the choice of \(D\).

We repeat the removal as long as three or more electrons stay. At the last removal one or two electrons stay near the nuclei, and they still have the zero.

\subsection{3.4\enspace The zero passes to every level of the last electron}

Let \(\Psi\) now be the last of these eigenstates. Far away in its cone the expansion is in inverse distance, and each coefficient is a function of the position \(y\) of the last electron. If one electron stays, this is \emph{the expansion in the cone}
\[\Psi\sim e^{-D|X|}\,|X|^{-\gamma}\sum_{i\ge0}|X|^{-i}B_i(y),\qquad B_i(p)=0. \tag{11}\]

The coefficients also depend on the direction of \(X\) and on powers of \(\log|X|\). If two electrons stay, we expand twice, first in the distance of the electrons that have left and then in the distance of one of the two.

The first coefficient \(B_0\) is not zero, and it is an eigenfunction of \(h\) at some level \(b<0\). We use (11) only as a formal series, whose coefficients satisfy an equation order by order. Whether it converges does not matter.

The repulsion from the electrons that have left connects the levels. To the last electron, a distant charge at \(x_1\) is a weak electric field: the expansion of \(1/|x_1-y|\) begins with \(1/|x_1|\), which does not depend on \(y\), and continues with \(x_1\cdot y/|x_1|^3\), which is linear in \(y\). The field takes the last electron from one level to another.

Such a jump is a derivative. Let \(P_{b'}\) be the projection to the level \(b'\). For an eigenfunction \(u\) at the level \(b\) and a constant vector \(\zeta\), \emph{the jump} is
\[P_{b'}\,\partial_\zeta u=(b-b')\,P_{b'}(\zeta\cdot y)\,u,\qquad\partial_\zeta=\zeta\cdot\nabla. \tag{12}\]

It follows from the commutator \([h,\zeta\cdot y]=-\partial_\zeta\).

To separate the linear term from the higher ones, we exploit the algebraic origin of the coefficients in (11): they come from integration of algebraic functions of \(x_1\). We can therefore evaluate them near a complex null vector, one with \(x_1\cdot x_1=0\), without continuing \(\Psi\) itself. In the square \(x_1\cdot x_1-2x_1\cdot y+|y|^2\) of the distance, the first term is small there, and the repulsion depends on \(y\) to leading order only through the linear coordinate \(\zeta\cdot y\), where \(\zeta\) has the direction of the null vector. This is why \(\zeta\) is a complex vector, with \(\zeta\cdot\zeta=0\).

One eigenfunction \(u\ne0\) at the level \(b\) keeps its zero through every sequence of jumps. A jump takes the series at one level to a series at another. All coefficients of the new series vanish at \(p\) again, and the first one is the jump applied to the first coefficient of the old series. Hence \emph{the chains} that start from \(u\) vanish at \(p\): for all levels \(b_1,\dots,b_J\),
\[\bigl(P_{b_J}\partial_\zeta\cdots P_{b_2}\partial_\zeta\,P_{b_1}\partial_\zeta u\bigr)(p)=0. \tag{13}\]

For a given \(\zeta\) the same \(u\) serves for all chains. For chains of at most \(J\) jumps, the eigenfunctions with the property (13) form a space that is not zero, and it can only shrink as \(J\) grows. Because a level has finitely many independent eigenfunctions, it stops shrinking, and some \(u\ne0\) is left.

The construction works for an open set of planes, and in each plane for the two null vectors \(\zeta=e\pm if\), where \(e\) and \(f\) are orthonormal. It also gives a \(u\) among the functions with a prescribed symmetry, as long as \(B_0\) has a part with this symmetry. Section 3.6 uses both.

\subsection{3.5\enspace The Coulomb tail carries the zero from the levels to the continuum}

The chains contain only bound states, but a derivative of \(u\) may also contain states of the continuum, in which the electron is free. The projections in (13) discard this part. To use the Schrödinger equation at \(p\), we need the whole derivative \(\partial_\zeta u\).

The long-range attraction of the nuclei supplies the missing part. Far away the nuclei attract the electron like the charge \(Z\), so \(h\) has infinitely many levels, and they accumulate at zero energy, as the levels \(-Z^2/2k^2\), \(k=1,2,\dots\), of a single nucleus do.

\emph{From the levels to the continuum:} let \(g_1,\dots,g_M\) and \(f_1,\dots,f_M\) be square-integrable functions, where the \(g_i\) vanish outside a ball and the \(f_i\) decay exponentially. Then
\[\sum_i\langle g_i,P_bf_i\rangle=0\ \text{ for every level }b<0\qquad\Longrightarrow\qquad\sum_i\langle g_i,f_i\rangle=0. \tag{14}\]

The reason is easiest to see for one nucleus. There the relation is an analytic function of the energy near zero, and it vanishes at infinitely many levels that accumulate at zero. Such a function is zero, and so the relation holds at every energy. For several nuclei, we continue the resolvent of \(h\) around zero energy by letting the distance from the nuclei become complex. If the relation holds at every level, then the contribution of the continuum, which is the jump of the resolvent at positive energies, is smaller near zero energy than an analytic function can be unless it is zero.

The implication (14) is false for a potential with finitely many levels, such as a short-range well. The proof needs the Coulomb tail.

\subsection{3.6\enspace A nucleus away from the zero raises its order without end}

The derivative of an eigenfunction obeys the Schrödinger equation with the pull of the nuclei as a source. Differentiating \(hu=bu\) gives \emph{the equation of the derivative}
\[(h-b)\,\partial_\zeta u=(\partial_\zeta V)\,u. \tag{15}\]

Near \(p\), a nucleus at \(R_a\ne p\) pulls with a nearly constant force, \(Z_a(R_a-p)/|R_a-p|^3\).

The chains (13) contain only projections of \(\partial_\zeta u\). But if a linear relation between integrals near \(p\) holds for every chain, then by (14) it holds for \(\partial_\zeta u\) itself, and we can use (15).

This pull does not allow a zero of any finite order. We measure the order of a zero by integrals against \(e^{-\lambda|y-p|}\) as \(\lambda\) grows. Suppose that all chains vanish at \(p\) to some order. Then the derivative and the pull each give a linear relation between their leading coefficients, and together the relations make these coefficients zero. The chains vanish to a higher order.

The pulls of several nuclei can cancel at \(p\), as they do at the center of a benzene ring. A later term in the expansion of \(\partial_\zeta V\) about \(p\) then takes their place. Because all the charges are positive, the terms cannot all cancel. The pull of a nucleus at \(p\) itself drops out, because its leading coefficient in these integrals is zero.

Repeating this, \(u\) vanishes at \(p\) to every order. An eigenfunction that does so is zero everywhere, which contradicts \(u\ne0\).

The relations leave one exception: all the nuclei lie on one line through \(p\). The reflection in any plane that contains this line preserves each level of \(h\). These reflections are labeled by an angle \(\theta\), and because a level has finite dimension, they act on it by finite sums of powers of \(e^{i\theta}\). We can therefore replace the unit complex number \(e^{i\theta}\) by any complex number that is not zero. One choice gives a symmetry that fixes the coordinate \(\zeta\cdot(y-p)\) and takes chains to chains. Together with the same construction for the conjugate null vector \(\bar\zeta\), it removes the exception.

Therefore no ground state of a strictly bound molecule satisfies the zero condition (7) at any point, and the density of every ground state, and of every mixture, is positive everywhere. This is the first half of Theorem 1. Table 2 collects the steps.

\needspace{22\baselineskip}\medskip\noindent \emph{Table 2: The steps of the proof that the density has no zeros.}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1200}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.6400}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2400}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Section
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Main idea
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Full proof
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3.1 & At the nucleus of an atom the pulls on the electrons would have to balance & Appendix A \\
3.2 & Some electrons leave at the slowest rate, and the ion that stays has the same zero & Appendix B \\
3.3 & The electrons never leave all together & Appendix C \\
3.4 & Far away, the wavefunction is a series for the last electron, and its zero passes to every level & Appendices D and E \\
3.5 & The levels accumulate at zero energy and carry the zero to the continuum & Appendix E \\
3.6 & A nucleus away from the zero raises its order without end & Appendix F \\
\end{longtable}

\section{4\enspace A positive density has exactly one Kohn--Sham potential}

The interaction has now served its purpose. The potential depends only on the density and the regularity that the density inherits from the nuclei. Appendix G gives the full proof.

\medskip\noindent \textbf{Theorem 2.} Let \(\rho\) be everywhere positive and locally Lipschitz, smooth away from the nuclei, with integer mass \(\int\rho=N\ge1\) and \(\sqrt\rho\in H^1(\mathbb R^3)\). Suppose its distributional Laplacian is a locally integrable function \(g\) and \(g+4V\rho\) is locally essentially bounded. Then a real scalar potential \(v\in\mathcal C\) represents \(\rho\); \(v+V\) is locally essentially bounded and \(v\) is smooth away from the nuclei. Every other representing potential in \(\mathcal C\) equals \(v\) plus a constant almost everywhere.

The condition on \(\sqrt\rho\) says that some noninteracting electrons with the density \(\rho\) have finite kinetic energy (Lieb 1983).

The bound on \(\Delta\rho+4V\rho\) is \emph{the cusp condition}. The usual spherical cusp is \(\bar\rho(r)=\rho(R_a)(1-2Z_ar)+o(r)\) (Kato 1957). Its singular Laplacian contribution is \(-4Z_a\rho(R_a)/r\); the stronger local distributional regularity in the theorem ensures the required cancellation with \(4V\rho\), including nonspherical densities.

The density of a molecule meets all these conditions (Fournais, Hoffmann-Ostenhof, Hoffmann-Ostenhof, and Sørensen 2002; Fournais and Sørensen 2021). With Section 3, Theorem 2 therefore proves Theorem 1.

\subsection{4.1\enspace From minimum kinetic energy to a common potential}

Let \(T\) be the least total kinetic energy of noninteracting states with the prescribed density \(\rho\) (Levy 1982; Lieb 1983). This constrained minimum is attained.

We change the density from \(\rho\) to \(\rho(1+\delta)\), where \(\int\rho\,\delta=0\) and the size \(\|\delta\|=\|\delta\|_\infty+(\int\rho|\nabla\delta|^2)^{1/2}\) of the change is small. The kinetic energy \(T'\) of any electrons with the new density obeys \emph{the linear bound}
\[T'\ge T+\ell(\delta) \tag{16}\]
with one linear functional \(\ell\), which is at most a multiple of \(\|\delta\|\). It exists because the least kinetic energy is a convex function of the density and stays below one common bound for all small \(\delta\). Positivity enters because the change is measured relative to \(\rho\).

The density constraint produces one common local potential \(v\). Every occupied orbital satisfies \(-\frac12\Delta\varphi_i+v\varphi_i=\varepsilon_i\varphi_i\), with its own energy level \(\varepsilon_i\).

We rotate the orbitals, move a little occupation from one to another, and compare the energies by (16). This gives an equation for each orbital in which \(\ell\) plays the part of the potential. The equations show that \(\ell(\delta)=-\int v\rho\,\delta\) with a function \(v\).

The comparison also shows that the occupied levels lie at or below a highest level \(\mu\), and that an orbital that is not full lies exactly at \(\mu\). For every bounded real orbital \(a\) of finite extent and finite kinetic energy it gives \emph{the orbital inequality}
\[q_v(a)\ge\mu\int a^2+\sum_{i:\,n_i=2}(\varepsilon_i-\mu)\Bigl(\int a\,\varphi_i\Bigr)^2. \tag{17}\]

In words, an orbital can have an energy below \(\mu\) only through its overlap with the full orbitals.

Multiplying each Schrödinger equation by its own orbital and occupation, and adding them up, gives \emph{the many-electron identity} (Ryabinkin, Kohut, and Staroverov 2015; see also Levy, Perdew, and Sahni 1984 for the differential equation for the density)
\[\tfrac14\Delta\rho=v\,\rho+\tau-e,\qquad\tau=\tfrac12\sum_in_i|\nabla\varphi_i|^2,\qquad e=\sum_in_i\varepsilon_i|\varphi_i|^2, \tag{18}\]
which reduces to the formula (5) for one electron.

\subsection{4.2\enspace The potential keeps the poles of the nuclei}

Solving the identity for the potential shows where each part comes from. This is \emph{the formula for the remainder}:
\[v+V=\frac{\Delta\rho+4V\rho}{4\rho}+\frac{e-\tau}\rho. \tag{19}\]

The first term is bounded on every ball, by the cusp condition and because \(\rho\) is positive. The poles of the nuclei are therefore already in the density.

The ratio \(e/\rho\) is an average of the occupied levels, so it is bounded. Only \(\tau/\rho\) is left, and it is large only where some orbital varies quickly compared with \(\sqrt\rho\). Figure 4 shows the two contributions to the potential in an exactly solvable example with three electrons.

\begin{figure}[tbp]\centering\includegraphics[width=1.0\textwidth]{figures/fig4-parts.png}\par\medskip\begin{minipage}{0.97\textwidth}\small

\emph{Figure 4: The two parts of the potential (exact, three noninteracting electrons, atomic units).} Two electrons fill the \(1s\) level of a nucleus of charge 1, and the third is in the \(2s\) level. (a) Their density \(\rho\), with the share of each level (dashed and dotted). The \(2s\) orbital vanishes at \(r=2\), but the density does not, because the lowest orbital has no zeros. (b) The identity (18), divided by \(\rho\). The curvature of the density, \(\Delta\rho/(4\rho)\), and the contribution of the orbitals, \((e-\tau)/\rho\), add up to the potential \(-1/r\). The pole is in the first part, and the second part is bounded.

\end{minipage}\end{figure}

The lowest orbital controls all the others because it has no zeros. By (17) it has the least energy of all orbitals, so its absolute value has the least energy too and solves the same equation. By (19) \(v\) is bounded above on every ball, because \(V\) is positive and \(\tau\) is not negative, and in such a potential a solution that is nowhere negative has no zeros.

At each point the numbers \(\sqrt{n_i}\,\varphi_i/\sqrt\rho\) are the components of a vector of length one, by (4). The potential multiplies all the components alike and drops out of the equation for this vector. One component, that of the lowest orbital, stays away from zero on every ball, and this bounds how fast the vector can turn. Hence \(\tau/\rho\) is bounded. Away from the nuclei the same equation, applied repeatedly, shows that \(v\) is smooth.

\subsection{4.3\enspace The orbitals are a ground state in this potential}

The orbital inequality (17) shows that the orbitals are more than solutions of an equation: they are a ground ensemble. The inequality bounds the energy (3) from below. Since \(v+V\) is bounded on every ball, \(v\) is also locally integrable.

It remains to see that the energy is closable. Let smooth orbitals \(f_k\) of compact support be a Cauchy sequence in the energy norm that goes to zero in \(L^2\). For a smooth orbital \(b\) of compact support the function \(vb\) is in \(L^2\), because the only poles of \(v\) are those of the nuclei. Therefore the mixed energy of \(f_k\) and \(b\) goes to zero. The limit of the \(f_k\) in the energy norm is orthogonal to every \(b\), and so it is zero. Hence \(v\) is in the class \(\mathcal C\).

Cutoffs at larger and larger distances place each occupied orbital in the domain of the closed form, with energy \(\varepsilon_i\), and (17) extends to all orbitals of finite energy. No other choice of orbitals and occupations then has a lower total energy, and \(v\) represents \(\rho\).

\subsection{4.4\enspace The potential is unique}

The familiar proof of uniqueness compares the energies of two potentials through \(\int v\rho\) (Hohenberg and Kohn 1964). For a potential in \(\mathcal C\) this integral may not exist, because the class asks nothing far from the nuclei. Let \(v'\) be a second potential in \(\mathcal C\) that represents \(\rho\). We compare the two after a cutoff at a large distance, and then remove the cutoff. The ground states in \(v\) and \(v'\) have the same kinetic energy, and one of them is a ground state in both potentials.

The two potentials therefore share occupied orbitals, and this fixes their difference. The finitely many fully occupied orbitals together with the lowest orbital span an invariant space. On this space the difference is \emph{a constant matrix} \(M\):
\[(v'-v)\,\varphi_i=\sum_jM_{ij}\,\varphi_j. \tag{20}\]

One of the orbitals has no zeros. Equation (20) supplies a continuous representative of \(v'-v\), which almost everywhere takes values among the finitely many eigenvalues of \(M\); since \(\mathbb R^3\) is connected, it is constant. Thus \(v'=v+c\) almost everywhere.

\subsection{4.5\enspace The orbitals show the structure of the potential}

By (19) each part of the potential has its source: the curvature of the density, the kinetic energy of the orbitals, and their levels. The orbitals explain why the poles of the nuclei survive, why the lowest orbital controls all the others, and why only the highest level can be partly filled.

Oldenburg (2026) also varies the density relative to itself and uses a linear bound. The proof there works with the wavefunction of all the electrons, so it covers interacting electrons as well, and it gives a smoother remainder \(v+V\).

\subsection{4.6\enspace The exchange--correlation potential has no pole at a nucleus}

The Kohn--Sham potential is usually split into the attraction of the nuclei, the repulsion of the average density, and the rest:
\[v=-V+v_{\rm H}+v_{\rm xc},\qquad v_{\rm H}(x)=\int\frac{\rho(y)}{|x-y|}\,dy. \tag{21}\]

The rest is, by definition, the exact exchange--correlation potential \(v_{\rm xc}\). By Theorem 1 it exists for every ground-state density of a strictly bound molecule, and it is unique up to a constant. The density is bounded, continuous, and integrable with integral \(N\), so the Hartree potential \(v_{\rm H}\) is continuous. Away from the nuclei it is smooth, as the density is, by Poisson's equation. Hence \(v_{\rm xc}=v+V-v_{\rm H}\) is bounded on every ball, like the remainder \(v+V\), and it is smooth away from the nuclei.

In particular, the exact \(v_{\rm xc}\) has no \(1/r\) pole at a nucleus. Many approximations that use the gradient of the density do have such a pole (Umrigar and Gonze 1994; Filippi, Gonze, and Umrigar 1996; Qian 2007).

\section{5\enspace The proof is checked in Lean}

Theorem 1, and the known facts about ground states that it uses, are proved in the proof assistant Lean (de Moura and Ullrich 2021), starting from the nuclei and the strict binding (2). The proof uses only the three standard axioms of Lean's mathematical library, Mathlib (The mathlib Community 2020): propositional extensionality, choice, and the soundness of quotients. It is in the repository exact-orbitals/ks-molecules and is archived at Zenodo (Amin 2026b). Six independent proof checkers have accepted it.

A reader who trusts Lean and these three axioms needs to check only that the definitions and statements in Lean say what this paper says. One file, Challenge.lean, holds the formal definitions and theorem statements without the proofs. Table 3 names the four statements that belong to this paper.

\needspace{10\baselineskip}\medskip\noindent \emph{Table 3: Each result and its name in Lean.}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5100}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.4900}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Name in Lean (namespace MolecularGround)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A strictly bound molecule has a ground state & exists\_ground\_state \\
The ground states span a space of finite dimension & ground\_states\_finite \\
Every ground state decays exponentially & ground\_states\_decay \\
Theorem 1 & ground\_density\_representation \\
\end{longtable}

Theorem 2 has no separate entry: its steps, including the passage from real to complex orbitals, are proved in Lean as part of the proof of Theorem 1. The exchange--correlation corollary (Section 4.6) and the one- and three-electron examples (Figures 2 and 4) are worked out on the page. That neutral molecules and positive ions are strictly bound is the theorem of Zhislin (1960), which we cite.

\subsection{Use of AI}

The written proof and its Lean formalization were generated entirely by AI models. The main models were Astra 6.2 and 6.3 (OpenAI) and Claude Opus 5.5 and 5.6 (Anthropic). Both contributed to the removal of electrons. Astra found how the zero of the last electron spreads through its levels and why no eigenfunction can have it (Sections 3.4 and 3.6), and Opus proved that the electrons never leave all together (Section 3.3) and that the levels determine the continuum (Section 3.5). The two model families then simplified the proof in alternating passes, and Opus wrote most of the Lean formalization. AI models also drafted almost all of the prose, produced the figures, and searched the literature to assess novelty and attribution.

Lean verifies every logical step of the formal proof from the stated axioms. The agreement of the formal statements with the paper was checked by AI models that took no part in writing them. The author has personally reviewed the definitions and four integer theorem statements in the archived Lean Challenge and confirms that they faithfully express the physical model and formally verified claims of this paper.

The author developed the discovery system, chose the research question and the standard of proof, directed the work, and edited and assessed the manuscript. The author takes full responsibility for its content.

\section{6\enspace Conclusions}

For a strictly bound molecule, Kohn--Sham theory starts from a theorem. Its ground-state density always belongs to noninteracting electrons in one local potential, and this potential is determined by the density up to a constant. If an otherwise exact calculation gives the wrong density, its exchange--correlation potential is at fault, because the exact one exists.

The class of potentials is part of the answer. Even an exact density can lie outside the range of the usual class, whose role in the duality between densities and potentials was made precise by Lieb (1983). The larger class \(\mathcal C\) contains exactly one potential for each ground-state density of a strictly bound molecule, up to a constant. It therefore gives a unique target for numerical inversion and for approximations of the exact potential (Ryabinkin, Kohut, and Staroverov 2015; Shi and Wasserman 2021). Because the remainder \(v+V\) is bounded near each nucleus, the exact exchange--correlation potential has no pole there.

The density of such a molecule is positive everywhere, in spite of the repulsion of the electrons and the Pauli principle. Perhaps the most surprising part of the proof is how much of it rests on the Coulomb interaction. The pulls of a single nucleus on the electrons cannot balance in every arrangement. Far from the molecule, the same attraction holds on to the last electron and gives it infinitely many bound levels, and the field of a nucleus away from the supposed zero forces its wavefunction to vanish to higher and higher orders. The repulsion plays another part: the field of the electrons that have left connects the levels of the electron that remains. In this way a zero of an interacting system can be studied with the spectrum of a single electron.

A question about the density near one point is thus answered by the wavefunction far away from it. Each removal of electrons preserves a local property of the wavefunction, and the levels that accumulate at zero energy then carry it to the continuum. The same descent may reach other local questions about wavefunctions of many electrons, where the set on which a property is known is too small for the usual theorems of unique continuation.

The construction of the potential begins with the density, its positivity, and its regularity at the nuclei. Because we vary the density in proportion to itself, the construction works even where the density decays to zero, and the equations of the orbitals separate the attraction of the nuclei from the contributions of the kinetic energy and the levels. A more specific question remains: how do these contributions behave far from the molecule, where the density becomes small at different rates in different directions?

The orbitals themselves are fixed less sharply than the potential. Full orbitals can be rotated into one another without changing the density matrix. Rotations within a degenerate level also preserve the orbital equations. When the highest level is degenerate and only partly filled, different occupations can give the same density. One orbital stands out. The lowest one has no zeros, and at every point it limits how fast the others can turn. For this reason the remainder \(v+V\) stays bounded on every ball, even where the higher orbitals have nodes (Figure 4).

An exact density does not make the noninteracting electrons a picture of the real ones. Nothing in the theorem equates their levels, their spins, or their wavefunction with those of the molecule. What they share with the real electrons is the density, and they share it exactly, at every point.

\section{Appendices: the full proofs}

The appendices give the proofs in full. Each begins with its main statement and an outline of its proof. Appendices A to F prove that the density is positive, and Appendix G constructs the potential from a positive density, without reference to the interacting electrons.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1300}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.6300}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1400}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Appendix
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Contents
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
For Section
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Page
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A & Ground states, their densities, and the first cases & 2, 3.1 & \pageref{app-A} \\
B & Some electrons leave, and an ion stays & 3.2 & \pageref{app-B} \\
C & The electrons never leave all together & 3.3 & \pageref{app-C} \\
D & The zero passes to one level of the last electron & 3.4 & \pageref{app-D} \\
E & The zero passes to every level and to the continuum & 3.4, 3.5 & \pageref{app-E} \\
F & A nucleus away from the zero makes the zero impossible & 3.6 & \pageref{app-F} \\
G & The potential of a positive density & 4 & \pageref{app-G} \\
\end{longtable}

\clearpage
\section{Appendix A: Ground states, their densities, and the first cases}\label{app-A}

This appendix proves the facts about ground states that Sections 2 and 3.1 use. Section A.1 fixes the notation of all the appendices.

\textbf{Main statement.} Let \(E_N<E_{N-1}\). The molecule has a ground state, its ground states span a space of finite dimension, and they decay exponentially (Theorem A.1). The density of every pure or mixed ground state is Lipschitz and smooth off the nuclei, and \(\Delta\rho+4V\rho\) is locally bounded; where the density is zero, every ground state in the mixture vanishes (Proposition A.6). A ground state of one or two electrons vanishes nowhere, and a ground state of an atom does not vanish at its nucleus (Proposition A.9).

\textbf{Outline of the proof.} In Section A.2 strict binding does the work. An electron far from the nuclei leaves the others with at least the energy \(E_{N-1}\), so being far away costs energy. States whose energies approach \(E_N\) therefore stay near the nuclei and converge, and the same estimate with an exponential weight gives the decay. In Section A.3 we integrate the Schrödinger equation over all electrons but one. Simple factors remove the poles of the Coulomb energy, and the rest is bounded over every ball. For higher derivatives we shift all electrons at once, each by an amount that depends on its position, so that the nuclei stay in place and the repulsion keeps its form. In Section A.4 we compare a ground state with its shifted copies. If an atomic ground state vanished at the nucleus, the shifts would cost so little energy that the pulls of the nucleus on the electrons would have to balance, and they balance almost nowhere. For one and two electrons, a zero at one point spreads until the wavefunction is zero.

\subsection{A.1\enspace Notation}

\textbf{The molecule.} The nuclei are finitely many distinct points \(R_a\in\mathbb R^3\) with charges \(Z_a>0\). There is at least one. Their attraction is \(V(y)=\sum_aZ_a/|y-R_a|\). A configuration of \(n\) electrons is \(x=(x_1,\dots,x_n)\) with \(x_i\in\mathbb R^3\). The Coulomb energy and the Hamiltonian are
\[
W(x)=-\sum_iV(x_i)+\sum_{i<j}\frac1{|x_i-x_j|},\qquad H_n=-\tfrac12\Delta+W .
\]

For \(n=0\) the operator \(H_0\) is zero.

\textbf{Wavefunctions} \(\Psi=(\Psi_\sigma)_\sigma\) have one component for each choice \(\sigma\) of the \(n\) spins, and \(H_n\) acts on each component. Norms and integrals of \(|\Psi|^2\) contain the sum over \(\sigma\). A \emph{state} is an antisymmetric wavefunction in \(H^1\), and \(E_n\) is the infimum of its energy \(\mathcal E\) over the states with norm one. A \emph{ground state} is a state with norm one and the energy \(E_n\).

\textbf{A localized eigenstate} of \(H_n\) with the energy \(E\) is an antisymmetric \(\Psi\ne0\) in \(H^1\) that solves \(H_n\Psi=E\Psi\) in the sense of distributions and satisfies \(e^{b|x|}\Psi\in L^2\) for some \(b>0\). By Theorem A.1 every ground state of a strictly bound molecule is one.

\textbf{Zeros.} \(\Psi\) \emph{vanishes at} \(p\in\mathbb R^3\) if for every electron \(j\)
\[
\int_{|x_j-p|<t}|\Psi|^2=o(t^3)\qquad(t\to0).
\]

This does not depend on the choice of \(\Psi\) on a null set. In Appendices D to F the point \(p\) is the origin.

\textbf{Hardy's inequality} is \(\int|f|^2/|y-R|^2\,dy\le4\int|\nabla f|^2\,dy\) for \(f\in H^1(\mathbb R^3)\). We use it in the position of one electron, also with another electron in place of the nucleus \(R\). It gives
\[
\int|W|\,|\Psi|^2\le\varepsilon\int|\nabla\Psi|^2+C_\varepsilon\int|\Psi|^2,\qquad \int|W|^2|\Psi|^2\le C\int|\nabla\Psi|^2 ,
\]
for every \(\varepsilon>0\). The first bound is what we mean by \emph{form bounded with bound zero}. By the second bound \(\Delta\Psi\in L^2\) for a localized eigenstate, so \(\Psi\in H^2\).

\textbf{Constants and letters.} \(C\) and \(c\) are positive constants that may change from line to line. A norm without an index is the norm of \(L^2\). Letters that a section introduces keep their meaning in that section only.

\subsection{A.2\enspace Ground states exist and decay exponentially}

\medskip\noindent \textbf{Theorem A.1.} Let \(N\ge1\) and \(E_N<E_{N-1}\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The molecule has a ground state with \(N\) electrons.
\item
  The ground states span a space of finite dimension.
\item
  There is a number \(b>0\) with \(e^{b|x|}\Psi\in L^2\) for every ground state \(\Psi\).
\end{enumerate}

These facts are known. The proof is short, and its tools are used again below. Throughout this section \(n=N-1\).

A state \(s\) of \(N\) electrons has the components \(\psi_\sigma(x)\), with the spins \(\sigma\) and the positions \(x=(x_1,\dots,x_N)\). Its norm and its energy are
\[
\begin{gathered}
\|s\|^2=\sum_\sigma\int|\psi_\sigma|^2,\qquad
\mathcal E(s)=\sum_\sigma\int\Bigl(\tfrac12|\nabla\psi_\sigma|^2+U|\psi_\sigma|^2\Bigr),\\
U(x)=-\sum_j V(x_j)+\sum_{j<k}\frac1{|x_j-x_k|},
\end{gathered}
\]
where \(U\) is the Coulomb energy \(W\) of Section A.1. For a real number \(E\) the \emph{excess} is \(q(s)=\mathcal E(s)-E\|s\|^2\). It is a quadratic form, and it is not negative if \(E\le E_N\).

\subsubsection{A.2.1\enspace Two bounds for the energy}

Hardy's inequality for one electron, \(\int|f|^2/|y-R|^2\le4\int|\nabla f|^2\), and \(2ab\le\varepsilon a^2+b^2/\varepsilon\) give for every \(\varepsilon>0\) a constant \(C\) with
\[
\int V(x_j)\,|\psi|^2\le\varepsilon\int|\nabla_j\psi|^2+C\int|\psi|^2 . \tag{A.1}
\]

The same holds for each repulsion \(1/|x_j-x_k|\), with \(x_k\) in place of the nucleus. Hence there is a constant \(C\) with
\[
\|\nabla s\|^2\le4\,q(s)+C\|s\|^2,\qquad q(s)\le C\bigl(\|\nabla s\|^2+\|s\|^2\bigr) \tag{A.2}
\]
for all states \(s\), with a constant that depends on \(E\). The first bound also shows that \(E_N\) is finite.

\subsubsection{A.2.2\enspace Local compactness}

\medskip\noindent \textbf{Lemma A.2.} A sequence \(f_k\) that is bounded in \(H^1(\mathbb R^d)\) has a subsequence that converges in \(L^2\) on every ball.

\smallskip\noindent \emph{Proof.} A subsequence converges weakly in \(L^2\) together with its gradients. Let \(h_k\) be its difference from the limit. This sequence tends weakly to zero and is bounded in \(H^1\), by \(B\) say. We take a smooth function \(\zeta\ge0\) with integral one and support in the ball of radius \(r\), and the average \(\bar h_k(x)=\int\zeta(z)h_k(x+z)\,dz\). For every \(x\) it tends to zero, since \(h_k\) tends weakly to zero, and it is bounded by a constant that depends on \(\zeta\) and \(B\) only. By dominated convergence it tends to zero in \(L^2\) on every ball. The average differs from \(h_k\) little, for all \(k\) at once: \(\|\bar h_k-h_k\|_2\le C_d\,r\,\|\nabla h_k\|_2\le C_d\,r\,B\). We take \(r\) small first and then \(k\) large. \hspace*{\fill}$\square$

\subsubsection{A.2.3\enspace One electron far away}

\medskip\noindent \textbf{Lemma A.3.} Let \(E'\le E_n\) and \(\eta>0\). There are \(C\) and \(R\) such that for every state \(s\) of \(n+1\) electrons, every electron \(j\) and every bounded smooth function \(f\) of \(x_j\) with bounded gradient
\[
(E'-\eta)\,\|f s\|^2\le\mathcal E(fs)+C\sum_\sigma\int_{|x_j|<R}|f\psi_\sigma|^2 .
\]

Here \(fs\) need not be antisymmetric in electron \(j\), and its energy is the integral above.

\smallskip\noindent \emph{Proof.} For almost every fixed \(x_j\) and every spin of electron \(j\), the function \(\psi\) of the other electrons is a state of \(n\) electrons, so its energy is at least \(E'\) times the square of its norm. We multiply by \(f(x_j)^2\) and integrate over \(x_j\). This bounds the part of \(\mathcal E(fs)\) that belongs to the other electrons from below by \(E'\|fs\|^2\). The repulsion between electron \(j\) and the others is not negative. The rest is \(\tfrac12\|\nabla_j(fs)\|^2-\sum_\sigma\int V(x_j)|f\psi_\sigma|^2\). In the ball of a small radius \(\varrho\) about a nucleus \(1/|y-R_a|\le\varrho/|y-R_a|^2\), so by Hardy's inequality the kinetic energy bounds this part of the attraction. Elsewhere \(V\) is bounded, and outside a large ball it is at most \(\eta\). \hspace*{\fill}$\square$

\subsubsection{A.2.4\enspace Exponential tails}

Let \(t_j=\sqrt{1+|x_j|^2}\), and for \(r,L>0\) let
\[
w_j=\exp\Bigl(r\,\frac{L\,t_j}{L+t_j}\Bigr).
\]

This weight is smooth and at most \(e^{rL}\), and \(|\nabla w_j|\le r\,w_j\), since the derivative of \(Lt/(L+t)\) is at most one. For \(L\to\infty\) it increases to \(e^{r t_j}\).

\medskip\noindent \textbf{Lemma A.4.} Let \(E\le E_N\) and \(E<E'\le E_n\). There are \(r>0\) and \(C\), and for every \(L>0\) a number \(K\), such that for all states \(s\) of \(N\) electrons
\[
\sum_j\|w_j s\|^2\le C\|s\|^2+K\,q(s).
\]

The constant \(C\) does not depend on \(L\).

\smallskip\noindent \emph{Proof.} Let \(\delta=E'-E\) and \(r^2=\delta/4\). We choose \(c>0\), depending on \(L\), so small that the functions \(f_j=c\,w_j\) satisfy \(\sum_jf_j^2\le\tfrac12\), and put \(a=(1-\sum_jf_j^2)^{1/2}\). Then \(a\) is smooth and \(a^2+\sum_jf_j^2=1\). Since \(a\nabla a=-\sum_jf_j\nabla f_j\) and \(\sum_jf_j^2\le a^2\), Cauchy--Schwarz gives \(|\nabla a|^2\le\sum_j|\nabla f_j|^2\). The product rule gives the localization formula
\[
\mathcal E(as)+\sum_j\mathcal E(f_js)=\mathcal E(s)+\tfrac12\sum_\sigma\int\Bigl(|\nabla a|^2+\sum_j|\nabla f_j|^2\Bigr)|\psi_\sigma|^2
\le\mathcal E(s)+r^2\sum_j\|f_js\|^2 . \tag{A.3}
\]

The function \(a\) is symmetric in the electrons, so \(as\) is a state and \(\mathcal E(as)\ge E\|as\|^2\). Lemma A.3 with \(\eta=\delta/4\) bounds \(\mathcal E(f_js)\) from below. On the ball \(|x_j|<R\) the weight \(w_j\) is at most \(B=e^{r(1+R)}\), which does not depend on \(L\). Since \(\|s\|^2=\|as\|^2+\sum_j\|f_js\|^2\), (A.3) becomes
\[
\Bigl(\delta-\tfrac\delta4-r^2\Bigr)\sum_j\|f_js\|^2\le q(s)+N\,C_0\,c^2B^2\|s\|^2 ,
\]
where \(C_0\) is the constant of Lemma A.3. The bracket is \(\delta/2\). We divide by \(c^2\). \hspace*{\fill}$\square$

\subsubsection{A.2.5\enspace Nearly optimal states converge}

\medskip\noindent \textbf{Proposition A.5.} Let \(E=E_N<E_n\), and let \(s_k\) be states with \(\|s_k\|=1\) and \(q(s_k)\to0\). A subsequence converges in \(L^2\) to a ground state.

\smallskip\noindent \emph{Proof.} By (A.2) the sequence is bounded in \(H^1\), so by Lemma A.2 a subsequence converges in \(L^2\) on every ball. If \(|x|\ge NL\), then some \(|x_j|\ge L\), and there \(w_j^2\ge e^{rL}\). Therefore Lemma A.4 gives
\[
\sum_\sigma\int_{|x|\ge NL}|\psi_{k,\sigma}|^2\le e^{-rL}\bigl(C+K\,q(s_k)\bigr).
\]

We take \(L\) large first and then \(k\) large. The mass far away is small, so the subsequence converges in \(L^2\).

The gradients converge too. The form \(q\) is not negative, so the parallelogram identity gives \(q(s_k-s_l)\le2q(s_k)+2q(s_l)\to0\). By (A.2) \(\|\nabla(s_k-s_l)\|\to0\). Thus the limit \(t\) is in \(H^1\), it is antisymmetric, and \(\|t\|=1\). By (A.2) \(q(t-s_k)\to0\), and \(q(t)\le2q(t-s_k)+2q(s_k)\) tends to zero. Hence \(\mathcal E(t)=E_N\). \hspace*{\fill}$\square$

\subsubsection{A.2.6\enspace The three statements}

\textbf{Existence.} By the definition of \(E_N\) there are normalized states with \(q(s_k)\to0\). Proposition A.5 gives a ground state.

\textbf{Finite dimension.} Suppose that for every \(d\) there are \(d\) orthonormal ground states. Then there is a sequence of ground states with \(\|s_k-s_l\|^2\ge\tfrac12\) for all \(k\ne l\). Indeed, if \(s_1,\dots,s_m\) are found, we take \(m+1\) orthonormal ground states. Their mutual distances are \(\sqrt2\). If each of them had a squared distance below \(\tfrac12\) from one of \(s_1,\dots,s_m\), two of them would be close to the same \(s_i\), and their squared distance would be below \(2\). Hence one of them can be added. By Proposition A.5 a subsequence converges, which is impossible.

\textbf{Decay.} We take \(E=E_N\) and \(E_N<E'\le E_n\). For a ground state \(q(s)=0\), so Lemma A.4 says \(\sum_j\|w_js\|^2\le C\) for every \(L\), with the same \(r\) and \(C\) for all ground states. Let \(L\to\infty\). By monotone convergence \(e^{r|x_j|}\psi_\sigma\) is in \(L^2\) for every \(j\). Since \(|x|\le N\max_j|x_j|\), the function \(e^{b|x|}\psi_\sigma\) is in \(L^2\) for \(b=r/N\). \hspace*{\fill}$\square$

\subsection{A.3\enspace The density is regular, and its zeros are zeros of the wavefunction}

\medskip\noindent \textbf{Proposition A.6.} Let \(E_n<E_{n-1}\), and let \(\rho\) be the density of a ground state of \(n\ge1\) electrons, pure or mixed. Then \(\rho\) has a representative with these properties. It is Lipschitz and not negative, its integral is \(n\), and \(\sqrt\rho\) is in \(H^1\). The function \(\Delta\rho+4V\rho\) is locally bounded, and \(\rho\) is smooth off the nuclei.

If \(\rho(p)=0\), then every ground state with a positive weight in \(\rho\) vanishes at \(p\).

The proof uses only that all ground states have the same energy \(E\). It needs no regularity theory for elliptic equations and no partition of the configurations.

\subsubsection{A.3.1\enspace One solution for a mixture}

Let \(\rho=\sum_kw_k\rho_k\), where \(\rho_k\) is the density of the ground state \(\Psi_k\). We put \(u=(\sqrt{w_k}\,\Psi_k)_k\). This is one function on \(\mathbb R^{3n}\) with values in the Hilbert space of square-summable sequences, and
\[
 \rho(y)=\sum_j\int_{x_j=y}|u|^2 .
\]

The kinetic energies of the \(\Psi_k\) have a common bound, so \(u\in H^1\). The equation holds for every component:
\[
 \Delta u=2(W-E)u, \tag{A.4}
\]
where \(W\) is the Coulomb energy. By Hardy's inequality \(Wu\in L^2\), so \(u\in H^2\). The rest of the proof treats a function \(u\in H^2\) with values in a Hilbert space that solves (A.4). \(\langle\cdot,\cdot\rangle\) is the real part of the inner product.

\subsubsection{A.3.2\enspace Bounds near one position}

A function \(f\in L^1(\mathbb R^{3n})\) is \emph{ball bounded} for electron \(j\) if for some \(B\), all centers \(c\) and all \(r>0\)
\[
 \int_{|x_j-c|<r}|f|\le Br^3 .
\]

By Lebesgue's differentiation theorem the integral of \(f\) over the other electrons is then a bounded function of \(x_j\).

\textbf{The poles are removed.} A pole of \(W\) belongs to a relative position \(y\): \(x_i-R_a\) with \(\kappa=Z_a\), or \(x_i-x_k\) with \(\kappa=-\frac12\). The factor \(f=1+\kappa(1-e^{-|y|})\) lies between two positive constants and has a bounded gradient. \(\Delta f\) is \(2s\kappa/|y|\) plus a bounded function, with \(s=1\) for a nucleus and \(s=2\) for two electrons. So the product \(w\) of \(u\) with all these factors is in \(H^2\) and satisfies
\[
 |\Delta w|\le C(|w|+|\nabla w|) . \tag{A.5}
\]

\textbf{The gradient is ball bounded.} Let \(y\) be the position of electron \(j\) from \(c\), and \(G=(|y|^2+r^2)^{-1/2}\). Then \(-\Delta G=3r^2G^5\), which is at least \(\frac12r^{-3}\) for \(|y|<r\), and \(|\nabla G|\le G^2\). Two integrations by parts give the following inequality. The term \(-2\int G|D^2w|^2\) on the right is left out.
\[
 -\int\Delta G\,|\nabla w|^2\le2\int G|\Delta w|^2+2\int\langle\nabla G\cdot\nabla w,\Delta w\rangle .
\]

By (A.5) and \(2G\le1+G^2\) the right side is at most \(C\int(1+G^2)(|w|^2+|\nabla w|^2)\). Since \(G\le1/|y|\), Hardy's inequality for \(w\) and for \(\nabla w\) bounds it by \(C\|w\|_{H^2}^2\), for all \(c\) and \(r\). The same weight in \(\int\Delta G|w|^2=2\int G(\langle w,\Delta w\rangle+|\nabla w|^2)\) treats \(|w|^2\). Hence \(|w|^2+|\nabla w|^2\) is ball bounded, and so is \(|u|^2+|\nabla u|^2\).

\textbf{The energy without one electron.} \((W+V(x_j))|u|^2\) is ball bounded for electron \(j\). For each of its poles is a pole in the position of another electron \(x_k\). Hardy's inequality in \(x_k\) holds for almost all values of the other positions. Its integral over \(|x_j-c|<r\) and the bound for \(|u|^2+|\nabla u|^2\) give the claim.

\subsubsection{A.3.3\enspace Lipschitz, the root and the Laplacian}

For a test function \(\eta\) on \(\mathbb R^3\), integration by parts and (A.4) give, in the sense of distributions,
\[
 \nabla\rho=\sum_j\int_{x_j=y}2\langle u,\nabla_ju\rangle,\qquad
 \Delta\rho+4V\rho=\sum_j\int_{x_j=y}\Big(4\big(W+V(x_j)-E\big)|u|^2+2|\nabla u|^2\Big) .
\]

By Section A.3.2 both right sides are bounded. Therefore \(\rho\) has a Lipschitz representative. With the inequality of Cauchy and Schwarz, \(|\nabla\rho|^2\le4\rho\,t\) with \(t=\sum_j\int_{x_j=y}|\nabla_ju|^2\), which is integrable. Thus \(\sqrt{\rho+\epsilon}\) is bounded in \(H^1\) up to the constant \(\sqrt\epsilon\), and \(\epsilon\to0\) gives \(\sqrt\rho\in H^1\).

\subsubsection{A.3.4\enspace Derivatives along a common shift}

Let \(\xi\) be a test function on \(\mathbb R^3\) with \(\xi(R_a)=0\) for all nuclei. For \(c=1,2,3\) let
\[
 L_c=\sum_k\xi(x_k)\,\partial_{k,c} .
\]

This field shifts all electrons at once. Let \(a\) and \(b\) be the positions of two electrons, or of an electron and a nucleus. The shift of a nucleus is \(\xi(R_a)=0\), so in both cases
\[
 L_c\frac1{|a-b|}=\frac1{|a-b|}\,s(a,b),\qquad s(a,b)=-\frac{(\xi(a)-\xi(b))\,(a-b)_c}{|a-b|^2},
\]
and \(s\) is bounded. The bounded functions that arise from sums, products and further derivatives have the same property: they are polynomials in values of test functions, in difference quotients \((\zeta(a)-\zeta(b))/|a-b|\) and in the components of \((a-b)/|a-b|\). Hence all derivatives of \(W\) along the fields are sums of poles times bounded functions of this class.

\textbf{Claim A.7.} If \(v\in H^2\), \(\Delta v=2(W-E)v+q\), and \(q\) has \(k\) derivatives along the fields in \(L^2\), then \(v\) has \(k\) derivatives along the fields in \(H^2\).

\smallskip\noindent \emph{Proof.} By induction on \(k\), for all \(v\) and \(q\) at once. For \(k=0\) there is nothing to prove. For the step, the claim for \(k\) gives \(k\) derivatives of \(v\) in \(H^2\). The field and a partial derivative commute up to partial derivatives of the first order:
\[
 [\partial_{p,d},L_c]=(\partial_d\xi)(x_p)\,\partial_{p,c} .
\]

So \(w=L_cv\) satisfies \(\Delta w=2(W-E)w+q'\) with
\[
 q'=2(L_cW)\,v+L_cq+\sum_{p,d}\Big(2(\partial_d\xi)(x_p)\,\partial_{p,d}\partial_{p,c}v+(\partial_d^2\xi)(x_p)\,\partial_{p,c}v\Big) .
\]

First \(w\in H^2\): it is in \(H^1\), and the right side is in \(L^2\) by Hardy's inequality and \(v\in H^2\). Next, \(q'\) has \(k\) derivatives along the fields in \(L^2\). For the last sum this holds because \(v\) has \(k\) derivatives in \(H^2\). For the first term it follows from Hardy's inequality and the form of the derivatives of \(W\). For \(L_cq\) it is the assumption. Hence the claim for \(k\) applies to \(w\). \hspace*{\fill}$\square$

With \(q=0\), all derivatives of \(u\) along the fields are in \(H^2\).

\subsubsection{A.3.5\enspace Smooth off the nuclei}

Let \(x_0\) be a point that is not a nucleus. We take \(\xi\) as above with \(\xi=1\) near \(x_0\). For a test function \(\varphi\) with \(\xi=1\) on its support, \(f\in H^1\), \(\kappa\in\mathbb R^3\) and \(\theta\in\mathbb R\) we put
\[
 I(\varphi,f;\theta)=\int\cos(\kappa\cdot x_j+\theta)\,\varphi(x_j)\,|f|^2 .
\]

\textbf{Claim A.8.} Let \(\varphi\) be any test function with \(\xi=1\) on its support. If \(f\) has \(m\) derivatives along the fields in \(H^1\), then \(|\kappa|^m|I(\varphi,f;\theta)|\le C\) for all \(\kappa\) and \(\theta\).

\smallskip\noindent \emph{Proof.} By induction on \(m\), for all \(\varphi\) and \(f\) at once. For \(\varphi(x_j)\ne0\) the field \(L_c\) moves electron \(j\) by the unit vector \(c\). The divergence of \(L_c\) is \(\sum_k(\partial_c\xi)(x_k)\). With \(h=L_cf+\frac12\sum_k(\partial_c\xi)(x_k)f\), integration by parts gives
\[
 \kappa_c\,I(\varphi,f;\theta+\tfrac\pi2)=-I(\partial_c\varphi,f;\theta)-\tfrac12I(\varphi,f+h;\theta)+\tfrac12I(\varphi,f-h;\theta) ,
\]
because \(4\langle f,h\rangle=|f+h|^2-|f-h|^2\). The functions \(f\) and \(f\pm h\) have \(m-1\) derivatives along the fields in \(H^1\), and the support of \(\partial_c\varphi\) is in that of \(\varphi\). Therefore the claim for \(m-1\) applies to the right side. \hspace*{\fill}$\square$

Now let \(\varphi=1\) near \(x_0\). The sum of \(I(\varphi,u;\theta)\) over \(j\) is the integral of \(\cos(\kappa\cdot y+\theta)\,\varphi(y)\rho(y)\). Thus the Fourier transform of the continuous function \(\varphi\rho\) decays faster than every power. By Fourier inversion \(\varphi\rho\) is smooth, and \(\rho\) is smooth near \(x_0\).

\subsubsection{A.3.6\enspace A zero of the density}

Let \(\rho=\sum_kw_k\rho_k\) be continuous with \(\rho(p)=0\), and let \(w_k>0\). For every electron \(j\)
\[
 w_k\int_{|x_j-p|<t}|\Psi_k|^2\le\int_{|y-p|<t}\rho\,dy=o(t^3)\qquad(t\to0).
\]

Hence \(\Psi_k\) vanishes at \(p\).

\subsection{A.4\enspace One or two electrons, and the nucleus of an atom}

\medskip\noindent \textbf{Proposition A.9.} Let \(E_N<E_{N-1}\), and let \(\Psi\) be a ground state of \(N\ge1\) electrons.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(N\le2\), then \(\Psi\) vanishes at no point.
\item
  If the molecule has only one nucleus, then \(\Psi\) does not vanish at this nucleus.
\end{enumerate}

For a state \(s\) let \(q(s)=\mathcal E(s)-E_N\|s\|^2\), and let \(q(s,t)\) be the real symmetric form with \(q(s,s)=q(s)\). It is not negative on states, so \(q(s,t)^2\le q(s)\,q(t)\). For the ground state \(q(\Psi)=0\), hence \(q(\Psi,t)=0\) for every state \(t\).

\subsubsection{A.4.1\enspace A kernel}

For \(z\in\mathbb R^3\) and \(\epsilon>0\) let
\[
K_\epsilon(z)=\frac{\epsilon^2}{|z|\,(|z|^2+\epsilon^2)^2}.
\]

\medskip\noindent \textbf{Lemma A.10.} Let \(\mu\) be a finite measure on \(\mathbb R^3\) with \(\mu(|z|<t)=o(t^3)\) for \(t\to0\). Then \(\int K_\epsilon\,d\mu\to0\) for \(\epsilon\to0\).

\smallskip\noindent \emph{Proof.} Let \(\delta>0\), and let \(\mu(|z|<t)\le\delta t^3\) for \(t\le t_0\). In particular the point zero has no mass. We divide the ball of radius \(t_0/2\) into the shells \(2^k\epsilon\le|z|<2^{k+1}\epsilon\), \(k\in\mathbb Z\). On a shell with \(k<0\) the kernel is at most \(2^{-k}\epsilon^{-3}\) and the measure at most \(8\delta\,2^{3k}\epsilon^3\). On a shell with \(k\ge0\) the kernel is at most \(2^{-5k}\epsilon^{-3}\). The sum over all shells is at most \(C\delta\). Outside the ball the kernel is at most \(\epsilon^2(t_0/2)^{-5}\). \hspace*{\fill}$\square$

\subsubsection{A.4.2\enspace The nucleus of an atom}

Let the only nucleus have the charge \(Z\) and the position \(p\), and suppose that \(\Psi\) vanishes at \(p\). We put \(y_j=x_j-p\).

\textbf{A shift costs little energy.} For \(a\in\mathbb R^3\) let \(\Psi_a(x)=\Psi(x_1+a,\dots,x_N+a)\). The shift changes only the attraction, so
\[
q(\Psi_a)=Z\sum_\sigma\int\sum_j\Big(\frac1{|y_j|}-\frac1{|y_j-a|}\Big)|\Psi_\sigma|^2 . \tag{A.6}
\]

We add this over the six vectors \(a=\pm re_i\), where \(e_1,e_2,e_3\) is the standard basis. For \(|y|\le2r\) the sum of the brackets is at most \(6/|y|\). For \(|y|>2r\) the function \(1/|y-a|\) is smooth for \(|a|\le r\), the terms of odd order cancel, the terms of second order cancel because \(1/|y|\) is harmonic, and the rest is at most \(Cr^4|y|^{-5}\). In both cases
\[
\sum_a\Big(\frac1{|y|}-\frac1{|y-a|}\Big)\le C\,r^2K_r(y).
\]

By Lemma A.10 the sum of the six energies \(q(\Psi_a)\) is \(o(r^2)\). None of them is negative, so each of them is \(o(r^2)\).

\textbf{The total force is zero.} Let \(m\) be a bounded smooth function of \(x\) with bounded gradient, symmetric in the electrons and zero if some \(|y_j|<2\delta\). Then \(m\Psi\) is a state. Let \((m\Psi)_a\) be its shift. The energies \(q((m\Psi)_a)\) have a common bound, so \(q(\Psi_a,(m\Psi)_a)^2\le C\,q(\Psi_a)=o(r^2)\) for \(|a|=r\). Since \(q(\Psi,m\Psi)=0\), the change of the attraction gives
\[
q(\Psi_a,(m\Psi)_a)=Z\sum_\sigma\int m\sum_j\Big(\frac1{|y_j|}-\frac1{|y_j-a|}\Big)|\Psi_\sigma|^2 .
\]

We take \(a=re_i\), divide by \(r\) and let \(r\to0\). By dominated convergence
\[
\sum_\sigma\int m\,F_i\,|\Psi_\sigma|^2=0,\qquad F(x)=\sum_j\frac{y_j}{|y_j|^3}.
\]

Let \(\chi\ge0\) be a smooth symmetric cutoff that is zero if an electron is close to \(p\) and if \(|x|\) is large, and take \(m=\chi F_i\). Then \(\chi F_i^2|\Psi|^2=0\) almost everywhere, for \(i=1,2,3\) and all such \(\chi\). So \(F=0\) almost everywhere where \(\Psi\ne0\).

But \(F\ne0\) almost everywhere. For given positions of the other electrons \(F=0\) prescribes the value of \(y_1/|y_1|^3\), and the map \(z\mapsto z/|z|^3\) is injective. Hence \(\Psi=0\), a contradiction.

\subsubsection{A.4.3\enspace A zero spreads}

Let \(X\) be the position of electron \(j\) and \(y\) the positions of the others.

\medskip\noindent \textbf{Lemma A.11.} Let \(w\ge0\) be in \(L^2\) and solve \(H_Nw=Ew\) in the sense of distributions. Let \(T\) be the set \(|X-p|<R\), \(|y-y_0|<\varrho\), and let the Coulomb energy be bounded from above on \(T\). If the integral of \(w^2\) over \(|X-p|<t\) is \(o(t^3)\), then \(w=0\) almost everywhere on \(T\).

\smallskip\noindent \emph{Proof.} Let \(\theta(u)=e^{-1/u}\) for \(u>0\) and \(\theta(u)=0\) for \(u\le0\). The function \(b(y)=\theta(\varrho^2-|y-y_0|^2)\) is positive exactly for \(|y-y_0|<\varrho\) and satisfies \(\Delta b\ge-C_2b\), since near the boundary the second derivative of \(\theta\) dominates. For \(\epsilon>0\) let
\[
g_\epsilon(X)=\frac1s\,\theta\Big(\frac{R-s}\tau\Big),\qquad s=\sqrt{\epsilon^2+|X-p|^2}.
\]

This is \(h(s)/s\) with \(h(s)=\theta((R-s)/\tau)\). In three dimensions
\[
\Delta g_\epsilon=\Big(1-\frac{\epsilon^2}{s^2}\Big)\frac{h''}s+\frac{3\epsilon^2h'}{s^4}-\frac{3\epsilon^2h}{s^5}.
\]

From \(\theta''(u)=(1-2u)u^{-4}\theta(u)\) it follows that \(h''\ge Ah\) for every given \(A\), if \(\tau\) is large. So
\[
\Delta g_\epsilon\ge A\,g_\epsilon-C\,K_\epsilon(X-p)\,1_{|X-p|<R},
\]
with \(C\) independent of \(\epsilon\). The product \(\varphi_\epsilon=g_\epsilon b\) is a smooth function with compact support. On \(T\) let \(W-E\le C_1\), and choose \(A=2(C_1+1)+C_2\). Then
\[
(H_N-E)\varphi_\epsilon\le-\varphi_\epsilon+C\,K_\epsilon(X-p)\,1_T .
\]

We multiply by \(w\ge0\) and integrate. The left side gives zero, so \(\int\varphi_\epsilon w\le C\int_TK_\epsilon(X-p)\,w\). By the Cauchy--Schwarz inequality the integral of \(w\) over the part \(|X-p|<t\) of \(T\) is at most \((Ct^3)^{1/2}\,o(t^3)^{1/2}=o(t^3)\). By Lemma A.10 the right side tends to zero for \(\epsilon\to0\). The function \(\varphi_\epsilon\) increases as \(\epsilon\) decreases. Therefore \(\int\varphi_\epsilon w=0\) for every \(\epsilon>0\). Every point of \(T\) has \(\varphi_\epsilon>0\) for small \(\epsilon\). \hspace*{\fill}$\square$

\subsubsection{A.4.4\enspace One or two electrons}

For one and for two electrons there is a function \(\chi\ne0\) of the spins that changes by the sign of a permutation of the electrons: the constant one, and the singlet. Let
\[
w=\Big(\sum_\sigma|\Psi_\sigma|^2\Big)^{1/2}
\]
be the length of the ground state.

\textbf{The length solves the equation.} The function \(w\) is symmetric, and \(|\nabla w|^2\le\sum_\sigma|\nabla\Psi_\sigma|^2\) by the Cauchy--Schwarz inequality. Thus \(\chi w\) is a state, and its energy divided by the square of its norm is at most \(E_N\). Hence \(q(\chi w)=0\) and \(q(\chi w,t)=0\) for all states \(t\). We take \(t=\chi\eta\) with a symmetric test function \(\eta\). As \(w\) is symmetric, the equation \(H_Nw=E_Nw\) then holds against all test functions.

\textbf{No zero.} Suppose that \(\Psi\) vanishes at \(p\). Then the integral of \(w^2\) over \(|x_j-p|<t\) is \(o(t^3)\) for every \(j\). For almost every \(z=(z_1,\dots,z_N)\) the distances \(|z_j-p|\) are different. Let electron \(j\) be the closest to \(p\). We take \(R\) slightly larger than \(|z_j-p|\) and \(\varrho\) small. On the set \(T\) of Lemma A.11 for \(y_0=(z_k)_{k\ne j}\) the electrons then have distances from each other above a positive number. Hence the repulsion is bounded on \(T\), and the attraction is negative. By Lemma A.11 \(w=0\) near \(z\). So \(w=0\) almost everywhere, a contradiction. \hspace*{\fill}$\square$

\section{Appendix B: Some electrons leave, and an ion stays}\label{app-B}

This appendix proves the statements of Section 3.2.

\textbf{Main statement.} Every localized eigenstate \(\Psi\) has escape data: a slowest rate \(D>0\) and an open cone of directions in which \(m\ge1\) of its electrons leave at this rate, while the other \(q\) electrons stay near the nuclei (Theorem B.1). If \(q\ge1\), there is a localized eigenstate of the \(q\) electrons with the energy \(E+\frac12D^2\), and it vanishes at every point \(p\) at which \(\Psi\) vanishes in the sense of Section A.1 (Lemma B.6).

\textbf{Outline of the proof.} All estimates come from one identity, (B.1), for the wavefunction multiplied by a growing weight \(e^F\). In Section B.1 we consider the set \(\mathcal K\) of all \(\eta\) with \(e^{\eta\cdot x}\Psi\in L^2\). It is convex, and \(D\) is its distance from the origin to its boundary. The identity shows that the boundary cannot be too flat where a ball inside \(\mathcal K\) touches it, and so the boundary points at the distance \(D\) fill an open set of directions. Section B.2 uses the identity with a weight close to \(e^{D|X|}\), where \(X\) are the positions of the electrons that leave. In the cone the weighted wavefunction varies slowly with \(X\), and the other electrons keep an exponential weight of their own. In Section B.3 we cut the wavefunction to slices far out in the cone, normalize them, and pass to the limit.

\subsection{B.1\enspace Some electrons leave in an open cone of directions}

Far from the nuclei a localized eigenstate is small. We find a cone of directions in which it is as large as possible. Some electrons leave there, and the others stay.

Let \(\Psi\) be a localized eigenstate of \(H_n\), \(n\ge1\). \emph{Escape data} of \(\Psi\) are a number \(D>0\), a number \(1\le m\le n\) of electrons that leave, and a nonempty open set \(\mathcal V\) of unit vectors of \(\mathbb R^{3m}\) with nonzero distinct blocks. After a permutation of the electrons, \(X\) are the positions of the first \(m\) electrons, \(r=|X|\), and \(y\) are the positions of the other \(q=n-m\). The data have three properties.

\begin{itemize}
\tightlist
\item
  \emph{The rate.} \(e^{t|x|}\Psi\in L^2\) for \(t<D\), and \(e^{t|x_j|}\Psi\notin L^2\) for \(t>D\) and every electron \(j\).
\item
  \emph{The weight.} For every compact \(K\subset\mathcal V\) there is \(b>0\) such that \(e^{(D-\epsilon)r+b|y|}\Psi\in L^2\) over \(X/r\in K\) for all \(\epsilon>0\).
\item
  \emph{No better rate.} For every nonempty open \(\mathcal V'\subset\mathcal V\) and all \(c,\epsilon>0\) the function \(e^{(D+\epsilon)r}\Psi\) is not in \(L^2\) over \(X/r\in\mathcal V'\), \(|y|<cr\).
\end{itemize}

\medskip\noindent \textbf{Theorem B.1.} Every localized eigenstate has escape data.

The only identity in the proof is one for the gradient of a weight. The geometry is that of balls inside a convex set.

\subsubsection{The weighted identity}

Let \(F\) be a smooth real function on \(\mathbb R^{3n}\), \(E\) a real number, \(v\in H^2\) with compact support, \(u=e^Fv\), \(g=\nabla F\) and \(\mathcal Au=g\cdot\nabla u+\frac12\Delta F\,u\). Then
\[
 2\|\mathcal Au\|^2+\int F''[\nabla u,\nabla\bar u]+\int\big(F''[g,g]-\tfrac14\Delta^2F-g\cdot\nabla W\big)|u|^2
   =2\operatorname{Re}\langle e^F(H_n-E)v,\mathcal Au\rangle . \tag{B.1}
\]

\smallskip\noindent \emph{Proof.} The product rule gives \(e^F(H_n-E)v=-\frac12\Delta u+\mathcal Au+\varphi u\) with \(\varphi=W-E-\frac12|g|^2\). We take twice the real part of the inner product with \(\mathcal Au\). The operator \(\mathcal A\) is antisymmetric, so
\[
 2\operatorname{Re}\langle\varphi u,\mathcal Au\rangle=-\int g\cdot\nabla\varphi\,|u|^2=\int\big(F''[g,g]-g\cdot\nabla W\big)|u|^2 .
\]

Two integrations by parts give \(-\operatorname{Re}\langle\Delta u,\mathcal Au\rangle=\int F''[\nabla u,\nabla\bar u]-\frac14\int\Delta^2F\,|u|^2\). Both formulas hold for smooth \(u\). They pass to \(u\in H^2\), because Hardy's inequality bounds the integrals of \(|u|^2/|x_i-R_a|^2\) and \(|u|^2/|x_i-x_j|^2\). \hspace*{\fill}$\square$

\subsubsection{Setting}

Let \(\Psi\) be a localized eigenstate of \(H_n\), \(n\ge1\), with energy \(E\). We write \(|\Psi|^2=\sum_\sigma|\Psi_\sigma|^2\), which is invariant under permutations of the electrons. All norms contain the sum over the spins. The point \(x=(x_1,\dots,x_n)\) has blocks \(x_i\in\mathbb R^3\). A hat means the unit vector. Put
\[
 \mathcal K=\{\eta\in\mathbb R^{3n}:e^{\eta\cdot x}\Psi\in L^2\},\qquad
 D=\operatorname{dist}(0,\partial\mathcal K),\qquad d(c)=\operatorname{dist}(c,\partial\mathcal K)\quad(c\in\operatorname{int}\mathcal K).
\]

By Hölder's inequality \(\mathcal K\) is convex. It is invariant under permutations of the blocks, and zero is an interior point.

\textbf{(a)} Let the closed ball \(\overline B(c,\tau)\) lie in \(\operatorname{int}\mathcal K\). Then finitely many \(\eta_k\in\mathcal K\) have a convex hull that contains this ball, so \(e^{c\cdot x+\tau|x|}\le\sum_ke^{\eta_k\cdot x}\) and \(e^{c\cdot x+\tau|x|}\Psi\in L^2\). Conversely this gives \(\overline B(c,\tau)\subset\mathcal K\).

\textbf{(b)} Let \(c+\tau\nu\in\operatorname{int}\mathcal K\) for a unit vector \(\nu\). Then some \(\eta\in\operatorname{int}\mathcal K\) and \(\delta>0\) satisfy \(\eta\cdot x\ge c\cdot x+(\tau+\delta)|x|\) on a cone around \(\nu\): we take \(\eta=c+(\tau+2\delta)\nu\).

By (a) the full rate of \(\Psi\) is \(D\). A \emph{contact} is a point of \(\partial\mathcal K\) with length \(D\). If \(D<\infty\), contacts exist.

\subsubsection{B.1.1\enspace Three facts about weights}

Here \(F\) is smooth, its derivatives of the orders one to four are bounded, and \(e^F\Psi\in L^2\). We put \(u=e^F\Psi\), \(g=\nabla F\) and \(\mathcal Au=g\cdot\nabla u+\frac12\Delta F\,u\).

\textbf{Energy.} By Hardy's inequality \(W\Psi\in L^2\), so \(\Psi\in H^2\). Testing the equation with \(e^{2F}\overline\Psi\) and cutoffs gives
\[
 \tfrac12\int|\nabla u|^2+\int(W-E-\tfrac12|g|^2)|u|^2=0 . \tag{B.2}
\]

The attraction is form bounded with bound zero. Hence \(\int|\nabla u|^2\le C\int|u|^2\), where \(C\) depends on \(F\) only through \(\sup|g|\).

\textbf{Identity.} The weighted identity for \(\chi(x/k)\Psi\), with a cutoff \(\chi\), and \(k\to\infty\) gives
\[
 2\|\mathcal Au\|^2+\int F''[\nabla u,\nabla\bar u]+\int\big(F''[g,g]-\tfrac14\Delta^2F\big)|u|^2=\int g\cdot\nabla W\,|u|^2 . \tag{B.3}
\]

\textbf{Repulsion.} Let \(T\) exchange the electrons \(i\) and \(j\). The vector \(x-Tx\) has the blocks \(\pm(x_i-x_j)\) at \(i\) and \(j\) and no other. Therefore \(g\cdot\nabla|x_i-x_j|^{-1}=-g(x)\cdot(x-Tx)\,|x_i-x_j|^{-3}\). We average over \(x\) and \(Tx\). The contribution of the pair to the right side of (B.3) is not positive if
\[
 \big(e^{2F(x)}g(x)-e^{2F(Tx)}g(Tx)\big)\cdot(x-Tx)\ge0 . \tag{B.4}
\]

This holds in two cases.

\begin{itemize}
\tightlist
\item
  \(F\) is convex. Then \(e^{2F}\) is convex, and \(2e^{2F}g\) is its gradient.
\item
  \(F=c\cdot x+G(N)\), where \(G\) is nondecreasing and \(N\) is convex and symmetric in the electrons. The part with \(c\) gives \(e^{2G(N)}(e^{2c\cdot x}-e^{2c\cdot Tx})\,c\cdot(x-Tx)\ge0\). For the other part \(\nabla N(x)\cdot(x-Tx)\ge N(x)-N(Tx)=0\) and \(\nabla N(Tx)\cdot(x-Tx)=-\nabla N(x)\cdot(x-Tx)\).
\end{itemize}

\subsubsection{B.1.2\enspace The rate is finite}

Suppose \(\mathcal K=\mathbb R^{3n}\). Let \(t=\sqrt{1+|x_1|^2}\) and \(F=\lambda f\), \(f=t-\sqrt t\), with \(\lambda\ge1\). This \(F\) is convex. By (B.4) only the attraction of electron 1 remains on the right side of (B.3). There are \(c,C,R_1\) that do not depend on \(\lambda\) with
\[
 F''[g,g]\ge c\lambda^3t^{-3/2},\qquad |\Delta^2F|\le C\lambda t^{-2},\qquad
 |g\cdot\nabla W_{\rm nuc}|\le C\lambda t^{-2}\qquad(|x_1|\ge R_1).
\]

Let \(f_1\) be the value of \(f\) at \(|x_1|=R_1\). For \(|x_1|\le R_1\) we have \(F''\ge0\), \(|\Delta^2F|\le C\lambda\) and \(e^F\le e^{\lambda f_1}\), and Hardy's inequality for \(\Psi\) itself bounds the attraction. Thus for large \(\lambda\)
\[
 \tfrac c2\lambda^3\int_{|x_1|\ge R_1}t^{-3/2}e^{2\lambda f}|\Psi|^2\le C'\lambda e^{2\lambda f_1} .
\]

As \(f\) increases in \(|x_1|\), the integral of \(t^{-3/2}|\Psi|^2\) over \(|x_1|\ge R_1\) is \(O(\lambda^{-2})\), hence zero. By exchange \(\Psi\) has compact support.

Now we use the weighted identity for \(\Psi\), the weight \(F=\frac\lambda2|x|^2\) and the molecule without nuclei. The attraction \(V\) of the electrons by the nuclei goes to the right side: \((H_n+V-E)\Psi=V\Psi\). By (B.4)
\[
 2\|\mathcal Au\|^2+\lambda\int|\nabla u|^2\le2\operatorname{Re}\langle Vu,\mathcal Au\rangle\le2\|\mathcal Au\|^2+\tfrac12\|Vu\|^2 ,
\]
and Hardy's inequality gives \(\|Vu\|^2\le C\int|\nabla u|^2\) with \(C\) independent of \(\lambda\). Hence \(\nabla u=0\) and \(\Psi=0\). This contradiction shows \(D<\infty\).

\subsubsection{B.1.3\enspace A touching ball has a radial normal}

For \(c\in\operatorname{int}\mathcal K\) let \(T(c)\) be the set of unit vectors \(\nu\) with \(c+d(c)\nu\in\partial\mathcal K\). It is compact and not empty. The ball \(B(c,d(c))\) lies in \(\mathcal K\) and touches \(\partial\mathcal K\) there. So the hyperplane that supports \(\mathcal K\) at this point is orthogonal to \(\nu\), and
\[
 \mathcal K\subset\{\eta:\eta\cdot\nu\le c\cdot\nu+d(c)\},\qquad
 d(c')\le d(c)-\nu\cdot(c'-c)\qquad(\nu\in T(c)). \tag{B.5}
\]

\medskip\noindent \textbf{Proposition B.2.} Let \(0\ne c\in\operatorname{int}\mathcal K\). Suppose that \(\nu_i\ne0\) for all \(\nu\in T(c)\) and all \(i\) with \(c_i\ne0\). Then \(T(c)\) contains \(\hat c\) or \(-\hat c\).

\smallskip\noindent \emph{Proof.} Let \(\rho=d(c)\) and suppose the contrary. For large \(|x|\) we divide the directions into a small open neighborhood \(\Gamma\) of \(T(c)\) and the rest. By compactness there are \(\kappa,\epsilon,\delta>0\) such that \(|c|^2-(c\cdot\nu)^2\ge\kappa\) on \(\Gamma\), \(|\nu_i|\ge\epsilon\) on \(\Gamma\) if \(c_i\ne0\), and by (b) finitely many \(\eta_k\in\operatorname{int}\mathcal K\) satisfy
\[
 c\cdot x+(\rho+\delta)|x|\le\max_k\eta_k\cdot x\qquad(\hat x\notin\Gamma). \tag{B.6}
\]

\emph{The weight.} For \(R\ge1\) and \(y\in\mathbb R^3\) let \(\phi(y)=\sqrt{R^2+|y|^2}-R\) and \(N(x)=\big(R^2+\sum_i\phi(x_i)^2\big)^{1/2}\). Then \(N\) is smooth, convex and symmetric, and \(|x|-\sqrt nR\le N\le|x|+R\). It is \(R\) times the same function for \(R=1\) at \(x/R\). Hence with a constant \(C\) that depends on \(n\) only
\[
 |\nabla N|\le1,\qquad|\partial^jN|\le CR^{2-j}/N\quad(j=2,3,4).
\]

For \(\mu\ge1\), \(0<\gamma\le\delta\) and \(\rho/2\le\tau<\rho\) let
\[
 F=c\cdot x+G(N),\qquad G(s)=\tau s+\gamma\,\frac{\mu s}{\mu+s}.
\]

Then \(\tau\le G'\le\rho+\gamma\), \(-\gamma/s\le G''\le0\) and \(|G^{(j)}|\le C\gamma s^{1-j}\) for \(j\ge2\). The second term of \(G\) is at most \(\gamma\mu\), so \(e^F\Psi\in L^2\) by (a). It increases to \(\gamma s\) as \(\mu\to\infty\). In the following, constants \(C\) do not depend on \(\mu,\tau,\gamma,R\), constants \(C_R\) do not depend on \(\mu,\tau\), and \(I=\int|u|^2/N\). This integral is finite.

\emph{The terms of (B.3).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(F''=G'\nabla^2N+G''\nabla N\otimes\nabla N\) and \(\nabla^2N\ge0\). By (B.2) for the weight \(F-\frac12\log N\), \(\int|\nabla u|^2/N\le CI\). Therefore \(\int F''[\nabla u,\nabla\bar u]\ge-C\gamma I\).
\item
  \(F''[g,g]\ge\tau\nabla^2N[g,g]-C\gamma/N\) with \(g=c+G'\nabla N\). As \(\frac12\phi(y)^2=\frac12|y|^2-R\sqrt{R^2+|y|^2}+R^2\) and the root is convex, \(N\nabla^2N\le1-\nabla N\otimes\nabla N\). Thus \(N\nabla^2N[\nabla N,\nabla N]\le1-|\nabla N|^2\). With \(|\nabla\phi(y)|^2=1-R^2/(R^2+|y|^2)\), \(N^2(1-|\nabla N|^2)=R^2+R^2\sum_i\Big(1-\frac R{\sqrt{R^2+|x_i|^2}}\Big)^2\le(1+n)R^2\). Hence this term is at most \(C_R/N^2\). On \(\Gamma\) the blocks with \(c_i\ne0\) are at least \(\epsilon|x|\), so \(N\nabla^2N[c,c]\to|c|^2-(c\cdot\hat x)^2\ge\kappa\) uniformly as \(|x|\to\infty\). Hence \(F''[g,g]\ge(\frac{\tau\kappa}4-C\gamma)/N\) on \(\Gamma\) for \(N\ge C_R\), and \(F''[g,g]\ge-(C\gamma+C_R/N)/N\) everywhere.
\item
  \(|\Delta^2F|\le C/(R^2N)+C_R/N^2\).
\item
  The repulsion has the good sign by (B.4).
\item
  \emph{Attraction, \(c_i=0\).} The block of \(g\) is \(G'\phi(x_i)\nabla\phi(x_i)/N\). We have \(\phi(y)\le|y|^2/(2R)\) and \(|\nabla\phi(y)|\le\min(1,|y|/R)\). Off a fixed ball that contains the nuclei the force is at most \(C/(RN)\). In this ball it is at most \(CR^{-2}N^{-1}\sum_a|x_i-R_a|^{-2}\), and Hardy's inequality for \(N^{-1/2}u\) with item 1 bounds its integral by \(CI/R^2\).
\item
  \emph{Attraction, \(c_i\ne0\).} Where \(|x_i|\ge\epsilon|x|\), the force is at most \(C_R/N^2\) for large \(|x|\). For bounded \(|x|\) we use Hardy's inequality for \(\Psi\). Elsewhere \(\hat x\notin\Gamma\), and by (B.6) \(e^{2F}\le C_R\sum_ke^{2\eta_k\cdot x}\). By (B.2) and Hardy's inequality \(\int|x_i-R_a|^{-2}e^{2\eta_k\cdot x}|\Psi|^2<\infty\). So this part is at most \(C_R\).
\end{enumerate}

By (B.6) also \(\int_{\hat x\notin\Gamma}|u|^2\le C_R\), and \(\int_{N\le s}|u|^2\le C(s)\). Together
\[
 \tfrac{\rho\kappa}8I\le C(\gamma+1/R)I+C_R\int|u|^2/N^2+C_R .
\]

We choose \(R\) large and \(\gamma\) small, and then split the last integral at a large value of \(N\). Hence \(I\le C_R\) for all \(\mu\ge1\) and \(\tau<\rho\). Let \(\mu\to\infty\) and \(\tau\to\rho\). By monotone convergence \(\int N^{-1}e^{2c\cdot x+2(\rho+\gamma)N}|\Psi|^2<\infty\). Therefore \(e^{c\cdot x+(\rho+\gamma/2)|x|}\Psi\in L^2\), and by (a) the ball about \(c\) with the radius \(\rho+\gamma/2\) lies in \(\mathcal K\). This contradicts \(\rho=d(c)\). \hspace*{\fill}$\square$

\subsubsection{B.1.4\enspace Contacts fill an open set}

\textbf{The lemma on constants.} Let \(\hat c\in T(c)\) for all \(c\ne0\) on a segment that avoids zero. Then \(h(c)=|c|+d(c)\) is constant on the segment. Indeed (B.5) gives \(h(c')-h(c)\le|c'|-|c|-\hat c\cdot(c'-c)\le C|c'-c|^2\). We exchange \(c\) and \(c'\). Thus \(h\) has derivative zero.

\textbf{Normals near a contact.} Let \(\zeta=D\omega\) be a contact, \(c\in\operatorname{int}\mathcal K\) and \(\nu\in T(c)\). The ball \(B(0,D)\) lies in \(\overline{\mathcal K}\), so (B.5) gives \(D\le c\cdot\nu+d(c)\). With \(d(c)\le|\zeta-c|\) this is
\[
 \omega\cdot\nu\ge1-2|\zeta-c|/D . \tag{B.7}
\]

\textbf{Contacts with the same blocks.} Let \(J\) be the set of \(i\) with \(\omega_i\ne0\). For \(0<t<1\) we put \(c_0=t\zeta\). Then \(d(c_0)=(1-t)D\), since \(B(0,D)\subset\overline{\mathcal K}\) and \(\zeta\in\partial\mathcal K\). We choose \(t\) close to one, and let \(c\) be close to \(c_0\) with \(c_i\ne0\) for exactly the \(i\in J\). By (B.7) every \(\nu\in T(c)\) is so close to \(\omega\) that \(\nu_i\ne0\) for \(i\in J\), and that \(-\hat c\notin T(c)\). By the proposition \(\hat c\in T(c)\). Hence \(h(c)=h(c_0)=D\), and \(c+d(c)\hat c=D\hat c\) is a contact. Hence all \(D\omega'\) with \(\omega'\) near \(\omega\) and with zero blocks outside \(J\) are contacts.

\textbf{The rate of one electron.} The contacts form a compact set. We take a contact \(D\omega\) with the largest \(|\omega_j|\) for some \(j\) with \(\omega_j\ne0\). Suppose that another block of \(\omega\) is not zero. We lengthen the block \(j\) a little and normalize. This gives a unit vector near \(\omega\) with the same nonzero blocks and a longer block \(j\). It gives a contact, a contradiction. So \(\omega\) has the single block \(j\). By exchange every electron has such a contact \(De\). For \(t>D\) this excludes \(e^{t|x_j|}\Psi\in L^2\), because \(te\notin\mathcal K\).

\subsubsection{B.1.5\enspace The other electrons stay}

Let now \(\zeta=D\omega\) be a contact with the largest number \(m\) of nonzero blocks. After a permutation they are the first \(m\) blocks. By Section B.1.4 all unit vectors near \(\omega\) with the same nonzero blocks give contacts. Hence we can change \(\omega\) a little and assume that its first \(m\) blocks are distinct. Let \(\mathcal V\) be an open set of unit vectors of \(\mathbb R^{3m}\) around \(\omega\) such that all \(D\omega'\), \(\omega'\in\mathcal V\), are contacts with nonzero distinct blocks, and let \(K\subset\mathcal V\) be compact. If \(m=n\), there are no other electrons.

\textbf{Claim B.3.} There is \(s_*>0\) such that \((D\omega',se)\in\overline{\mathcal K}\) for \(\omega'\in K\), \(0\le s\le s_*\) and all unit vectors \(e\) in which only one of the other electrons moves.

\smallskip\noindent \emph{Proof.} Let \(e\) belong to electron \(j\). We choose \(t<1\) close to one and then \(s_0>0\) small, with \(s_0<\sqrt{1-t^2}\,D\). For \(0\le s\le s_0\) we put \(c(s)=(tD\omega',se)\). Its length is less than \(D\), so it lies in \(\operatorname{int}\mathcal K\). By (B.7) every \(\nu\in T(c(s))\) is close to \((\omega',0)\), uniformly on \(K\). Therefore its first \(m\) blocks are not zero, and \(-\hat c(s)\notin T(c(s))\).

By (B.5) for \(c(0)\), where \((\omega',0)\) is a normal orthogonal to \(e\), the function \(d(c(s))\) is largest at \(s=0\), with the value \((1-t)D\). It is concave. Thus it has this value exactly on an interval \([0,s_1]\). If \(0<s\le s_0\) and some \(\nu\in T(c(s))\) has \(\nu_j=0\), then \(\nu\cdot e=0\). By (B.5) \(d(c(s))\) is the largest value, and \(s\le s_1\). For \(s_1<s\le s_0\) the proposition therefore gives \(\hat c(s)\in T(c(s))\). By the lemma on constants
\[
 h(c(s_0))=h(c(s_1))=\sqrt{t^2D^2+s_1^2}+(1-t)D .
\]

On the other hand \(h(c(s_0))>D\). This is clear if \(s_1=s_0\). Otherwise \(h(c(s_0))\,\hat c(s_0)\in\partial\mathcal K\). Its length is at least \(D\), and it is not \(D\), since there is no contact with \(m+1\) nonzero blocks. As \(h\) is continuous, it is at least \(D+\kappa_0\) for all \(\omega'\in K\) and all \(e\), with one \(\kappa_0>0\). And \(h(c(s_1))\le D+s_1\). Hence \(s_1\ge s_*=\min(\kappa_0,s_0)\). For \(s\le s_*\) the ball about \(c(s)\) with radius \((1-t)D\) lies in \(\overline{\mathcal K}\). It contains \((D\omega',se)\) in its closure. \hspace*{\fill}$\square$

\textbf{Escape data.} Let \(y\) be the positions of the other \(q=n-m\) electrons, and \(r=|X|\) the length of the first \(m\) blocks. For \(q\ge1\) we put \(b=s_*/(2n)\). For \(q=0\) we take any \(b>0\).

\begin{itemize}
\tightlist
\item
  \emph{The weight.} If \(q=0\), then \(r=|x|\) and \(|y|=0\), and \(e^{aDr}\Psi\in L^2\) for \(a<1\) by (a). Let now \(q\ge1\), \(\hat X\in K\), and let \(y_j\) be the longest block of \(y\). Then \((D\hat X,s_*\hat y_j)\cdot x\ge Dr+2b|y|\). By the claim the points \((D\omega',s_*e)\) with \(\omega'\in K\) form a compact subset of \(\overline{\mathcal K}\), and zero is an interior point of \(\mathcal K\). So for \(\frac12<a<1\) the points \(a(D\omega',s_*e)\) form a compact subset of \(\operatorname{int}\mathcal K\). As in (a) there are finitely many \(\eta_k\in\mathcal K\), fixed for \(a\), with \(e^{aDr+b|y|}\le\sum_ke^{\eta_k\cdot x}\) over \(K\). Hence \(e^{aDr+b|y|}\Psi\in L^2\) over \(K\).
\item
  \emph{No better rate.} Suppose that \(e^{(D+\epsilon)r}\Psi\in L^2\) over an open part of \(\mathcal V\) and \(|y|<\epsilon'r\). Let \(\omega'\) be in this part. For small \(\tau,\theta>0\) the function \(e^{D\omega'\cdot X+\tau|x|}\) is at most \(e^{(D+\epsilon)r}\) there, and elsewhere at most \(e^{(1-\theta)D|x|}\). By (a) a ball about \(D\omega'\) lies in \(\mathcal K\), and \(D\omega'\) is no contact. This is a contradiction.
\end{itemize}

With Section B.1.4 these are all three properties of escape data.

\subsection{B.2\enspace In the cone the wavefunction varies slowly, and the other electrons stay}

In a cone of directions in which electrons leave, two things hold with a weight close to the exponential rate: the other electrons stay near the nuclei, and the wavefunction varies slowly with the positions of the electrons that leave. The exchange symmetry of the electrons is not needed in this section.

\(X\) are the positions of the \(m\ge1\) electrons that leave, \(r=|X|\), \(\omega=X/r\), and \(y\) are the positions of the other \(q\) electrons. We fix \(D>0\), a real \(L\) and a compact set \(K\) of directions with nonzero distinct blocks. Let \(f(X)\) be smooth for \(X\ne0\), and let \(v\in H^2\) be zero unless \(\omega\in K\), \(r\ge R\) and \(|y|\le ar\). For these \(X\) let \(|\partial^jf|\le\delta r^{1-j}\), \(1\le j\le4\). Put
\[
 F=Dr+f(X),\qquad U=e^Fv,\qquad s=(H_n-L+\tfrac12D^2)v .
\]

For small \(a\) the electrons of \(X\) have distances at least \(cr\) from each other, from the electrons \(y\) and from the nuclei. Therefore the terms of the Coulomb energy \(W\) that contain \(X\) have gradients at most \(Cr^{-2}\) on the support of \(v\). Constants \(C\) do not depend on \(\delta\), \(R\), \(f\) and \(v\).

\medskip\noindent \textbf{Lemma B.4 (slow variation).} Let \(\sqrt r\,U\in L^2\). For small \(a\) and \(\delta\) and large \(R\)
\[
 \|\nabla_XU\|^2\le C(\delta+1/R)\|U\|^2+C\|\sqrt r\,e^Fs\|^2 .
\]

\medskip\noindent \textbf{Lemma B.5 (the electrons that stay).} For \(\lambda>0\) there are \(\beta>0\), \(a\), \(\delta\), \(R_0\) and \(C\) such that for \(R\ge R_0\), if \(e^{F+\lambda|y|}v\in L^2\),
\[
 \|e^{\beta|y|}U\|\le C\big(\|U\|+\|e^{F+\lambda|y|}s\|\big).
\]

\textbf{Two facts.} Let \(\Phi\) be a smooth weight with bounded derivatives on the support of \(v\), \(g=\nabla\Phi\), \(u=e^\Phi v\) and \(\mathcal Au=g\cdot\nabla u+\frac12\Delta\Phi\,u\). Then the weighted identity (B.1) and \(2ab\le a^2+b^2\) give
\[
 \|\mathcal Au\|^2+\int\mathcal D\le\|e^\Phi s\|^2,\qquad
 \mathcal D=\Phi''[\nabla u,\nabla\bar u]+\big(\Phi''[g,g]-\tfrac14\Delta^2\Phi-g\cdot\nabla W\big)|u|^2 . \tag{B.8}
\]

The form bound of the attraction gives, with \(C\) depending on \(\sup|g|\) only,
\[
 \int|\nabla u|^2\le C\big(\|u\|^2+\|e^\Phi s\|^2\big). \tag{B.9}
\]

\subsubsection{B.2.1\enspace Slow variation}

We take \(\Phi=F+\frac12\log r\), so \(u=\sqrt r\,U\). Up to factors \(O(\delta+1/r)\), the matrix \(\Phi''\) is \(D(1-\omega\omega^t)/r\) and \(\mathcal A\) is \(D\partial_r\). All terms with \(|u|^2\) are \(O((\delta+1/R)/r)\). Thus \(\Phi''\) controls the gradient across \(\omega\), and \(\mathcal A\) controls the derivative along \(\omega\). For small \(\delta\) and large \(R\) this gives at every point
\[
 \frac D{2r}|\nabla_Xu|^2\le|\mathcal Au|^2+\mathcal D+C(\delta+1/R)\frac{|u|^2}r .
\]

We integrate and use (B.8) and \(|u|^2/r=|U|^2\). As \(|\nabla_XU|^2\le\frac2r|\nabla_Xu|^2+\frac1{r^2}|U|^2\), the claim follows. \hspace*{\fill}$\square$

\subsubsection{B.2.2\enspace The weight for the electrons that stay}

Let \(\kappa=\lambda/2\) and
\[
 N=\Big(1+\sum_j|y_j|^4\Big)^{1/4},\qquad \Phi=F+\kappa\,(N-\sqrt N)+D\,\frac{N^2}r .
\]

\(N\) is convex, \(N\le1+|y|\le CN\), \(|\nabla N|\le1\), \(|\partial^jN|\le CN^{1-j}\), and \(|\nabla N|\ge\sigma>0\) for \(N\ge2\). The block \(j\) of \(\nabla N\) is \(|y_j|^2y_j/N^3\). This has two uses.

\begin{itemize}
\tightlist
\item
  \emph{Repulsion.} The map \(y_j\mapsto|y_j|^2y_j\) is monotone. Hence the repulsion between two electrons of \(y\) has the good sign in (B.8) at every point.
\item
  \emph{Attraction.} A nucleus at \(P\) contributes at most \(C\big(N^{-2}+N^{-3}|y_j-P|^{-2}\big)|u|^2\).
\end{itemize}

Let \(\theta>0\) be small, with \(D\theta\le\kappa\). For small \(a\) and large \(R\) we have \(N\le\theta r\) on the support of \(v\).

\textbf{The second derivative.} Where \(N\le r\), for every vector \(w\) with the part \(w_X\) in \(X\)
\[
 \Phi''[w,w]\ge\frac\kappa4N^{-3/2}(\partial_wN)^2+\frac{2D}{r^3}\big(r\,\partial_wN-N\,\partial_wr\big)^2
   -\frac{C\delta}r|w_X|^2 . \tag{B.10}
\]

The first term comes from \(-\sqrt N\). The second comes from \(N^2/r\), whose negative part \(-DN^2r''/r^2\) is covered by \(Dr''\). Now let \(w=g\) and \(N\ge2\). Then \(\partial_gN\ge\frac\kappa2\sigma^2\), and \(|\partial_gr|\le C\). For small \(\theta\) the bracket is at least \(\frac\kappa4\sigma^2r\). So with some \(c_1>0\)
\[
 \Phi''[g,g]\ge c_1\big(N^{-3/2}+r^{-1}\big)-C\big(N^{-2}+\delta/r\big).
\]

The term \(DN^2/r\) is needed: \(Dr\) is flat in the direction \(\omega\), and the errors from \(f\) have the order \(\delta/r\).

\textbf{At every point.} With \(h=\sum_{j,P}|y_j-P|^{-2}\), summed over the nuclei \(P\),
\[
 c_1\big(N^{-3/2}+r^{-1}\big)|u|^2\le\mathcal D+\frac{C\delta}r|\nabla_Xu|^2
   +C\big(\delta r^{-1}+r^{-2}+N^{-2}+N^{-3}h\big)|u|^2 . \tag{B.11}
\]

\subsubsection{B.2.3\enspace The integral}

We put \(I_1=\int N^{-3/2}|u|^2\), \(I_2=\int r^{-1}|u|^2\) and \(S=\|e^\Phi s\|^2\). We use (B.9) for the weights \(\Phi-\frac32\log N\) and \(\Phi-\frac12\log r\), and Hardy's inequality in \(y_j\) for the first one:
\[
 \int N^{-3}h|u|^2\le C\Big(\int N^{-3}|u|^2+S\Big),\qquad \int r^{-1}|\nabla_Xu|^2\le C(I_2+S).
\]

We integrate (B.11) and use (B.8):
\[
 c_1(I_1+I_2)\le CS+C(\delta+1/R)I_2+C\int N^{-2}|u|^2 .
\]

Let \(\epsilon>0\). For \(N\ge\epsilon^{-2}\) we have \(N^{-2}\le\epsilon N^{-3/2}\). For \(N\le\epsilon^{-2}\) we have \(\Phi\le F+C_\epsilon\), so \(|u|\le e^{C_\epsilon}|U|\). We choose first \(\epsilon\) small, then \(\delta\) small, then \(R\) large. This gives \(I_1\le C(S+\|U\|^2)\).

On the support of \(v\) we have \(DN^2/r\le\kappa N\). Hence \(\Phi\le F+2\kappa N\le F+\lambda(1+|y|)\), and \(S\le C\|e^{F+\lambda|y|}s\|^2\). The same bound shows that \(u\in L^2\). For small \(\beta>0\) also \(e^{2\beta|y|}\le CN^{-3/2}e^{2\kappa(N-\sqrt N)}\), so \(\|e^{\beta|y|}U\|^2\le CI_1\). \hspace*{\fill}$\square$

\subsection{B.3\enspace The electrons that stay form an ion}

When electrons leave, the others are left in a localized eigenstate of their own, and a zero of the wavefunction stays. The proof uses the escape data (Section B.1) and the two estimates (Section B.2).

Let \(\Psi\) be a localized eigenstate of \(H_n\), \(n\ge1\), with energy \(E\). We take escape data of \(\Psi\) with the rate \(D\) and \(m\) electrons that leave, and put \(q=n-m\), \(L=E+\frac12D^2\).

\medskip\noindent \textbf{Lemma B.6 (ion at infinity).} If \(q=0\), then \(L=0\). If \(q\ge1\), there is a localized eigenstate \(w\) of \(H_q\) with energy \(L\). If \(\Psi\) vanishes at a point \(p\), so does \(w\).

\textbf{Consequence.} Every localized eigenstate has \(E<0\). We use induction on \(n\): \(L\) is zero or the energy of a localized eigenstate with fewer electrons, so \(E=L-\frac12D^2<0\).

\subsubsection{Setting}

\(X\) are the positions of the \(m\) electrons that leave, \(r=|X|\), and \(y\) are the positions of the other \(q\) electrons. The escape data give an open cone \(\mathcal C\) of directions with two properties.

\emph{Decay.} For every compact set \(K\subset\mathcal C\) of unit vectors there is \(b>0\) such that for every \(\epsilon>0\)
\[
e^{(D-\epsilon)r+b|y|}\Psi\in L^2\quad\text{over } X/r\in K . \tag{B.12}
\]

\emph{No better rate.} For every open cone \(\mathcal C'\subset\mathcal C\), \(c>0\) and \(\epsilon>0\)
\[
e^{(D+\epsilon)r}\Psi\notin L^2\quad\text{over } X\in\mathcal C',\ |y|<cr . \tag{B.13}
\]

We choose a unit vector \(\nu\) and \(\kappa_1\le\frac12\) such that \(K=\{|X|=1,\ \nu\cdot X\ge1-\kappa_1\}\) lies in \(\mathcal C\), then \(b\) from (B.12), and put \(\lambda=b/4\). The two estimates for \(K\) and \(\lambda\) give \(\beta\) and \(a\). Let \(\kappa=\min(\kappa_1,a^2/8)\) and \(A=4/\kappa\). The other parameters are chosen in the order \(\delta\), \(R\), \(\rho\). Constants \(C\) do not depend on them.

\subsubsection{B.3.1\enspace The weight and the cutoff}

\textbf{Weight.} For \(\rho>0\) let
\[
 f_\rho(X)=(1-A)\,r+A\,\nu\cdot X-2\big(\sqrt{\rho^2+r^2}-\rho\big),\qquad F=Dr+\delta f_\rho .
\]

The first two terms are homogeneous of degree one in \(X\), and the root is homogeneous of degree one in \((\rho,X)\). Therefore \(|\partial^jf_\rho|\le Cr^{1-j}\) for \(1\le j\le4\), uniformly in \(\rho\). Moreover
\[
 f_\rho\le2\rho-r,\qquad f_\rho\uparrow r-A(r-\nu\cdot X)\quad(\rho\to\infty). \tag{B.14}
\]

\textbf{Cutoff.} With \(|x|^2=r^2+|y|^2\) let
\[
 \Omega=\{|x|\ge2R,\ \nu\cdot X\ge(1-\kappa)|x|\},\qquad T=\{|x|>4R,\ \nu\cdot X>(1-\tfrac\kappa2)|x|\}.
\]

Let \(\varphi=\psi^2\) be a smooth function of \(|x|\) and \(\nu\cdot X\) with bounded derivatives, zero outside \(\Omega\) and one on \(T\). In \(\Omega\) we have \(r\ge R\), \(X/r\in K\) and \(|y|^2\le8\kappa r^2\le a^2r^2\). Thus \(v=\varphi\Psi\) fits the two estimates. Put
\[
 U=e^Fv,\qquad s=(H_n-E)v=-\nabla\varphi\cdot\nabla\Psi-\tfrac12\Delta\varphi\,\Psi .
\]

\textbf{The source is bounded in \(\rho\).} It lives in \(\Omega\) outside \(T\). If there \(|x|>4R\), then \(\nu\cdot X\le(1-\frac\kappa2)(r+|y|)\). As \(A\kappa/2=2\), this gives \(f_\rho\le-r+A|y|\). For \(\delta\le D\) and \(A\delta\le b/4\) we get outside \(T\)
\[
 F+\lambda|y|\le C_R+(D-\delta)r+\tfrac b2|y| .
\]

By (B.12) and the energy estimate for \(\psi\,\nabla\Psi\), the norm of \(\sqrt r\,e^{F+\lambda|y|}s\) has a bound \(B(\delta,R)\) that does not depend on \(\rho\). For fixed \(\rho\) the functions \(\sqrt r\,U\) and \(e^{F+\lambda|y|}v\) are in \(L^2\), by (B.12) and \(f_\rho\le2\rho-r\).

\textbf{The mass is not.} For fixed \(\delta\) and \(R\) the norm \(\|U\|\) has no bound in \(\rho\). Suppose it has one. By (B.14) and monotone convergence \(e^{Dr+\delta(r-A(r-\nu\cdot X))}\Psi\in L^2(T)\). Where \(\nu\cdot X>(1-\frac\kappa8)r\) and \(|y|<\frac\kappa4r\), the exponent is at least \((D+\frac\delta2)r\), and for large \(r\) these points are in \(T\). This contradicts (B.13).

Hence for given \(\delta\) and \(R\) there is \(\rho\) with \(B(\delta,R)\le\delta\|U\|\).

\subsubsection{B.3.2\enspace The equation of the electrons that stay}

Let \(T_q=H_q-L\) act on \(y\). For every \(\epsilon>0\) there are \(\delta\), \(R\) and \(\rho\) with
\[
 \|e^{\beta|y|}U\|\le C\|U\|,\qquad \|\nabla_XU\|\le\epsilon\|U\|,\qquad \|(T_q-\tfrac12\Delta_X)U\|\le\epsilon\|U\| . \tag{B.15}
\]

The first two are the two estimates. For the third let \(g=\nabla F\) and let \(W_n(x)\), \(W_q(y)\) be the Coulomb energies. Then
\[
 (T_q-\tfrac12\Delta_X)U=-g\cdot\nabla_XU+cU+e^Fs,\qquad c=\tfrac12(|g|^2-D^2)-\tfrac12\Delta F-(W_n-W_q).
\]

The electrons of \(X\) have distances of the order \(r\) from each other, from the electrons \(y\) and from the nuclei. So \(|W_n-W_q|\le C/r\) and \(|c|\le C(\delta+1/R)\).

\subsubsection{B.3.3\enspace One slice}

Let \(\zeta\ge0\) be a test function with integral one, and for \(Z\) in the space of \(X\) let
\[
 w_Z(y)=\int\zeta(X-Z)\,U(X,y)\,dX .
\]

By Fubini \(\int\|w_Z\|^2dZ\) is the square of the norm of the average of \(U\) over translations in \(X\). This average differs from \(U\) by at most \(C\|\nabla_XU\|\le C\epsilon\|U\|\). Hence for small \(\epsilon\)
\[
 \int\|w_Z\|^2dZ\ge\tfrac14\|U\|^2 .
\]

In the same way \(\int\|e^{\beta|y|}w_Z\|^2dZ\le C\|U\|^2\). One integration by parts in \(X\) gives
\[
 T_qw_Z=\int\zeta(X-Z)\,(T_q-\tfrac12\Delta_X)U\,dX-\tfrac12\int\nabla\zeta(X-Z)\cdot\nabla_XU\,dX ,
\]
so \(\int\|T_qw_Z\|^2dZ\le C\epsilon^2\|U\|^2\). Hence some \(Z\) has \(w=w_Z\ne0\) with
\[
 \|e^{\beta|y|}w\|\le C\|w\|,\qquad \|T_qw\|\le C\epsilon\|w\| . \tag{B.16}
\]

\subsubsection{B.3.4\enspace The limit}

We take \(w_k\) with norm one and (B.16) for \(\epsilon_k\to0\). If \(q=0\), the \(w_k\) are unit vectors in the finite-dimensional spin space and \(Lw_k\to0\), so \(L=0\). Let \(q\ge1\). The energy bound is
\[
 \|u\|_{H^2}\le C\big(\|u\|+\|T_qu\|\big). \tag{B.17}
\]

By local compactness (Lemma A.2) a subsequence converges in \(L^2\) over bounded sets, and by the weight in \(L^2\). By (B.17) for the differences it converges in \(H^2\). The limit \(w\) has norm one, \(T_qw=0\) and \(e^{\beta|y|}w\in L^2\).

\textbf{Antisymmetry.} \(F\) and \(\varphi\) depend on \(|x|\) and \(X\) only. Therefore all steps keep the antisymmetry in the electrons that stay. At the end we take a nonzero component of \(w\) in the spins of the other electrons.

\textbf{Zeros.} That \(\Psi\) vanishes when one electron is at \(p\) means that the integral of \(|\Psi|^2\) over \(|x_j-p|<t\) is \(o(t^3)\). A bounded factor and an average over a bounded set of \(X\) keep this, so it holds for \(w_k\). For the limit we use
\[
 \int_{|y_j-p|<t}|u|^2\le Ct^3\|u\|_{H^2}^2 \tag{B.18}
\]
for \(u=w-w_k\). \emph{Proof of (B.18).} Let \(z=y_j-p\) and \(G=z\,(|z|^2+t^2)^{-3/2}\). Then \(\operatorname{div}G=3t^2(|z|^2+t^2)^{-5/2}\), which is at least \(ct^{-3}\) for \(|z|<t\). We integrate \(\operatorname{div}G\,|u|^2\) by parts, use \(|G|\le|z|^{-2}\) and Hardy's inequality for \(u\) and \(\nabla u\). \hspace*{\fill}$\square$

\section{Appendix C: The electrons never leave all together}\label{app-C}

This appendix proves the statement of Section 3.3.

\textbf{Main statement.} A localized eigenstate of \(n\ge2\) electrons has no escape data for which all \(n\) electrons leave (Theorem C.8).

\textbf{Outline of the proof.} Suppose that all electrons leave. Then the wavefunction has the leading term (10), with a power of the distance that depends on the direction. We let one electron lag behind the others, by a factor that we then make complex. Section C.1 bounds the wavefunction at the critical rate itself, up to a factor that grows more slowly than an exponential. Section C.2 continues the wavefunction to complex scales of all electrons but the one that lags, with bounds of the same kind. Section C.3 compares this continuation with the leading term. On the half-plane of the complex factor \(\kappa\), one weighted estimate makes the wavefunction smaller than the continued leading term by a factor that decays exponentially in \(|\kappa|\), at the same rate in every direction. An analytic function on a half-plane with this decay is zero. So the leading term is zero, which contradicts the choice of the cone.

\subsection{C.1\enspace At the critical rate the norm over a shell grows slowly}

A localized eigenstate decays at every rate below its rate \(D\). At the rate \(D\) itself its norm over a shell of radius \(\varrho\) grows at most like \(e^{C\varrho^{1/3}}\). The bound is used at real positions in the proof of Theorem C.8.

\medskip\noindent \textbf{Theorem C.1.} Let \(\Psi\) be a localized eigenstate of \(H_n\), \(n\ge1\), let \(D>0\), and let \(e^{\lambda|x|}\Psi\in L^2\) for all \(\lambda<D\). There is \(C\) with
\[
 \int_{\varrho\le|x|\le2\varrho}e^{2D|x|}|\Psi|^2\,dx\le e^{2C\varrho^{1/3}}\qquad(\varrho\ge1).
\]

\textbf{The idea.} We use the weighted identity (B.1) with a weight \(F\) close to \(D|x|\). The weight \(D|x|\) itself has two defects. Its second derivative is zero along its gradient, so nothing pays for the errors. And it pushes an electron away from the origin that is near a nucleus, against an attraction that is not small. The first defect is removed by a small term, \(-A|x|^{1/3}\). The second one is removed by a length that ignores each electron nearer to the origin than \(|x|^{2/3}\). Both changes cost \(C|x|^{1/3}\) in the exponent. All errors that are left have the order \(|x|^{-5/3}\), and for large \(A\) the small term pays for them. Neither the exchange symmetry nor a relation between \(D\) and the energy enters.

\subsubsection{C.1.1\enspace A length that ignores slow electrons}

Put
\[
 s=(1+|x|^2)^{1/6},\qquad T_j=s^4+|x_j|^2,\qquad \psi_j=1-\frac{s^8}{T_j^2},\qquad M=s^3-\frac12\sum_j\frac{s\,|x_j|^2}{T_j}.
\]

Thus \(s^3=\sqrt{1+|x|^2}\), and \(\psi_j\) is between zero and one, small for \(|x_j|\ll s^2\) and close to one for \(|x_j|\gg s^2\). In this section \(C\) depends only on \(n\).

\medskip\noindent \textbf{Lemma C.2.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\frac12s^3\le M\le s^3\) and \(M\ge s^3-\frac n2s\).
\item
  The gradient of \(M\) has at the electron \(j\) the value \(a_jx_j\) with \(a_j=s^{-3}\psi_j+c\) and a number \(c\) that is the same for all electrons, \(|c|\le2ns^{-5}\). Moreover \(|\nabla M|\le1+2n\), and \(|\nabla M|\ge\frac12\) if \(s\ge12n+2\).
\item
  \(M''[w,w]\ge-16n\,s^{-5}|w|^2\) for all \(w\in\mathbb R^{3n}\).
\item
  The derivatives of \(M\) of order \(k\le4\) are at most \(Cs^{3-2k}\).
\end{enumerate}

\smallskip\noindent \emph{Proof.} \emph{1.} The sum in \(M\) is at most \(\sum_js^{-3}|x_j|^2\le s^3\), and each of its terms is at most \(s\).

\emph{2.} We have \(M=s^3-\frac n2s+\frac12\sum_js^5/T_j\) and \(\nabla s=x/3s^5\). This gives the formula with
\[
 c=-\frac n{6s^5}+\sum_k\Big(\frac5{6sT_k}-\frac{2s^3}{3T_k^2}\Big),
\]
and \(T_k\ge s^4\) gives the bound for \(c\). As \(|a_j|\le(1+2n)s^{-3}\) and \(|x|\le s^3\), the upper bound follows. For the lower bound we use \((1-\psi_j)|x_j|^2=s^8|x_j|^2/T_j^2\le\frac14s^4\). So
\[
 |x|\,|\nabla M|\ge x\cdot\nabla M=\sum_ja_j|x_j|^2\ge\frac{|x|^2}{s^3}-\frac n4s-2ns\ge\frac12s^3\qquad(s\ge12n+2).
\]

\emph{3.} Primes are derivatives along \(w\) at the point \(x\), and \(p=x\cdot w\). Then \(s'=p/3s^5\), so \(|s'|\le s^{-2}|w|\) and \(|s''|\le s^{-5}|w|^2\), and \((s^3)''=s^{-3}|w|^2-s^{-9}p^2\). In
\[
 \frac12\Big(\frac{s^5}{T_j}\Big)''=\frac{(s^5)''}{2T_j}-\frac{5s^4s'T_j'}{T_j^2}+\frac{s^5(T_j')^2}{T_j^3}-\frac{s^5T_j''}{2T_j^2}
\]
the second and the third term are \(s^5T_j^{-3}\big(T_j'-\frac52T_js'/s\big)^2\) up to a term of the size \(s^3(s')^2/T_j\). In the last term \(T_j''=(s^4)''+2|w_j|^2\). By \(T_j\ge s^4\) everything except the square and \(-s^5|w_j|^2/T_j^2=-s^{-3}(1-\psi_j)|w_j|^2\) is at most \(Cs^{-5}|w|^2\). So
\[
 M''[w,w]\ge s^{-3}\sum_j\psi_j|w_j|^2-s^{-9}p^2-Cs^{-5}|w|^2 .
\]

Now \(\psi_j=|x_j|^2(|x_j|^2+2s^4)/T_j^2\), and hence \(|x_j|^2\le(|x_j|^2+\frac12s^4)\,\psi_j\). The inequality of Cauchy and Schwarz gives
\[
 p^2\le\Big(\sum_j|x_j||w_j|\Big)^2\le\sum_j\big(|x_j|^2+\tfrac12s^4\big)\sum_j\psi_j|w_j|^2\le\big(s^6+\tfrac n2s^4\big)\sum_j\psi_j|w_j|^2 .
\]

Hence \(s^{-9}p^2\) is at most the first term plus \(\frac n2s^{-5}|w|^2\). Counting the constants gives \(16n\).

\emph{4.} Say that \(f\) has the order \(m\) if its derivatives of order \(k\le4\) are at most \(Cm\,s^{-2k}\). The orders of products multiply, and a power of a positive function \(f\) of the order \(f\) has the order of this power. The function \(1+|x|^2\) has the order \(s^6\), and \(T_j\) has the order \(T_j\), because \(|x_j|\le T_j^{1/2}\le T_j/s^2\). So \(s^3\), \(s\) and \(s^5/T_j\le s\) have the order \(s^3\). \hspace*{\fill}$\square$

\subsubsection{C.1.2\enspace The weight}

Let \(A\ge0\), \(t=1+2A/D\), \(\frac12D\le D'<D\) and
\[
 F=D'M-A\,(M+t^3)^{1/3}.
\]

Let \(Q(x)\) be the sum of all \(|x_j-R_a|^{-1}\) and all \(|x_j-x_k|^{-1}\), \(j<k\). From now on \(C\) depends on the molecule, \(n\) and \(D\), and not on \(A\) or \(D'\). Numbers \(C_A\) may depend on \(A\) as well, and not on \(D'\).

\medskip\noindent \textbf{Lemma C.3.} \(D'|x|-C_A(1+|x|)^{1/3}\le F\le D'(1+|x|)\), \(|\nabla F|\le C\) and \(F''[w,w]\ge-Cs^{-5}|w|^2\). For every \(G\) there are \(A\), \(B\) and \(K\) that do not depend on \(D'\) such that
\[
 F''[\nabla F,\nabla F]-\tfrac14\Delta^2F-\nabla F\cdot\nabla W+Cs^{-5}(1+Q^2)
\]
is at least \(Gs^{-5}\) for \(|x|\ge B\), and at least \(-K\) for \(|x|<B\).

\smallskip\noindent \emph{Proof.} The bounds for \(F\) follow from the first part of Lemma C.2, since \(s\le(1+|x|)^{1/3}\) and \(M+t^3\le(s+t)^3\). Let \(v=(M+t^3)^{1/3}\ge t\). Then
\[
 \nabla F=b\,\nabla M,\qquad F''[w,w]=b\,M''[w,w]+\frac{2A}{9v^5}(w\cdot\nabla M)^2,\qquad b=D'-\frac A{3v^2}.
\]

By the choice of \(t\) we have \(\frac14D\le b\le D\). With Lemma C.2 this gives the bounds for \(\nabla F\) and \(F''\).

\emph{The gain.} If \(s\ge t\) and \(s\ge12n+2\), then \(v\le2s\) and
\[
 \frac{2A}{9v^5}(\nabla F\cdot\nabla M)^2=\frac{2A}{9v^5}\,b^2|\nabla M|^4\ge\frac{D^2}{36864}\,A\,s^{-5}.
\]

\emph{The fourth derivatives.} By part 4 of Lemma C.2, \(|\Delta^2M|\le Cs^{-5}\). The function \(v\) has the order \(v\) with a constant that depends on \(A\), and \(v\le(1+t)s\). Hence \(A|\Delta^2v|\le C_As^{-7}\). This is at most \(s^{-5}\) for large \(s\).

\emph{The nuclei.} We have \(\psi_j|x_j|\le|x_j|^2/s^2\). Therefore the gradient of \(F\) at the electron \(j\) is at most \(D(|x_j|^2+2n|x_j|)s^{-5}\): near a nucleus it is small. With \(d=|x_j-R_a|\) and \(|x_j|\le d+|R_a|\) the attraction by the nucleus \(a\) contributes to \(\nabla F\cdot\nabla W\) at most
\[
 Z_aD\,\frac{|x_j|^2+2n|x_j|}{d^2}\,s^{-5}\le C(1+d^{-2})s^{-5}.
\]

\emph{The electrons.} The pair \(j,k\) contributes to \(\nabla F\cdot\nabla W\)
\[
 -\frac{b\,(a_jx_j-a_kx_k)\cdot(x_j-x_k)}{|x_j-x_k|^3}.
\]

The number \(\psi_j\) grows with \(|x_j|\). So
\[
 (\psi_jx_j-\psi_kx_k)\cdot(x_j-x_k)\ge(\psi_j|x_j|-\psi_k|x_k|)(|x_j|-|x_k|)\ge0 .
\]

The common part \(c\) of \(a_j\) and \(a_k\) contributes at most \(2nD\,s^{-5}/|x_j-x_k|\).

Together the expression in the lemma is at least \((AD^2/36864-C)s^{-5}\) for \(|x|\ge B\) with a large \(B\). We choose \(A\) large. For \(|x|<B\) the gain is not negative, and only the term \(-C_As^{-7}\) is left. \hspace*{\fill}$\square$

\subsubsection{C.1.3\enspace The bound}

We choose \(D'\) and \(F\) as in Section C.1.2, and put \(u=e^F\Psi\). As \(D'<D\), the functions \(u\) and \(\nabla u\) are in \(L^2\), also with a slightly larger rate. Thus the weighted identity holds for \(\Psi\) without an error from a cutoff. Its right side is zero. With Lemma C.3 it gives
\[
 G\int_{|x|\ge B}s^{-5}|u|^2\le C\int s^{-5}\big(|\nabla u|^2+(1+Q^2)|u|^2\big)+K\int_{|x|<B}|u|^2 . \tag{C.1}
\]

The energy estimate for the weight \(F-\frac52\log s\), whose gradient is at most \(C\), bounds \(\int s^{-5}|\nabla u|^2\) by \(C\int s^{-5}|u|^2\). Hardy's inequality for \(s^{-5/2}u\) then bounds \(\int s^{-5}Q^2|u|^2\) in the same way. Hence the first term on the right side of (C.1) is at most \(C_1\int s^{-5}|u|^2\), where \(C_1\) does not depend on \(G\). We take \(G=C_1+1\). This fixes \(A\), \(B\) and \(K\), and
\[
 \int s^{-5}|u|^2\le(C_1+1+K)\int_{|x|<B}|u|^2\le(C_1+1+K)\,e^{2D(1+B)}\,\|\Psi\|^2 .
\]

The right side does not depend on \(D'\).

For \(\varrho\ge1\) we take \(D'=\max(\frac12D,D-\frac1\varrho)\). On the shell \(\varrho\le|x|\le2\varrho\) we have \(D|x|\le D'|x|+2\le F+C\varrho^{1/3}\), and \(s^5\le C\varrho^{5/3}\le Ce^{C\varrho^{1/3}}\). So the integral of \(e^{2D|x|}|\Psi|^2\) over the shell is at most \(Ce^{C\varrho^{1/3}}\int s^{-5}|u|^2\). \hspace*{\fill}$\square$

\subsection{C.2\enspace The wavefunction continues to complex scales}

A localized eigenstate that decays at the full rate in all electrons together continues to complex scales of all electrons but one, with explicit bounds. Let \(y\) be the position of one electron and \(x\) the positions of the others, and put \(X=(x,y)\), \(r=|x|\), \(s=|y|\) and \(Z=\sum_aZ_a\). For real \(t\) and constants \(c_0>0\), \(C_0\ge1\) let \(G_t\) be the set of all \(X\) with
\[
 s>C_0,\qquad r>C_0s,\qquad r>C_0(1+|t|)^{C_0},\qquad|x_i|>c_0r,\qquad|x_i-x_k|>c_0r .
\]

\medskip\noindent \textbf{Theorem C.4.} Let \(\Psi\) be a localized eigenstate of \(n\ge2\) electrons with the energy \(E=-\frac12D^2\), \(D>0\), such that \(e^{b|X|}\Psi\in L^2\) for every \(b<D\). Then for every \(c_0>0\) there are \(C_0\) and, for each spin, functions \(u_t\) on \(G_t\), \(t\in\mathbb R\), with \(u_0=\Psi\) and the following properties. We write \(\Psi(\kappa x,y)=u_t(\operatorname{Re}\kappa\,x,y)\) with \(t=-\operatorname{Im}\kappa/\operatorname{Re}\kappa\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \emph{Bounds.} For all \(t\) and \(\varrho\ge1\)
  \[
   \int_{G_t,\ \varrho\le r\le2\varrho}e^{2Dr}|u_t|^2\le e^{2C_0\varrho^{1/3}+2C_0(1+|t|)^{C_0}},\qquad
   \int_{\varrho\le|X|\le2\varrho}e^{2D|X|}|\Psi|^2\le e^{2C_0\varrho^{1/3}} .
  \]
\item
  \emph{Equation.} In \(G_t\)
  \[
   -\tfrac12(1-it)^{-2}\Delta_xu_t-\tfrac12\Delta_yu_t+W_tu_t=-\tfrac12D^2u_t,\qquad\Big|W_t+\frac Zs\Big|\le C_0\Big(\frac1r+\frac1{s^2}\Big).
  \]
\item
  \emph{Holomorphy.} The integral of \(\Psi(\kappa x,y)\) against a fixed function in \(L^2\) with compact support is holomorphic in \(\kappa\), as long as the support stays in the region.
\end{enumerate}

Parts 1 and 2 are meant for functions in \(L^2\) with a weak gradient in \(L^2\) on compact sets.

\textbf{The idea.} Every coordinate of every electron moves on the same curve \(\xi\mapsto\xi-itg(\xi)\) in \(\mathbb C\). The function \(g\) is zero for small \(|\xi|\), and \(g(\xi)=\xi\) for larger \(|\xi|\). Where all coordinates of \(x\) are large and those of \(y\) are small, the point on the curve is \(((1-it)x,y)\). In these coordinates the equation has a diagonal matrix. Section C.2.2 continues \(\Psi\) along the curve in small steps. In each step the equation is solved only on functions that vanish on many small cubes, because there it is coercive. Section C.2.3 bounds the solution, and Section C.2.4 puts the solutions for all sizes and directions together.

The equation holds for each spin. From here on \(\Psi\) is one component. It is in \(H^1\), solves \(H_n\Psi=E\Psi\) and decays at every rate \(b<D\). \(X\) has the coordinates \(X_p\), \(p=1,\dots,3n\), and \(\partial_p\) is the derivative in \(X_p\).

\subsubsection{C.2.1\enspace The curve}

\textbf{The profile.} \emph{For every \(L\ge4\) there is a number \(C\ge1\) and for every \(Y>0\) a smooth, odd and bounded function \(g\) on \(\mathbb R\) with}
\[
 g(\xi)=0\ \text{ for }|\xi|\le Y,\qquad 0\le g'\le C,\qquad|g''|\le\frac CY,\qquad 2\int_0^\xi g\le\xi^2,
\]

\emph{and \(g(\xi)=\xi\), \(2\int_0^\xi g=\xi^2\) for \(4Y\le|\xi|\le LY\).}

For \(a>0\) let \(f_a(\xi)\) be zero for \(0\le\xi\le\frac a2\), \(a\xi-\frac12a^2\) for \(\frac a2\le\xi\le a\), and \(\frac12\xi^2\) for \(\xi\ge a\). This is convex and at most \(\frac12\xi^2\). We take the mean value of \(f_a\) over \(a\in[3Y,4Y]\) with a smooth density that depends on \(a/Y\) only, up to the factor \(1/Y\). Its derivative is \(g\) for \(0\le\xi\le LY\). Beyond \(LY\) let \(g'\) decrease to zero.

\textbf{New coordinates.} For a complex number \(z\) let \(h_z(\xi)=\xi+zg(\xi)\) and \(\Phi_z(X)=(h_z(X_p))_p\). For real \(z\) near zero this is a change of coordinates of \(\mathbb R^{3n}\). Hence \(u=\Psi\circ\Phi_z\) satisfies, with \(h=h_z\) and \(W_h=W\circ\Phi_z\),
\[
 \int\sum_p\frac{\partial_pu}{2h'(X_p)^2}\Big(\partial_p\eta-\frac{h''(X_p)}{h'(X_p)}\,\eta\Big)+(W_h-E)\,u\,\eta=0\qquad(\eta\in C_c^\infty(\mathbb R^{3n})). \tag{C.2}
\]

To see this, we use the equation of \(\Psi\) with the test function whose values in the new coordinates are \(\eta(X)/\prod_ph'(X_p)\). If \(u\in H^1\), then (C.2) also holds for all \(\eta\in H^1\), by Hardy's inequality and the bound of \(W_h\) below.

\textbf{The Coulomb energy.} Let \(T\ge0\) and \(\alpha=\arctan(CT)\), and let \(Y\) be at least the size of every coordinate of every nucleus. Then \(\Phi_z\) does not move the nuclei. Let \(z=-it\) with \(0\le t\le T\). All values of \(h'\) lie on the segment \(1-i[0,CT]\). For \(x,x'\in\mathbb R^3\) we have \(h(x_k)-h(x_k')=b_k(x_k-x_k')\), where \(b_k\) is a mean value of \(h'\). Therefore \(b_k\) is on the same segment, and \(e^{i\alpha}b_k^2\) has its argument in \([-\alpha,\alpha]\). Hence
\[
 \operatorname{Re}\Big(e^{i\alpha}\sum_{k=1}^3(h(x_k)-h(x_k'))^2\Big)\ge\cos\alpha\,|x-x'|^2 . \tag{C.3}
\]

If \(z\) is only close to the segment \(-i[0,T]\), this holds with the factor \(\frac12\cos\alpha\). The \emph{inverse distance} on the curve is the power \(-\frac12\) of the sum in (C.3). It is holomorphic in \(z\) and at most \(C_T/|x-x'|\). Therefore \(W_h\) is holomorphic in \(z\), and it is at most \(C_T\) times the sum of all inverse distances in \(W\). For \(z=-it\) the sum in (C.3) has its argument in \([-2\alpha,0]\). Thus the inverse distance has nonnegative real and imaginary parts.

\subsubsection{C.2.2\enspace The solution on the curve}

\medskip\noindent \textbf{Proposition C.5.} Let \(T\ge0\), and let \(Y\) be as in Section C.2.1. There are a neighborhood \(O\) of the segment \(-i[0,T]\) and functions \(U_z\in H^1\) for \(z\in O\) with the following properties.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(e^{b|X|}U_z\) is holomorphic in \(z\) with values in \(L^2\) for every \(b<D\), and \(U_z=\Psi\circ\Phi_z\) for real \(z\) near zero.
\item
  \(U_z\) satisfies (C.2) for \(h=h_z\).
\item
  \(e^{b|X|}U_z\) and \(e^{b|X|}\nabla U_z\) are in \(L^2\) for every \(b<D\).
\item
  The derivative in \(z\) is
  \[
   \partial_zU_z=\sum_p\frac{g(X_p)}{1+zg'(X_p)}\,\partial_pU_z .
  \]
\end{enumerate}

The equation (C.2) alone does not determine \(U_z\): every multiple of a solution is a solution. Hence the proof prescribes the values on a set of small cubes and solves the equation outside.

\textbf{Small cubes.} Let \(\ell>0\). For \(m=0,\dots,3n\) let \(\chi_m\) be a smooth function on \(\mathbb R\) with the period \(\ell\) and \(0\le\chi_m\le1\). In each period it is zero on an interval whose length is a fixed part of \(\ell\), and one outside a larger interval. The larger intervals are disjoint for different \(m\), also after a small enlargement. So each coordinate of \(X\) is in at most one of them. There are \(3n\) coordinates and \(3n+1\) functions. Hence for each \(X\) there is an \(m\) with \(\chi_m=1\) near \(X_p\) for all \(p\). We take smooth functions \(\theta_m\) of \(X\) with bounded derivatives and \(\sum_m\theta_m=1\), such that this holds for \(m\) wherever \(\theta_m\ne0\).

Let \(\mathcal H_m\) be the space of all \(v\in H^1\) with \(v(X)=0\) for almost all \(X\) in the set
\[
 N_m=\{X:\ \chi_m(X_p)=0\text{ for all }p\} .
\]

There are finitely many translations \(\tau\) of length at most \(C\ell\) such that for each \(X\) one of the points \(X+\tau\) is in \(N_m\). Their number does not depend on \(\ell\). Since \(\|v(\cdot+\tau)-v\|\le|\tau|\,\|\nabla v\|\),
\[
 \|v\|\le C\ell\,\|\nabla v\|\qquad(v\in\mathcal H_m). \tag{C.4}
\]

\textbf{A coercive form.} Let \(F=b\,(1+|X|^2)^{1/2}\) with \(b<D\). The equation (C.2) for \(u=e^{-F}v\) and the test functions \(e^F\eta\) has the form
\[
 \mathfrak a_h(v,\eta)=\int\sum_p\frac{\partial_pv-F_pv}{2h'(X_p)^2}\Big(\partial_p\eta+F_p\eta-\frac{h''(X_p)}{h'(X_p)}\,\eta\Big)+(W_h-E)\,v\,\eta,\qquad F_p=\partial_pF .
\]

For \(h=h_z\) and \(z\) near \(-i[0,T]\) we have \(\operatorname{Re}(e^{-i\alpha}h'^{-2})\ge c_T>0\). Every other term contains \(v\) or \(\eta\) without a derivative. Its coefficients are bounded, or at most \(C_T\) times an inverse distance, and Hardy's inequality applies. Hence by (C.4), for a small \(\ell\),
\[
 \operatorname{Re}\big(e^{-i\alpha}\mathfrak a_h(v,\bar v)\big)\ge\tfrac12c_T\,\|\nabla v\|^2\qquad(v\in\mathcal H_m). \tag{C.5}
\]

Now we fix \(\ell\). Let \(h_{z,\zeta}(\xi)=\xi+(z+\zeta\chi_m(\xi))g(\xi)\) with a second complex number \(\zeta\). There is \(r_1>0\) such that (C.5) holds, with \(\frac14c_T\), for all these \(h\) with \(|\zeta|<r_1\) and \(z\) near \(-i[0,T]\): the first two derivatives of \(h\) change little. The number \(r_1\) depends on \(g\) and \(\ell\). It is the same for all \(b<D\) and all \(z\).

\textbf{The local problems.} Let \(O'\) be an open convex set that contains the segment \(-i[0,a]\), and suppose that \(U_z\) is known for \(z\in O'\). For \(z\in O'\) and \(|\zeta|<r_1\) let \(U^m_{z,\zeta}\) be the function with
\[
 e^F(U^m_{z,\zeta}-U_z)\in\mathcal H_m,\qquad \mathfrak a_h(e^FU^m_{z,\zeta},\eta)=0\ \text{ for }\eta\in\mathcal H_m,\ h=h_{z,\zeta}.
\]

By (C.5) it exists, it is unique, and it is holomorphic in \(z\) and in \(\zeta\).

\medskip\noindent \textbf{Lemma C.6.} If \(z\) and \(z+\zeta\) are in \(O'\) and \(|\zeta|<r_1\), then \(U^m_{z,\zeta}=U_{z+\zeta}\) at all \(X\) with \(\chi_m(X_p)=1\) for all \(p\).

\smallskip\noindent \emph{Proof.} Let \(z\) and \(\zeta\) be real and small. In the coordinates \(h_{z,\zeta}\) the function \(\Psi\) solves the equation. On \(N_m\) these are the coordinates \(h_z\), and there it is \(U_z\). Therefore it is \(U^m_{z,\zeta}\), by uniqueness. At the points \(X\) of the lemma the coordinates are \(h_{z+\zeta}\), and there it is \(U_{z+\zeta}\).

Now keep \(\zeta\) real and small. Both sides are holomorphic in \(z\) on the convex set \(O'\cap(O'-\zeta)\), and they agree for small real \(z\). Thus they agree on this set. Then we fix \(z\in O'\). Both sides are holomorphic in \(\zeta\) on a convex set that contains zero, and they agree for small real \(\zeta\). Hence they agree on this set as well. \hspace*{\fill}$\square$

\textbf{One step.} Let \(z_0=-ia\). For \(|\zeta|<r_1\) we put
\[
 U_{z_0+\zeta}=\sum_m\theta_mU^m_{z_0,\zeta} .
\]

This is holomorphic in \(\zeta\), and by Lemma C.6 it is the known function if \(z_0+\zeta\in O'\). So \(U_z\) is now known on a neighborhood of the segment up to \(-i(a+\frac12r_1)\). The first step starts at \(z_0=0\) with \(U_0=\Psi\) and uses only real \(z\) and \(\zeta\) in Lemma C.6. Finitely many steps reach \(-iT\), because \(r_1\) is the same in each.

\textbf{The properties.} The family was constructed for one \(b<D\). The families for two rates agree for small real \(z\) and are holomorphic, so they are one family on the same set \(O\). This is part 3. For a fixed \(\eta\) the left side of (C.2) for \(U_z\) is holomorphic in \(z\). It is zero for small real \(z\), so it is zero on \(O\). This is part 2. The formula in part 4 holds for small real \(z\) by the chain rule. Tested against a fixed function, both sides are holomorphic, so it holds on \(O\). \hspace*{\fill}$\square$

\subsubsection{C.2.3\enspace The energy estimate}

Let
\[
 M(X)=\Big(1+2\sum_p\int_0^{X_p}g\Big)^{1/2},\qquad v_t=U_{-it} .
\]

Then \(1\le M\le1+|X|\) and \(\partial_pM=g(X_p)/M\). From \(0\le g'\le C\) follows \(g(\xi)^2\le2C\int_0^\xi g\). Hence \(|\nabla M|\) is bounded and \(|g(X_p)|\le CM\).

\medskip\noindent \textbf{Proposition C.7.} There is \(P\ge1\), which depends only on the molecule, \(n\), \(D\) and the number \(C\) of the profile, such that for \(T\ge0\), \(Y\ge P(1+T)^P\), \(0<\delta<\frac D8\) and \(0\le t\le T\) the following holds:
\[
 \int e^{2(D-\delta-P(1+T)^Pt/Y)M}|v_t|^2\le e^{P(1+T)^P}\int e^{2(D-\delta)M}|\Psi|^2 .
\]

In this section \(K\) is a number of the form \(P(1+T)^P\) that may grow from line to line. It does not depend on \(Y\), \(\delta\), \(t\) or the size of \(g\).

\textbf{The parts of the Coulomb energy.} On the curve
\[
 \begin{gathered}
W_h=W_0+W_1+W_2,\\
|W_0|\le K\sum_{j,a}\frac1{|x_j-R_a|},\qquad|W_1|\le\frac KY,\qquad\operatorname{Re}W_2\ge0,\quad\operatorname{Im}W_2\ge0,
\end{gathered}
\]
and \(W_0\) is real. Here \(W_2\) is the repulsion, by the end of Section C.2.1. An electron with all coordinates in \([-Y,Y]\) does not move. Its attraction is real and goes into \(W_0\). Every other electron has the distance at least \(\frac12Y\) from all nuclei if \(Y\) is large, and by (C.3) its attraction goes into \(W_1\).

\textbf{The weight.} Let \(F=\varrho M\) with \(\varrho=D-\delta-K_0t/Y\). The number \(K_0\) of the form \(P(1+T)^P\) is chosen at the end, and \(Y\ge8K_0T/D\). Therefore \(\frac D2\le\varrho\le D\). Put
\[
 w=e^Fv_t,\qquad B=1+\frac MY,\qquad a_p=tg'(X_p),\qquad k_p=\frac1{(1-ia_p)^2},\qquad d_p=\frac{-itg''(X_p)}{1-ia_p} .
\]

Then \(|d_p|\le K/Y\). As \(\varrho<D\), all integrals below are finite, and (C.2) holds for the test functions that are used.

\textbf{The gradient.} \emph{We have \(\int B|\nabla w|^2\le K\int B|w|^2\).} We take \(\eta=Be^{2F}\bar v_t\) in (C.2), multiply by \(e^{-i\alpha}\) and take the real part. The argument of \(k_p\) is in \([0,2\alpha]\), so \(\operatorname{Re}(e^{-i\alpha}k_p)\ge1/K\). The argument of \(W_2\) is in \([0,\frac\pi2]\) and \(0\le\alpha<\frac\pi2\), so \(\operatorname{Re}(e^{-i\alpha}W_2)\ge0\). Hardy's inequality for \(\sqrt B\,w\) controls \(W_0\). All other terms have bounded coefficients.

\textbf{The imaginary part.} We take \(\eta=me^{2F}\bar v_t\) with \(m=M/\varrho\). Then \(m\,\partial_pF=g(X_p)\). We write \(g\) for \(g(X_p)\), \(w_p=\partial_pw\) and \(F_p=\partial_pF\). The imaginary part of (C.2) is
\[
 0=\int\sum_p\operatorname{Im}\Big(\frac{k_p}2\big(m(\bar w_p+F_p\bar w)+(\partial_pm-d_pm)\bar w\big)(w_p-F_pw)\Big)+m\operatorname{Im}W_h\,|w|^2 .
\]

We have \(|\partial_pm-d_pm|\le KB\) and \(m\operatorname{Im}W_h\ge-KB\). With the bound of the gradient this gives
\[
 \int\sum_p\Big(\frac m2\operatorname{Im}k_p\,\big(|w_p|^2-F_p^2|w|^2\big)+g\operatorname{Re}k_p\operatorname{Im}(\bar ww_p)\Big)\le K\int B|w|^2 . \tag{C.6}
\]

\textbf{The derivative in \(t\).} By part 4 of Proposition C.5, \(\partial_tv_t=\sum_pV_p\,\partial_pv_t\) with \(V_p=-ig/(1-ia_p)\). So
\[
 \frac12\frac d{dt}\int|w|^2=\int\partial_tF\,|w|^2+\int\sum_p\operatorname{Re}\big(\bar wV_p(w_p-F_pw)\big) . \tag{C.7}
\]

For each \(p\) there is the identity
\[
 \begin{aligned}
&\frac m2\operatorname{Im}k_p\big(|w_p|^2-F_p^2|w|^2\big)+g\operatorname{Re}k_p\operatorname{Im}(\bar ww_p)-\operatorname{Re}\big(\bar wV_p(w_p-F_pw)\big)\\
&\qquad=\frac m2\operatorname{Im}k_p\,|w_p-ia_pF_pw|^2-\operatorname{Re}V_p\operatorname{Re}(\bar ww_p) .
\end{aligned}
\]

To check it, we use \(mF_p=g\) and
\[
 \operatorname{Re}k_p=\frac{1-a_p^2}{(1+a_p^2)^2},\qquad\operatorname{Im}k_p=\frac{2a_p}{(1+a_p^2)^2},\qquad V_p=g\,\frac{a_p-i}{1+a_p^2} .
\]

As \(a_p\ge0\), the first term on the right side is nonnegative. The integral of the last term is \(\frac12\int\partial_p(\operatorname{Re}V_p)|w|^2\), and
\[
 |\partial_p\operatorname{Re}V_p|\le g'(X_p)+|g(X_p)|\,t\,|g''(X_p)|\le KB .
\]

Thus (C.6) and (C.7) give
\[
 \frac12\frac d{dt}\int|w|^2\le\int\Big(\partial_tF+K_1\Big(1+\frac MY\Big)\Big)|w|^2 .
\]

Here \(K_1\) does not depend on \(K_0\), because only \(\frac D2\le\varrho\le D\) was used. We choose \(K_0=K_1\). Then \(\partial_tF=-K_1M/Y\), the derivative of \(\int|w|^2\) is at most \(2K_1\int|w|^2\), and an integration in \(t\) proves the proposition. \hspace*{\fill}$\square$

\subsubsection{C.2.4\enspace All sizes and directions}

Let \(X=(x,y)\), \(r\) and \(s\) be as in the theorem, and let \(c_0>0\).

\textbf{Coordinates for every direction.} \emph{There are finitely many isometries \(\mathsf T\) of \(\mathbb R^3\) and \(c'>0\) such that for each \(x\ne0\) with \(|x_i|\ge c_0r\) for all \(i\) one of them satisfies \(|(\mathsf Tx_i)_k|>c'r\) for all \(i\) and \(k\).} For \(v\ne0\) in \(\mathbb R^3\) the reflection \(x_i\mapsto x_i-2(v\cdot x_i)v/|v|^2\) has coordinates that are, up to the factor \(|v|^{-2}\), polynomials in \(v\). They are not the zero polynomial if \(x_i\ne0\). Hence for each \(x\) some \(v\) makes all of them nonzero, and by compactness finitely many \(v\) are enough for \(r=1\).

\textbf{One piece.} Let \(\mathsf T\) be one of these isometries and \(L=17/c'\), and let \(P\) be the largest of the numbers in Proposition C.7 for these isometries. Let \(Y\) and \(N\) be whole numbers with \(Y\ge P(1+N)^P\) and \(Y\ge|R_a|\) for all \(a\). We use Sections C.2.1 to C.2.3 with \(T=N\) for the molecule with the nuclei \(\mathsf TR_a\) and the function \(\Psi(\mathsf T^{-1}\cdot)\). Let \(A\) be the open set of all \(X\) with
\[
 |(\mathsf Ty)_k|<Y,\qquad4Y<|(\mathsf Tx_i)_k|<LY\qquad\text{for all }i,k .
\]

At these points \(g\) is zero in the coordinates of \(\mathsf Ty\) and the identity in those of \(\mathsf Tx_i\). So \(V_\kappa(X)=U_{\kappa-1}(\mathsf TX)\) has the following properties on \(A\).

\begin{itemize}
\tightlist
\item
  It is \(\Psi(\kappa x,y)\) for real \(\kappa\) near one, and it is holomorphic in \(\kappa\) near the segment \(1-i[0,N]\).
\item
  For \(\kappa=1-it\) it satisfies the equation in part 2 of the theorem, where \(W_t(X)\) is the Coulomb energy at \(((1-it)x,y)\).
\item
  The weight is \(M=(1+r^2)^{1/2}\).
\end{itemize}

For negative \(t\) we use the same for the solution \(\bar\Psi\). If \(V'_\kappa\) belongs to \(\bar\Psi\), then \(\overline{V'_{\bar\kappa}}\) is a piece for \(\Psi\) near \(1+i[0,N]\).

\textbf{One function.} Let \(V\) and \(V'\) be two pieces with the sets \(A\) and \(A'\). The integrals of \(V_\kappa\) and \(V'_\kappa\) against a function in \(L^2\) that is zero off \(A\cap A'\) are holomorphic in \(\kappa\) on a common convex neighborhood of one, and they agree for real \(\kappa\) near one. Hence \(V_\kappa=V'_\kappa\) almost everywhere on \(A\cap A'\), for all \(\kappa\) for which both are defined. There are countably many pieces. Therefore they are parts of one function, and \(u_t=V_{1-it}\) is defined on the union of the sets \(A\) of all pieces with \(N\ge|t|\). For \(t=0\) this is \(u_0=\Psi\).

\textbf{The region is covered.} Let \(X\in G_t\) with \(\varrho\le r\le2\varrho\). Let \(N\) be the least whole number with \(N\ge|t|\). As \(2\varrho\ge C_0(1+|t|)^{C_0}\), for a large \(C_0\) there is a whole number \(Y\) with
\[
 \tfrac18c'\varrho\le Y\le\tfrac14c'\varrho,\qquad Y\ge P(1+N)^P,\qquad Y\ge|R_a|\ \text{ for all }a .
\]

Then \(s<r/C_0\le Y\). We choose \(\mathsf T\) for the direction of \(x\). Then \(4Y\le c'r<|(\mathsf Tx_i)_k|\le2\varrho\le16Y/c'<LY\). Thus \(X\in A\). For given \(t\) and \(\varrho\) the numbers \(N\) and \(Y\) are the same for all these \(X\). Only \(\mathsf T\) depends on \(X\).

\textbf{Part 1 of the theorem.} The second bound is Theorem C.1. It gives, by a sum over the shells \(2^k\le|X|\le2^{k+1}\),
\[
 \int e^{2(D-\delta)|X|}|\Psi|^2\le e^{C\delta^{-1/2}}\qquad(0<\delta\le1), \tag{C.8}
\]
because \(C\tau^{1/3}-\delta\tau\le C\delta^{-1/2}\) for \(\tau>0\). For the first bound we take \(N\), \(Y\) and one of the finitely many pieces as above, and \(\delta=c\varrho^{-2/3}\) with a small \(c\). On \(A\) with \(\varrho\le r\le2\varrho\) we have \(r\le M\le3\varrho\). Hence with \(K=P(1+N)^P\)
\[
 Dr\le\Big(D-\delta-\frac{K|t|}Y\Big)M+3\varrho\Big(\delta+\frac{K|t|}Y\Big)\le\Big(D-\delta-\frac{K|t|}Y\Big)M+C\varrho^{1/3}+C(1+|t|)^C .
\]

Proposition C.7, \(M\le1+|X|\) and (C.8) then bound the integral of \(e^{2Dr}|u_t|^2\) over this part of \(A\) by \(e^{C\varrho^{1/3}+C(1+|t|)^C}\).

\textbf{Part 2.} The equation holds on each set \(A\). These sets are open and cover \(G_t\), so it holds in \(G_t\). The attraction of the electron at \(y\) is \(Z/s\) up to \(C/s^2\). The square of every other distance in \(W((1-it)x,y)\) is \((1-it)^2|x_i-x_k|^2\), or it differs from \((1-it)^2|x_i|^2\) by at most \(C|1-it|\,r(1+s)\). In \(G_t\) its absolute value is at least \(cr^2\) for a large \(C_0\). So these terms contribute at most \(C/r\).

\textbf{Part 3.} Let \(V\) be a piece with the set \(A\). For real \(\lambda\) near one
\[
 V_\kappa(\lambda x,y)=V_{\lambda\kappa}(x,y)\qquad\text{if }(x,y)\text{ and }(\lambda x,y)\text{ are in }A .
\]

This holds for real \(\kappa\) near one, and both sides are holomorphic in \(\kappa\). Let \(\lambda_0=\operatorname{Re}\kappa_0\). For \(\kappa\) near \(\kappa_0\) it follows that
\[
 \Psi(\kappa x,y)=V_{\kappa/\operatorname{Re}\kappa}(\operatorname{Re}\kappa\,x,y)=V_{\kappa/\lambda_0}(\lambda_0x,y)
\]
for all \((x,y)\) with \((\lambda_0x,y)\) in a compact part of \(A\). The right side is holomorphic in \(\kappa\) in the sense of integrals against fixed functions. A compact set is covered by finitely many such parts. \hspace*{\fill}$\square$

\subsection{C.3\enspace The leading term must vanish}

At least two electrons never leave all together in one cone of directions. Hence at least one electron stays in every step of the proof of positivity (Section F.2).

\medskip\noindent \textbf{Theorem C.8.} A localized eigenstate of \(n\ge2\) electrons has no escape data (Section B.1) with \(m=n\).

\textbf{The idea.} Suppose that all electrons leave. Then the wavefunction has a leading term \(e^{-D|X|}|X|^{-\gamma(X)}A(X)\). Let one electron be at \(y\) and the others at \(\kappa x\) with a large factor \(\kappa\). The slow electron feels the nuclei most, and the leading term grows like the power \(S^{\alpha\kappa|x|/|y|}\) of the common distance \(S\), with \(\alpha=Z/D\). The wavefunction continues to complex \(\kappa\) in the right half-plane. There one weighted estimate shows that it is smaller than the continued leading term by a factor \(e^{-\alpha|\kappa|}\) in all directions of \(\kappa\). A holomorphic function on a half-plane with this decay is zero. Therefore \(A=0\), and this is impossible.

\subsubsection{Setting}

Let \(\Psi\) be a localized eigenstate of \(H_n\), \(n\ge2\), with escape data for which all electrons leave. \(E\) is its energy, \(D\) the rate, \(Z=\sum_aZ_a\) and \(\alpha=Z/D\). By the ion lemma (Lemma B.6) for \(q=0\)
\[
 E=-\tfrac12D^2 .
\]

\(y\) is the position of one electron and \(x\) are the positions of the others. We put \(X=(x,y)\), \(r=|x|\) and \(s=|y|\).

For a complex number \(\kappa\) with \(\operatorname{Re}\kappa>0\) we write \(q=|\kappa|\), \(e=\kappa/q\), \(\beta=\arg\kappa\) and \(\vartheta=\operatorname{Re}e=\cos\beta\). Let
\[
 \mathcal R(\kappa)=\mathcal R(\kappa;X)=(\kappa^2r^2+s^2)^{1/2},\qquad\operatorname{Re}\mathcal R>0 .
\]

As \(|\mathcal R+\kappa r|\ge qr\) and \((\mathcal R-\kappa r)(\mathcal R+\kappa r)=s^2\),
\[
 |\mathcal R-\kappa r|\le\frac{s^2}{qr},\qquad
 0\le\operatorname{Re}\mathcal R-\vartheta qr\le\frac{4\vartheta s^2}{qr}\quad\text{for }2s^2\le q^2r^2 . \tag{C.9}
\]

\subsubsection{C.3.1\enspace All directions}

\textbf{Every direction is a direction of escape.} Let \(\mathcal K\) be the convex set of Section B.1. If \(\omega\) is a direction of the escape data, then \(D\omega\) is a contact. Otherwise \(D\omega\in\operatorname{int}\mathcal K\), and by (b) of that section \(e^{(D+\delta)|X|}\Psi\in L^2\) over a cone about \(\omega\) for some \(\delta>0\). This contradicts \emph{no better rate}. Let \(\Omega\) be the set of unit vectors of \(\mathbb R^{3n}\) in which every block is nonzero. It is connected, because its complement has codimension three. The contacts in \(D\Omega\) are a closed part of \(D\Omega\). They are also open in \(D\Omega\), by Section B.1.4. Thus all points of \(D\Omega\) are contacts. The argument of Section B.1.5 then gives the escape data for the set \(\mathcal V\) of all unit vectors with nonzero distinct blocks.

\textbf{The leading term.} Theorem D.5, on the expansion in a cone, holds for \(q=0\), \(L=0\) and the cone \(\mathcal C\) of all \(X\) with nonzero distinct blocks. Let
\[
 \gamma(X)=\frac{3n-1}2+\frac{|X|}D\Big(-\sum_i\frac Z{|X_i|}+\sum_{i<k}\frac1{|X_i-X_k|}\Big).
\]

By parts 2 and 5 of this theorem, with \(J=1\) and the grade zero, there is for each spin a smooth function \(A\) on \(\mathcal C\), homogeneous of degree zero, with
\[
 \lim_{S\to\infty}\int a(X)\,e^{DS|X|}(S|X|)^{\gamma(X)}\,\Psi(SX)\,dX=\int a\,A\,dX\qquad(a\in C_c^\infty(\mathcal C)). \tag{C.10}
\]

On no nonempty open cone in \(\mathcal C\) are all these functions zero. Otherwise all expansions vanish there: if the first coefficient is zero, the equation of each later order has only the polynomial solution zero. Then \(\Psi\) has a better rate, and this contradicts the escape data.

\subsubsection{C.3.2\enspace The continuation}

By the escape data \(e^{b|X|}\Psi\in L^2\) for every \(b<D\), and \(E=-\frac12D^2\). Hence Theorem C.4 applies to \(\Psi\). It gives \(\Psi(\kappa x,y)\) for complex \(\kappa\) with \(\operatorname{Re}\kappa>0\).

\textbf{The patch.} We fix \(X_0=(x_0,y_0)\) with \(|x_0|=|y_0|=1\), where the blocks of \(x_0\) are nonzero and distinct. For small \(\rho>0\) let
\[
 \mathcal P_\rho=\{\tau X:\ 1\le\tau\le\tfrac32,\ |x|=1,\ |X-X_0|\le\rho\} .
\]

We fix \(\rho\) such that this is a set of separated positions also for \(3\rho\), and take Theorem C.4 for a corresponding \(c_0\). On \(\mathcal P_{3\rho}\) the numbers \(r\) and \(s\) are between \(\frac45\) and \(\frac85\), and \(r/s\ge\frac12\). We write \(\|\cdot\|_\rho\) for the norm of \(L^2(\mathcal P_\rho)\).

\subsubsection{C.3.3\enspace A bound in a sector}

\medskip\noindent \textbf{Lemma C.9.} There is \(\nu\in(0,\frac1{50}]\) such that for every \(\delta>0\) there is \(q_1\) with
\[
 \big\|e^{DS\mathcal R(\kappa)}\,\Psi(\kappa Sx,Sy)\big\|_{3\rho}\le\exp\!\Big(\vartheta\big(6C_0(qS)^{1/3}+\delta S/q\big)\Big)
 \qquad\text{for } q\ge q_1,\ \vartheta\ge q^{-\nu},\ S\ge q^2 .
\]

All terms have the factor \(\vartheta\), and \(\delta\) is as small as we like. Section C.3.5 needs both close to the imaginary axis.

\smallskip\noindent \emph{Proof.} By (C.9) and the first bound of Theorem C.4 the left side is at most
\[
 \exp\!\big(C_0(\vartheta qS)^{1/3}+C_0(2/\vartheta)^{C_0}+C_1\vartheta S/q\big) . \tag{C.11}
\]

For real \(\kappa\) we have \(S\mathcal R=|(\kappa Sx,Sy)|\), and the second bound gives \(\exp(2C_0(qS)^{1/3})\).

Let \(\epsilon=q^{-4\nu}\) for the given \(\kappa\) and \(\nu=1/(50C_0)\), and consider the sector \(\operatorname{Re}z\ge\epsilon|z|\), \(|z|\ge q_0=4C_0/\epsilon\). For \(b\in L^2(\mathcal P_{3\rho})\) of norm one the function \(F(z)=\int b\,e^{DS\mathcal R(z)}\Psi(zSx,Sy)\) is holomorphic there, by the third property in Theorem C.4, because the exponential is holomorphic in \(z\) and continuous on the patch. For large \(q\) the points \((zSx,Sy)\) lie in the region of the continuation there, because \((2/\epsilon)^{C_0}\le S\). It is enough to bound \(|F(\kappa)|\). The bounds do not change if \(z\) is replaced by \(\bar z\), so let \(\operatorname{Im}\kappa\le0\). On the boundary of the lower half of the sector \(\log|F(z)|\) is at most

\begin{itemize}
\tightlist
\item
  \(A_1|z|^{1/3}\) with \(A_1=2C_0S^{1/3}\) on the real axis,
\item
  \(A_2|z|^{1/3}+A_3+A_4/|z|\) with \(A_2=C_0(\epsilon S)^{1/3}\), \(A_3=C_0(2/\epsilon)^{C_0}\), \(A_4=C_1\epsilon S\) on the ray \(\operatorname{Re}z=\epsilon|z|\),
\item
  \(A_5=Cq_0S\) on the arc \(|z|=q_0\).
\end{itemize}

We compare with the real part of
\[
 2A_1e^{-i\pi/3}z^{1/3}+2A_2z^{1/3}+A_3+2A_4e^{-i\pi/4}z^{-1}+4A_5e^{-3\pi i/8}(q_0/z)^{3/2} .
\]

For \(-\frac\pi2\le\arg z\le0\) the real part of each term is not negative, and the sum is at least \(\log|F|\) on the boundary: the cosines are at least \(\frac12\) for the first term on the real axis, and at least \(\frac12\), \(\frac12\) and \(\frac14\) for the second, fourth and fifth term everywhere. A small multiple of \(e^{3\pi i/8}z^{3/2}\) takes care of large \(|z|\). So the maximum principle gives the bound inside. The first term is smaller there than on the axis:
\[
 \operatorname{Re}\big(e^{-i\pi/3}z^{1/3}\big)=|z|^{1/3}\sin\tfrac{\pi/2+\arg z}3\le|z|^{1/3}\sin(\tfrac\pi2+\arg z)=|z|^{1/3}\,\frac{\operatorname{Re}z}{|z|} .
\]

At \(z=\kappa\) this is
\[
 \log|F(\kappa)|\le2A_1\vartheta q^{1/3}+2A_2q^{1/3}+A_3+\frac{2A_4}q+4A_5\Big(\frac{q_0}q\Big)^{3/2} .
\]

The first term is \(4C_0\vartheta(qS)^{1/3}\). The second one is at most \(2C_0\vartheta(qS)^{1/3}\), as \(\epsilon^{1/3}\le q^{-\nu}\le\vartheta\). By \(S/q\ge q\) and \(\vartheta\ge q^{-\nu}\) each of the other three is at most \(C\vartheta S/q\) times a negative power of \(q\). \hspace*{\fill}$\square$

\subsubsection{C.3.4\enspace The weighted estimate}

Now we fix \(e\) with \(|e|=1\) and \(\vartheta>0\), and turn the coordinates \(x\): let \(u(x,y)=\Psi(ex,y)\). For \(r_0>0\) we put
\[
 P=\Big(e^2+\frac{s^2}{r^2}\Big)^{1/2},\qquad \mathcal R=\mathcal R(e)=rP,\qquad f=\frac rs\log\frac r{r_0},\qquad
 \varphi=D\mathcal R-\alpha ef,\qquad v=e^\varphi u .
\]

The second part of \(\varphi\) removes the attraction \(-Z/s\), which is the largest term.

\medskip\noindent \textbf{Lemma C.10.} There is a constant \(C_2\) with the following property. Let \(q\ge1\) with \(q^2\vartheta\ge8\). Let \(\chi\ge0\) be a test function with support in the region of the continuation, in \(r\ge r_0\) and \(\frac12r\le qs\le2r\), and let \(\lambda\) be a real smooth function. Suppose that on the support of \(\chi\) we have
\[
 C_2\Big(\alpha^2\vartheta|\nabla f|^2+\frac{|\nabla\lambda|^2+|\nabla P|^2}\vartheta+\frac{C_0}{\vartheta r}+\frac{C_0}{s^2}+\frac Z{q^2s}\Big)\le\frac{D}{r}X\cdot\nabla\lambda . \tag{C.12}
\]

Then
\[
 \int e^{-\lambda}|v|^2\chi^2\,\frac DrX\cdot\nabla\lambda\le C_2\int e^{-\lambda}|v|^2\Big(\frac{|\nabla\chi|^2}\vartheta+\frac Dr\chi\,|X\cdot\nabla\chi|\Big). \tag{C.13}
\]

\smallskip\noindent \emph{Proof.} Let \(K\) be the diagonal matrix with the entries \(e^{-2}\) for the coordinates \(x\) and one for \(y\). By Theorem C.4
\[
 -\tfrac12\operatorname{div}(K\nabla u)+\big(-\tfrac Zs+w+\tfrac12D^2\big)u=0,\qquad|w|\le C_0\Big(\frac1{\vartheta r}+\frac1{s^2}\Big).
\]

\emph{Three facts.} First, \(\nabla\mathcal R=(e^2x,y)/\mathcal R\) and \(\mathcal R=rP\), so
\[
 PK\nabla\mathcal R=\frac Xr . \tag{C.14}
\]

This is a real vector field. It is the reason for the factor \(P\) in the test function. Second, \(\mathcal R\) and \(P\) are homogeneous of the degrees one and zero, so \(X\cdot\nabla\mathcal R=rP\), \(X\cdot\nabla P=0\) and \(X\cdot\nabla f=r/s\). Third, \(|P-e|\le s^2/r^2\le4/q^2\le\vartheta/2\). With \(\operatorname{Re}e^3\le4\vartheta\) and \(|\operatorname{Im}e^2|\le2\vartheta\) this gives for both entries of \(K\)
\[
 \operatorname{Re}(PK)\ge\tfrac12\vartheta,\qquad|\operatorname{Im}(ePK)|\le C\vartheta,\qquad\operatorname{Re}(e^2PK)\le C\vartheta . \tag{C.15}
\]

\emph{The test.} We multiply the equation by \(2\chi^2Pe^{\varphi+\bar\varphi-\lambda}\bar u=2e^{\varphi-\lambda}\chi^2P\bar v\) and integrate. As \(e^\varphi\nabla u=\nabla v-v\nabla\varphi\), the real part of the integral of \(e^{-\lambda}\) times
\[
 K(\nabla v-v\nabla\varphi)\cdot\Big[\big(\nabla(\chi^2P)-\chi^2P\nabla\lambda+\chi^2P\nabla\varphi\big)\bar v+\chi^2P\nabla\bar v\Big]
 +\chi^2P\Big(-\frac{2Z}s+2w+D^2\Big)|v|^2
\]
is zero. By (C.14) \(PK\nabla\varphi=\frac DrX-\alpha ePK\nabla f\). The terms are as follows.

\begin{itemize}
\tightlist
\item
  \emph{Two derivatives of \(v\).} \(\chi^2\operatorname{Re}(PK)\nabla v\cdot\nabla\bar v\ge\frac12\vartheta\chi^2|\nabla v|^2\).
\item
  \emph{The transport terms} \(\chi^2PK\nabla\varphi\cdot(\bar v\nabla v-v\nabla\bar v)\). The bracket is imaginary and the field \(\frac DrX\) is real, so this part drops out. By (C.15) the other part is at most \(C\alpha\vartheta\chi^2|\nabla f||v||\nabla v|\).
\item
  \emph{One derivative of \(v\) and one of \(\chi^2P\) or \(\lambda\).} At most \(C(\chi|\nabla\chi|+\chi^2|\nabla P|+\chi^2|\nabla\lambda|)|v||\nabla v|\).
\item
  \emph{The gain.} \(-(\nabla(\chi^2P)-\chi^2P\nabla\lambda)\cdot K\nabla\varphi\,|v|^2\) contains \(\frac Dr\chi^2X\cdot\nabla\lambda\,|v|^2\) and \(-\frac{2D}r\chi X\cdot\nabla\chi\,|v|^2\). The term with \(X\cdot\nabla P\) is zero. The rest is at most \(C\alpha|\nabla f|(\chi|\nabla\chi|+\chi^2|\nabla P|+\chi^2|\nabla\lambda|)|v|^2\).
\item
  \emph{No derivative of \(v\), \(\chi\) and \(\lambda\).} By (C.14) and the second fact
  \[
   PK\nabla\varphi\cdot\nabla\varphi=D^2P-\frac{2\alpha De}s+\alpha^2e^2PK\nabla f\cdot\nabla f .
  \]
\end{itemize}

As \(\alpha D=Z\), the sum with the last term of the test is \(\chi^2|v|^2\) times \(\frac{2Z}s(e-P)+2Pw-\alpha^2e^2PK\nabla f\cdot\nabla f\). By (C.15) its real part is at least \(-C\big(\frac Z{q^2s}+|w|+\alpha^2\vartheta|\nabla f|^2\big)\).

The first item absorbs all products with \(|\nabla v|\). The products \(\alpha|\nabla f||\nabla\lambda|\), \(\alpha|\nabla f||\nabla P|\) and \(\alpha|\nabla f||\nabla\chi|\) are at most \(\alpha^2\vartheta|\nabla f|^2\) plus the squares of the other factors over \(\vartheta\). By (C.12) half of the gain absorbs the errors with \(\chi^2\). \hspace*{\fill}$\square$

\subsubsection{C.3.5\enspace The estimate out to infinity}

\medskip\noindent \textbf{Proposition C.11.} There are \(\nu\in(0,\frac1{50}]\), \(A,N\) and \(K_0\ge2\) such that for every \(K\ge K_0\) there are \(B\) and \(q_2\) with
\[
 \Big\|\exp\!\Big(DS\mathcal R(\kappa)-\alpha\kappa\frac rs\log\frac{rS}{Kq^2}\Big)\Psi(\kappa Sx,Sy)\Big\|_\rho\le S^N\exp\!\Big(\big(B+\tfrac AK\log S\big)\operatorname{Re}\kappa\Big)
\]
for \(q\ge q_2\), \(\vartheta\ge q^{-\nu}\) and \(S\ge2Kq^2\).

\smallskip\noindent \emph{Proof.} We take \(r_0=Kq^3\) in Section C.3.4. At the point \((qSx,Sy)\) the function \(v\) is the function on the left side. In the following \(C\) does not depend on \(K,q,\vartheta,S\).

\emph{The cutoff.} The direction of \(X\) is measured by \(\omega=(x,qy)/r\). Let \(\eta\) and \(b\) be smooth functions of \(\omega\) with values in \([0,1]\): \(\eta=0\) for \(|\omega-X_0|\le\rho\) and \(\eta=1\) for \(|\omega-X_0|\ge2\rho\), and \(b=1\) for \(|\omega-X_0|\le2\rho\) and \(b=0\) for \(|\omega-X_0|\ge3\rho\). Let \(g(r)\) be zero for \(r\le r_0\) and for \(r\ge2R_1\), one for \(2r_0\le r\le R_1\), with \(|g'|\le C/r\). We put \(\chi=b\,g\). On its support \(qs/r\) is close to one, and for large \(q\) the point \((ex,y)\) is in the region of the continuation. Derivatives of functions of \(\omega\) are at most \(Cq/r\), and \(X\cdot\nabla\) of them is zero.

\emph{The weight.} With \(k=m\vartheta q\), \(m=A/K\), \(\kappa_1=a\vartheta/q^2\) and a number \(T>0\) let
\[
 \lambda=k\log\frac r{r_0}+2\kappa_1\big(r\eta^2+\sqrt{T^2+r^2}-T\big),\qquad
 \frac1rX\cdot\nabla\lambda=\frac kr+2\kappa_1\Big(\eta^2+\frac r{\sqrt{T^2+r^2}}\Big).
\]

\emph{Condition (C.12).} We choose \(A\) large, then \(a\) small, then \(K_0\) large, and for given \(K\) the number \(q_2\) large. As \(\vartheta\ge q^{-\nu}\), the product \(\vartheta^2q\) is as large as we like.

\begin{itemize}
\tightlist
\item
  With \(\ell=\log(r/r_0)\) we have \(|\nabla f|^2\le C(1+\ell)^2q^4/r^2\) and \((1+\ell)^2\le4r/r_0\). Hence \(\alpha^2\vartheta|\nabla f|^2\le C\alpha^2\vartheta q/(Kr)\). This is a small part of \(Dk/r=DA\vartheta q/(Kr)\) for large \(A\).
\item
  \(|\nabla\lambda|^2/\vartheta\) is at most \(Ck^2/(\vartheta r^2)\) plus \(C\kappa_1^2q^2(\eta^2+r/\sqrt{T^2+r^2})/\vartheta\). The first part is \(Cmq/r\le Cm/K\) times \(k/r\), and the second one is \(Ca\) times a part of the gain.
\item
  \(|\nabla P|^2/\vartheta\le C/(q^2r^2\vartheta)\), \(1/(\vartheta r)\), \(1/s^2\le Cq^2/r^2\le C/(qr)\) and \(Z/(q^2s)\le CZ/(qr)\) are small parts of \(k/r\) for large \(q\).
\end{itemize}

\emph{The right side of (C.13).} There \(|\nabla\chi|^2/\vartheta+\chi|X\cdot\nabla\chi|/r\le Cq^2/\vartheta\le Cq^3\). We divide the support into the shells \(\zeta\le r\le\frac32\zeta\) with \(\zeta=(\frac32)^ir_0\), and put \(S'=\zeta/q\ge q^2\). On a shell \(X=(qS'x',S'y')\) with \((x',y')\in\mathcal P_{3\rho}\). As \(|e^{-\alpha ef}|\le1\), Lemma C.9 with \(\delta=a/2\) gives
\[
 \int_{\rm shell}|v|^2\le\zeta^{3n}\exp\!\Big(\vartheta\big(12C_0(qS')^{1/3}+aS'/q\big)\Big).
\]

Where \(b\) varies, \(\eta=1\), so \(e^{-\lambda}\le e^{-2\kappa_1r}\le e^{-2a\vartheta S'/q}\). This outweighs the last factor, since \(12C_0(qS')^{1/3}\le\frac12aS'/q+Cq\). The sum over the shells is at most \(Cq^{N'}e^{C\vartheta q}\). Where \(g\) varies near \(r_0\), we have \(S'\le CKq^2\), and the integral is at most \(q^{N'}e^{C_K\vartheta q}\). Where \(g\) varies near \(R_1\), the weight contains \(e^{-2\kappa_1(r-T)}\), and the integral tends to zero for \(R_1\to\infty\). Therefore the right side is at most \(C_Kq^{N'}e^{C_K\vartheta q}\), for every \(T\).

\emph{The left side.} Let \(X=(qSx,Sy)\) with \((x,y)\in\mathcal P_\rho\). Then \(\eta=0\), \(\chi=1\) and \(qS\le r\le\frac32qS\). We take \(T=1+3\kappa_1(qS)^2\). As \(\sqrt{T^2+r^2}-T\le r^2/2T\), this gives \(\lambda\le k\log S+1\). The gain is at least \(Dk/r\ge cm\vartheta/S\). Thus the square of the left side of the proposition is at most \(C_KS\,q^{N'+1}e^{(C_K+m\log S)\vartheta q}\), and \(q\le S\). \hspace*{\fill}$\square$

\subsubsection{C.3.6\enspace The half-plane}

\medskip\noindent \textbf{Lemma C.12.} Let \(0\le b<1\), \(c>0\) and \(W>0\). There are \(t_0\) and a function \(G(t)\) with the following property. Let \(F\) be holomorphic for \(W<|\kappa|<\Lambda\), \(|\kappa|^b<\operatorname{Re}\kappa\), with \(|F(\kappa)|\le M_0\exp(-c|\kappa|+M\operatorname{Re}\kappa)\). Then for real \(t\ge t_0\) and \(\Lambda\ge G(t)\) we have
\[
 |F(t)|\le M_0\exp\!\Big(Mt-\frac c{4\pi}\,t\log\Lambda+G(t)\Big).
\]

\smallskip\noindent \emph{Proof.} We replace \(F\) by \(Fe^{-M\kappa}\), so \(M=0\). Let \(b<a<1\). For large \(|z|\) the map \(z\mapsto z+z^a\) takes the half-plane \(\operatorname{Re}z\ge0\) into the region \(|\kappa|^b<\operatorname{Re}\kappa\), because \(\operatorname{Re}z^a\ge\cos(\frac{a\pi}2)|z|^a\), and it changes \(|z|\) by a factor between \(\frac12\) and \(2\). After this change of variables and a change of the unit, \(F\) is holomorphic near the closed half-disc \(\operatorname{Re}z\ge0\), \(1\le|z|\le\Lambda'\), with \(|F|\le M_0e^{-c'|z|}\), where \(\Lambda/\Lambda'\) is fixed and \(c'\) is \(c/2\) times the unit. Let \(N=\frac{2c'}\pi\log\Lambda'\). By \(|\arg z|\le\frac\pi2\)
\[
 \Big|\exp\!\Big(Nz-\frac{2c'}\pi z\log z\Big)\Big|\le\exp\!\Big(\operatorname{Re}z\,\Big(N-\frac{2c'}\pi\log|z|\Big)+c'|z|\Big).
\]

Hence the product of \(F\) with this function is at most \(M_0\) for \(\operatorname{Re}z=0\) and for \(|z|=\Lambda'\), and at most \(M_0e^N\) for \(|z|=1\). By the maximum principle \(|F(t)|\le M_0\exp(-N(t-1)+\frac{2c'}\pi t\log t)\) for real \(t\). Returning to the old variable gives the desired bound. \hspace*{\fill}$\square$

The region in Lemma C.12 has to be nearly the whole half-plane. On a sector with a smaller angle the function \(e^{-\kappa\log^2\kappa}\) has the decay \(e^{-c|\kappa|}\) in all directions, and it is not zero.

\textbf{A holomorphic weight.} Let
\[
 h_S(\kappa)=h_S(\kappa;X)=\exp\!\Big(DS\mathcal R(\kappa)-\alpha\kappa\frac rs\big(\log S-2\log\kappa\big)\Big).
\]

It is holomorphic in \(\kappa\). As \(2\log\kappa=2\log q+2i\beta\), it is the weight of Proposition C.11 times
\[
 \exp\!\Big(\alpha\kappa\frac rs\Big(\log\frac rK+2i\beta\Big)\Big),\qquad\text{of size}\quad\exp\!\Big(\alpha\frac rs\Big(\operatorname{Re}\kappa\log\frac rK-2q\beta\sin\beta\Big)\Big).
\]

Here \(r\le K\), \(r/s\ge\frac12\) and \(\beta\sin\beta\ge1-\cos\beta\), so the size is at most \(e^{-\alpha q+\alpha\operatorname{Re}\kappa}\). With Proposition C.11 this gives
\[
 \|h_S(\kappa)\Psi(\kappa Sx,Sy)\|_\rho\le S^N\exp\!\Big(-\alpha|\kappa|+\big(B+\alpha+\tfrac AK\log S\big)\operatorname{Re}\kappa\Big)
\]
for \(q_2\le|\kappa|\le(S/2K)^{1/2}\) and \(\operatorname{Re}\kappa\ge|\kappa|^{1-\nu}\). We apply Lemma C.12 to the integrals of this function against functions of norm one, with \(c=\alpha\), \(\Lambda=(S/2K)^{1/2}\) and \(K\ge16\pi A/\alpha\). For real \(t\ge t_0\) and large \(S\) we get
\[
 \|h_S(t)\Psi(tSx,Sy)\|_\rho\le C(t)\,S^{N-\alpha t/16\pi} . \tag{C.16}
\]

\subsubsection{C.3.7\enspace The contradiction}

For real \(t\) and \(X\in\mathcal P_\rho\) let \(Y=(tx,y)\). Then
\[
 |h_S(t)|=e^{DS|Y|}S^{-\alpha tr/s}\,t^{2\alpha tr/s},\qquad\gamma(Y)\le C-\alpha t\frac rs\quad(t\ge C).
\]

For the second formula we drop all \(-Z/|Y_i|\) but the one of the electron at \(y\), and use \(|Y|\ge tr\). The repulsion contributes at most \(C\), because all distances between the electrons are at least \(ct\) and \(|Y|\le Ct\). The constant does not depend on \(t\). So
\[
 e^{DS|Y|}(S|Y|)^{\gamma(Y)}\le C(t)\,S^C\,|h_S(t)| .
\]

Let \(a\) be a test function with support in the open set \(\mathcal W_t\) of all inner points of \(\{(tx,y):X\in\mathcal P_\rho\}\). By (C.16) the integral in (C.10) is at most \(C(t)S^{C+N-\alpha t/16\pi}\). The exponent is negative for large \(t\). We fix such a \(t\) for all spins. Then (C.10) gives \(\int aA=0\) for all these \(a\), so \(A=0\) on \(\mathcal W_t\) and on the open cone over it. This holds for each spin, and it contradicts Section C.3.1. \hspace*{\fill}$\square$

\section{Appendix D: The zero passes to one level of the last electron}\label{app-D}

This appendix constructs the expansion (11) of Section 3.4. In it and in the next two appendices the zero \(p\) is the origin.

\textbf{Main statement.} Let \(\Psi\) be a localized eigenstate of at least three electrons that vanishes at the origin, with escape data for which one or two electrons stay. Then there is a formal solution at some level \(b<0\) of one electron: a series in the inverse distance of the electrons that leave, whose coefficients are functions of the last electron, are zero at the origin, and begin with an eigenfunction of \(h=-\frac12\Delta-V\) with the energy \(b\) (Proposition D.15).

\textbf{Outline of the proof.} Sections D.1 and D.2 collect what we need about the electrons that stay: their localized solutions have a common exponential weight, and off these solutions the operator has an inverse that costs little of a weight. Section D.3 constructs the expansion in the cone (Theorem D.5). Its coefficients are averages of the wavefunction over the positions of the electrons that leave. All derivatives fall on the test functions of the averages, and each order is found from the earlier ones. Section D.4 shows that the expansion is zero only if the wavefunction decays faster than its escape data allow. In Section D.5 one electron stays, and the expansion itself is the formal solution. In Section D.6 two electrons stay. We expand first in the distance of the electrons that have left and then in the distance of one of the two, and the double series gives a formal solution for the electron that is left.

\subsection{D.1\enspace The levels of one electron}

The last electron that is left is described by \(h=-\frac12\Delta-V\) on \(\mathbb R^3\). We collect what the proof needs about \(h\) below zero: its eigenvalues, the decay of its eigenfunctions, and the inverse of \(h-L\) off the eigenfunctions.

For \(b<0\) let \(W_b\) be the space of the continuous functions \(u\in L^2(\mathbb R^3)\) that solve \((h-b)u=0\) in the sense of distributions. A \emph{level} is a number \(b<0\) with \(W_b\ne0\).

\medskip\noindent \textbf{Lemma D.1 (levels).} Below every \(c<0\) there are only finitely many levels. Every \(W_b\) has finite dimension. If \(u\in W_b\) and \(t<\sqrt{-2b}\), then \(e^{t|y|}u\in L^2\).

\medskip\noindent \textbf{Lemma D.2 (reduced inverse).} Let \(L<0\) and \(0\le t<\sqrt{-2L}\). There is a constant \(C\) such that for every \(f\perp W_L\) with \(e^{t|y|}f\in L^2\) the equation \((h-L)v=f\) has a continuous solution \(v\perp W_L\) in \(H^2\) with
\[
 \|e^{t|y|}v\|+\|e^{t|y|}\Delta v\|+\sup_ye^{t|y|}|v(y)|\le C\,\|e^{t|y|}f\| .
\]

If \(L\) is no level, then \(W_L=0\), and every \(f\) is allowed. The solution is unique, since the difference of two solutions is in \(W_L\) and orthogonal to it.

\subsubsection{D.1.1\enspace The estimate outside a ball}

Let \(L<0\) and \(t^2/2<-L\). There are \(R\) and \(C\) such that for every number \(b\le L\), every \(u\in H^2\) and every bounded smooth \(a>0\) with \(|\nabla a|\le t\,a\)
\[
 \|a u\|^2+\|\nabla(a u)\|^2+\|a\nabla u\|^2\le C\Big(\|a(h-b)u\|^2+\int_{|y|<R}|a u|^2\Big). \tag{D.1}
\]

\smallskip\noindent \emph{Proof.} We take the inner product of \((h-b)u\) with \(a^2u\). With \(w=au\), integration by parts gives
\[
 \tfrac12\int|\nabla w|^2-b\int|w|^2-\tfrac12\int|\nabla a|^2|u|^2-\int V|w|^2=\operatorname{Re}\int a\,(h-b)u\,\bar w .
\]

The third term is at most \(\frac{t^2}2\int|w|^2\). Let \(4\epsilon=-L-t^2/2\) and choose \(R\) with \(V\le\epsilon\) for \(|y|\ge R\). In the ball Hardy's inequality gives
\[
 \int_{|y|<R}V|w|^2\le\Big(\int V^2|w|^2\Big)^{1/2}\Big(\int_{|y|<R}|w|^2\Big)^{1/2}\le\tfrac14\int|\nabla w|^2+C\int_{|y|<R}|w|^2 .
\]

The right side of the identity is at most \(\epsilon\int|w|^2+C\|a(h-b)u\|^2\). So \(\frac14\int|\nabla w|^2+2\epsilon\int|w|^2\) is bounded by the right side of (D.1). The last term on the left follows from \(a\nabla u=\nabla w-u\nabla a\). \hspace*{\fill}$\square$

\textbf{Exponential weights.} Let \(\langle y\rangle=\sqrt{1+|y|^2}\). For \(t\ge0\) and \(s>0\) the function \(a_s=\exp\big(t\langle y\rangle/(1+s\langle y\rangle)\big)\) is bounded and \(|\nabla a_s|\le t\,a_s\). On the ball \(a_s\le e^{t(1+R)}\) for all \(s\). We use (D.1) with \(b=L\), and let \(s\to0\). If \(u\in H^2\) and \(e^{t|y|}(h-L)u\in L^2\), then
\[
 \|e^{t|y|}u\|+\|e^{t|y|}\nabla u\|+\|e^{t|y|}\Delta u\|\le C\big(\|e^{t|y|}(h-L)u\|+\|u\|\big). \tag{D.2}
\]

For the Laplacian we use \(\Delta u=-2(h-L)u-2(V+L)u\) and Hardy's inequality for \(a_su\).

\subsubsection{\texorpdfstring{D.1.2 The inverse of \(h+c\)}{D.1.2 The inverse of h+c}}

By Hardy's inequality the form of \(h+c\) on \(H^1\) is bounded and at least \(\frac14\|\nabla u\|^2+\|u\|^2\) for large \(c\). Hence for every \(f\in L^2\) there is one \(Bf\in H^1\) with \((h+c)Bf=f\). The operator \(B\) on \(L^2\) is bounded, symmetric and positive. As \(VBf\in L^2\), the function \(Bf\) is in \(H^2\), and every \(\varphi\in H^2\) is \(B(h+c)\varphi\).

\emph{A function \(u\in L^2\) with \((h+c)u=f\) in the sense of distributions is \(Bf\).} The difference \(d\) is orthogonal to \((h+c)\varphi\) for all test functions \(\varphi\). By Hardy's inequality this passes to all \(\varphi\in H^2\), and for these \((h+c)\varphi\) is every function in \(L^2\). Therefore \(d=0\).

In particular every \(u\in W_b\) is \((b+c)Bu\). Thus \(W_b\subset H^2\), the levels are above \(-c\), and the spaces \(W_b\) for different \(b\) are orthogonal.

\subsubsection{D.1.3\enspace Proof of Lemma D.1}

The decay is (D.2) with \(L=b\) and \((h-b)u=0\).

Suppose that there are infinitely many levels below \(c_0<0\), or that some \(W_b\) has infinite dimension. In both cases there is an orthonormal sequence \(u_k\) of eigenfunctions with levels \(b_k\le c_0\). By Section D.1.2 the levels are bounded below, so we may assume that \(b_k\) converges. By (D.1) with \(a=1\) the \(u_k\) are bounded in \(H^1\). By local compactness (Lemma A.2) we may assume that they converge in \(L^2\) on every ball. Now we use (D.1) for the differences, where
\[
 (h-b_k)(u_k-u_l)=(b_k-b_l)\,u_l .
\]

The right side of (D.1) tends to zero for \(k,l\to\infty\). Hence \(\|u_k-u_l\|\to0\). But \(\|u_k-u_l\|^2=2\). \hspace*{\fill}$\square$

\subsubsection{D.1.4\enspace Proof of Lemma D.2}

We choose \(c>-L\) large as in Section D.1.2, and put \(\kappa=c+L>0\) and \(A=1-\kappa B\). For \(w\in L^2\)
\[
 (h-L)Bw=w-\kappa Bw=Aw . \tag{D.3}
\]

\(A\) is bounded and symmetric, and by Section D.1.2 its kernel is \(W_L\).

\textbf{Compactness.} Let \(w_k\) be bounded with \(Aw_k\to0\). Then a subsequence converges. Indeed \(u_k=Bw_k\) is bounded in \(H^1\), so a subsequence converges in \(L^2\) on every ball. By (D.3) and (D.1) with \(a=1\), for the differences, it converges in \(L^2\). So \(w_k=Aw_k+\kappa u_k\) converges too.

\textbf{The inverse in \(L^2\).} There is \(m\) with \(\|w\|\le m\|Aw\|\) for all \(w\perp W_L\). Otherwise there are \(w_k\perp W_L\) of norm one with \(Aw_k\to0\). The limit of a subsequence has norm one, is orthogonal to \(W_L\) and is in the kernel \(W_L\). This is impossible. Hence the range of \(A\) is closed. As \(A\) is symmetric, the range is the orthogonal complement of \(W_L\).

Now let \(f\perp W_L\) be in \(L^2\). We take \(w\perp W_L\) with \(Aw=f\) and \(v=Bw\). By (D.3) \((h-L)v=f\), and \(\|v\|\le C\|f\|\). As \(B\) is symmetric and maps \(W_L\) into itself, \(v\perp W_L\).

\textbf{The weight.} If \(e^{t|y|}f\in L^2\), then (D.2) bounds \(v\), \(\nabla v\) and \(\Delta v\) with this weight by \(\|e^{t|y|}f\|\).

\textbf{The bound at a point.} Every \(g\in H^2(\mathbb R^3)\) is continuous and \(|g(y)|\le C(\|g\|+\|\Delta g\|)\), because \((1+|\xi|^2)^{-1}\) is in \(L^2(\mathbb R^3)\). We use this for \(g=\zeta(\cdot-y)\,v\) with a cutoff \(\zeta\) in the unit ball, \(\zeta(0)=1\). In the unit ball about \(y\) the weight \(e^{t|\cdot|}\) is at least \(e^{-t}e^{t|y|}\). \hspace*{\fill}$\square$

\subsection{D.2\enspace One or two electrons that stay have a common weight}

In the last removals one or two electrons stay near the nuclei. They are described by solutions of \(H_qw=Lw\) that decay. We show that all these solutions have one common exponential weight, and that \(H_q-L\) has an inverse off them that costs only a little of a weight. The number \(L\) may lie in the continuous spectrum of \(H_q\).

Let \(q\ge0\), let \(L\) be a real number, and let \(y=(y_1,\dots,y_q)\) be the positions of \(q\) electrons. A \emph{localized solution} is a function \(w\in H^1(\mathbb R^{3q})\) that solves \(H_qw=Lw\) in the sense of distributions and satisfies \(e^{b|y|}w\in L^2\) for some \(b>0\). No symmetry is assumed. \(W\) is the space of all localized solutions, and
\[
 N=N(y)=\Big(1+\sum_j|y_j|^4\Big)^{1/4},\qquad cN\le1+|y|\le CN .
\]

\medskip\noindent \textbf{Lemma D.3 (common weight).} Let \(q\le2\) and \(L<0\). There is \(b>0\) with \(e^{b|y|}w\in L^2\) for all \(w\in W\).

\medskip\noindent \textbf{Lemma D.4 (estimate off the localized solutions).} Let \(b_0>0\) and \(e^{b_0N}w\in L^2\) for all \(w\in W\). Then \(W\) has finite dimension. For \(0\le d'<d''<b_0\) there is \(C\) such that for every \(v\in H^2\) with \(v\perp W\) and \(e^{d''N}v\in L^2\)
\[
 \|e^{d'N}v\|\le C\,\|e^{d''N}(H_q-L)v\| .
\]

In Lemma D.4 the numbers \(q\) and \(L\) are arbitrary.

\subsubsection{D.2.1\enspace The common weight}

For \(q=0\) there is nothing to prove. Let \(q\) be one or two, and let \(w\ne0\) be a localized solution. We give the electrons different spins: the antisymmetric function \(\Psi\) with the component \(w(y)\) for one choice of different spins, the component \(-w(y_2,y_1)\) for the exchanged spins if \(q=2\), and zero for all other spins is a localized eigenstate of \(H_q\) with the energy \(L\).

By Theorem B.1 \(\Psi\) has escape data with a rate \(D\) and \(m\ge1\) electrons that leave, and \(e^{t|y|}\Psi\in L^2\) for all \(t<D\). At most one electron stays. Therefore by Lemma B.6 the number \(L'=L+\frac12D^2\) is zero, or it is negative and a level of one electron (Lemma D.1). As \(L'>L\), and as there are only finitely many levels below \(L/2\), there is \(\delta>0\) that depends only on \(L\) with \(L'-L\ge\delta\). Thus \(D\ge\sqrt{2\delta}\) for every \(w\), and every \(b<\sqrt{2\delta}\) is a common weight. \hspace*{\fill}$\square$

\subsubsection{D.2.2\enspace An estimate with a weight}

For all \(0\le d'<d''\) there are \(R\) and \(C\) such that for every \(v\in H^2\) with \(e^{d''N}v\in L^2\)
\[
 \|e^{d'N}v\|^2\le C\Big(\|e^{d''N}(H_q-L)v\|^2+\int_{|y|<R}|v|^2\Big). \tag{D.4}
\]

\smallskip\noindent \emph{Proof.} We may assume that the right side is finite. Let \(\lambda=\frac12(d'+d'')\), \(F=\lambda(N-\sqrt N)\) and \(u=e^Fv\). This is the weight of Section B.2.2 without the electrons that leave, and the properties of \(N\) stated there give three facts.

\begin{itemize}
\tightlist
\item
  \(F\) is convex, and \(F''[\nabla F,\nabla F]\ge cN^{-3/2}\) for \(N\ge2\). The term \(-\sqrt N\) gives this lower bound.
\item
  The repulsion between the electrons has the good sign in the weighted identity (B.1) at every point.
\item
  The nuclei contribute at most \(C\big(N^{-2}+N^{-3}h\big)|u|^2\) with \(h=\sum_{j,a}|y_j-R_a|^{-2}\), and \(|\Delta^2F|\le CN^{-2}\).
\end{itemize}

The identity is for functions with compact support. Hence we cut off first. The errors of the cutoff vanish in the limit, because \(\lambda<d''\). With \(2ab\le a^2+b^2\) this gives
\[
 c\int N^{-3/2}|u|^2\le\|e^F(H_q-L)v\|^2+C\int\big(N^{-2}+N^{-3}h\big)|u|^2 .
\]

Hardy's inequality in each \(y_j\) and the energy estimate for the weight \(F-\frac32\log N\) bound the last term:
\[
 \int N^{-3}h|u|^2\le C\Big(\int N^{-3}|u|^2+\|e^F(H_q-L)v\|^2\Big).
\]

For \(\epsilon>0\) we have \(N^{-2}\le\epsilon N^{-3/2}\) outside a ball. We take \(\epsilon\) small. This bounds \(\int N^{-3/2}|u|^2\) by the right side of (D.4), since \(F\le d''N\) and \(F\) is bounded on the ball. As \(d'<\lambda\), we have \(e^{2d'N}\le CN^{-3/2}e^{2F}\). \hspace*{\fill}$\square$

The sign of \(L\) plays no role. The number \(L\) enters only in the energy estimate.

\subsubsection{D.2.3\enspace Limits of nearly exact solutions}

\emph{Let \(d>0\), and let \(v_k\in H^2\) be bounded in \(L^2\) with \(e^{dN}v_k\in L^2\) and \(\|e^{dN}(H_q-L)v_k\|\to0\). Then a subsequence converges in \(L^2\) to a localized solution.}

\smallskip\noindent \emph{Proof.} By (D.4) the functions \(e^{dN/2}v_k\) are bounded in \(L^2\). By the energy bound, \(v_k\) is bounded in \(H^1\). By local compactness (Lemma A.2) a subsequence converges in \(L^2\) on every ball, and by the weight it converges in \(L^2\). The weight and the equation pass to the limit. \hspace*{\fill}$\square$

\subsubsection{D.2.4\enspace Proof of Lemma D.4}

\emph{Finite dimension.} Suppose that \(W\) contains an orthonormal sequence \(w_k\). It satisfies the assumptions of Section D.2.3 with \(d=b_0\), so a subsequence converges. An orthonormal sequence has no such subsequence.

\emph{The estimate.} First let \(d>0\). There is \(C\) with
\[
 \|v\|\le C\,\|e^{dN}(H_q-L)v\|\qquad\text{for }v\in H^2,\ v\perp W,\ e^{dN}v\in L^2 .
\]

Otherwise there are such \(v_k\) with norm one for which the right side tends to zero. By Section D.2.3 a subsequence converges to some \(w\in W\). The limit has norm one and is orthogonal to \(W\), which is impossible. Now we use this with \(d=d''\) for the last term in (D.4). \hspace*{\fill}$\square$

\subsection{D.3\enspace The expansion in the cone}

Let some electrons leave in a cone of directions, and let \(r\) be their distance. To a localized eigenstate belongs a formal series there: \(e^{-Dr}r^{-\gamma}\) times powers of \(1/r\) with logarithms of \(r\). It solves the equation order by order, and it is zero only if the eigenstate decays faster in this cone. We construct the series when at most two electrons stay.

\textbf{The idea.} The recursion works with averages of the solution over the positions of the electrons that leave, against fixed test functions that are scaled with the distance. All derivatives fall on the test functions. So one step of the recursion costs two derivatives of a test function and gains one power of the distance, and no estimate for derivatives of the solution enters. Estimates for the solution are needed in three places only: a polynomial bound at the start, the smoothness of one free function, and the case in which all coefficients vanish (Theorem D.10).

\subsubsection{Statement}

\(m\ge1\) electrons leave at the positions \(X\in\mathbb R^d\), \(d=3m\), \(r=|X|\), in the directions of an open cone \(\mathcal C\) on which the positions \(x_i\) are nonzero and distinct. The other \(q\le2\) electrons stay at \(y\). Let \(D>0\), let \(L<0\) if \(q\ge1\) and \(L=0\) if \(q=0\), let \(T=H_q-L\), and let \(W\) be the space of the localized solutions (Section D.2) of \(Tw=0\), with projection \(P\), \(Q=1-P\). By Lemma D.3 and Lemma D.4 \(W\) has finite dimension and one common weight. The Coulomb energy of the electrons that leave has an expansion for \(|y|<c\,r\),
\[
 V(X,y)=\sum_{h\ge0}M_h(X,y),\qquad M_h(tX,y)=t^{-h-1}M_h(X,y),
\]
where \(M_h\) is a polynomial of degree \(h\) in \(y\) and smooth in \(X\in\mathcal C\). \(M_0\) does not depend on \(y\). Put
\[
 \gamma=\tfrac{d-1}2+\tfrac rD M_0,\qquad N=e^{-Dr}r^{-\gamma}.
\]

\textbf{The system.} There are functions \(u_i\) in \(H^1\), each with a grade \(g_i\in\mathbb N\), and
\[
 (H_n-L+\tfrac12D^2)u_i=\sum_{i'}\sum_{k<g_i-g_{i'}}S_{ii'k}u_{i'} , \tag{D.5}
\]
a finite sum over \(i'\) of lower grade. \(S_{ii'k}\) is a finite sum of products \(f(X)g(y)\) with \(f\) smooth on \(\mathcal C\) and homogeneous of degree \(k\), and with \(g\) continuous of polynomial growth. For every compact \(K\subset\mathcal C\) there is \(b>0\) with
\[
 e^{(D-\epsilon)r+b|y|}u_i\in L^2(X\in\mathbb R_+K)\qquad\text{for all }\epsilon>0 . \tag{D.6}
\]

\medskip\noindent \textbf{Theorem D.5.} There are functions \(F_{i,s}(l,X)\), polynomials in \(l\) with coefficients smooth on \(\mathcal C\), homogeneous of degree zero in \(X\), with values in finite-dimensional spaces of functions of \(y\) in \(H^2\) with exponential weights, such that the series \(N\sum_sr^{g_i-s}F_{i,s}(\log r,X)\) solve (D.5) order by order, and:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Zeros and symmetry.} If \(u_i\) vanishes when an electron that stays is at a point \(p\), or is even or odd under an exchange of the electrons that stay, so are the functions of \(y\) in all \(F_{i,s}\).
\item
  \emph{First coefficient.} If all expansions of lower grade vanish, then \(F_{i,s}=0\) for \(s<g_i\), and \(F_{i,g_i}\) is free of \(l\) with values in \(W\).
\item
  \emph{Faster decay.} On an open cone \(\mathcal C'\subset\mathcal C\) all expansions up to a grade vanish exactly if on compact sets of directions in \(\mathcal C'\) all \(u_i\) up to this grade have a weight \(e^{(D+c)r+c|y|}\) with some \(c>0\).
\item
  \emph{Relations.} If \(\sum_jT_ju_{i_j}=0\) on \(\mathcal C\), a finite sum with factors \(T_j\) of the kind of \(S_{ii'k}\) and of any degrees, then the same relation holds between the series, order by order.
\item
  \emph{Averages.} The series is asymptotic to \(u_i\). For \(a\in C_c^\infty(\mathcal C)\), \(J\ge0\) and \(\kappa>0\) there are \(w>0\) and \(C\) such that for \(R\ge1\) the functions \(\int a(X)e^{DRr}(Rr)^\gamma u_i(RX,y)\,dX\) and \(\sum_{s<J}\int a(X)(Rr)^{g_i-s}F_{i,s}(\log Rr,X)\,dX\) of \(y\) differ by at most \(CR^{g_i-J+\kappa}\) in \(L^2\) with the weight \(e^{w|y|}\).
\end{enumerate}

If no electron stays, there is no variable \(y\). The functions of \(y\) are numbers, \(T=0\), and \(W\) consists of all numbers.

\textbf{How it is used.} If no electron stays, the theorem gives the leading term (Section C.3.1) of an eigenstate that has escape data with all electrons. If one electron stays, the theorem is used for one function of grade zero without a source, the eigenstate. If two electrons stay, it is used for the eigenstate first. The coefficients of this expansion are functions of two electrons. They solve a system of the form (D.5) with their index as the grade, and the theorem is used for this system when one of the two electrons leaves. The weights in \(y\) may depend on \(s\), so this is done for finitely many indices at a time.

\textbf{The formal equation.} For \(l\in\mathbb R\) we put \(\Phi_{i,s}=e^{-l\gamma}r^{g_i-s-\gamma}F_{i,s}(l+\log r,X)\). Let
\[
 A_1=D\Big(\partial_r+\frac{d-1}{2r}\Big)+M_0,\qquad A_2=-\tfrac12\Delta_X+M_1,\qquad A_p=M_{p-1}\quad(p\ge3).
\]

The equation of order \(J\) is, for all \(l\) and all \(X\in\mathcal C\),
\[
 T\Phi_{i,J}+\sum_{s<J}A_{J-s}\Phi_{i,s}=\sum_{i',k}S_{ii'k}\Phi_{i',\,g_{i'}+J+k-g_i} . \tag{D.7}
\]

The operators have the exact degree \(-p\), so \(l\) stands for a change of the unit of length.

\subsubsection{D.3.1\enspace Bounds for the solution}

\medskip\noindent \textbf{Lemma D.6 (derivatives along rotations).} Let \(K\subset\mathcal C\) be compact and \(L_{ab}=X_a\partial_b-X_b\partial_a\). Every product \(\Omega u_i\) of operators \(L_{ab}\) is in \(H^2\) with weights as in (D.6), over \(K\) and for \(r\ge1\), \(|y|\le ar\).

\smallskip\noindent \emph{Proof.} We use induction on the length, for all \(K\). We multiply \(\Omega u_i\) by a smooth function \(\zeta\) of the directions, of \(|y|/r\) and of \(r\) that is one over \(K\). It is a function in \(H^2\) on all of space, so it has second derivatives in \(L^2\), and \(v=\zeta' L_{ab}\zeta\Omega u_i\) is in \(H^1\). Rotations commute with \(\Delta_X\) and with \(T\), and \(V\) is smooth on the support for small \(a\). Hence \(v\) solves its equation with a source in \(L^2\), and hence it is in \(H^2\). A cutoff energy estimate gives the weights. \hspace*{\fill}$\square$

\textbf{Gradients with weights.} Let \(G\) have a bounded gradient on an open set \(\Sigma\), and let \(e^Gu\) and \(e^G(H_n-L+\tfrac12D^2)u\) be in \(L^2(\Sigma)\). Then \(e^G\nabla u\) is in \(L^2\) on every set with a positive distance from the complement of \(\Sigma\), with a bound by these two norms. To see this, we test the equation with \(\zeta^2e^{2G}\bar u\) and use that the Coulomb energy is form bounded by \(-\Delta\) with an arbitrarily small constant. By (D.6) for \(u_i\) and for the \(u_{i'}\) in the sources, this applies over compact sets of directions to \(G=(D-\epsilon)r+b|y|\) with every \(\epsilon>0\) and with a smaller \(b\). No expansion of \(V\) enters, so the region \(|y|>ar\) is included.

\medskip\noindent \textbf{Lemma D.7 (polynomial bound).} For \(K\subset\mathcal C\) compact there are \(a,b>0\) and numbers \(B_i\) such that for all \(\Omega\) and all \(R\ge1\):
\[
 \int_{X\in RK,\ |y|\le ar}e^{2Dr}|\Omega u_i|^2\le C_\Omega R^{2B_i},\qquad \int_{X\in RK}e^{2Dr+2b|y|}|u_i|^2\le CR^{2B_i} .
\]

The number \(B_i\) does not depend on \(\Omega\).

\smallskip\noindent \emph{Proof.} Here \(RK\) stands for a compact set of \(X\) scaled by \(R\). We use the weighted identity (B.1) with \(v=\theta\,\Omega u_i\), where \(\theta\) cuts off the directions, \(|y|\le ar\), small \(r\) and very large \(r\), and with
\[
 F=(D-\epsilon)r-\eta(X)-A\log r .
\]

\(\eta\ge0\) is smooth and homogeneous of degree one, small with its derivatives, zero over \(K\) and at least \(\eta_0r\) where the cutoff in the directions varies. As \(\eta''X=0\), the Hessian of \(F\) has the radial entry \(A/r^2\), no mixed entry and a tangential block of at least \(D/4r\). Thus \(F''\ge0\) and \(F''[\nabla F,\nabla F]\ge AD^2/2r^2\). The other terms of the identity, \(\Delta^2F\) and \(\nabla F\cdot\nabla V\), are at most \(C/r^2\) with \(C\) independent of \(A\) for large \(r\). For large \(A\) the identity gives
\[
 \int r^{-2}e^{2F}|v|^2\le\int e^{2F}|(H_n-L+\tfrac12D^2)v|^2 .
\]

On the right there are three kinds of terms.

\begin{itemize}
\tightlist
\item
  \emph{Rotations of the interaction} leave \(Cr^{-1}|\Omega'u_i|\) with a shorter product \(\Omega'\). This is bounded by the same estimate for \(\Omega'\) with the same \(A\).
\item
  \emph{Sources} have shorter products or lower grade, and \(|y|\le ar\) turns a polynomial in \(y\) into a power of \(r\). They are bounded by induction on the grade, over a slightly larger compact set. Therefore \(A\) grows with the grade and not with \(\Omega\).
\item
  \emph{The cutoffs} leave \(\nabla\theta\cdot\nabla(\Omega u_i)\) and \(\Delta\theta\,\Omega u_i\). Where the cutoff in the directions varies, \(F\le(D-\eta_0)r\). Where the cutoff in \(|y|/r\) varies, \(b|y|\) is at least a multiple of \(r\). In both places (D.6), Lemma D.6 and the bound for gradients give a finite integral that does not depend on \(\epsilon\ge0\). Where the outer cutoff in \(r\) varies, near \(r=\varrho\), the integral tends to zero for \(\varrho\to\infty\), as long as \(\epsilon>0\) is fixed.
\end{itemize}

Thus first let \(\varrho\to\infty\) and then \(\epsilon\to0\), by monotone convergence. This gives \(\int r^{-2-2A}e^{2Dr}|\Omega u_i|^2<\infty\) over the cone of \(K\) for \(|y|\le ar\), which contains the first bound.

For the second bound, we apply the estimate for the electrons that stay (Section B.2) to \(v=\theta u_i\), now without the outer cutoff, with the exponent \((D-\epsilon)r-\eta-A'\log r\) and \(A'>A\) large. For \(\epsilon>0\) and a small \(\lambda>0\) the function \(e^{F+\lambda|y|}v\) is in \(L^2\) by (D.6). The first bound controls \(e^Fv\). The source with the weight \(e^{\lambda|y|}\) consists of the terms with derivatives of \(\theta\), which are bounded as before, and of the sources of lower grade, which are bounded by the second bound for \(u_{i'}\) over a larger compact set. All bounds are uniform in \(\epsilon\). Let \(\epsilon\to0\). For \(|y|>ar/2\) the second bound follows from (D.6) alone, since half of the weight \(e^{b|y|}\) there outweighs \(e^{\epsilon r}\) for a small \(\epsilon\). \hspace*{\fill}$\square$

\subsubsection{D.3.2\enspace Averages}

For \(a\in C_c^\infty(\mathcal C)\) and \(R\ge1\) we put
\[
 I^i_R[a](y)=\int e^{DRr}(Rr)^{\gamma}a(X)\,u_i(RX,y)\,dX .
\]

This is linear in \(a\), and \(I_{tR}[a]=I_R[a^{(t)}]\) with \(a^{(t)}(X)=t^{-d}a(X/t)\). We write \(|a|_k\) for the largest derivative of \(a\) up to the order \(k\).

\textbf{Orders.} A family \(Z_R[a]\) of functions of \(y\), linear in \(a\), \emph{has order \(\sigma\) with \(k\) derivatives} if for every compact \(K\subset\mathcal C\) and every \(\kappa>0\) there are \(w>0\) and \(C\) with
\[
 \|e^{w|y|}Z_R[a]\|\le C\,|a|_k\,R^{\sigma+\kappa}\qquad\text{for }R\ge1\text{ and all }a\text{ supported in }K .
\]

A power of \(\log R\), a polynomial in \(y\) and a smooth factor of \(a\) do not change this. \(Z_R[\partial a]\) needs one derivative more. The number \(k\) may depend on \(K\), and \(\sigma\) may not. An order \emph{on} \(K\) is the same bound for one \(K\). By Lemma D.7, \(I^i\) has some order on each \(K\) with \(k=0\). This first order depends on \(K\), because \(\gamma\) is unbounded near the boundary of \(\mathcal C\).

\medskip\noindent \textbf{Lemma D.8 (the equation of the averages).} We put \(\delta a=\operatorname{div}(\hat xa)\) with \(\hat x=X/r\). For every \(H\):
\[
 TI^i_R[a]=\frac DRI^i_R[\delta a]+\frac1{2R^2}I^i_R[\mathcal G_{\log R}a]-\sum_{h=1}^{H}\frac1{R^{h+1}}I^i_R[M_ha]
 +\sum_{i',k}R^kI^{i'}_R[S_{ii'k}a]+E_R[a] . \tag{D.8}
\]

Here \(\mathcal G_la=(e^lr)^{-\gamma}\Delta\big((e^lr)^\gamma a\big)\) is of second order with coefficients that are smooth in \(X\) and polynomials in \(l\). In \(I[M_ha]\) and \(I[S_{ii'k}a]\) the powers of \(y\) stand in front of the average. On each \(K\), \(E_R\) has any given negative order if \(H\) is large.

\smallskip\noindent \emph{Proof.} We test (D.5) with \(\rho(X)\eta(y)\), where \(\rho\) is the weight in \(I_R\). All derivatives in \(X\) fall on \(\rho\). For \(b=(Rr)^\gamma a\),
\[
 \big(\tfrac1{2R^2}\Delta-\tfrac12D^2-\tfrac1RM_0\big)(e^{DRr}b)=e^{DRr}\Big(\tfrac1R\big(D\operatorname{div}(\hat xb)-\tfrac{D(d-1)}{2r}b-M_0b\big)+\tfrac1{2R^2}\Delta b\Big) ,
\]
and \(D\gamma/r=D(d-1)/2r+M_0\) turns the first bracket into \((Rr)^\gamma D\,\delta a\). \(E_R\) contains the rest of the expansion of \(V\) at \((RX,y)\). For all \(y\) it is at most
\[
 C\Big(\frac{1+|y|}{Rr}\Big)^{H+1}\sum_{i,z}\Big(1+\frac1{|Rx_i-z|}\Big) ,
\]
where \(z\) runs over the nuclei and the electrons that stay. For \(|y|<c\,Rr\) the remainder of the series is at most \(C(1+|y|)^{H+1}(Rr)^{-H-2}\). The one in \(1+|y|\) is needed because the nuclei are at fixed points away from the origin. This is smaller than the displayed bound. For \(|y|\ge c\,Rr\) the energy \(V\) and every term of the series that is taken away are at most the displayed bound, each by itself. By the Cauchy--Schwarz inequality in \(X\), \(E_R[a](y)\) is at most the norm of \(e^{DRr}u_i(RX,y)\) over the support of \(a\) times the norm of \(a\) with this factor. Hardy's inequality for the test function, \(\int a^2|Rx_i-z|^{-2}dX\le4R^{-2}\int|\nabla a|^2\), bounds the second norm by \(C|a|_1(1+|y|)^{H+1}R^{-H-1}\). The first one has a polynomial bound with a weight in \(y\) by Lemma D.7. Hence \(E_R\) has the order \(B-H-1\) on \(K\) with one derivative, for a number \(B\) that depends on \(K\) and not on \(H\), and no gradient of \(u_i\) is needed. If \(I^i\) has an order \(\sigma\) on every \(K\), then \(E_R\) has the order \(\sigma-H-2\) on every \(K\), because it is the sum of the next terms of (D.8) and of \(E_R\) for a larger \(H\). The averages are in \(H^1\) and solve a weak equation with a source in \(L^2\), so they are in \(H^2\). \hspace*{\fill}$\square$

\textbf{Three rules.}

\emph{(Q)} If \(TZ\) has order \(\sigma\) and \(Z\) has some order, then \(QZ\) has order \(\sigma\), with the same \(k\). This is Lemma D.4. It costs a little weight and no power of \(R\).

\emph{(P)} Let \(Z_{tR}[a]=Z_R[a^{(t)}]\) and let \(PZ_R[\delta a]\) have order \(\sigma\) with \(k\) derivatives. If \(\sigma\ge0\), then \(PZ\) has order \(\sigma\). If \(\sigma<0\), then \(A[a]=\lim PZ_R[a]\) exists, \(PZ-A\) has order \(\sigma\), and \(A[a^{(t)}]=A[a]\), \(A[\delta a]=0\). Indeed \(a^{(t)}-a=\delta c\) with \(c\) supported in a slightly larger compact set and \(|c|_k\le C|a|_k\) for \(1\le t\le2\), because along each ray both functions have the same integral with \(r^{d-1}dr\). So \(PZ_{tR}[a]-PZ_R[a]\) has order \(\sigma\), and one sums over \(R,2R,4R,\ldots\).

\emph{(E)} Let \(p(l)=\sum_{j\le n}l^jv_j\) be a polynomial with values in a finite-dimensional space of functions with exponential weights, let \(z_R\) be localized functions in \(H^2\) and let \(Tz_R-p(\log R)\) tend to zero with an exponential weight, faster than some negative power of \(R\). Then each \(v_j\) is \(Tz\) for a localized \(z\perp W\). Indeed the \(n\)-th difference of \(p\) in \(l\) is \(n!\,v_n\). Hence \(v_n\) is a limit of \(Tz'\) with \(z'\perp W\), in \(L^2\) with an exponential weight. By (Q) these \(z'\) are a Cauchy sequence in \(L^2\) with a smaller weight. The bound \(\|e^{w|y|}z\|_{H^2}\le C(\|e^{w|y|}Tz\|+\|e^{w|y|}z\|)\), which holds because the Coulomb energy is bounded relative to \(\Delta\) with an arbitrarily small constant, makes them converge in \(H^2\) with this weight. The equation holds for the limit in the weak sense, so \(v_n=Tz\) with \(z\perp W\). We subtract \(l^nz\) and continue with \(n-1\).

\subsubsection{D.3.3\enspace The recursion}

We use induction on the grade, and for one \(i\) on \(J\). We write \(I=I^i\), \(g=g_i\), \(F_s=F_{i,s}\). For smooth \(F_s\) let
\[
 S_J(R)[a]=\sum_{s<J}\int a(X)(Rr)^{g-s}F_s(\log Rr,X)\,dX ,\qquad Z^J=I-S_J .
\]

\textbf{Claim D.9.} There are \(F_s\), \(s<J\), that solve (D.7) up to the order \(J-1\), such that \(Z^J\) has order \(g-J\), \(TZ^J\) has order \(g-J\), and the equations of the order \(J\) can be solved.

\textbf{The size.} Let \(K'\) contain a neighbourhood of \(K\). By Lemma D.7, \(I\) has some order \(\sigma\) on \(K'\). If \(\sigma>g\), then by (D.8) and the induction on the grade \(TI\) has order \(\sigma-1\) or \(g-1\). Therefore \(QI\) has this order by (Q). The projection of (D.8) on \(W\) says that \(PI[\delta a]\) has order \(\sigma-1\) or \(g\), and (P) gives the larger one of \(\sigma-1\) and \(g\) for \(PI\). Only (P) makes the compact set smaller, by as little as one likes. Thus after finitely many steps \(I\) has order \(g\) on \(K\). As \(K\) is arbitrary, \(I\) has order \(g\). This is the case \(J=0\).

\textbf{One step.} Let \(\tau=g-J\). Integration by parts moves the operators in (D.8) from \(a\) to the smooth functions in \(S_J\) and turns (D.8) for \(S_J\) into the left side of (D.7). Hence (D.7) below the order \(J\) gives
\[
 TZ^J_R[a]=-\int a(X)(Rr)^\tau G(\log Rr,X)\,dX+\text{order }\tau-1 , \tag{D.9}
\]
where \(N r^{\tau}G(\log r,X)\) is the sum of all terms of (D.7) of order \(J\) without \(T\Phi_J\). We divide by \(R^\tau\). The right side becomes a polynomial in \(\log R\), and (E) shows that its coefficients are in the range of \(T\). So far the coefficients are integrated against \(a\). The values of \(G\) lie in a finite-dimensional space \(\mathcal V\) of functions with exponential weights. Its part in the range of \(T\) is a subspace of a finite-dimensional space, so it is closed. Let \(a\) concentrate at a point. As \(G\) is continuous in \(X\), its values are in the range too, and there is a unique \(F^Q_J\) with values orthogonal to \(W\) and \(TF^Q_J=-G\). The inverse of \(T\) on the range in \(\mathcal V\) is a linear map between finite-dimensional spaces. Hence \(F^Q_J\) has the same coefficients in \(X\) as \(G\).

The projection of (D.7) for the order \(J+1\) on \(W\) is an equation for \(F^P_J=PF_J\). With the choice of \(\gamma\) it says
\[
 D(\partial_l+\tau)F_J^P=-PG' ,
\]
where \(G'\) contains \(F_s\) with \(s<J\) and \(F_J^Q\). For \(\tau\ne0\) it has exactly one polynomial solution. For \(\tau=0\) it has one up to a function \(A(X)\) with values in \(W\) that is homogeneous of degree zero. We take \(A=0\) first and let \(Z'=Z^J-\int a\,(Rr)^\tau F_J(\log Rr,X)dX\). Then \(TZ'\) has order \(\tau-1\) by (D.9), so \(QZ'\) has order \(\tau-1\) by (Q). By the choice of \(F_J^P\) the projection of (D.8) says that \(PZ'[\delta a]\) has order \(\tau-1\). Therefore by (P):

\begin{itemize}
\tightlist
\item
  if \(\tau\ge1\), then \(PZ'\) has order \(\tau-1\).
\item
  if \(\tau\le0\), then \(PZ'-A[\cdot]\) has order \(\tau-1\) for a functional \(A\). If \(\tau<0\), then \(A=0\), because \(Z'\) has the negative order \(\tau\). If \(\tau=0\), then \(A[a]=\int a(X)A(X)dX\) with a smooth function \(A\) by Section D.3.4. We add it to \(F_J\).
\end{itemize}

This proves the claim for \(J+1\). One step costs two derivatives of \(a\), so \(Z^J\) has order \(g-J\) with \(k_0+2J\) derivatives.

\textbf{The five additions.} \emph{Zeros and symmetry.} By the claim \(Z^{J+1}\) and \(TZ^{J+1}\) have a lower order than the term of order \(J\). Thus a difference in \(\log R\) as in (E) writes each coefficient of \(F_J\), integrated against \(a\), as a limit in weighted \(H^2\) of combinations of averages of \(u_i\) and of earlier coefficients. Averages keep a zero and a symmetry. Both are closed conditions in \(H^2\): functions in \(H^2\) have traces at \(y_j=p\), and these depend continuously on the function. Hence the integrated coefficients keep them. The functions of \(y\) in \(F_J\) are chosen as a basis of the span of the integrated coefficients, so they keep them as well. This span is a finite-dimensional space of classes in \(L^2\), where functions that agree almost everywhere are one element. We fix one function for each element of the basis. The basis is independent in \(L^2\), so two combinations that agree almost everywhere have the same coefficients. Hence every equation for \(F_J\) is an equation for its coefficients, and it holds for all \(l\), all \(X\) and all \(y\) with the chosen functions. \emph{First coefficient.} If all lower expansions vanish, then \(G=0\) and \(G'=0\) for \(J\le g\) by induction on \(J\). So \(F_J=0\) for \(\tau>0\), and for \(\tau=0\) only \(A\) is left. Its coefficients are free of \(l\), so \(F_g(l,X)=F_g(0,X)\) as functions of \(y\), at every point. \emph{Faster decay gives zero.} If \(u_i\) has a better rate over \(\mathcal C'\), then \(I_R[a]\) is exponentially small for \(a\) supported in \(\mathcal C'\). Hence all \(F_s\) vanish there by the claim. \emph{Relations.} If \(T_j\) has the degree \(k_j\), the relation gives \(\sum_jR^{k_j}I^{i_j}_R[T_ja]=0\) for all \(a\). We insert the claim. The terms of each order are a power of \(R\) times a polynomial in \(\log R\), and by induction on the order this polynomial tends to zero. Therefore it is zero, for every \(a\) and hence at every \(X\). \emph{Averages.} This is the claim.

\subsubsection{D.3.4\enspace The free function is smooth}

Let \(w\) be in \(W\) and \(p_R(X)=e^{DRr}(Rr)^\gamma\int\chi_0(y/Rr)\bar w(y)u_i(RX,y)dy\) with a smooth radial cutoff \(\chi_0\) to \(|y|\le aRr\). By (D.6) the cutoff changes \(\langle w,I_R[a]\rangle=\int a\,p_R\) only by an exponentially small part, and it commutes with the \(L_{ab}\). Section D.3.3 gives a functional \(A\) on \(C_c^\infty(\mathcal C)\) and smooth functions \(s_R\) with all derivatives at most \(CR^{B}\) on compact sets such that
\[
 \Big|A[a]-\int a\,(p_R-s_R)\Big|\le C|a|_kR^{-1/2},\qquad A[a^{(t)}]=A[a] . \tag{D.10}
\]

We fix \(\theta\in C_c^\infty(1,2)\) with integral one and replace \(p_R-s_R\) by its average over dilations, \(q_R(X)=\int\theta(t)(p_R-s_R)(tX)\,dt\). This leaves (D.10) as it is, because \(A\) does not change under dilations. Now \(X\cdot\nabla q_R\) is an integral of the same kind with \(-(t\theta)'\) in place of \(\theta\). With the \(L_{ab}\) these derivatives span all derivatives. By Lemma D.7 each derivative of \(q_R\) of any order is in \(L^2\) on compact sets, with the norm at most \(C R^{B}\), where \(B\) does not depend on the order.

We take \(\chi\in C_c^\infty(\mathcal C)\) and \(a=\chi e^{i\xi\cdot X}\). Integration by parts and (D.10) give for every \(M\)
\[
 |A[\chi e^{i\xi\cdot X}]|\le C_M|\xi|^{-M}R^B+C(1+|\xi|)^kR^{-1/2}\qquad\text{for all }R\ge1 .
\]

We choose \(R=|\xi|^{2(k+M')}\) and then \(M\) large. Thus the left side decays faster than \(|\xi|^{-M'}\) for every \(M'\), and \(A[\chi a]=\int aA_\chi\) with the smooth function whose Fourier transform this is. The functions \(A_\chi\) fit together to one smooth function on \(\mathcal C\), homogeneous of degree zero. \hspace*{\fill}$\square$

It remains to show the converse in \emph{Faster decay}: if all expansions up to a grade vanish, then the solutions decay faster. This is Theorem D.10, which the next section proves.

\subsection{D.4\enspace If the expansion is zero, the wavefunction decays faster}

If the expansion on a cone is zero in some directions, then the solution decays faster there. First it is smaller than every power of the distance, and then an estimate with a weight turns this into an exponential gain. The notation is that of Section D.3.

\medskip\noindent \textbf{Theorem D.10.} Let \(\mathcal C'\subset\mathcal C\) be an open cone on which all expansions up to a grade vanish. Then for every \(u_i\) up to this grade and every compact \(K\subset\mathcal C'\) there is \(c>0\) with
\[
 e^{(D+c)r+c|y|}u_i\in L^2(X\in\mathbb R_+K).
\]

We use induction on the grade. Let \(u=u_i\), and let \(f\) be the right side of its equation,
\[
 (H_n-E)u=f,\qquad E=L-\tfrac12D^2 .
\]

By induction \(f\) has a better rate over \(\mathcal C'\): \(e^{(D+s)r+s|y|}f\) is in \(L^2\) over compact sets of directions, with some \(s>0\) for each of them. All sets below are over compact sets of directions in \(\mathcal C'\). A function has \emph{the order} \(B\) if its norm over \(X\in RK\) is at most \(CR^B\) for \(R\ge1\), for each such compact set \(K\) of \(X\ne0\).

\subsubsection{D.4.1\enspace Smaller than every power}

\medskip\noindent \textbf{Lemma D.11.} \(e^{Dr}u\) has every order \(B_0\in\mathbb R\).

\smallskip\noindent \emph{Proof.} By the recursion (Section D.3.3), the averages \(I_R[a]\) of \(u\) have every negative order. We take one order that is low enough for \(B_0\). Let \(k\) be the number of derivatives in it, and choose a small \(\epsilon>0\) that depends on \(k\). We show: if \(e^{Dr}u\) has an order \(B\), then it has the order \(\max(B-\frac\epsilon2,B_0)\). The start is the polynomial bound, Lemma D.7. As \(\epsilon\) is the same in all steps, finitely many of them give \(B_0\).

For \(|y|\ge ar/2\) the function \(e^{Dr}u\) and its gradient are exponentially small by (D.6) and the bound for gradients, Lemma D.6. Hence the cutoffs in the next two steps also restrict to \(|y|\le ar\), where the bounds for rotations hold.

\emph{The derivative along the radius.} We use the weighted identity with the weight \(Dr\) for \(u\) times a cutoff on the scale \(R\). The second derivative of \(Dr\) is not negative and is zero along the radius, and the other terms are \(O(R^{-2})\). The right side contains derivatives of the cutoff, which are \(O(R^{-1})\), times \(u\) and \(\nabla u\), and the source. So \(\partial_r(e^{Dr}u)\) has the order \(B-1\).

\emph{The derivatives along the sphere.} They are \(r^{-1}L_{ab}\). The operator \(L=L_{ab}\) is antisymmetric, so \(\|L^jv\|^2\le\|L^{j-1}v\|\,\|L^{j+1}v\|\) and
\[
 \|Lv\|^{k'+1}\le\|v\|^{k'}\,\|L^{k'+1}v\| .
\]

We take for \(v\) the function \(e^{Dr}u\) times a cutoff. By the polynomial bound the last factor has an order \(A\) that does not depend on \(k'\). Hence for large \(k'\) the norm of \(Lv\) has the order \(B+\frac\epsilon2\). Together \(\nabla_X(e^{Dr}u)\) has the order \(B-1+\frac\epsilon2\).

\emph{Averages.} We take the average of \(e^{Dr}u\) over balls of radius \(R^{1-\epsilon}\) in \(X\) with a smooth density. It differs from the function by \(R^{1-\epsilon}\) times the gradient, so by the order \(B-\frac\epsilon2\). Its value at a point \(X\) is an average \(I_R[a]\) with \(|a|_k\le CR^{\epsilon k+C}\). By the choice of the order and of \(\epsilon\) it has the order \(B_0\). \hspace*{\fill}$\square$

\textbf{A weight for the electrons that stay.} The second polynomial bound has a weight \(e^{b|y|}\) and some order. Lemma D.11 has no weight and every order. By the Cauchy--Schwarz inequality and the bound for gradients
\[
 r^pe^{Dr+b|y|/2}u,\quad r^pe^{Dr+b|y|/2}\nabla u\ \in L^2\qquad\text{for every }p . \tag{D.11}
\]

\subsubsection{D.4.2\enspace An estimate for functions of the electrons that leave}

For \(X\in\mathbb R^d\), \(d=3m\), let
\[
 F=Dr+B\log\frac rR-\sigma R\Big(\big(\tfrac Rr\big)^{1/4}+\eta\Big) , \tag{D.12}
\]
where \(\eta\ge0\) is a smooth function of the direction \(X/r\). The constants are chosen in the order \(B\), \(\sigma\), \(R\): first \(B\) large, then \(\sigma\) small, then \(R\) large.

\medskip\noindent \textbf{Lemma D.12.} There is \(C\), which does not depend on \(B\), \(\sigma\) and \(R\), such that for large \(B\), small \(\sigma\) and large \(R\) every \(g\in H^2(\mathbb R^d)\) with compact support in \(r\ge R\) satisfies
\[
 B\int e^{2F}|g|^2\le C\int r^2e^{2F}\big|(-\tfrac12\Delta+\tfrac12D^2)g\big|^2 .
\]

\smallskip\noindent \emph{Proof.} The factor \(r/R\) changes \(B\) to \(B+1\) in (D.12). Therefore it is enough to bound \(B\int r^{-2}e^{2F}|g|^2\) by the integral without the factor \(r^2\). We put \(w=e^Fg\), \(p=\nabla F\) and
\[
 e^F(-\tfrac12\Delta+\tfrac12D^2)g=\mathcal Sw+\mathcal Aw,\qquad
 \mathcal S=-\tfrac12\Delta+\tfrac12(D^2-|p|^2),\qquad \mathcal Aw=p\cdot\nabla w+\tfrac12\Delta F\,w .
\]

The computation for the weighted identity (B.1), without the Coulomb energy, gives
\[
 2\operatorname{Re}\langle\mathcal Sw,\mathcal Aw\rangle=\int F''[\nabla w,\nabla\bar w]+\int\big(F''[p,p]-\tfrac14\Delta^2F\big)|w|^2 .
\]

For the real function \(h=4D/(5r)\) we have \(\|\mathcal Sw\|^2\ge-2\operatorname{Re}\langle hw,\mathcal Sw\rangle-\|hw\|^2\). An integration by parts gives
\[
 -2\operatorname{Re}\langle hw,\mathcal Sw\rangle=-\int h|\nabla w|^2+\int\big(\tfrac12\Delta h+h(|p|^2-D^2)\big)|w|^2 .
\]

Together
\[
 \begin{aligned}
\|\mathcal Sw+\mathcal Aw\|^2\ge{}&\|\mathcal Aw\|^2+\int\big(F''[\nabla w,\nabla\bar w]-h|\nabla w|^2\big)\\
&+\int\big(F''[p,p]+h(|p|^2-D^2)+\tfrac12\Delta h-h^2-\tfrac14\Delta^2F\big)|w|^2 .
\end{aligned} \tag{D.13}
\]

\emph{The derivatives of \(F\) in the variable \(X\).} Let \(M=\sigma R\), \(\tau=(R/r)^{1/4}\le1\) and \(b=B+\frac14M\tau\). Then

\begin{itemize}
\tightlist
\item
  the radial part of \(p\) is \(D+b/r\), and the part across the radius is at most \(CM/r\);
\item
  the radial entry of \(F''\) is \(-\big(B+\frac5{16}M\tau\big)/r^2\ge-\frac54b/r^2\), the mixed entries are at most \(CM/r^2\), and the tangential block is at least \((D-C\sigma)/r\);
\item
  \(M/r\le\sigma\), \(b/r\le B/R+\sigma\), and \(M^2/r\le\sigma M\tau\le4\sigma b\), because \(R/r\le\tau\).
\end{itemize}

\emph{The terms with \(|w|^2\).} Let \(\delta=B/R+\sigma\). By the list
\[
 F''[p,p]\ge-\big(\tfrac54D^2+C\delta\big)\frac b{r^2},\qquad h(|p|^2-D^2)\ge\frac{4D}{5r}\cdot\frac{2Db}r=\tfrac85D^2\frac b{r^2} .
\]

The other three terms are at most \(C/r^2\) for large \(R\). As \(\frac85-\frac54>\frac3{10}\) and \(b\ge B\), the sum is at least \(\frac14D^2B/r^2\) for large \(B\), small \(\sigma\) and large \(R\).

\emph{The terms with \(\nabla w\).} Let \(w_r\) be the derivative along the radius and \(w_t\) the rest of the gradient. In the tangential block \(h\) takes away four fifths of \(D/r\). Thus the integrand is at least \(\frac D{10r}|w_t|^2-\frac Cr|w_r|^2\) for small \(\sigma\). The definition of \(\mathcal A\) and the list give \(D|w_r|\le|\mathcal Aw|+C\sigma|w_t|+\frac Cr|w|\). For large \(R\) and small \(\sigma\) this bounds \(\frac Cr|w_r|^2\) by \(|\mathcal Aw|^2+\frac D{20r}|w_t|^2+\frac C{r^3}|w|^2\). The first two terms are absorbed in (D.13), and the last one by \(\frac14D^2B/r^2\). \hspace*{\fill}$\square$

\subsubsection{D.4.3\enspace Components along the localized solutions}

\medskip\noindent \textbf{Lemma D.13.} Let \(\varphi_1,\ldots,\varphi_N\) be a basis of \(W\) and \(\beta,\tau>0\). There is a \(C\) with
\[
 \|U\|^2\le C\Big(\sum_j\big\|\langle\varphi_j,U(X,\cdot)\rangle\big\|^2+\|(T-\tfrac12\Delta_X)U\|^2+\|\nabla_XU\|^2\Big)+\tau\|e^{\beta|y|}U\|^2 .
\]

\smallskip\noindent \emph{Proof.} For a function \(w(y)\) alone, \(\|w\|^2\le C(\sum_j|\langle\varphi_j,w\rangle|^2+\|Tw\|^2)+\tau\|e^{\beta|y|}w\|^2\). Otherwise there are \(w_n\) of norm one with \(\langle\varphi_j,w_n\rangle\to0\), \(Tw_n\to0\) and bounded \(e^{\beta|y|}w_n\). By local compactness (Lemma A.2) and the weight a subsequence converges to a localized solution of \(Tw=0\) that is orthogonal to \(W\) and has norm one. This is impossible. Now let \(\psi\) be a smooth density on the unit ball in \(X\). We use this for \(w=(U*\psi)(X,\cdot)\) and integrate over \(X\). Here \(Tw=\big((T-\frac12\Delta_X)U\big)*\psi+\frac12\nabla_XU*\nabla\psi\), and \(\|U-U*\psi\|\le\|\nabla_XU\|\). \hspace*{\fill}$\square$

\subsubsection{D.4.4\enspace The estimate over a cone}

\medskip\noindent \textbf{Lemma D.14.} Let \(F\) be the weight (D.12). Let \(v\) in \(H^2\) have compact support, over a compact set of directions, with \(r\ge R\) and \(|y|\le ar\) for a small \(a\). Let \(\lambda>0\). For large \(B\), small \(\sigma\) and large \(R\):
\[
 \|e^Fv\|\le C\,\|r\,e^{F+\lambda|y|}(H_n-E)v\| .
\]

\smallskip\noindent \emph{Proof.} Let \(U=e^Fv\) and apply Lemma D.13. The derivatives of \(F-Dr\) of the order \(j\) are at most \(C(\sigma+B/R)r^{1-j}\). Hence the two estimates (Section B.2) apply. The one for the electrons that stay bounds \(\|e^{\beta|y|}U\|\) by \(C\|U\|\) and the right side, so the last term is absorbed for a small \(\tau\). Slow variation bounds \(\|\nabla_XU\|\) by \(o(1)\|U\|\) and the right side. In \((T-\frac12\Delta_X)U\) stand the source, the interaction \(V=O(1/r)\), the drift \(\nabla F\cdot\nabla_XU\) and \(\frac12(|\nabla F|^2-D^2-\Delta F)U=o(1)U\), with \(o(1)\) for \(R\to\infty\) and \(\sigma\to0\). The components are functions of \(X\) alone: \(g_j=\langle\varphi_j,v(X,\cdot)\rangle\) satisfies
\[
 (-\tfrac12\Delta_X+\tfrac12D^2)g_j=\big\langle\varphi_j,(H_n-E)v-Vv\big\rangle .
\]

Lemma D.12 gives \(\|e^Fg_j\|\le CB^{-1/2}\|re^F(\cdot)\|\) for the right side. As \(rV\) is bounded, the term with \(V\) is at most \(CB^{-1/2}\|U\|\). A large \(B\) absorbs it. \hspace*{\fill}$\square$

\subsubsection{D.4.5\enspace The exponential gain}

Let \(\nu\) be a direction in \(\mathcal C'\). We choose a small cone about \(\nu\) and \(\eta\) in (D.12) with \(\eta=0\) on its axis and \(\eta\ge1\) at its side. Let \(\lambda\) be small, and let \(\varrho\ge512R\). We cut \(u\) off to \(R\le r\le2\varrho\), to this cone, and to \(|y|\le ar\). For the function \(v\) that remains, \((H_n-E)v\) consists of \(f\) times the cutoff and of the terms with derivatives of the cutoffs. We bound them in the norm of Lemma D.14, for small \(\sigma\).

\begin{itemize}
\tightlist
\item
  \emph{The source.} It has the weight \(e^{(D+s)r+s|y|}\), and \(F\le Dr+B\log\frac rR\). So this part is at most \(Ce^{-\frac34\sigma R}\).
\item
  \emph{Near \(r=R\) and at the side of the cone.} There \((R/r)^{1/4}+\eta\ge\frac34\). By (D.11) the powers of \(r\) do no harm, so this part is at most \(Ce^{-\frac34\sigma R}\).
\item
  \emph{Near \(|y|=ar\).} A part of the weight \(e^{b|y|/2}\) in (D.11) is left, and it is at least \(e^{\sigma r}\). Hence this part is at most \(Ce^{-\sigma R}\).
\item
  \emph{Near \(r=\varrho\).} By (D.11) this part tends to zero for \(\varrho\to\infty\).
\end{itemize}

Let \(\varrho\to\infty\). For \(256R\le r\le512R\) and near the axis \((R/r)^{1/4}\le\frac14\) and \(\eta\le\frac18\), so \(F\ge Dr-\frac38\sigma R\). By Lemma D.14 the norm of \(e^{Dr}u\) over this shell, for \(|y|\le\frac a2r\), is at most \(Ce^{-\frac38\sigma R}\). This is a gain by a factor \(e^{-cr}\). We sum over \(R=2^j\). For \(|y|\ge\frac a2r\) the weight in \(y\) of the solution, (D.6), contains such a gain. An interpolation with this weight restores a weight in \(y\). Finitely many of these cones cover \(K\). \hspace*{\fill}$\square$

\subsection{D.5\enspace When one electron stays, the zero passes to one of its levels}

At the last removal the electrons that leave are described by a series in their inverse distance, and one electron stays. We define the series and construct it from a localized eigenstate for which one electron stays. From here on the proof is about one electron.

\subsubsection{The definition}

\textbf{The equation.} \(k\ge1\) \emph{distant electrons} are at the positions \(X=(x_1,\dots,x_k)\), \(r=|X|\), in the directions of an open cone \(\mathcal C\) on which the \(x_i\) are nonzero and distinct. One electron is at \(y\). Let \(D>0\) be their rate and \(b<0\) a level (Lemma D.1) of \(h=-\frac12\Delta-V\) with the space \(W_b\) of eigenfunctions. \(M_j(X,y)\) is the part of degree \(-j-1\) in \(X\) of the Coulomb energy of the distant electrons, that is of
\[
 -\sum_iV(x_i)+\sum_i\frac1{|x_i-y|}+\sum_{i<i'}\frac1{|x_i-x_{i'}|} .
\]

With the sum \(Z\) of the charges the exponent of the distant electrons is
\[
 \gamma=\frac{3k-1}2+\frac rDM_0,\qquad M_0=-(Z-1)\sum_i\frac1{|x_i|}+\sum_{i<i'}\frac1{|x_i-x_{i'}|} .
\]

It depends only on the direction of \(X\). As in Section D.3, let
\[
 A_1=D\Big(\partial_r+\frac{3k-1}{2r}\Big)+M_0,\qquad A_2=-\tfrac12\Delta_X+M_1,\qquad A_p=M_{p-1}\quad(p\ge3).
\]

\textbf{Definition.} Let \(\kappa\) be a real function on \(\mathcal C\), the \emph{phase}. A \emph{formal solution} of the distant electrons with the rate \(D\), the level \(b\) and the phase \(\kappa\) is a sequence of functions \(B_i(l,\lambda,X)\), \(i\ge0\), with values in the functions of \(y\), and with four properties.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(B_i\) is a polynomial in \(l\) and \(\lambda\). Its coefficients are smooth on \(\mathcal C\) and homogeneous of degree zero in \(X\). Their values lie in a finite-dimensional space of continuous functions of \(y\) that are in \(H^2\) with an exponential weight.
\item
  \(B_0\) does not depend on \(l\) and \(\lambda\), and \(0\ne B_0(X)\in W_b\) for all \(X\in\mathcal C\).
\item
  \(B_i(l,\lambda,X)(0)=0\) for all \(i\), \(l\), \(\lambda\) and \(X\).
\item
  The formal equation (D.14) holds.
\end{enumerate}

The formal equation is, for \(\Phi_i=e^{-l\gamma+\lambda\kappa}\,r^{-i-\gamma}B_i(l+\log r,\lambda,X)\),
\[
 (h-b)\Phi_J+\sum_{i<J}A_{J-i}\Phi_i=0\qquad\text{for all }J\ge0,\ l,\lambda\in\mathbb R,\ X\in\mathcal C . \tag{D.14}
\]

Therefore for every \(\lambda\) the series
\[
 e^{-Dr+\lambda\kappa}\,r^{-\gamma}\sum_{i\ge0}r^{-i}B_i(\log r,\lambda,X)
\]
solves the equation of the distant electrons and the electron at \(y\) order by order, for the energy \(b-\frac12D^2\). As in the expansion, \(l\) stands for a change of the unit of length.

There are two forms, one for each case of the last removal.

\textbf{Group solutions.} A \emph{group solution} at the level \(b\) is a formal solution of \(k\ge2\) distant electrons with the phase \(\kappa=\gamma\).

\textbf{Single solutions.} A \emph{single solution} at the level \(b\) describes one distant electron at \(x\in\mathbb R^3\) that leaves after \(m\ge1\) other electrons at \(X=(X_1,\dots,X_m)\). Given are rates \(D,d>0\) and a nonempty open set \(\mathcal W\) of pairs \((X,x)\), invariant under multiplication of \(X\) and of \(x\) by positive numbers. On \(\mathcal W\) the blocks \(X_i\) are nonzero and distinct, \(x\ne0\), and
\[
 \kappa_X(x)=\sum_{i=1}^m\Big|\frac{D}{|X|}X_i-\frac d{|x|}x\Big|^{-1}
\]
is finite with \(\nabla_x\kappa_X\ne0\). For each \(X\) there is a formal solution of the one distant electron at \(x\) with the rate \(d\), the level \(b\) and the phase \(\kappa_X\), on the cone of all \(x\) with \((X,x)\in\mathcal W\). The level is the same for all \(X\).

\medskip\noindent \textbf{Proposition D.15.} Let \(\Psi\) be a localized eigenstate of \(n\ge3\) electrons that vanishes at the origin, with escape data for which \(q\) electrons stay.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(q=1\), there is a group solution at some level \(b<0\).
\item
  If \(q=2\), there is a single solution at some level \(b<0\).
\end{enumerate}

The first part is proved here. The second part needs a second expansion, and it is proved in Section D.6.

\subsubsection{One electron stays}

Let \(q=1\). Then \(m=n-1\ge2\) electrons leave. Let \(D\) be their rate, \(\mathcal C\) the cone of the escape data, \(E\) the energy of \(\Psi\) and \(L=E+\frac12D^2\). By Lemma B.6 \(L\) is the energy of a localized eigenstate of one electron, so \(L<0\) by the consequence of that lemma.

\textbf{The expansion.} Each spin component \(\Psi_\sigma\) solves its equation without a source and has the weight that Theorem D.5 asks for. Thus this theorem gives functions \(F_{\sigma,s}(l,X)\), \(s\ge0\), for \(\Psi_\sigma\) with the grade zero. The coefficients \(F_{\sigma,0}\) do not depend on \(l\) and have values in the space \(W\) of the localized solutions of \((h-L)w=0\).

\textbf{A first coefficient is not zero.} Suppose \(F_{\sigma,0}=0\) on \(\mathcal C\) for all \(\sigma\). Then all \(F_{\sigma,s}\) are zero. Otherwise let \(s\ge1\) be the least index with \(F=F_{\sigma,s}\ne0\). The formal equation of the order \(s\) says \((h-L)F=0\), so \(F\) has values in \(W\). The one of the order \(s+1\), in the inner product with the functions in \(W\), says \(D(\partial_l-s)F=0\). A polynomial in \(l\) with this property is zero, a contradiction. Hence all expansions vanish on \(\mathcal C\), and by the third part of the theorem all \(\Psi_\sigma\) decay faster: over each compact set of directions they have a weight \(e^{(D+c)r}\) with \(c>0\). The escape data exclude this: they have no better rate.

\textbf{The formal solution.} We fix \(\sigma\) and \(X_0\in\mathcal C\) with \(F_{\sigma,0}(X_0)\ne0\), and write \(F_s=F_{\sigma,s}\). The functions of \(y\) in all \(F_s\) are in \(H^2(\mathbb R^3)\), so they are continuous. We take a point \(y_0\) with \(F_0(X_0)(y_0)\ne0\), and make \(\mathcal C\) smaller, to the open cone of all \(X\) with \(F_0(X)(y_0)\ne0\). The values of \(F_0\) are nonzero functions in \(W\), so \(b=L\) is a level. Put
\[
 B_i(l,\lambda,X)=F_i(l-\lambda,X).
\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A power of \(l-\lambda\) is a polynomial in \(l\) and \(\lambda\).
\item
  \(F_0\) does not depend on \(l\), so \(B_0=F_0\) depends neither on \(l\) nor on \(\lambda\).
\item
  \(\Psi\) vanishes when the electron that stays is at the origin. By the first part of the theorem the functions of \(y\) in \(F_i\) do the same. They are continuous, so they are zero at the origin.
\item
  With \(\kappa=\gamma\) we have \(\Phi_i=e^{-(l-\lambda)\gamma}\,r^{-i-\gamma}F_i(l-\lambda+\log r,X)\). This is the function \(\Phi_{\sigma,i}\) in the formal equation (D.7) of the expansion, at \(l-\lambda\) in place of \(l\). That equation holds for all \(l\). So (D.14) holds for all \(l\) and \(\lambda\). \hspace*{\fill}$\square$
\end{enumerate}

Hence \(\lambda\) is a change of the unit of length. It does not change the equation, and it multiplies the solution by \(e^{\lambda\gamma}\), where \(\gamma\) depends on the direction.

\subsection{D.6\enspace When two electrons stay, the second one leaves too}

Let the electrons at \(X\) leave, and let two electrons at \(x\) and \(y\) stay. The coefficients of the expansion (Section D.3) in \(X\) are functions of \(x\) and \(y\), and they have an expansion of their own when \(x\) leaves too. We make a single solution from the two expansions. The notation is that of Section D.5.

\textbf{The idea.} The two expansions together are a series in \(X\) and \(x\) that solves the equation of all electrons order by order. In the ratio \(t=|x|/|X|\) this is a differential equation of first order. It is singular at \(t=0\), where the series begins, and at \(t=t_*\), the ratio of the two rates. Near \(t_*\) the solution is a polynomial in \(\log u\) with \(u=1-t/t_*\), up to a power of \(u\). It stays a solution if \(\log u\) is replaced by \(\log u+\lambda\) everywhere, because \(\log u\) enters the equation only through its derivatives. Back at \(t=0\) this gives the free number \(\lambda\) of a formal solution.

\medskip\noindent \textbf{Proposition D.16.} Let \(\Psi\) be a localized eigenstate of \(n\ge3\) electrons that vanishes at the origin, with escape data (Section B.1) for which two electrons stay. Then there is a single solution at some level \(b<0\).

In this section \(m=n-2\ge1\) electrons leave at \(X=(X_1,\dots,X_m)\) with the rate \(D\) in the directions of the cone \(\mathcal C\). We put \(\varrho=|X|\) and \(r=|x|\). \(E\) is the energy of \(\Psi\) and \(L=E+\frac12D^2\). By Lemma B.6 \(L\) is the energy of a localized eigenstate of two electrons, so \(L<0\).

\subsubsection{D.6.1\enspace The rate of the second electron}

\textbf{The first expansion.} Let \(\Psi_{\sigma ss'}\) be the components of \(\Psi\), where \(s,s'\) are the spins of the electrons at \(x\) and \(y\). Each function \(\Psi_{\sigma ss'}\pm\Psi_{\sigma s's}\) is even or odd under the exchange of \(x\) and \(y\). Theorem D.5 gives coefficients \(F_j(l,X)\), \(j\ge0\), for each of these functions, with the grade zero. The values of \(F_j\) are functions of \((x,y)\). They are even or odd, and they are zero for \(x=0\) and for \(y=0\). Let \(N_j\) be the span of all values of the \(j\)-th coefficients of all these functions. It has finite dimension, and its functions have an exponential weight.

The formal equation of the order \(j\), at suitable points \((l,X)\), says for each \(w\in N_j\)
\[
 (H_2-L)\,w=\sum_{h=1}^j\ \sum_{w'}p_{h,w'}\,w' , \tag{D.15}
\]
where \(w'\) runs over a basis of \(N_{j-h}\), and \(p_{h,w'}\) is a polynomial in \((x,y)\) of degree at most \(h-1\). In particular \((H_2-L)w=0\) for \(w\in N_0\). The space \(N_0\) is not zero, by the argument in Section D.5: otherwise all \(F_j\) are zero, and \(\Psi\) decays faster than its escape data allow.

\textbf{Rates.} Let \(d_J\) be the supremum of all \(\sigma\) such that \(e^{\sigma|x|}w\in L^2\) for all \(w\) in \(N_0,\dots,N_J\). It is positive, and it does not increase with \(J\).

\emph{\(L+\frac12d_0^2\) is a level.} Let \(w\ne0\) be an even or odd function in \(N_0\). With a factor that depends on the two spins it is antisymmetric, so it is a localized eigenstate of \(H_2\) with the energy \(L\). It has escape data (Section B.1). Its two electrons do not leave together (Theorem C.8), so one stays. The rate \(D'\) of the escape data is the supremum of all \(\sigma\) with \(e^{\sigma|x|}w\in L^2\), and by Lemma B.6 \(L+\frac12D'^2\) is a level. The number \(d_0\) is the least of these rates for a basis of \(N_0\).

\medskip\noindent \textbf{Lemma D.17 (a weight for the other electron).} Let \(w\) be even or odd under the exchange of \(x\) and \(y\), with \((H_2-L)w=g\). Let \(d,\beta_0>0\) and \(L+\frac12d^2<0\), and let \(e^{(d-\varepsilon)|x|}w\) and \(e^{(d-\varepsilon)|x|+\beta_0|y|}g\) be in \(L^2\) for every \(\varepsilon>0\). Then there is \(\beta>0\) with \(e^{(d-\varepsilon)|x|+\beta|y|}w\in L^2\) for every \(\varepsilon>0\).

\smallskip\noindent \emph{Proof.} Let \(\varepsilon\le\frac d2\). We take a small \(\delta>0\) and a large \(R\). For \(|x|\le\delta|y|\) exchange the electrons: \(e^{(d-\varepsilon)|y|}w\) is in \(L^2\) there, and this is enough for small \(\delta\) and \(\beta\). For \(|y|\le2R\) nothing is to be shown. For the rest let \(F=(d-\varepsilon)|x|+\beta\min(|y|,M)\), and let \(\chi\) be a cutoff with bounded derivatives that is one where \(|x|\ge\delta|y|\) and \(|y|\ge2R\), and zero where \(|x|\le\frac\delta2|y|\) or \(|y|\le R\). We test the equation with \(\chi^2e^{2F}\bar w\). On the support of \(\chi\) the attraction of the nuclei is at most \(C_\delta/R\), and the repulsion is positive. Therefore the quadratic form of \(\chi e^Fw\) is at least \(c\,\|\chi e^Fw\|^2\) with
\[
 c=-L-\tfrac12\big(d^2+\beta^2\big)-\frac{C_\delta}R>0
\]
for small \(\beta\) and large \(R\). The derivatives of \(\chi\) live in the two regions that are already treated. Let \(M\to\infty\). \hspace*{\fill}$\square$

\textbf{The second expansion.} We fix \(J\) and put \(d=d_J\) and \(b=L+\frac12d^2\). As \(d\le d_0\), we have \(b<0\). By (D.15) and Lemma D.17, with an induction on \(j\le J\), all even or odd functions in \(N_j\) have the weights \(e^{(d-\varepsilon)|x|+\beta|y|}\) with some \(\beta>0\): the polynomials in (D.15) cost only a small part of the weight. Thus bases of \(N_0,\dots,N_J\) form a system for Theorem D.5, where now one electron leaves at \(x\) in the directions of the cone \(\mathbb R^3\setminus\{0\}\), with the rate \(d\), one electron stays at \(y\), and \(b\) stands in place of \(L\). A function in \(N_j\) has the grade \(j\). In (D.15) the degree in \(x\) is at most \(h-1\), so it is less than the difference \(h\) of the grades. The exponent of the theorem is the number
\[
 \gamma_d=1-\frac{Z-1}d .
\]

Hence to each \(w\in N_j\) belongs a series
\[
 e^{-dr}r^{-\gamma_d}\sum_{s\ge0}r^{\,j-s}\,C_{j,s}[w](\log r,x) , \tag{D.16}
\]
where \(C_{j,s}[w](l,x)\) is a polynomial in \(l\) with coefficients that are smooth and homogeneous of degree zero in \(x\). Its values are functions of \(y\) that are zero for \(y=0\). By the part \emph{Relations} of the theorem \(C_{j,s}[w]\) is linear in \(w\).

\medskip\noindent \textbf{Lemma D.18.} The number \(b\) is a level. There is \(j_0\le J\) such that

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(C_{j,s}=0\) if \(j<j_0\) or \(s<j_0\),
\item
  \(C_{j_0,j_0}[w](l,x)\) does not depend on \(l\), has values in \(W_b\), and is not zero for some \(w\in N_{j_0}\).
\end{enumerate}

\smallskip\noindent \emph{Proof.} If all \(C_{j,s}\) are zero, then by the part \emph{Faster decay} of the theorem all functions in \(N_0,\dots,N_J\) have a weight \(e^{(d+c)|x|}\) with \(c>0\), against the choice of \(d=d_J\). Let \(j\) be the least index for which some \(C_{j,s}\) is not zero, and then let \(s\) be the least one. The sources in (D.15) have lower indices \(j\). So the formal equations of the orders \(s\) and \(s+1\) say
\[
 (h-b)\,C_{j,s}=0,\qquad P\,d\,(\partial_l+j-s)\,C_{j,s}=0 .
\]

Hence \(C_{j,s}\) has values in \(W_b\). A polynomial in \(l\) with the second property is zero if \(j\ne s\), and it does not depend on \(l\) if \(j=s\). Hence \(s=j\). We put \(j_0=j\). This is part 2, and part 1 for \(j\le j_0\). For \(j>j_0\) we induct on \(j\) and then on \(s<j_0\). A term of (D.15) with a function \(w'\in N_{j-h}\) and a power \(r^k\), \(k\le h-1\), brings \(C_{j-h,s'}[w']\) with \(s'=s+k-h\le s-1\) into the equation of the order \(s\). Therefore the coefficients that enter in the orders \(s\) and \(s+1\) are zero, and the two equations hold again. As \(j>j_0>s\), \(C_{j,s}=0\). \hspace*{\fill}$\square$

The numbers \(L+\frac12d_J^2\) are levels, and they are at most \(L+\frac12d_0^2<0\). There are only finitely many (Lemma D.1) such levels above \(L\), and \(d_J\) does not increase. Thus \(d_J\) is one number \(d>0\) for all large \(J\). From now on \(d\) and \(b=L+\frac12d^2\) are these numbers. By the part \emph{Averages} of the theorem a function determines its series. Hence the series (D.16) are the same for all large \(J\), and they exist for all \(j\).

\subsubsection{D.6.2\enspace The double series}

By Lemma D.18 one of the functions \(\Psi_{\sigma ss'}\pm\Psi_{\sigma s's}\) has a coefficient \(F_{j_0}\) with \(C_{j_0,j_0}[F_{j_0}(l,X)]\ne0\) for some \((l,X)\). We take the coefficients \(F_j\) of this function and insert the series (D.16) for \(w=F_j(\log\varrho,X)\) in the first expansion. The terms of the same total degree in \((X,x)\) are \(e^{-D\varrho-dr}\,\Phi_i\) with
\[
 \Phi_i=\varrho^{-\gamma-j_0}\,r^{-\gamma_d-i}B_i,\qquad
 B_i=\sum_{n\ge0}t^n\,C_{j_0+n,\,j_0+i}[F_{j_0+n}(\log\varrho,X)](\log r,x),\qquad t=\frac r\varrho . \tag{D.17}
\]

Here \(\gamma=\gamma(X)\) is the exponent of the first expansion. By Lemma D.18 there are no terms with \(n<0\) or \(i<0\). For now \(B_i\) is a formal series in \(t\) whose coefficients are polynomials in \(\log\varrho\) and \(\log r\).

\textbf{The equation.} Let \(\mathcal M_p(X,x,y)\) be the part of degree \(-p-1\) in \((X,x)\) of the Coulomb energy of the \(m+1\) distant electrons \(X_1,\dots,X_m,x\) in the presence of the electron at \(y\). Put
\[
 \begin{gathered}
\mathcal A_1=D\Big(\partial_\varrho+\frac{3m-1}{2\varrho}\Big)+d\Big(\partial_r+\frac1r\Big)+\mathcal M_0,\\
\mathcal A_2=-\tfrac12(\Delta_X+\Delta_x)+\mathcal M_1,\qquad \mathcal A_p=\mathcal M_{p-1}\quad(p\ge3).
\end{gathered}
\]

Then
\[
 (h-b)\,\Phi_i+\sum_{p=1}^i\mathcal A_p\Phi_{i-p}=0\qquad(i\ge0), \tag{D.18}
\]
where \(|X_\nu-x|^{-1}\) stands for its Taylor series in \(x\). To see this, we take the formal equation of the first expansion for fixed \((l,X)\) and write its terms with \(H_2-L\) by (D.15). It is a linear relation between functions in the spaces \(N_j\), with polynomials in \((x,y)\) as factors. By the part \emph{Relations} it holds for the series (D.16). These series also solve (D.15) order by order. As \(H_2-L=(h-b)-\frac12\Delta_x+\frac12d^2-V(x)+|x-y|^{-1}\), this is (D.18).

All \(\Phi_i\) are zero for \(y=0\). The values of \(\Phi_i\) lie in one finite-dimensional space of functions of \(y\) with an exponential weight. Indeed \(P\Phi_i\) has values in \(W_b\), and by (D.18)
\[
 Q\Phi_i=-S\,Q\sum_{p=1}^i\mathcal A_p\Phi_{i-p} \tag{D.19}
\]
with the reduced inverse (Lemma D.2) \(S\) of \(h-b\). The operators \(\mathcal A_p\) act on \(y\) only as multiplications with finitely many polynomials.

\subsubsection{D.6.3\enspace The equation in the ratio}

From now on \(X\in\mathcal C\), and \(x\ne0\) is not parallel to any \(X_\nu\). Let \(\omega_\nu=X_\nu/\varrho\) and \(\theta=x/r\). By \emph{the directions} we mean \((X/\varrho,\theta)\). Put
\[
 t_*=\frac dD,\qquad u=1-\frac t{t_*},\qquad \tau=\log\varrho+\log u=\log\Big(\varrho-\frac r{t_*}\Big),\qquad 0<t<t_*.
\]

Then \((D\partial_\varrho+d\,\partial_r)\,\tau=0\) and \((D\partial_\varrho+d\,\partial_r)\,t=d\,ut/r\).

The operator \(\mathcal A_1\) does not act on \(y\). So the part of (D.18) in \(W_b\), for \(i+1\) in place of \(i\), is
\[
 \mathcal A_1P\Phi_i=-\sum_{p=2}^{i+1}P\mathcal A_p\Phi_{i+1-p} .
\]

We write \(PB_i=f\) as a function of \(t\), \(\tau\) and the directions. The exponents \(\gamma\) and \(\gamma_d\) cancel the parts of \(\mathcal M_0\) that depend only on \(X\) or only on \(x\). What is left is
\[
 d\,ut\,\partial_tf+\big(t^2U(t)-Dj_0t-d\,i\big)f=G_i,\qquad
 U(t)=\frac1t\sum_\nu\Big(\frac1{|\omega_\nu-t\theta|}-\frac1{|\omega_\nu|}\Big), \tag{D.20}
\]
where \(G_i\) is made from \(\Phi_0,\dots,\Phi_{i-1}\). The function \(U\) is analytic for all \(t\ge0\), also at \(t=0\). For \(G_i=0\) a solution is
\[
 H_i=t^i\,u^{-i-j_0}\,q(t),\qquad q(t)=\exp\Big(-\int_0^t\frac{s\,U(s)}{d\,(1-s/t_*)}\,ds\Big) .
\]

Near \(t_*\) the function \(q\) is \(u^{\kappa_*}\) times an analytic function without a zero, where
\[
 \kappa_*=\frac{t_*U(t_*)}D=\sum_\nu\frac1{|D\omega_\nu-d\,\theta|}-\sum_\nu\frac1{D|\omega_\nu|} .
\]

With \(f=H_ig\) the equation (D.20) becomes
\[
 \partial_tg=\frac{G_i}{d\,ut\,H_i}\qquad\text{for fixed }\tau . \tag{D.21}
\]

\textbf{Admissible functions.} In what follows \emph{analytic} functions of \(t\) also depend smoothly on the directions, and near given directions they are holomorphic in one complex neighborhood of the point \(t\) in question. A function of \(t\in(0,t_*)\), \(\tau\) and the directions is \emph{admissible} if it is a polynomial in \(\tau\) whose coefficients are analytic in \(t\), have values in a finite-dimensional space of functions of \(y\) with an exponential weight, and are

\begin{itemize}
\tightlist
\item
  near \(t=0\) a finite sum of terms \((\log t)^k\,a(t)\) with \(a\) analytic at \(t=0\),
\item
  near \(t=t_*\) a finite sum of terms \(u^{\kappa_*-N}(\log u)^k\,a(t)\) with \(a\) analytic at \(t_*\) and \(k,N\in\mathbb N\).
\end{itemize}

Derivatives in \(t\), \(\tau\) and the directions, multiplied by \(t\) in the first case, are admissible again: a derivative of \(u^{\kappa_*}\) in the directions gives a factor \(\log u\). The same is true for products with \(\log u\), with \(1/u\) and with functions that are analytic on \([0,t_*]\). If \(B_0,\dots,B_{i-1}\) are admissible, so is \(G_i\): a derivative in \(x\) costs a factor \(1/r\), a derivative in \(X\) costs \(1/\varrho=t/r\), the derivatives of \(\varrho^{-\gamma}\) in the directions give \(\log\varrho=\tau-\log u\), and \(\mathcal M_p\) is \(r^{-p-1}\) times a function that is analytic on \([0,t_*]\) and a polynomial in \(y\).

\medskip\noindent \textbf{Lemma D.19.} Let \(G_i\) be admissible.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A solution \(f\) of (D.20) near one point of \((0,t_*)\) that is a polynomial in \(\tau\) with analytic coefficients extends to an admissible solution on \((0,t_*)\).
\item
  Let the series \(\sum_{n\ge0}t^nf_n\), with polynomials \(f_n\) in \(\tau\) and \(\log t\), solve (D.20) formally at \(t=0\). Then it is the expansion of an admissible solution.
\end{enumerate}

\smallskip\noindent \emph{Proof.} We use (D.21). Near \(t=0\) its right side is a convergent sum of terms \(t^{n-i-1}(\log t)^k\tau^{k'}\) with \(n\ge0\) and bounded \(k,k'\). Its primitives are convergent sums of terms \(t^{n-i}(\log t)^k\tau^{k'}\) with \(n\ge0\), and \(H_i\) brings back the factor \(t^i\). Near \(t_*\) the factors \(u^{\kappa_*}\) in \(G_i\) and \(H_i\) cancel. The primitives of \(u^{n}(\log u)^k\), \(n\in\mathbb Z\), are of the same kind. This proves part 1. For part 2 we take the formal series \(g=f/H_i=\sum_nt^{n-i}g_n\) and subtract a primitive of the right side of (D.21). The difference satisfies \((n-i+\partial_{\log t})\,g_n=0\) for all \(n\). Hence only \(g_i\) is left, and it is a polynomial in \(\tau\) alone. We add it to the primitive. \hspace*{\fill}$\square$

\textbf{The double series converges.} \emph{Each \(B_i\) in (D.17) is the expansion at \(t=0\) of an admissible function. These functions satisfy (D.18) for \(0<t<t_*\), and they are zero for \(y=0\).} We insert \(\log\varrho=\tau-\log u\) and \(\log r=\log\varrho+\log t\) in (D.17), and expand \(\log u\) in powers of \(t\). We now induct on \(i\). \(QB_i\) is given by (D.19), and \(S\) is a linear map between finite-dimensional spaces. \(PB_i\) solves (D.20) formally, so part 2 of Lemma D.19 applies. Both sides of (D.18) are analytic in \(t\) with the same expansion at \(t=0\). The same argument gives the zero at \(y=0\).

\textbf{The first term.} For \(i=0\) we have \(QB_0=0\) and \(G_0=0\). Therefore \(g\) in (D.21) depends only on \(\tau\), and
\[
 \Phi_0=\varrho^{-\gamma-j_0}\,r^{-\gamma_d}\,u^{-j_0}\,q(t)\,c(\tau),\qquad c(\tau)=C_{j_0,j_0}[F_{j_0}(\tau,X)](x) . \tag{D.22}
\]

The polynomial \(c\) is found from (D.17) for \(t\to0\). Its values are in \(W_b\), and it is not zero for some \((X,x)\).

\subsubsection{D.6.4\enspace A shift of the logarithm}

Let \(\lambda\) be a real number. Near \(t=t_*\) let \(f^\lambda\) be the function that comes from an admissible function \(f\) if one replaces
\[
 \log u\ \text{ by }\ \log u+\lambda,\qquad u^{\kappa_*}\ \text{ by }\ e^{\lambda\kappa_*}u^{\kappa_*},\qquad \tau\ \text{ by }\ \tau+\lambda ,
\]
and nothing else. Thus \(\log\varrho=\tau-\log u\) and \(r\) do not change. This is well defined, because a polynomial in \(\log u\) whose coefficients are analytic at \(t_*\) up to a power of \(u\) is zero only if all coefficients are zero. The replacement respects sums, products with functions that are analytic at \(t_*\) or have a pole there, operators in \(y\), and all derivatives. For derivatives in the directions this is
\[
 (\partial\kappa_*)(\log u+\lambda)\,e^{\lambda\kappa_*}u^{\kappa_*}=\partial\big(e^{\lambda\kappa_*}u^{\kappa_*}\big) .
\]

Hence the functions \(\Phi_i^\lambda\) satisfy (D.18) near \(t_*\), and they are zero for \(y=0\).

\textbf{Back to small \(t\).} \emph{\(B_i^\lambda=e^{\lambda\kappa_*}\sum_k\lambda^kB_{i,k}\) is a finite sum with functions \(B_{i,k}\) that extend to admissible functions. With these extensions \(\Phi_i^\lambda\) satisfies (D.18) for \(0<t<t_*\) and is zero for \(y=0\).} Near \(t_*\) the form of \(B_i^\lambda\) is clear. We use induction on \(i\). \(QB_i^\lambda\) is given by (D.19). \(PB_i^\lambda\) solves (D.20), where \(G_i^\lambda\) is again \(e^{\lambda\kappa_*}\) times a polynomial in \(\lambda\) with admissible coefficients: a derivative of \(e^{\lambda\kappa_*}\) in the directions gives a factor \(\lambda\). The left side of (D.20) does not contain \(\lambda\) or derivatives in the directions, so part 1 of Lemma D.19 applies to each power of \(\lambda\). The zero at \(y=0\) extends because the functions are analytic in \(t\). By (D.22)
\[
 \Phi_0^\lambda=e^{\lambda\kappa_*}\,\varrho^{-\gamma-j_0}\,r^{-\gamma_d}\,u^{-j_0}\,q(t)\,c(\tau+\lambda) . \tag{D.23}
\]

\subsubsection{D.6.5\enspace The single solution}

\textbf{The part without the outer electrons.} Near \(t=0\) we insert \(\tau=\log\varrho+\log u\) and \(\log t=\log r-\log\varrho\):
\[
 \Phi_i^\lambda=e^{\lambda\kappa_*}\,\varrho^{-\gamma-j_0}\,r^{-\gamma_d-i}\sum_{n\ge0}\Big(\frac r\varrho\Big)^n\,b_{i,n}(\log\varrho,\log r,\lambda)
\]
with polynomials \(b_{i,n}\) whose coefficients are smooth functions of the directions. We take the terms with \(n=0\). They have the least power of \(1/\varrho\). In (D.18) every derivative in \(X\) and every part of \(\mathcal M_p\) that contains \(X\) gives at least one more factor \(1/\varrho\). So for fixed \(X\) and with \(l_1=\log\varrho\) the functions
\[
 \varphi_i(x)=e^{\lambda\kappa_*}\,r^{-\gamma_d-i}\,b_{i,0}(l_1,\log r,\lambda)
\]
satisfy \((h-b)\varphi_i+\sum_pA_p\varphi_{i-p}=0\), where \(A_p\) are the operators of a formal solution (Section D.5) of the one distant electron at \(x\) with the rate \(d\). This is an identity between polynomials in \(l_1\). Hence it holds for every real number \(l_1\), whatever \(\varrho\) is. By (D.23) \(b_{0,0}=c(l_1+\lambda)\).

\textbf{The choice of the constant.} There is a number \(l_0\) such that \(c(l_0)\ne0\) on a nonempty open set \(\mathcal W\) of pairs \((X,x)\), which is invariant under multiplication of \(X\) and of \(x\) by positive numbers. We put \(l_1=l_0-\lambda\), that is
\[
 B_i^{\rm single}(l,\lambda,x)=b_{i,0}(l_0-\lambda,\,l,\,\lambda) .
\]

For fixed \(X\) this is a formal solution of the distant electron at \(x\) with the rate \(d\), the level \(b\) and the phase \(\kappa_*\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  It is a polynomial in \(l\) and \(\lambda\) with coefficients of the kind that is asked for.
\item
  \(B_0^{\rm single}=c(l_0)\) depends neither on \(l\) nor on \(\lambda\), and it is a nonzero element of \(W_b\).
\item
  All \(B_i^{\rm single}\) are zero at \(y=0\).
\item
  The equation holds for all \(r>0\). The operators \(A_p\) have the exact degree \(-p\), so it also holds after a change of the unit of length, and this is the formal equation for all \(l\).
\end{enumerate}

\textbf{The phase.} For fixed \(X\) the phase \(\kappa_X\) in the definition of a single solution differs from \(\kappa_*\) by the number \(\sum_\nu1/(D|\omega_\nu|)\). We multiply the solution by \(e^\lambda\) to the power of this number. Then the phase is \(\kappa_X\). It is finite, because \(x\) is not parallel to any \(X_\nu\). For a change of \(\theta\) in a direction perpendicular to \(\theta\) its derivative is given by the vector
\[
 \sum_\nu\frac{D\,d\ \omega_\nu^\perp}{|D\omega_\nu-d\,\theta|^3} ,
\]
where \(\omega_\nu^\perp\) is the part of \(\omega_\nu\) perpendicular to \(\theta\). We turn \(X_1\) alone about the axis \(\theta\). This changes the first term, because \(\omega_1^\perp\ne0\), and no other term. Therefore the vector is not zero on an open set in \(\mathcal W\), and with \(\mathcal W\) made smaller \(\nabla_x\kappa_X\ne0\) everywhere. This is a single solution at the level \(b\). \hspace*{\fill}$\square$

The phase \(\kappa_X\) comes from the repulsion between the electron at \(x\) and the outer electrons, each with its own velocity. The case \(d=D\) is not special.

\section{Appendix E: The zero passes to every level and to the continuum}\label{app-E}

This appendix proves (13) of Section 3.4 and (14) of Section 3.5. From here on there is one electron.

\textbf{Main statement.} Let there be a formal solution at the level \(b\), as Appendix D gives it. There is a nonempty open set of directions \(n\), each with orthonormal vectors \(e,f\) orthogonal to \(n\) and an eigenfunction \(A\ne0\) at the level \(b\), for which the following holds with both null vectors \(\zeta=e\pm if\). For every symmetry \(S\) of the levels with \(SA\ne0\) some eigenfunction \(u\) at the level \(b\) has \(Su\ne0\), and \(Su\) stays zero at the origin under all sequences of derivatives along \(\zeta\) and projections to levels (Theorem E.4). The function \(u\) may depend on \(\zeta\) and \(S\), but not on the sequence. Moreover, a linear relation between functions of compact support and functions with an exponential weight that holds in the projection to every level holds without the projections (Theorem E.11).

\textbf{Outline of the proof.} The coefficients of a formal solution depend algebraically on the positions of the distant electrons, up to integrations. In Section E.1 we evaluate them at complex positions near a root of \(x_1\cdot x_1\). There they form a series in a new variable \(s\) that satisfies a simple equation with the operator \(h-b\). Section E.2 takes a transform of this series in \(s\). Its poles give a solution of the same equation at any other level, and its first coefficient is a jump of the old one. In Section E.3 we repeat the jumps. Each level has finite dimension, so for given \(\zeta\) and \(S\) one eigenfunction serves for all sequences of jumps. Sections E.4 and E.5 treat the continuum. We continue the resolvent of \(h\) around the energy zero by turning the radial variable into the complex plane. The Coulomb attraction far from the nuclei keeps it bounded there. If the relation holds at every level, the contribution of the continuum, which is the jump of the resolvent at positive energies, is exponentially small near zero energy in too many directions for an analytic function that is not zero.

\subsection{E.1\enspace The equation at a complex root of the distance}

Let \(x\) be the position of an electron that leaves. On a complex line the square \(x\cdot x\) has a root. Near this root a formal solution (Section D.5) becomes a series in a variable \(s\) that solves an equation with the operator \(h-b\) of the last electron. We construct these series. The proof is algebra with formal series: no function is continued from infinity to the complex root, and no series has to converge. As before \(h=-\frac12\Delta-V\), and \(W_b\) is the space of its eigenfunctions at the level \(b\).

\textbf{Series.} Let \(d\in\mathbb N\). A \emph{series} is a formal sum
\[
 F=\sum_{r,\delta,k,a}t^r\eta^\delta s^{k/2}(\log s)^a\,F_{r,\delta,k,a}(y),\qquad r,k\in\mathbb Z,\ \ \delta\in\mathbb N^d,\ \ a\in\mathbb N .
\]

\textbf{Operators.} The operators of the equation are
\[
 L_i=\sum_xP_x(y)\,t^{r_x}\eta^{\kappa_x}s^{m_x/2}\,\partial_s^{\,n_x}\,\partial_\eta^{\nu_x},\qquad i=1,2,\dots,
\]
with polynomials \(P_x\). For each \(i\) the powers \(r_x\) are bounded below, and each pair \((r_x,\kappa_x)\) occurs in finitely many terms. \(L_i\) has at most \(i\) derivatives in \(\eta\), so \(|\nu_x|\le i\), and \(L_1\) has no derivative at all, neither in \(s\) nor in \(\eta\).

\textbf{Solutions.} We fix a level \(b_0\), to which the operators belong. The series \(F_0,\dots,F_J\) are a \emph{solution of length} \(J\) at a level \(b<0\) if

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\tightlist
\item
  the powers of \(t\) are bounded below, and for each \(j\) and \(r\) there is one upper bound for \(k\) and \(a\), for all \(\delta\),
\item
  all coefficients are continuous and in \(H^2\) with one weight \(e^{w|y|}\), \(w>0\),
\item
  \(F_0\) does not depend on \(s\), and its coefficients are in \(W_b\),
\item
  the equation (E.1) holds for the coefficients of \(t^r\eta^\delta s^{k/2}(\log s)^a\) with \(j+|\delta|\le J\), and all \(r,k,a\),
\item
  \(F_{j;r,0,k,a}(0)=0\). This is asked for \(\delta=0\) only.
\end{enumerate}

The equation is
\[
 (\partial_s+h-b)\,F_j=-\sum_{i=1}^jL_iF_{j-i}\qquad\text{with }\partial_s-(b-b_0)\text{ in place of }\partial_s\text{ in }L_i . \tag{E.1}
\]

\medskip\noindent \textbf{Theorem E.1.} Let there be a group solution or a single solution at the level \(b\). There is a nonempty open set \(\mathcal O\subset\mathbb R^3\) such that for every \(n\in\mathcal O\) there are orthonormal vectors \(e,f\) orthogonal to \(n\) and a function \(A\in W_b\) with \(A\ne0\) and \(A(0)=0\) as follows. For both \(\zeta=e+if\) and \(\zeta=e-if\) and for every \(J\) there are operators \(L_i\) and a solution \(F_0,\dots,F_J\) of length \(J\) at the level \(b=b_0\) such that

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  at \(\eta=0\), with a number \(c\ne0\) and expanded in descending powers of \(s\),
  \(\displaystyle L_1=c\Big((s-t\,\zeta\cdot y)^{-1/2}-\sum_aZ_a(s-t\,\zeta\cdot R_a)^{-1/2}\Big)\),
\item
  at \(\eta=0\) the series \(F_0\) is a Laurent polynomial in \(t\), and its value at some \(t_0\ne0\) is a nonzero multiple of \(A\).
\end{enumerate}

\textbf{The idea.} A formal solution has the phase \(e^{\lambda\kappa}\) with a free number \(\lambda\). We look at it at the points \(\lambda x\), where \(x\) runs over the straight lines \(x=z\,v+a(v)\), with \(v\) a unit vector and \(a=\nabla\kappa/D\). There it is \(e^{\lambda(-Dz+\kappa(v))}\sum_{n\ge0}\lambda^{-n}\Phi_n\), and each \(\Phi_n\) is a formal series in \(1/z\) and \(\log z\). Its part in \(W_b\) solves an equation of first order in \(z\) with algebraic coefficients. The rest follows from the reduced inverse (Lemma D.2). Thus \(\Phi_n\) is made from algebraic functions of \(z\) by integrations, and one can make the same integrations with formal series at the root in place of formal series at infinity. The only question is whether the conditions ``the value at the origin is zero'' stay true with a fitting choice of the constants. They do:

\medskip\noindent \textbf{Lemma E.2.} Let \(K\) be a field with a derivation, \(M\) and \(M'\) two vector spaces over \(K\), each with an additive map \(\nabla\) with \(\nabla(km)=k'm+k\nabla m\). Let \(\nabla:M'\to M'\) be onto. Let \(\mu\in M\), \(\mu\ne0\), \(\mu'\in M'\) with \(\nabla\mu=0\), \(\nabla\mu'=0\). Then there are a subspace \(U\ni\mu\) of \(M\) with \(m\in U\iff\nabla m\in U\), and a \(K\)-linear \(\varphi:U\to M'\) with \(\varphi\nabla=\nabla\varphi\), \(\varphi(\mu)=\mu'\).

\smallskip\noindent \emph{Proof.} We take a maximal pair \((U,\varphi)\) with \(\nabla U\subset U\) (Zorn, starting with \(K\mu\)). If \(\nabla m\in U\) and \(m\notin U\), we choose \(m'\) with \(\nabla m'=\varphi(\nabla m)\) and put \(\varphi(w+km)=\varphi(w)+km'\) on \(U\oplus Km\). This is a larger pair. \hspace*{\fill}$\square$

Every linear relation with coefficients in \(K\) between elements of \(U\) holds for their images. In particular a sum that is zero at infinity is zero at the root.

\subsubsection{E.1.1\enspace The solution near a root}

There are \(k\) distant electrons with the rate \(D\), and \(X=(x_1,\dots,x_k)\) has \(N=3k\) coordinates. For a single solution \(k=1\), and \(D\) stands for the rate \(d\) of the distant electron. \(X_0\) is a point of the cone with \(|X_0|=D\), and all series in \(\eta=(\eta_1,\dots,\eta_N)\) are formal. Electron \(1\) is the one whose root is used.

\textbf{Taylor series.} A function that is smooth near \(X_0\) has a Taylor series in \(\eta=X-X_0\). Sums, products and derivatives are respected. \(\log|X|\) and \(\lambda\) stay symbols in the coefficients.

\textbf{Coordinates.} \(V=X_0+\eta\), \(r=|V|\), \(v=V/r\), and \(a=\nabla\kappa/D\) at \(v\). The square \(x_1\cdot x_1\) on the line is a polynomial of degree two in \(z\). It has a root \(z_0(\eta)\), by Hensel's lemma for a simple root at \(\eta=0\). The point on the line is \(x=(z_0+Dw)\,v+a\), so the root is at \(w=0\) for all \(\eta\). The direction has one coordinate too many: \(v\), \(a\) and \(z_0\) are annihilated by \(\sum_lV_l\partial_l\). Since \(v\cdot v=1\), \(v\cdot a=0\) and \(\partial_l\kappa=D\,a\cdot\partial_lv\), the phase \(\mathcal L=-D(z_0+Dw)+\kappa\) has \(\nabla_x\mathcal L=-Dv\), and \(Dv\cdot\nabla_x=\partial_w\).

\textbf{The equation in these coordinates.} After division by \(e^{\lambda\mathcal L}\) it is
\[
 (h-b)\Phi+\lambda^{-1}\partial_w\Phi+\tfrac12\lambda^{-1}D(\nabla\cdot v)\Phi-\tfrac12\lambda^{-2}\Delta\Phi+\sum_{g\ge1}\lambda^{-g}C_g\Phi=0, \tag{E.2}
\]
with \(C_g\) the part of degree \(-g\) of the Coulomb energy of the distant electrons. The derivatives in space are \(\partial_a=\sum_lM^{-1}_{al}(r\,\partial_l+s_l\,\partial_w)\) with the matrix \(M_{la}=z\,\delta_{la}+r\,\partial_la_a\) and with \(s_l\) from the derivatives of \(z_0\).

\textbf{No positive powers of \(\lambda\) occur.} The change of the phase brings in powers of \(\lambda\), each with a power of \(1/w\). We take the least power of \(1/w\) with a positive power of \(\lambda\), and there the highest one. This coefficient is an eigenfunction, and the next equation shows that it is zero.

\textbf{The field.} All coefficients of the equation are series in \(\eta\) over the field \(K\) that is generated by \(w\) and the inverse roots of \(x_i\cdot x_i\) and \((x_i-x_j)\cdot(x_i-x_j)\) at \(\eta=0\), inside the Laurent series in \(1/w\). These squares are polynomials in \(w\) that are not \(0\) and not divisible by \(w^2\). Hence they have inverse roots among the Laurent series in \(\sigma=\sqrt w\) too, and there is a homomorphism of \(K\) to this second field that respects \(d/dw\).

\textbf{Transfer.} By induction on \(n\) and on the order in \(\eta\) all coefficients of \(\Phi_n\) are finite sums \(\sum m\,u(y)\) with \(m\in U\). So \(\varphi\) gives a solution near the root, with coefficients in \(\mathbb C[\log w]((\sigma))\), and its value at the origin is zero.

\textbf{Order of the pole.} \(\Phi_n\) begins at \(w^{-n}\) or later. For this the matrix \(M\) has to be invertible at \(w=0\), \(\eta=0\). There it is \(z_0\) plus a real symmetric matrix, the second derivatives of \(\kappa\), and \(z_0\) is not real. In \(\Delta\) the factor of \(\partial_w^2\) is \(|\nabla w|^2=O(w)\), because \(x_1\cdot x_1\) has a simple zero and \(\nabla(x_1\cdot x_1)=2x_1\) is a null vector there. \(C_g\) begins at \(w^{-(2g-1)/2}\).

\textbf{The series.} We put \(w=s/\lambda\) and collect \(\lambda^{-j/2}\): a term \(\lambda^{-n}\sigma^k\) goes to \(F_j\) with \(j=2n+k\ge0\). A term \(\lambda^{-g}w^{p/2}\partial_w^q\partial_\eta^\nu\) of the equation belongs to \(L_i\) with \(i=2g+p-2q\). For \(i=1\) only the leading poles of \(C_g\) remain. They come from electron \(1\) and give the operator \(L_1\) of the theorem with the null vector \(x_1\) at \(w=0\).

\subsubsection{E.1.2\enspace All rotations at once}

\textbf{Rotations.} A rotation of the whole picture leaves \(V\), \(\kappa\) and all distances between the distant electrons unchanged. It changes only the coordinates of these electrons in the \(C_g\). At \(w=0\), \(\eta=0\) the vector \(x_1\) is \(\rho(e\pm if)\) with orthonormal \(e,f\). The rotation by \(u\) in their plane is \(t^{-1}B_{-1}+B_0+tB_1\) with \(t=\tau e^{\mp iu}\) and a number \(\tau\), and \(B_{-1}\), \(B_0\) annihilate \(e\pm if\). Hence the \(L_i\) are Laurent polynomials in \(t\) that do not depend on the rotation, and in \(L_1\) each power of the null vector has the same power of \(t\).

\textbf{All values of \(t\) at once.} For given constants of integration the system for \(F_0,\dots,F_J\) has just one solution. The conditions at the origin are linear equations for finitely many constants, with coefficients that are polynomial in \(t\) after a factor \(t^M\). Gauss elimination gives: outside a finite set of \(t_0\) every solution at \(t_0\) is the value at \(t_0\) of a solution that is a series in \(t\), and \(F_0\) is a Laurent polynomial. The finite sets for all \(J\), for both roots and for all choices of the signs of the inverse roots are countable together. Therefore one angle \(u\), as small as we want, serves all.

\textbf{The open set of directions.} For every unit vector \(n\) near \(n_0=e\times f\) there is a rotation near the identity that takes \(n_0\) to \(n\). The formal solutions exist on an open set, so the rotated point is in it, and the steps above give the null vectors \(e'\pm if'\) in the plane orthogonal to \(n\).

\subsubsection{E.1.3\enspace A good point}

Let \(g_i\) be the part of \(\nabla\kappa\) that belongs to electron \(i\). The proof needs a point \(X_0\) where \(x_1\) and \(g_1\) are independent, and where no other \(z\,x_i+g_i\) and no \(z(x_i-x_j)+(g_i-g_j)\) is a null vector for the number \(z\) for which \(z\,x_1+g_1\) is one.

\textbf{One distant electron.} \(\kappa\) depends only on the direction, so \(x_1\cdot g_1=0\), and \(g_1\ne0\) is part of the definition of a single solution.

\textbf{Two or more distant electrons.} Up to one common factor and one common multiple of \(x_i\), \(g_i\) is the force \(T_i\) on electron \(i\) from a charge \(Z-1\) at the origin and from the other distant electrons. Neither changes the condition. The number \(z\) is not real, and a root \(z\) of \((zv+T)^2\) that is not real has \(|z|^2=|T|^2/|v|^2\). Thus it is enough that \(T_1\) and \(x_1\) are independent, and
\[
|T_i|^2|x_1|^2\ne|T_1|^2|x_i|^2,\qquad |T_i-T_j|^2|x_1|^2\ne|T_1|^2|x_i-x_j|^2 .
\]

Let an open set of configurations be given. We give the number \(1\) to the electron closest to the origin, and move it a little so that it is closer than all others and not parallel to \(F=\sum_{j\ne1}x_j/|x_j|^3\). If \(F=0\), we first scale the position of one of the others. Now we replace \(x_1\) by \(\theta x_1\) with \(0<\theta\le1\). The electrons stay apart, because \(|\theta x_1|<|x_j|\), and the differences of both sides above are analytic functions of \(\theta\). We choose \(\omega\) with \(\omega\cdot x_1=0\) and \(\omega\cdot F\ne0\). As \(\theta\to0\), \(\omega\cdot T_1\to\omega\cdot F\), whatever the charge at the origin is. Hence \(|T_1|\) stays away from zero while \(|\theta x_1|\to0\), and all conditions hold for small \(\theta\). Hence each of them fails only at isolated \(\theta\) in \((0,1]\), and they hold for some \(\theta\) as close to \(1\) as we want. \hspace*{\fill}$\square$

\subsection{E.2\enspace One jump between levels}

A solution of the equation at a root, (E.1), for one level \(b\) of one electron gives a solution of the same equation for every other level \(b'\). It is read from a transform in the variable \(s\). The transform has a second variable \(z\), its order. Therefore nothing has to be continued in the first variable, and only energies on one parallel of the real axis and the two levels enter. The notation is that of Section E.1.

Let \(b,b'<0\) be two different energies, \(\beta=b'-b\), and let \(L_1,L_2,\dots\) be the operators and \(b_0\) the level in the definition of a solution (Section E.1).

\medskip\noindent \textbf{Theorem E.3.} Let \(F_0,\dots,F_{J+1}\) be a solution of length \(J+1\) at the level \(b\). There is a solution \(G_0,\dots,G_J\) of length \(J\) at the level \(b'\), for the same operators and the same \(b_0\). For \(|\delta|\le J\) its first series is
\[
 G_{0;r,\delta,0,0}=-P_{b'}\,\big(\widehat{L_1}F_0\big)_{r,\delta},
\]
where \(P_{b'}\) is the projection to \(W_{b'}\), and \(\widehat{L_1}\) has \(\beta^{\nu-1}/\Gamma(\nu)\) in place of \(s^{-\nu}\).

For \(\beta<0\) the power \(\beta^{\nu-1}\) is the principal one, with \(\arg\beta=\pi\). This is the limit from the upper half-plane, where the path below lies. In the proof we write \(\gamma=b-b_0\). So the equation at the level \(b\) is
\[
 (\partial_s+h-b)\,F_j=-\sum_{i=1}^jL_iF_{j-i}\qquad\text{with }\partial_s-\gamma\text{ in place of }\partial_s\text{ in }L_i, \tag{E.3}
\]
and the one at the level \(b'\) has \(\partial_s-\gamma-\beta\) in the operators.

\subsubsection{Finitely many equations for each coefficient}

We fix \(q=(j,r,\delta)\) with \(j+|\delta|\le J+1\) and write \(F_q=\sum_{k,a}s^{k/2}(\log s)^aF_{j;r,\delta,k,a}\). The right side of (E.3) at \(q\) is
\[
 -S_q,\qquad S_q=\sum_{i=1}^j\sum_x c_{x}\,P_x(y)\,s^{m_x/2}(\partial_s-\gamma)^{n_x}F_{q'},\qquad
 q'=(j-i,\ r-r_x,\ \delta-\kappa_x+\nu_x),
\]
where \(x\) runs over the terms of \(L_i\) with \(\kappa_x\le\delta\), and \(c_x\) is the integer from \(\partial_\eta^{\nu_x}\). Three facts make this a finite system of ordinary equations in \(s\).

\begin{itemize}
\tightlist
\item
  \emph{The sum is finite.} The series \(F_{q'}\) is zero if \(r-r_x\) is below the lower bound of (a). Hence \(r_x\) is bounded above and below, \(\kappa_x\le\delta\) takes finitely many values, and each pair \((r_x,\kappa_x)\) belongs to finitely many terms.
\item
  \emph{The system does not leave the range where (E.3) holds.} From \(|\nu_x|\le i\) one has \((j-i)+|\delta-\kappa_x+\nu_x|\le j+|\delta|\le J+1\). The derivatives in \(\eta\) are paid for by the steps in \(j\).
\item
  \emph{It is triangular.} \(q'\) has the first index \(j-i<j\). Therefore the equations are solved for \(j=0,1,\dots\), and each needs finitely many earlier ones.
\end{itemize}

Thus from here on only the variable \(s\) matters. \(F\) and \(S\) stand for \(F_q\) and \(S_q\), with \(k\) and \(a\) bounded above, and
\[
 (\partial_s+h-b)F=-S . \tag{E.4}
\]

\subsubsection{The transform of all orders}

Let \(g_a(w,x)=(-d/dw)^a\,x^{w-1}/\Gamma(w)\) for \(x\ne0\), \(\operatorname{Im}x\ge0\), with the principal power. It is entire in \(w\), and \(x\,g_a(w)=w\,g_a(w+1)-a\,g_{a-1}(w+1)\). The transform of \(s^{-w}(\log s)^a\) at the point \(x\) is \(g_a(w,x)\). Let \(H(z,x)\) be the transform of \(s^{-z}F\), that is
\[
 H(z,x)=\sum_{k,a}g_a\big(z-\tfrac k2,x\big)F_{k,a}. \tag{E.5}
\]

This sum is used at one point \(x\) only, the start of the path. At the other points \(H\) is \emph{defined} by sums
\[
 H(z,x+d)=\sum_{m\ge0}\frac{d^m}{m!}H(z-m,x). \tag{E.6}
\]

Formula (E.6) is the Taylor series of \(H\) in \(x\), since \(\partial_xg_0(w)=g_0(w-1)\). But no continuation in \(x\) is assumed: a function of \(z\) alone moves along the path as long as (E.6) converges. Three rules hold at the start, and (E.6) carries them along:

\begin{itemize}
\tightlist
\item
  \(s^{n/2}F\) has the transform \(H(z-\tfrac n2,x)\),
\item
  \(\partial_sF\) has the transform \(zH(z+1,x)-xH(z,x)\),
\item
  a bounded operator \(T\) takes the transform of \(F\) to that of \(TF\).
\end{itemize}

By (E.4) the transform solves, at each point of the path and for all \(z\),
\[
 (h-b-x)\,H(z,x)=-zH(z+1,x)-H_S(z,x). \tag{E.7}
\]

\textbf{The path.} We take a small \(\mu>0\). The path starts at \(x=i\mu\), goes in \(M\) equal real steps to \(x=i\mu+\beta\), and ends with the one step \(-i\mu\) to \(x=\beta\). ``Bounded'' below means: for \(z\) in a fixed ball, with a constant that depends on the ball.

\textbf{The start.} Let \(R\) be the reduced inverse of \(h-b\) and \(16\mu\Vert R\Vert\le1\). The coefficients of (E.4) give
\[
 \Vert F_{k-2m,a}\Vert\le C_k\,m!\,(4\mu)^{-m},
\]
if \(S\) has this bound. Since \(|g_a(w+m,i\mu)|\le C(3\mu)^m/m!\), the terms of (E.5) are at most \(C(3/4)^m\). Hence \(H(\cdot,i\mu)\) is entire. The next step bounds \(H(z-m,i\mu)\) for large \(m\).

\textbf{The steps.} There is a constant \(C_\mu\) with \(\Vert u\Vert\le C_\mu\Vert(h-b-x)u\Vert\) for all \(x\) on the segment and all \(u\) for which the right side is defined. This is an a priori bound for solutions that are already there. It does not say that \(h-b-x\) has an inverse, and nothing more is needed, because (E.6) gives the solutions. It holds near each real energy by the reduced inverse and a Neumann series, and on the segment by compactness. So (E.7) at \(z-m-1\) gives \(H(z-m-1)\) from \(H(z-m)\), and with \(4\varrho C_\mu\le1\)
\[
 \Vert H(z-m,x)\Vert\le C\,m!\,\varrho^{-m}.
\]

For steps of length at most \(\varrho/2\) the terms of (E.6) are at most \(C2^{-m}\), and \(H(\cdot,x+d)\) is entire. \(M\) is chosen after \(\varrho\).

\textbf{The end.} The last step has the length \(\mu\), so a bound by \(m!\,\mu^{-m}\) alone is not enough. Let \(R\) be the reduced inverse of \(h-b'\) with \(16\mu\Vert R\Vert\le1\), and \(P\) the projection to the level \(b'\), with \(P=0\) if \(b'\) is no level. At \(x=i\mu+\beta\) equation (E.7) says
\[
 i\mu\,PH(z)=P\big(zH(z+1)+H_S(z)\big),\qquad (1-P)H(z)=R\big(i\mu H(z)-zH(z+1)-H_S(z)\big).
\]

We use both at \(z-n\) with \(n=m+1\). In the first one the factor is \(|z-n|/\mu\), and
\[
 |z-n|\,(n+1)^2\le n^2(n-1)\qquad\text{for }\operatorname{Re}z>4,\ n\ge|z|^2+4 .
\]

Hence the product of these factors is at most \(C\,m!\,\mu^{-m}(m+1)^{-2}\). The second one is small by \(16\mu\Vert R\Vert\le1\). Together, for \(\operatorname{Re}z>c\),
\[
 \Vert H(z-m,i\mu+\beta)\Vert\le C\,m!\,\mu^{-m}(m+1)^{-2},
\]
if \(H_S\) has this bound for \(\operatorname{Re}z>c-1\). Therefore (E.6) converges at \(x=\beta\) in the half-plane \(\operatorname{Re}z>c\) and is analytic there.

\textbf{The left half-plane.} We write \(H(z)=H(z,\beta)\). For \(\operatorname{Re}z>c\) equation (E.7) at \(x=\beta\) splits into
\[
 PH(z)=-\frac{PH_S(z-1)}{z-1},\qquad(1-P)H(z)=-R\big(zH(z+1)+H_S(z)\big).
\]

Let \(\sin(2\pi z)^NH_S(z)\) be equal to an entire function. Then \(\sin(2\pi z)^{N+1}PH(z)\) is entire by the first formula. In the second one \(H(z+1)\) stands on the right side, so \(\sin(2\pi z)^{N+1}(1-P)H\) extends from \(\operatorname{Re}z>c-n\) to \(\operatorname{Re}z>c-n-1\), for each \(n\). Thus \(\sin(2\pi z)^{N+1}H(z)\) is entire: \(N\) grows by at most one in each equation. The poles of \(H\) lie at the numbers \(k/2+1\) with \(k\in\mathbb Z\), their orders are at most \(N+1\), and they are bounded above, because \(H\) is analytic for \(\operatorname{Re}z>c\).

\textbf{One path.} For finitely many equations one \(\mu\), one \(\varrho\) and one \(M\) are enough. Different \(j\) use different spaces (below), but there are only \(J+2\) of them. Hence \(H_q\) exists for all \(q\), one \(j\) after the other, with the same path.

\textbf{Uniqueness.} \(F=0\) gives \(H=0\) by (E.5), (E.6) and the identity theorem in \(z\). So every linear relation \(TF+T'(\partial_sF+S)=0\) with bounded operators \(T,T'\) passes to \(TH(z)+T'(zH(z+1)-\beta H(z)+H_S(z))=0\).

\subsubsection{The new series}

Let \(V_{k,a}\) be the polar parts of \(H\):
\[
 V_{k,a}=\frac1{2\pi i\,a!}\oint\big(z-\tfrac k2-1\big)^aH(z)\,dz\qquad\text{around }\tfrac k2+1 .
\]

Then \(k\) and \(a\) are bounded above. The shift by \(n/2\) is again the multiplication by \(s^{n/2}\), and \(zH(z+1)-\beta H(z)\) has the polar parts \((\partial_s-\beta)V\). Hence every relation for \(F\) holds for \(V\) with \(\partial_s-\beta\) in place of \(\partial_s\). This gives (E.3) at the level \(b'\), with \(\gamma+\beta\) in the operators, for the same indices \(j+|\delta|\le J+1\).

\(F_0\) is one coefficient \(v\) at \(s^0\) for each \(r,\delta\). Its transform \(\beta^{z-1}/\Gamma(z)\,v\) is entire, so \(V_0=0\). This is where one order is lost: we put
\[
 G_{j;r,\delta}=V_{j+1;r,\delta}\quad\text{if }j+|\delta|\le J,\qquad G_{j;r,\delta}=0\quad\text{otherwise.}
\]

Equation (E.3) for \(V_{j+1}\) has the terms \(L_iV_{j+1-i}\) with \(1\le i\le j+1\). The last one is zero, and the others are \(L_iG_{j-i}\), since all their indices stay in the range. Therefore (d) holds for \(G\) up to \(J\). The powers of \(t\) have the old lower bound, because \(F_q=0\) gives \(V_q=0\). For fixed \(j\) and \(r\) only finitely many \(\delta\) have \(G_{j;r,\delta}\ne0\), so there is one upper bound for \(k\) and \(a\) for all \(\delta\), and (a) holds.

\textbf{The first series.} \(V_1\) solves (E.3) without a right side. From the highest power of \(s\) down, the equation gives that \(V_1\) does not depend on \(s\) and lies in the level. Its value is \(P V_{1;0,0}\), the residue of \(PH_1\) at \(z=1\). By the first formula for the left half-plane \((z-1)PH_1(z)=-PH_S(z-1)\) with \(S=L_1F_0\). Here \(H_S\) is entire, because \(L_1\) has no \(\partial_s\) and is a finite sum of powers of \(s\) on \(F_0\). Thus the residue is \(-PH_S(0)=-P\widehat{L_1}F_0\), because at \(z=0\) the rule gives \(s^{m/2}\mapsto\beta^{-m/2-1}/\Gamma(-m/2)\). This is (c) and the formula for \(G_0\).

\textbf{The spaces.} \(F_j\) is a function in \(L^2\) with the weight \(e^{\kappa_j|y|}\), where \(w\ge\kappa_0>\kappa_1>\dots>0\) and \(\kappa_0<\sqrt{-2\max(b,b')}\). Multiplication by a polynomial is bounded from the weight \(\kappa_i\) to a smaller one. In each of these spaces the equation \((h-L)u=g\) is given by test functions, so it is a closed linear relation, and all of the above applies. The common weight of \(G\) in (b) is \(\kappa_{J+1}\). Continuous functions in \(H^2\) come back from the equation by the next item.

\textbf{The value at the origin.} At one low energy \(-c\) the operator \(h+c\) has a bounded inverse in the space with the weight, and its values are continuous functions that are bounded at every point. Hence \(u(0)=e\big(g+(L+c)u\big)\) with one bounded functional \(e\), for every solution of \((h-L)u=g\) and every \(L\). With (E.3) the condition \(F_{j;r,0}(0)=0\) becomes a relation as above between \(F_{j;r,0}\) and \(\partial_sF_{j;r,0}+S\). The other \(\delta\) enter only through \(S\), and nothing is asked about their values at the origin. The relation passes to \(V_{j;r,0}\) and says there that \(V_{j;r,0}(0)=0\), which is (e). \hspace*{\fill}$\square$

\subsection{E.3\enspace From one level to all levels}

A formal solution (Section D.5) at one level of one electron gives eigenfunctions that are zero at the origin. We show that this zero passes to every level: it stays under all sequences of derivatives and projections to levels.

Let \(h=-\frac12\Delta-V\). For \(b<0\) let \(W_b\) be the space of eigenfunctions (Lemma D.1) and \(P_b\) the projection of \(L^2\) to \(W_b\). If \(b\) is no level, \(P_b=0\). For \(\zeta\in\mathbb C^3\) we write \(\zeta\cdot y=\sum_a\zeta_ay_a\) and \(\partial_\zeta=\zeta\cdot\nabla\).

\textbf{Chains.} The \emph{chains} of a function \(A_0\in W_b\) are \(A_0\) itself and all functions
\[
 P_{b_n}\partial_\zeta\,P_{b_{n-1}}\partial_\zeta\cdots P_{b_1}\partial_\zeta A_0,\qquad b_1,\dots,b_n<0 .
\]

The derivatives are weak ones, because an eigenfunction has a kink at each nucleus.

\textbf{Symmetries.} A \emph{symmetry} for \(\zeta\) is a linear map \(S\) on functions that maps every \(W_b\) to itself with \((Su)(0)=u(0)\), and with
\[
 S\,P_{b'}(\zeta\cdot y)^ku=P_{b'}(\zeta\cdot y)^kSu\qquad\text{for }u\in W_b,\ b,b'<0,\ k\ge0 .
\]

The identity is one.

\medskip\noindent \textbf{Theorem E.4.} Let there be a group solution or a single solution at the level \(b\). There is a nonempty open set \(\mathcal O\subset\mathbb R^3\) such that for every \(n\in\mathcal O\) there are orthonormal vectors \(e,f\) orthogonal to \(n\) and a function \(A\in W_b\) with \(A\ne0\) and \(A(0)=0\) that have the following property for both \(\zeta=e+if\) and \(\zeta=e-if\). For every symmetry \(S\) with \(SA\ne0\) there is \(u\in W_b\) with \(u(0)=0\) and \(Su\ne0\) such that all chains of \(Su\) are zero at the origin.

\(\mathcal O\), \(e\), \(f\) and \(A\) are those of Theorem E.1. We fix \(\zeta\) and a symmetry \(S\) with \(SA\ne0\).

\subsubsection{E.3.1\enspace Jumps}

For \(u\in W_b\) and \(b'<0\)
\[
 P_{b'}\partial_\zeta u=(b-b')\,P_{b'}(\zeta\cdot y)u . \tag{E.8}
\]

Indeed \((h-b')(\zeta\cdot y)u=(b-b')(\zeta\cdot y)u-\partial_\zeta u\), the function \((\zeta\cdot y)u\) is in \(H^2\), and the left side is orthogonal to \(W_{b'}\).

A \emph{sequence} of \(n\) jumps consists of numbers \(b=b_0,b_1,\dots,b_n<0\) with \(b_i\ne b_{i-1}\). It has the map
\[
 T=P_{b_n}(\zeta\cdot y)\,P_{b_{n-1}}(\zeta\cdot y)\cdots P_{b_1}(\zeta\cdot y) .
\]

By (E.8) every chain of \(A_0\in W_b\) is a multiple of \(TA_0\) for some sequence of jumps, with the factor zero if two neighbours among its numbers are equal.

\subsubsection{E.3.2\enspace One jump and the lowest power}

Theorem E.1 gives for each \(J\) series \(F_0,\dots,F_J\). They contain the powers \(t^r\), \(r\in\mathbb Z\), of a formal variable. Only their coefficients at \(\eta=0\) matter here, and \(F_{0;r}\in W_b\) is the coefficient of \(t^r\) in \(F_0\) at \(\eta=0\).

\medskip\noindent \textbf{Lemma E.5.} Let \(F\) be a solution of length \(J+1\) at a level \(b_1\) for these operators, and let \(SF_{0;r}=0\) for \(r<r_0\). Let \(b_1\ne b_2<0\). There are a solution \(G\) of length \(J\) at \(b_2\) and a number \(c\ne0\) with \(SG_{0;r}=0\) for \(r\le r_0\) and
\[
 SG_{0;r_0+1}=c\,P_{b_2}(\zeta\cdot y)\,SF_{0;r_0} .
\]

\smallskip\noindent \emph{Proof.} Theorem E.3 gives \(G\) with \(G_{0}=-P_{b_2}\widehat{L_1}F_0\). At \(\eta=0\) the operator \(L_1\) is, with a number \(c_0\ne0\),
\[
 c_0\sum_{m\ge0}4^{-m}\binom{2m}m\,t^ms^{-m-\frac12}\Big((\zeta\cdot y)^m-\sum_aZ_a(\zeta\cdot R_a)^m\Big),
\]
and \(\widehat{L_1}\) has \(\beta^{m-\frac12}/\Gamma(m+\frac12)\) in place of \(s^{-m-\frac12}\), with \(\beta=b_2-b_1\). The numbers in the bracket do not contribute, because \(P_{b_2}F_{0;r}=0\) for \(b_2\ne b_1\). The same holds for \(m=0\). So with numbers \(c_m\ne0\)
\[
 SG_{0;r}=\sum_{m\ge1}c_m\,P_{b_2}(\zeta\cdot y)^mSF_{0;r-m} .
\]

For \(r\le r_0\) all terms are zero. For \(r=r_0+1\) only \(m=1\) is left. \hspace*{\fill}$\square$

\subsubsection{E.3.3\enspace One length}

We fix \(J\) and take the solution \(F\) of length \(J\) at the level \(b\). \(F_0\) at \(\eta=0\) is a Laurent polynomial in \(t\), and its value at some \(t_0\ne0\) is a nonzero multiple of \(A\). As \(SA\ne0\), some \(SF_{0;r}\) is not zero. Let \(r_0\) be the least such \(r\), and \(u=F_{0;r_0}\in W_b\). All coefficients of a solution at \(\eta=0\) are zero at the origin, so \(u(0)=0\).

Let a sequence of \(n\le J\) jumps be given. We use Lemma E.5 for one jump after the other. The result is a solution of length \(J-n\) at \(b_n\) with a coefficient \(g\in W_{b_n}\) such that \(Sg\) is a nonzero multiple of \(TSu\). Again \(g(0)=0\), and \(S\) does not change the value at the origin. Hence \((TSu)(0)=0\).

\subsubsection{E.3.4\enspace All lengths}

Let \(\mathcal V_J\subset W_b\) be the set of all \(Su\) with \(u\in W_b\) and \(u(0)=0\) such that \((TSu)(0)=0\) for all sequences of at most \(J\) jumps. It is a linear subspace, it is not zero by Section E.3.3, and \(\mathcal V_{J+1}\subset\mathcal V_J\). As \(W_b\) has finite dimension, \(\mathcal V_J\) does not change for large \(J\). Therefore some \(Su\ne0\) is in all \(\mathcal V_J\). By Section E.3.1 all its chains are zero at the origin. \hspace*{\fill}$\square$

\subsection{E.4\enspace One electron on a complex contour}

The next section shows that a condition at all levels of one electron says something about positive energies too. For this we continue the resolvent of \(h\) around the energy zero, and the tool is a change of the radial variable to a curve in the complex plane. We collect here what is needed: an estimate near infinity, the independence of the curve, and the way from one curve to another. The electron is at \(x\in\mathbb R^3\), and \(U=-V\) is its potential energy, so \(h=-\frac12\Delta+U\).

\subsubsection{E.4.1\enspace The operator on a contour}

Products of functions are bilinear in this section, without complex conjugation. We write \(x=r\omega\), \(\omega\in S^2\), and use \emph{reduced} functions \(v=ru\). On them
\[
h=-\tfrac12\partial_r^2+\tfrac{1}{2r^2}\Lambda+U(r\omega),\qquad \Lambda=-\Delta_{S^2},\quad v(0)=0.
\]

Let \(Z=\sum_aZ_a>0\) and \(R_*=4\max_a|R_a|+1\). For complex \(r\) with \(|r|\ge R_*\) the function \(U(r\omega)\) is holomorphic in \(r\), and \(|U(r\omega)+Z/r|\le C|r|^{-2}\).

\textbf{Contours.} We fix \(0<\delta<\pi/16\). A contour is \(q(\rho)=\rho e^{i\theta(\rho)}\) with \(\theta\) smooth,
\[
0\le\theta(\rho)\le\tfrac\pi2+\delta ,
\]

\(\theta=0\) for \(\rho\le R_0\), and \(\theta=\theta_\infty\) for large \(\rho\). It need not be monotone. Because of the bound, two contours that have the same value at \(\rho\) have the same angle there. This matters: solutions have logarithms at the Coulomb singularities, so a solution that is continued by a full turn around the nuclei need not return to itself. The operator \(h_q\) acts on functions of \((\rho,\omega)\) by \(r=q(\rho)\). Its symmetric bilinear form at energy \(E\) is
\[
a_q^E(w,v)=\iint\Big\{\tfrac{1}{2q'}\partial_\rho w\,\partial_\rho v+q'\Big[\tfrac{1}{2q^2}\nabla_\omega w\cdot\nabla_\omega v+(U(q\omega)-E)wv\Big]\Big\}\,d\omega\,d\rho ,
\]
and \((h_q-E)v=s\) means \(a^E_q(w,v)=\iint w\,s\,q'\) for all \(w\). Here \(q'=e^{i\theta}(1+i\rho\theta')\). Norm:
\[
\|v\|_X^2=\iint |\partial_\rho v|^2+\rho^{-2}|\nabla_\omega v|^2+\rho^{-1}|v|^2+|E||v|^2 .
\]

\textbf{Fixed constants.} \(0<\theta_1<\delta/3\), \(\eta=\theta_1/4\), and \(R_0\ge K_1R_*\), where \(K_1>1\) is the number in Lemma E.10 below. A contour is \textbf{admissible} if

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\theta\) increases from \(0\) to \(\theta_1\) on \([R_0,2R_0]\) by a fixed profile with \(0\le\rho\theta'\le2\theta_1\), and \(\theta=\theta_1\) on \([2R_0,R_1]\),
\item
  \(0\le\rho\theta'\le\eta\) for \(\rho\ge R_1\).
\end{enumerate}

All admissible contours agree on \(B=\{\rho<R_1\}\). The radius \(R_1=R_1(R_0,\eta)\) is chosen in Lemma E.6. Condition \textbf{(P)} for \((q,E)\): for each \(\rho\ge R_1\) either \(2\theta(\rho)+\arg E\in[\theta_1,\pi-\theta_1]\) or \(|E|\rho\le\varepsilon_1\). Here \(\arg E\) is a real number, not a class modulo \(2\pi\). It records the sheet.

\subsubsection{E.4.2\enspace The basic estimate}

\medskip\noindent \textbf{Lemma E.6 (the basic estimate).} There are \(R_1,\varepsilon_0,\varepsilon_1,C\), depending only on \(U,R_0,\eta\), such that for every admissible \(q\), every \(E\ne0\) with \(|E|\le1\) and (P), and every bounded weight \(m=e^\mu\) with \(\mu=0\) on \(B\) and \(|\mu'|\le\varepsilon_0\rho^{-1/2}\): if \(v\in X\) and \((h_q-E)v=s\), then
\[
\|mv\|_X\le C\big(\|m\rho^{1/2}s\|_{L^2}+\|v\|_{L^2(B)}\big).
\]

\smallskip\noindent \emph{Proof.} Let \(\tilde v=mv\), \(\tau=\rho\theta'\). We test with \(w=e^{i\theta-i\beta(\rho)}m^2\bar v\), where \(\beta=0\) for \(\rho\le2R_0\), \(\beta=-\frac\pi2+2\eta\) for \(\rho\ge R_1\), monotone between. Since \(e^{i\theta}/q'=(1+i\tau)^{-1}\) and \(q'e^{i\theta}/q^2=(1+i\tau)\rho^{-2}\), the form is the integral of \(e^{-i\beta}\) times
\[
\frac{|\partial_\rho\tilde v|^2}{2(1+i\tau)}+\frac{(1+i\tau)|\nabla_\omega\tilde v|^2}{2\rho^2}+(1+i\tau)e^{2i\theta}(U-E)|\tilde v|^2
\]
plus terms bounded by \((|\mu'|+\theta'+|\beta'|)|\tilde v||\partial_\rho\tilde v|+(\mu'^2+\theta'|\mu'|+|\beta'\mu'|)|\tilde v|^2\).

\emph{Region \(\rho\ge R_1\).} Here \(0\le\tau\le\eta\) and \(\theta_1=4\eta\le\theta\le\pi/2+\delta\). Relative to \(e^{i\beta}\) the arguments of the main coefficients are:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Term
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Coefficient
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Argument minus \(\beta\) lies in
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
radial & \((1+i\tau)^{-1}\) & \([\frac\pi2-3\eta,\frac\pi2-2\eta]\) \\
angular & \(1+i\tau\) & \([\frac\pi2-2\eta,\frac\pi2-\eta]\) \\
attraction & \(-(1+i\tau)e^{i\theta}Z/\rho\) & \([-\frac\pi2+2\eta,\delta-\eta]\) \\
energy, if \(2\theta+\arg E\in[4\eta,\pi-4\eta]\) & \(-(1+i\tau)e^{2i\theta}E\) & \([-\frac\pi2+2\eta,\frac\pi2-5\eta]\) \\
\end{longtable}

Thus the real part of each is at least \(\sin\eta\) times its modulus. Where the phase condition fails, \(|E||\tilde v|^2\le\varepsilon_1|\tilde v|^2/\rho\). The remaining terms are at most \(C(\varepsilon_0+\varepsilon_1+R_1^{-1/2})(|\partial_\rho\tilde v|^2+|\tilde v|^2/\rho)\), because \(\theta'\le\eta/\rho\) and \(|U+Z/q|\le C\rho^{-2}\). They are absorbed for small \(\varepsilon_0,\varepsilon_1\) and large \(R_1\).

\emph{Region \(\rho<R_1\).} For \(\rho\le2R_0\) we have \(\beta=0\) and \(0\le\tau\le8\eta<\pi/4\), so the real part of each of the first two coefficients is at least \(\frac12\). On \([2R_0,R_1]\) we have \(\tau=0\) and \(-\beta\in[0,\frac\pi2-2\eta]\), so their real part is at least \(\sin2\eta\). The potential is form bounded with bound zero (Hardy), and all other terms are bounded by \(\epsilon|\partial_\rho\tilde v|^2+C_\epsilon|\tilde v|^2\). This leaves \(-C\|v\|^2_{L^2(B)}\).

Together \(c\|\tilde v\|_X^2\le|\iint ws q'|+C\|v\|^2_{L^2(B)}\), and \(|\iint wsq'|\le C\|\rho^{-1/2}\tilde v\|\,\|m\rho^{1/2}s\|\). \hspace*{\fill}$\square$

\textbf{Two consequences.} \emph{Unbounded weights.} The weights \(e^{\mu}\) with the same bound for \(\mu'\) are allowed when the right side is finite: truncate \(\mu\) and pass to the limit. With \(\mu=\varepsilon_0(\sqrt\rho-\sqrt{R_1})_+\) this gives the estimate for \(m=e^{\varepsilon_0\sqrt\rho}\) too, since the two weights differ by a bounded factor. \emph{Index.} For \(E\ne0\) with (P), \(h_q-E\) is Fredholm of index zero from \(X\) to its dual, since the form is coercive after adding a multiple of \(1_B\), which is compact.

\subsubsection{E.4.3\enspace Another contour}

In this section the contours need not be admissible. An energy \(E\ne0\) comes with a fixed real number \(\arg E\). \(W(q)\) is the set of energies with \(0<2\theta_\infty+\arg E<\pi\).

\textbf{Coercive estimate.} \emph{For \(E\in W(q)\) the form \(a_q^E\) is coercive on \(X\) up to a compact term. Hence \(h_q-E\) is Fredholm of index zero from \(X\) to its dual. Both persist for small complex changes of \(E\) and of the parameter \(z\) in \(q_z=\rho e^{iz\theta}\).}

\smallskip\noindent \emph{Proof.} We put \(\tau=\rho\theta'\) and test with \(w=e^{i\theta-i\beta(\rho)}\bar v\), as in Lemma E.6. Apart from \(e^{-i\beta}\), the radial, angular and energy terms have the coefficients \((1+i\tau)^{-1}\), \(1+i\tau\) and \(-(1+i\tau)e^{2i\theta}E\). The first two have positive real part for all real \(\tau\). We take \(\beta=0\) until \(\theta\) is constant. From there on \(\tau=0\). Let \(\beta\) decrease to \(\beta_\infty=\frac12(2\theta_\infty+\arg E-\pi)\in(-\frac\pi2,0)\). The energy coefficient has the argument \(2\beta_\infty\) there. So after the factor \(e^{-i\beta}\) the kinetic terms have arguments in \([0,-\beta_\infty]\) and, far out, the energy term has the argument \(\beta_\infty\). All real parts are positive. The terms with \(\theta'\) and \(\beta'\) live on a bounded set and are at most \(\epsilon|\partial_\rho v|^2+C_\epsilon|v|^2\). The potential is form bounded with bound zero on bounded sets (Hardy) and at most \(C/\rho\) far out, where \(|E||v|^2\) absorbs it. Hence, for some \(R\),
\[
\operatorname{Re}a_q^E(e^{i\theta-i\beta}\bar v,v)\ge c\|v\|_X^2-C\|v\|^2_{L^2(\rho<R)} .
\]

Multiplication by \(e^{i\theta-i\beta}\) is an isomorphism of \(X\), and \(X\to L^2(\rho<R)\) is compact. This gives index zero. The form depends continuously on \((z,E)\) in the norm of bounded forms on \(X\), with \(|E|\) in the norm fixed, so the estimate persists. \hspace*{\fill}$\square$

\textbf{Test sources.} \(\mathcal G\) is the span of

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  all \(s\in L^2\) supported in \(\{\rho<R_0\}\), the same function for every contour,
\item
  \(s=1_{\{\rho\ge R_0\}}Y(\omega)\,r^{-m}\), \(Y\in L^2(S^2)\), \(m\ge1\). On the contour \(q\) this is \(s_q=1_{\{\rho\ge R_0\}}Y\rho^{-m}e^{-im\theta}\).
\end{enumerate}

\medskip\noindent \textbf{Lemma E.7 (moments).} Let \(q_0,q_1\) be two contours and \(w_0,w_1\in L^2((R_0,\infty))\) with
\[
\int_{R_0}^\infty w_0\,q_0^{-m}\,d\rho=\int_{R_0}^\infty w_1\,q_1^{-m}\,d\rho\qquad\text{for all }m\ge1 .
\]

Then \(w_0=w_1\) almost everywhere on \(\{\rho>R_0:q_0(\rho)=q_1(\rho)\}\).

\smallskip\noindent \emph{Proof.} We put \(C(\zeta)=\int\frac{w_0}{q_0-\zeta}d\rho-\int\frac{w_1}{q_1-\zeta}d\rho\). It is holomorphic off the two curves. For \(|\zeta|<R_0\) it is a power series in \(\zeta\). Its coefficients are the differences of the moments, so it is zero there. Let \(\Omega\) be the union of this disc and of all \(\rho e^{i\varphi}\) with \(\rho\ge R_0\) and \(\max_i\theta_i(\rho)<\varphi<\min_i\theta_i(\rho)+2\pi\), taken as an open set. It is connected, since a path can turn to the middle angle and then go inward. Hence \(C=0\) on \(\Omega\).

Let \(q_0(\rho_0)=q_1(\rho_0)\). The circle \(|\zeta|=\rho_0\) meets the curves only in this point, and the rest of it lies in \(\Omega\). Hence \(\oint C\,d\zeta=0\). The kernel is integrable over the circle with a value at most \(C(1+|\log|\rho-\rho_0||)\) near \(\rho_0\) and \(C/\rho\) far away, which is in \(L^2(d\rho)\). Therefore Fubini applies. As \(\oint\frac{d\zeta}{q-\zeta}\) is \(-2\pi i\) for \(|q|<\rho_0\) and \(0\) for \(|q|>\rho_0\), this gives
\[
H(\rho_0)=\int_{R_0}^{\rho_0}(w_0-w_1)\,d\rho=0 .
\]

\(H'=w_0-w_1\) almost everywhere. Almost every point of the common set is an accumulation point of it, and there \(H'=0\). \hspace*{\fill}$\square$

\textbf{Density.} With \(q_0=q_1\) and \(w_1=0\) this says that on each contour the functions \(s_q\), \(s\in\mathcal G\), are dense in \(L^2\). We apply it to \(w_0=\int_{S^2}Yv\,q'd\omega\). They are then dense in \(X^\ast\) too.

Let \(\mathcal G_3\subset\mathcal G\) be the span of the first functions and of the second ones with \(m\ge3\). \emph{If \(v\) is a function with \(\rho^{-1/2}v\in L^2\), \(v\in L^2(\rho<R_0)\) and \(\iint s_q\,v\,q'=0\) for all \(s\in\mathcal G_3\), then \(v=0\).} For \(\rho<R_0\) this is clear. For \(\rho\ge R_0\) the function \(v/q^2\) is in \(L^2\), and its integrals against \(Yq^{-m}q'\), \(m\ge1\), are zero.

\medskip\noindent \textbf{Lemma E.8 (another contour).} Let \(q_0,q_1\) be contours. Let \(E\ne0\) with one fixed real number \(\arg E\) for both, and \(0<2\theta^k_\infty+\arg E<\pi\) for \(k=0,1\). If \(h_{q_0}-E\) is invertible, so is \(h_{q_1}-E\). Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \(s,s'\in\mathcal G\) the matrix elements are equal: \(\iint s'_{q_0}(h_{q_0}-E)^{-1}s_{q_0}\,q_0'=\iint s'_{q_1}(h_{q_1}-E)^{-1}s_{q_1}\,q_1'\).
\item
  For the sources \(s_{q_0},s_{q_1}\) with \(s\in\mathcal G\), and for one source in \(L^2\) supported where \(q_0=q_1\), the two solutions agree almost everywhere where \(q_0=q_1\).
\end{enumerate}

With one complex number \(E\) and two different arguments the lemma is false. Section E.5.4 is about that difference.

\smallskip\noindent \emph{Proof.} \textbf{Step 1 (real distortions).} Let \(\theta\) be the angle of a contour and \(q_z=\rho e^{iz\theta}\), \(z\in\mathbb C\), \(q_z'=e^{iz\theta}(1+iz\rho\theta')\). We fix \(E_0\) with \(\operatorname{Im}E_0>0\). The form \(a_{q_z}^E\) on \(X\) is analytic in \((z,E)\) near \((0,E_0)\), and invertible there since \(h-E_0\) is. For \(s,s'\in\mathcal G\) let
\[
F(z,E)=\iint s'_{q_z}\,(h_{q_z}-E)^{-1}s_{q_z}\,q_z' .
\]

It is analytic, because \(s_{q_z}=1_{\{\rho\ge R_0\}}Y\rho^{-m}e^{-imz\theta}\) is entire in \(z\) with values in \(L^2\), and sources of the first kind do not depend on \(z\). For \(z=-i\sigma\) with \(\sigma\) real and small, \(q_z=\phi(\rho)=\rho e^{\sigma\theta(\rho)}\) is real. It is a smooth increasing map of \([0,\infty)\) onto itself, the identity on \([0,R_0]\), and it maps \([R_0,\infty)\) onto itself. Substitution gives
\[
a_\phi^E(w\circ\phi,v\circ\phi)=a^E(w,v),\qquad s_\phi=s\circ\phi .
\]

Thus the solution for \(\phi\) is \(u\circ\phi\), where \(u\) is the one for the real axis, and \(F(-i\sigma,E)=F(0,E)\). By the identity theorem \(F(z,E)=F(0,E)\) near \((0,E_0)\).

\textbf{Step 2 (one path for both contours).} We fix \(\alpha_0\in(0,\pi)\) and put, for \(w\) near \([0,1]\),
\[
E_w=|E|\,e^{i((1-w)\alpha_0+w\arg E)},\qquad q^k_w=\rho e^{iw\theta^k}\quad(k=0,1).
\]

For real \(w\in[0,1]\) the phase \(2w\theta^k_\infty+\arg E_w=(1-w)\alpha_0+w(2\theta^k_\infty+\arg E)\) lies in \((0,\pi)\), so \(h_{q^k_w}-E_w\) is coercive up to a compact term. This persists for \(w\) in a complex neighborhood of \([0,1]\). Both families are analytic and invertible at \(w=0\). Hence their inverses are meromorphic near \([0,1]\). Let \(F^k(w)\) be the matrix element for \(s,s'\). By Step 1 both equal \(F(0,E_w)\) for small \(w\). Hence \(F^0=F^1\) as meromorphic functions near \([0,1]\).

\textbf{Step 3 (no pole).} By assumption \(F^0\) is regular at \(w=1\). Suppose the inverse for \(k=1\) has a pole of order \(n\ge1\) there, with leading coefficient \(A\). We multiply \(F^1\) by \((w-1)^n\) and let \(w\to1\): \(\iint s'_{q_1}As_{q_1}q_1'=0\) for all \(s,s'\in\mathcal G\). By density \(A=0\), a contradiction. So \(h_{q_1}-E\) is invertible, and \(F^0(1)=F^1(1)\) is the first claim.

\textbf{Step 4 (agreement).} Let \(s\in\mathcal G\) and \(v_k=(h_{q_k}-E)^{-1}s_{q_k}\). For all \(s'\in\mathcal G\) we have \(\iint s'_{q_0}v_0q_0'=\iint s'_{q_1}v_1q_1'\). Sources \(s'\) of the first kind give \(v_0=v_1\) for \(\rho<R_0\). Those of the second kind and Lemma E.7, with \(w_k=\int_{S^2}Yv_kq_k'd\omega\), give \(v_0q_0'=v_1q_1'\) almost everywhere on the common set, and \(q_0'=q_1'\) almost everywhere there.

Let now \(g\in L^2\) be supported in the common set and \(u_k=(h_{q_k}-E)^{-1}g\). By symmetry of the forms
\[
\iint s'_{q_k}u_kq_k'=\iint g\,(h_{q_k}-E)^{-1}s'_{q_k}\,q_k' ,
\]
and the right side is the same for \(k=0,1\) by the first part. As before \(u_0=u_1\) on the common set. \hspace*{\fill}$\square$

\subsubsection{E.4.4\enspace Rotating a plateau}

\medskip\noindent \textbf{Lemma E.9 (local solutions are analytic).} There are \(c_1>0\) and \(C_1\) such that the following holds. Let \(\Delta u=Wu\) in a real ball of radius \(s\) in \(\mathbb R^3\). Let \(W\) be holomorphic in the complex ball with the same center and radius, with \(|W|\le s^{-2}\). Then \(u\) extends to a holomorphic function on the complex ball of radius \(c_1s\), and there \(|u|\le C_1s^{-3/2}\|u\|_{L^2}\).

\smallskip\noindent \emph{Proof.} By scaling let \(s=1\). Cauchy's formula gives \(|\partial^\alpha W|\le C^{|\alpha|+1}|\alpha|!\) on the real ball of radius \(\frac34\). As \(W\) is smooth, so is \(u\). We fix an order \(m\). For \(0\le j\le m\) let \(M_j\) be the largest \(L^2\) norm of a derivative of \(u\) of the order \(j\) on the ball of radius \(\frac34-\frac j{4m}\). We test the equation for a derivative \(\partial^\alpha u\) of the order \(j\) with \(\zeta^2\partial^\alpha\bar u\), where the cutoff \(\zeta\) is one on the next ball and has a gradient of at most \(Cm\). This gives
\[
 M_{j+1}\le C m M_j+C\sum_{i=0}^j \binom ji C^{i+1}i!\, M_{j-i}\qquad(j<m).
\]

Since \(\binom ji i!\le m^i\), induction yields \(M_j\le (Km)^jM_0\) for a fixed large \(K\). We use this through the order \(m+2\). A function in \(H^2\) of a ball in \(\mathbb R^3\) is bounded on a smaller ball, so on the ball of radius \(\frac14\) all derivatives of the order \(m\) are at most \(C^{m+1}m!\,\|u\|_{L^2}\). The Taylor series converges on a complex ball and represents \(u\). \hspace*{\fill}$\square$

\medskip\noindent \textbf{Lemma E.10 (rotating a plateau).} There are a number \(K_1>1\) and a constant \(C=C(U)\) such that the following holds for all \(\rho_0\ge K_1R_*\), \(0\le\alpha,\alpha'\le\pi/2+\delta\) and \(E\in\mathbb C\). Let \(u\) solve \((h_q-E)u=0\) for \(\rho\in(\rho_0/K_1,K_1\rho_0)\), where \(\theta=\alpha\) on this interval. Then \(u\) extends to a function holomorphic in \(r\) for \(\frac12\rho_0<|r|<2\rho_0\) and \(\arg r\) between \(\alpha\) and \(\alpha'\), which solves the same equation, and there
\[
|u(r\omega)|\le e^{C(1+\sqrt{\rho_0}+|k|\rho_0)}\,\|u\|_{L^2(\rho_0/K_1<\rho<K_1\rho_0)} .
\]

\smallskip\noindent \emph{Proof.} On the ray we put \(x=e^{i\alpha}y\), \(y\) real. The function \(u/r\) satisfies \(\Delta_y(\cdot)=2e^{2i\alpha}(U(e^{i\alpha}y)-E)(\cdot)\). The coefficient is holomorphic for complex \(y\) with \(|y-y_0|\le c|y_0|\), \(y_0\) real, \(|y_0|\ge R_*\), and bounded there by \(C(|y_0|^{-1}+|E|)\). We apply Lemma E.9 with \(s=c_2|y_0|M^{-1/2}\), \(M=1+\rho_0+|E|\rho_0^2\). It gives \(u\) on the rays of angle \(\alpha\pm c_3M^{-1/2}\), \(c_3=c_1c_2/2\), on an annulus whose logarithmic width has shrunk by \(O(c_2M^{-1/2})\). After \(O(\sqrt M/c_3)\) steps every angle between \(\alpha\) and \(\alpha'\) is reached. The total loss of logarithmic width is at most a number that does not depend on \(c_2\). It determines \(K_1\). Then \(c_2\) is chosen small, depending on \(K_1\) and \(U\), so that \(|W|\le s^{-2}\). The norm \(\|u\|_{L^2(d\rho\,d\omega)}\) on a ray is the norm of \(u/r\) in \(L^2(dy)\). In the supremum norm each step costs a fixed factor. The first step, from \(L^2\) to the supremum, costs a power of \(M\), which \(e^{C\sqrt M}\) absorbs, as it does the factor \(|r|\). \hspace*{\fill}$\square$

\textbf{Gluing.} Let \(v\) be the solution of \((h_q-E)v=s\) for a contour \(q\) with a plateau as in Lemma E.10, without a source there. Let \(\hat q\) differ from \(q\) only for \(\frac12\rho_0<\rho<2\rho_0\), with values in the region of Lemma E.10. Then \(v\), replaced there by \(u(\hat q(\rho)\omega)\), solves the equation for \(\hat q\). If \(h_{\hat q}-E\) is invertible, it is \emph{the} solution for \(\hat q\).

\subsection{E.5\enspace What holds at all levels holds on the continuum}

If functions with compact support and functions with an exponential weight show nothing at any level of one electron, they show nothing at all. The zero of the last electron has passed to all levels (Theorem E.4). We carry what is known at the levels to all of \(L^2\).

For a level \(b\) of \(h\) let \(P_b\) be the projection onto its eigenspace.

\medskip\noindent \textbf{Theorem E.11.} Let \(g_1,\dots,g_M\in L^2(\mathbb R^3)\) have compact support, and let \(e^{\kappa|x|}f_i\in L^2(\mathbb R^3)\) for some \(\kappa>0\). If \(\sum_i\langle g_i,P_bf_i\rangle=0\) for every level \(b<0\), then \(\sum_i\langle g_i,f_i\rangle=0\).

The single products need not vanish.

\textbf{The idea.} For one nucleus and one angular momentum the regular radial solution is entire in the energy \(E\). The condition at the levels says that a function of \(E\), analytic near \(E=0\), vanishes at the points \(-Z^2/2n^2\), which accumulate at \(E=0\). Hence it vanishes identically. For several nuclei the variables do not separate. The proof replaces the radial solution by the analytic continuation of the resolvent around \(E=0\). The attraction \(-Z/|x|\) at infinity is essential: the theorem is false for potentials with finitely many levels. It enters in the third row of the table for Lemma E.6.

The proof uses the operator \(h_q\) on a complex contour, with the notation and the lemmas of Section E.4. We write \(k=\sqrt{2E}\).

\subsubsection{E.5.1\enspace No eigenvalue at or above zero}

\medskip\noindent \textbf{Lemma E.12.} Let \(E\ge0\) and let \(\psi\in L^2\) solve \(h\psi=E\psi\). Then \(\psi=0\).

\smallskip\noindent \emph{Proof.} As in the proof for the levels (Section D.1), \(\psi\in H^2\). By Lemma E.9 \(\psi\) is analytic off the nuclei. The complement of the nuclei is connected. Therefore it is enough to show that \(\psi=0\) for \(|x|>R\) and some \(R\).

Let \(v=r\psi(r\omega)\) and \(w=2(U-E)\), so \(v''=(w+r^{-2}\Lambda)v\). Norms and real inner products are those of \(L^2(S^2)\), and primes are derivatives in \(r\). Put
\[
 A=\|v\|^2,\quad B=\|v'\|^2,\quad C=\langle v,\Lambda v\rangle,\quad D=\langle v,v'\rangle,\quad P=\langle v,wv\rangle,\quad Q=\langle v,w'v\rangle .
\]

Then \(A'=2D\), \(D'=B+C/r^2+P\) and \(B'=C'/r^2+P'-Q\). As \(\psi\in H^1\), the functions \(A,B,C/r^2\) are integrable over \(r>R\), and so are \(P\) and \(D/r\). Moreover \(P\le0\). As \(U=-Z/r+O(r^{-2})\) with the corresponding derivative, and \(E\ge0\), there is \(c>0\) with
\[
 \tfrac32w+rw'\le-\tfrac cr,\qquad w+\tfrac r2w'\le-\tfrac cr\qquad(r>R).
\]

\emph{The first function.} Let \(F=B-C/r^2-P-\frac12D/r\). Then
\[
 (rF)'=\tfrac12B+\tfrac12C/r^2-\tfrac32P-rQ\ge0 .
\]

If \(F(r_0)>0\) for some \(r_0\), then \(F\ge r_0F(r_0)/r\) for \(r>r_0\), and \(F\) is not integrable. Thus \(F\le0\).

\emph{The second function.} For \(m\in\mathbb N\) let \(B_m=\|v'+\frac mrv\|^2=B+2mD/r+m^2A/r^2\) and
\[
 H_m=B_m+\big(m(m+1)A-C\big)/r^2-P-\gamma A,\qquad \gamma=a\,r^{-3/2} ,
\]
with a small \(a>0\). The derivative of \(r^{2m+2}H_m\) is \(2r^{2m+1}\) times
\[
 (2m+1)B_m-r\gamma\big(D+\tfrac mrA\big)-P-\tfrac r2Q-\tfrac14\gamma A .
\]

The second term is at most \(r\gamma\sqrt{AB_m}\le\frac12B_m+\frac{a^2}{2r}A\), and \(-P-\frac r2Q\ge\frac crA\). For \(a\) small compared to \(c\) and one, and \(r\ge1\), the derivative is not negative.

\emph{The contradiction.} Suppose \(A(r_1)>0\) for some \(r_1>R\). As \(B_m\ge0\) and \(P\le0\), there is \(m\) with \(H_m(r_1)>0\), and then \(H_m(r)>0\) for all \(r\ge r_1\). The function \(A\ge0\) is integrable, so \(A/r\) does not increase strictly on any half line. Hence there are arbitrarily large \(r\) with \((A/r)'\le0\), that is \(2rD\le A\). At such a point
\[
 H_m-F=\big(2m+\tfrac12\big)\frac Dr+m(2m+1)\frac A{r^2}-\gamma A\le\Big(\frac{m(2m+1)+m+\frac14}{r^2}-\gamma\Big)A ,
\]
and this is not positive for large \(r\). So \(0<H_m(r)\le F(r)\le0\), which is impossible. Hence \(A=0\) for \(r>R\). \hspace*{\fill}$\square$

This is the argument of Fournais and Skibsted (2004, Section 2), for this potential.

\subsubsection{E.5.2\enspace Uniform bounds near the energy zero}

In the rest of this section \(R_0\) is so large that all \(g_i\) are supported in \(\{|x|<R_0\}\). Let \(\theta_1<\theta_2<\dots<\theta_J=\frac\pi2+\delta\) with steps at most \(\pi/4\), and let \(q_j\) be an admissible contour with \(\theta_\infty=\theta_j\). Let \(q_0(\rho)=\rho\). Put
\[
S_j=\{E:\ \theta_1-2\theta_j\le\arg E\le\pi-\theta_1-2\theta_j\}\quad(j\ge1),\qquad S_0=\{\theta_1\le\arg E\le\pi-\theta_1\}.
\]

For \(j\ge1\), (P) holds on \(S_j\) when \(|E|\) is small enough, because \(\theta=\theta_j\) outside a bounded set. Consecutive \(S_j\) overlap in sectors.

\medskip\noindent \textbf{Lemma E.13 (uniform bounds).} For each \(j\ge1\) there are \(\kappa_j,C_j\) such that \(h_{q_j}-E\) is invertible for \(E\in S_j\), \(0<|E|\le\kappa_j\), and
\[
\|(h_{q_j}-E)^{-1}s\|_X\le C_j\|\rho^{1/2}s\|_{L^2}.
\]

The proof is by induction on \(j\). For \(j\ge1\) the step to \(j+1\) is direct, with explicit constants. The first step starts from the real axis and uses Lemma E.12.

\textbf{An identity.} Let \(q=q_{j+1}\), and let \(E_\ast\in S_j\cap S_{j+1}\) be small, with \(|E_\ast|\le\kappa_j\) if \(j\ge1\). Let \(g'\) be a function in \(L^2(B)\), or \(g'=s'_q\) with \(s'\in\mathcal G_3\). By Lemma E.8 and the case \(j\), \(y=(h_q-E_\ast)^{-1}g'\) exists. For \(j=0\) the case \(j\) is the real axis, where \(E_\ast\) is not in the spectrum. Let \(E\in S_{j+1}\), \(E\ne0\) small, \(v\in X\) and \((h_q-E)v=s\). The form is symmetric, so
\[
\iint g'v\,q'=a_q^{E_\ast}(v,y)=a_q^E(y,v)+(E-E_\ast)\iint yv\,q'=\iint ys\,q'+(E-E_\ast)\iint yv\,q' . \tag{E.9}
\]

Let \(R'=\max(R_1,\varepsilon_0^{-2})\) and \(\mu=\log\max(1,\rho/R')\). Then \(\mu=0\) on \(B\) and \(|\mu'|\le\varepsilon_0\rho^{-1/2}\). Since \(\rho\le R'e^\mu\), Lemma E.6 at \(E_\ast\) with this weight gives
\[
\|\rho^{1/2}y\|\le R'\,\|\rho^{-1/2}e^\mu y\|\le C\big(\|e^\mu\rho^{1/2}g'\|+\|y\|_{L^2(B)}\big). \tag{E.10}
\]

The first norm on the right is finite in both cases, because \(\rho^{3/2-m}\) is in \(L^2\) at infinity for \(m\ge3\).

\smallskip\noindent \emph{Proof of Lemma E.13.} \textbf{From \(j\ge1\) to \(j+1\).} Let \(g'\in L^2(B)\). This source lies where \(q_j=q_{j+1}\). By Lemma E.8, \(y\) agrees on \(B\) with the solution for \(q_j\). The bound for \(j\) gives \(\|y\|_{L^2(B)}\le C\|g'\|\), uniformly in \(E_\ast\). We take the supremum over \(\|g'\|\le1\) in (E.9), with (E.10) and \(|q'|\ge1\):
\[
\|v\|_{L^2(B)}\le C_2\big(\|\rho^{1/2}s\|+(|E|+|E_\ast|)\|v\|_X\big) .
\]

Lemma E.6 says \(\|v\|_X\le C_1(\|\rho^{1/2}s\|+\|v\|_{L^2(B)})\). We fix one \(E_\ast\) with \(4C_1C_2|E_\ast|\le1\) and put \(\kappa_{j+1}=|E_\ast|\). For \(|E|\le\kappa_{j+1}\) this gives \(\|v\|_X\le2C_1(1+C_2)\|\rho^{1/2}s\|\). Hence \(h_q-E\) is injective. It has index zero, so it is invertible, with this bound.

\textbf{From \(j=0\) to \(1\).} Let \(q=q_1\).

\emph{Compactness.} Let \(E_n\to0\) satisfy (P), and let \(v_n\in X\) with \(\|v_n\|_X=1\) and \(\|\rho^{1/2}s_n\|\to0\), where \(s_n=(h_q-E_n)v_n\). Then \(\iint s'_q\,v_n\,q'\) does not tend to zero for some \(s'\in\mathcal G_3\). Indeed, a subsequence converges in \(L^2\) on every bounded set to some \(u\), and \(\rho^{-1/2}u\in L^2\). This is local compactness (Lemma A.2) for the functions \(v_n/\rho\) times a cutoff, which are bounded in \(H^1(\mathbb R^3)\) by Hardy's inequality. If all these integrals tend to zero, then \(\iint s'_q\,u\,q'=0\) for all \(s'\in\mathcal G_3\), because \(\rho^{1/2}s'_q\in L^2\). Therefore \(u=0\) by the density of these functions (Section E.4.3), and \(\|v_n\|_{L^2(B)}\to0\) for the subsequence. This contradicts Lemma E.6.

\emph{The solutions at \(it\).} Let \(s'\in\mathcal G_3\) and \(y_t=(h_q-it)^{-1}s'_q\) for small \(t>0\). Then \(t\|y_t\|_X\to0\) as \(t\downarrow0\). Otherwise \(t_n\|y_{t_n}\|_X\ge c>0\) for some \(t_n\downarrow0\). Let \(v_n=y_{t_n}/\|y_{t_n}\|_X\). Its source is \(s'_q/\|y_{t_n}\|_X\), which is at most \(t_n|s'_q|/c\). By Lemma E.8 with the real axis, for all \(s''\in\mathcal G_3\)
\[
\Big|\iint s''_q\,v_n\,q'\Big|\le\frac{t_n}c\,\Big|\iint s''\,(h-it_n)^{-1}s'\Big|\to0 ,
\]
because zero is not an eigenvalue of \(h\) by Lemma E.12. This contradicts the compactness. By (E.10) also \(t\|\rho^{1/2}y_t\|\to0\).

\emph{The bound.} Suppose the claim fails for \(j=1\). Then there are \(E_n\to0\) in \(S_1\) and \(v_n\) with \(\|v_n\|_X=1\) and \(\|\rho^{1/2}s_n\|\to0\), \(s_n=(h_q-E_n)v_n\). We take \(E_\ast=it\) and \(g'=s'_q\) in (E.9). Let first \(n\to\infty\) with \(t\) fixed, then \(t\to0\). The first term on the right tends to zero for each \(t\), and the upper limit of the second is at most \(Ct\|\rho^{1/2}y_t\|\). Thus \(\iint s'_q\,v_n\,q'\to0\) for every \(s'\in\mathcal G_3\), against the compactness. Hence the bound holds, \(h_q-E\) is injective, and with index zero it is invertible. \hspace*{\fill}$\square$

\subsubsection{E.5.3\enspace The continued solution}

Let \(\kappa_0=\min\kappa_j\) and \(0<|E|\le\kappa_0\). Let \(g\) be one of the functions \(g_i\) of the theorem. For real \(x\) we define \(v_E(x)\) by the solution with source \(rg\) for any contour that has \(\theta=0\) near \(\rho=|x|\) and \(\theta_\infty=\theta_j\), where \(E\in S_j\). By Lemma E.8 the value does not depend on the contour or on \(j\). On every ball it is analytic in \(E\) with values in \(L^2\), and for \(0<\arg E<\pi\) it is \(r\,(h-E)^{-1}g\).

\medskip\noindent \textbf{Lemma E.14 (growth).} For \(E\in\bigcup_{j\ge1}S_j\), \(|E|\) small: \(\big\|e^{-C(\sqrt{|x|}+|k||x|)}v_E\big\|_{L^2}\le C\).

\smallskip\noindent \emph{Proof.} Let \(K_2=e^{2\pi/\eta}\), so an admissible contour can turn from \(\theta_1\) to any \(\theta_j\) within \([\rho',K_2\rho']\). Let \(q^{(1)}\) do this with \(\rho'=\rho_*=\varepsilon_1/(K_2|E|)\) and \(q^{(2)}\) with \(\rho'=\rho_*/(K_1^2K_2)\). Both have turned by \(\rho=\varepsilon_1/|E|\), so they satisfy (P), and for small \(|E|\) they start to turn beyond \(R_1\). On \(B\) their solutions agree with the one for \(q_j\), so by Lemmas E.13 and E.6 they are bounded in \(X\) uniformly in \(E\). If \(2K_1R_0\le|x|\le\rho_*/K_1\), then \(q^{(1)}\) has a plateau around \(|x|\). If \(|x|\ge\rho_*/K_1\), then \(q^{(2)}\) has one. On a plateau around \(|x|\) the norm in \(L^2\) is at most \(C\sqrt{|x|}\) times the norm in \(X\). Hence Lemma E.10 with \(\alpha'=0\) and gluing give the bound. For \(|x|\le2K_1R_0\) we repeat the construction with \(2K_1R_0\) in place of \(R_0\), for which the contours are real there. \hspace*{\fill}$\square$

The function
\[
\varphi_i(E)=\int v_{E}\,f_i\,\frac{dx}{|x|}\qquad(g=g_i)
\]
therefore exists for small \(|E|\). It is a locally uniform limit of the integrals over balls, so it is analytic, and it is bounded for \(\arg E\in[-\pi-\delta,\pi-3\theta_1]\). For \(0<\arg E<\pi\) it is \(\int g_i\,(h-E)^{-1}f_i\), because the resolvent is symmetric for the bilinear product.

\subsubsection{E.5.4\enspace The two sheets}

\medskip\noindent \textbf{Lemma E.15 (two sheets).} Let \(E=|E|e^{i(\pi-\delta)}\) as a complex number, and let \(v_E^a,v_E^b\) be the solutions for the arguments \(\pi-\delta\) and \(-\pi-\delta\). Let \(f\) be the function \(f_i\) that belongs to \(g\). Then \(\int(v_E^a-v_E^b)f\,dx/|x|=O(e^{-c/|k|})\) as \(E\to0\).

\smallskip\noindent \emph{Proof.} For the argument \(\pi-\delta\) we use \(q_1\): \(2\theta_1+\pi-\delta\le\pi-\theta_1\) since \(3\theta_1\le\delta\). For \(-\pi-\delta\) we use \(q^{(1)}\) of Lemma E.14 with \(j=J\): \(2\theta_J-\pi-\delta=\delta\in[\theta_1,\pi-\theta_1]\). The two contours agree for \(\rho\le\rho_*\), and \(E\) is the same number. So \(z=v^a-v^b\) satisfies \(a^E(w,z)=0\) for all \(w\) supported in \(\rho<\rho_*\), and \(\|z\|_X\le C\) on this set.

Let \(w'\) be supported in \(\rho\le\rho_*/4\), \(y=(h_{q_1}-E)^{-1}w'\). By Lemmas E.6 and E.13, \(\|e^{\varepsilon_0\sqrt\rho}y\|_X\le C\|e^{\varepsilon_0\sqrt\rho}\rho^{1/2}w'\|\). Let \(\chi=1\) for \(\rho\le\rho_*/2\), \(\chi=0\) for \(\rho\ge\frac34\rho_*\), \(|\chi'|\le C/\rho_*\). Then
\[
\iint w'zq'=a^E(\chi z,y)-a^E(z,\chi y)=\iint\frac{\chi'}{2q'}\,(z\,\partial_\rho y-y\,\partial_\rho z)=O\big(e^{-\varepsilon_0\sqrt{\rho_*/2}}\big)\,\|e^{\varepsilon_0\sqrt\rho}\rho^{1/2}w'\| .
\]

By duality \(\|e^{-\varepsilon_0\sqrt\rho}\rho^{-1/2}z\|_{L^2(\rho<\rho_*/4)}=O(e^{-\varepsilon_0\sqrt{\rho_*/2}})\). Now we split the integral over real \(x\) at \(2K_1R_0\) and \(\sqrt{\rho_*}\).

\begin{itemize}
\tightlist
\item
  For \(2K_1R_0\le|x|\le\sqrt{\rho_*}\) Lemma E.10 moves the bound for \(z\) to the real axis. It costs a factor of at most \(e^{C\rho_*^{1/4}}\), because \(|k||x|\le C\sqrt{|x|}\) there. Hence this part is \(O(e^{-c\sqrt{\rho_*}})\).
\item
  For \(|x|\le2K_1R_0\) we make the whole comparison of the two contours with \(2K_1R_0\) in place of \(R_0\).
\item
  For \(|x|\ge\sqrt{\rho_*}\) we use Lemma E.14 for each of the two solutions. For small \(|k|\) the growth is at most \(Ce^{\kappa|x|/2}\), and \(e^{\kappa|x|}f\in L^2\). Therefore this part is \(O(e^{-\kappa\sqrt{\rho_*}/4})\).
\end{itemize}

Finally \(\sqrt{\rho_*}=c'/|k|\). \hspace*{\fill}$\square$

\subsubsection{E.5.5\enspace Proof of the theorem}

\textbf{A half plane.} \emph{A bounded function \(f\), holomorphic for \(\operatorname{Re}z>0\), \(|z|>1\) and continuous up to the boundary, with \(|f|\le Ce^{-c|z|}\) for \(\operatorname{Re}z=0\), is zero.} For \(1\le|z|\le R\) we put
\[
 F_R=z\log(R/z)-4z+2z^2/R-\log R .
\]

On the unit half circle \(\operatorname{Re}F_R\) is bounded above, uniformly in \(R\). For \(\operatorname{Re}z=0\) it is at most \(\frac\pi2|z|\). For \(z=Re^{it}\) it is at most \(R(\frac\pi2-4\cos t+4\cos^2t-2)\le0\). Thus \(|f|\,|e^{aF_R}|\) is bounded uniformly in \(R\) for a small \(a>0\), by the maximum principle. At a real \(z>1\) the number \(F_R(z)\) tends to infinity with \(R\). Hence \(f(z)=0\), and \(f=0\). \hspace*{\fill}$\square$

\textbf{Around the negative axis.} We replace \(g_i\) by \(\bar g_i\). Then the assumption is \(\sum_i\int g_i\,P_bf_i=0\) for all levels. Let \(\varphi=\sum_i\varphi_i\). The spectrum of \(h\) below zero consists of the levels. The complex measure \(\mu(\cdot)=\sum_i\int g_i\,1_{(\cdot)}(h)f_i\) is a combination of finite positive measures, by polarization. It vanishes on \((-\infty,0)\) by assumption, and
\[
\varphi(E)=\sum_i\int g_i\,(h-E)^{-1}f_i=\int_{[0,\infty)}\frac{d\mu(\lambda)}{\lambda-E}
\]
is analytic for \(0<\arg E<2\pi\), with \(|E\varphi(E)|\le\sum_i\|g_i\|\|f_i\|\) where \(\mathrm{Re}\,E<0\).

\textbf{All arguments.} Let \(\tilde\varphi\) be the function \(\varphi\) for the functions \(\bar g_i,\bar f_i\). Then \(\varphi(E)=\overline{\tilde\varphi(\bar E)}\). So Section E.5.3, applied to \(\bar g_i,\bar f_i\), continues \(\varphi\) from below through the positive axis with the same bounds as from above. Together with the bound for \(\mathrm{Re}\,E<0\), the function \(k^2\varphi\) of \(k\) is analytic and bounded for
\[
-\tfrac\pi2-\tfrac\delta2\le\arg k\le\tfrac{3\pi}2+\tfrac\delta2,\qquad 0<|k|\le k_0 .
\]

\textbf{The difference.} Let \(d(k)=k^2\big(\varphi(k)-\varphi(e^{i\pi}k)\big)\) for \(|\arg k|\le\frac\pi2+\frac\delta2\). It is analytic and bounded. On the edge \(\arg k=-\frac\pi2-\frac\delta2\) the two arguments of \(E\) are \(-\pi-\delta\) and \(\pi-\delta\), so \(d=O(e^{-c/|k|})\) by Lemma E.15. The other edge is the same for \(\bar g_i,\bar f_i\). We put \(z=(k_0/k)^{\pi/(\pi+\delta)}\). As a function of \(z\), \(d\) is bounded and holomorphic for \(\operatorname{Re}z>0\), \(|z|>1\). For \(\operatorname{Re}z=0\) it is at most \(Ce^{-c|z|}\), because \(1/|k|\ge|z|/k_0\). Hence \(d=0\).

\textbf{Conclusion.} For \(k>0\), \(d(k)/k^2\) is the jump of \(\varphi\) across the positive axis, the limit of \(\varphi(E+i\epsilon)-\varphi(E-i\epsilon)\) for \(\epsilon\downarrow0\). On all of \((0,\infty)\) this limit exists, locally uniformly, and is real analytic in \(E\), as shown next. It is zero near \(0\), so it is zero on \((0,\infty)\). For \(0<a<b\)
\[
\int_a^b\big(\varphi(E+i\epsilon)-\varphi(E-i\epsilon)\big)\,dE=2i\int_{[0,\infty)}\Big(\arctan\frac{b-\lambda}\epsilon-\arctan\frac{a-\lambda}\epsilon\Big)\,d\mu(\lambda) .
\]

The left side tends to zero for \(\epsilon\downarrow0\), because the jump tends to zero uniformly on \([a,b]\). The bracket is at most \(\pi\). It tends to \(\frac\pi2(\operatorname{sign}(b-\lambda)-\operatorname{sign}(a-\lambda))\), and this function tends to \(\pi\) for \(\lambda>0\) and to zero for \(\lambda=0\), when \(a\downarrow0\) and \(b\to\infty\). Therefore \(\mu((0,\infty))=0\). By Lemma E.12 zero is not an eigenvalue, so \(\mu(\{0\})=0\). On \((-\infty,0)\) the measure is zero by assumption. Thus \(\mu(\mathbb R)=\sum_i\int g_if_i\) is zero.

\textbf{Positive energies.} We fix \(E_0>0\) and a small \(\vartheta>0\), and let \(q\) be a contour with \(\theta=\vartheta\) for \(\rho\ge2R_0\). For \(E\) near \(E_0\) we have \(0<2\vartheta+\arg E<\pi\), so \(h_q-E\) is Fredholm of index zero by the coercive estimate. For \(\arg E>0\) it is invertible, and for \(s,s'\in\mathcal G\) Lemma E.8 with the real axis gives \(\iint s'_q(h_q-E)^{-1}s_q\,q'=\iint s'(h-E)^{-1}s\). By Lemma E.12 \(E_0\) is not an eigenvalue of \(h\), so \((i\epsilon)^m(h-E_0-i\epsilon)^{-1}\to0\) strongly as \(\epsilon\downarrow0\), for every \(m\ge1\). Hence the leading coefficient of a pole of order \(m\) of \((h_q-E)^{-1}\) at \(E_0\) has zero matrix elements between the functions \(s'_q\) and \(s_q\). These are dense by Lemma E.7, so the coefficient is zero. Hence there is no pole. We define \(v_E\) as in Section E.5.3, now with \(\theta_\infty=\vartheta\). For every \(R\) the restriction of \(v_E\) to \(\{|x|<R\}\) is analytic near \(E_0\) with values in \(L^2\). For this we take contours that are real for \(\rho\le R\). By Lemma E.8 the neighborhood of \(E_0\) is the same for all \(R\).

In Lemma E.10 a rotation by \(\vartheta\) takes at most \(1+C\vartheta\sqrt M\) steps. So at real \(x\) with \(|x|\ge2K_1R_0\) the growth of \(v_E\) is at most a power of \(|x|\) times \(e^{C\vartheta(\sqrt{|x|}+|k||x|)}\), with \(C\) independent of \(\vartheta\). For smaller \(|x|\) we take a contour that is real there, as in Lemma E.14. For \(\vartheta\) small, depending on \(E_0\) and \(\kappa\), the growth is at most \(Ce^{\kappa|x|/2}\). Hence the integrals of \(v_Ef_i/|x|\) over \(\{|x|<R\}\) are analytic near \(E_0\), and they converge uniformly for \(R\to\infty\). Their limit is analytic. Therefore \(\varphi\) has a limit from above the axis near \(E_0\), locally uniform and real analytic. The limit from below is its mirror image. \hspace*{\fill}$\square$

\section{Appendix F: A nucleus away from the zero makes the zero impossible}\label{app-F}

This appendix proves the statement of Section 3.6 and completes the proof of positivity.

\textbf{Main statement.} Let \(E_N<E_{N-1}\). The density of every pure or mixed ground state has a continuous representative that is positive at every point (Theorem F.6).

\textbf{Outline of the proof.} In Section F.1 some nucleus is away from the origin, and we suppose that all chains of some eigenfunction are zero there. We measure the order of the zero by integrals against \(e^{-\kappa|y|}\) times a polynomial, as \(\kappa\) grows. The derivative and the pull of the nuclei give two linear relations between the leading coefficients of these integrals. Both pass from the levels to the whole derivative by Theorem E.11. Together they raise the order of the zero without end, and an eigenfunction with a zero of every order is zero. The one exception, nuclei on a line through the origin, is removed by a symmetry of the line. Section F.2 puts Appendices A to F together.

\subsection{F.1\enspace A zero on all levels is impossible}

If the zero of the last electron passes to all its levels, no nucleus is off the origin. Chains and symmetries are those of Section E.3, and \(h=-\frac12\Delta-V\) with \(V(y)=\sum_aZ_a/|y-R_a|\).

\medskip\noindent \textbf{Theorem F.1.} Let some \(R_a\ne0\), and let \(b<0\) and an open set \(\mathcal O\subset\mathbb R^3\) have the property in Theorem E.4: for every \(n\in\mathcal O\) there are orthonormal \(e,f\perp n\) and \(A\in W_b\), \(A\ne0\), such that for \(\zeta=e+if\) and for \(\zeta=e-if\) the following holds. For every symmetry \(S\) with \(SA\ne0\) there is \(u\in W_b\) with \(Su\ne0\) such that all chains of \(Su\) are zero at the origin. Then \(\mathcal O\) is empty.

\textbf{The idea.} Integrals of a chain against \(e^{-\kappa|y|}\) times a polynomial measure its zero at the origin for \(\kappa\to\infty\). The derivative \(\partial_\zeta u\) of a chain is not in any level. But chains are its projections to the levels, and by Theorem E.11 this is enough. Thus two relations between the leading coefficients of these integrals pass from the levels to \(\partial_\zeta u\). They show that a zero of all chains has a higher and higher order, and then the chains are zero. The only exception is that all nuclei lie on one line through the origin. There a complex reflection at the line is a symmetry that removes it.

\textbf{The choice of \(n\).} Suppose that \(\mathcal O\) is not empty. Almost every \(n\) has the following properties, so we choose \(n\in\mathcal O\) with them. For all \(R_a\ne0\) and all \(R_b\ne0\), \(b\ne a\): \(n\cdot R_a\ne0\), \(R_a\) is not parallel to \(n\), and \(R_a/|R_a|^2-R_b/|R_b|^2\) is not parallel to \(n\). Only the direction of \(n\) matters, so let \(|n|=1\). We fix \(\zeta=e+if\) until Section F.1.4.

\subsubsection{F.1.1\enspace Moments}

\textbf{Coordinates.} Let \(\xi=\zeta\cdot y\), \(\eta=\bar\zeta\cdot y\), \(t=n\cdot y\). Then \(|y|^2=\xi\eta+t^2\), \(\Delta=4\partial_\xi\partial_\eta+\partial_t^2\) and \(\partial_\zeta=2\partial_\eta\). Near the origin \(V=Z/|y|+V_0\), where \(Z\ge0\) is the charge at the origin and \(V_0\) has a convergent expansion in monomials.

\textbf{Moments.} Let \(\chi\) be a cutoff to a small ball that depends only on \(|y|\), and
\[
I_{ijkq}(\kappa;u)=\int|y|^{q-1}e^{-\kappa|y|}\,\chi\,\xi^i\eta^jt^k\,u\,dy .
\]

Then \(I_{ijkq}'=-I_{ijk,q+1}\). If \((h+c)u=F\) near the origin, we put \(\kappa_c=\sqrt{2c}\). The equation, tested with \(e^{-\kappa|y|}\chi\,\xi^i\eta^jt^k\), gives with \(m=i+j+k\), up to terms that are exponentially small in \(\kappa\),
\[
\tfrac12(\kappa^2-\kappa_c^2)\,I_{ijk0}'+\big((m+1)\kappa-Z\big)I_{ijk0}=I_{ijk1}(F+V_0u)+2ij\,I_{i-1,j-1,k,1}+\tfrac12k(k-1)\,I_{i,j,k-2,1}. \tag{F.1}
\]

The homogeneous solution of (F.1) decays like \(\kappa^{-2(m+1)}\).

\textbf{Orders.} An order is a pair \(N=(N_0,N_1)\) of an even and an odd number with \(|N_0-N_1|=1\), for even and for odd powers of \(t\). We write \(N_k\) for the entry with the parity of \(k\). We say that \(u\) \emph{vanishes below} \(N\) if \(\kappa^{2(m+1)}I_{ijk0}\to0\) whenever \(2j+k<N_k\). The factor \(\xi\) does not count: the order describes the zero of \(u\) on the null line \(\xi=t=0\), not the zero at the origin in \(|y|\). The size that belongs to \(N\) is
\[
I_{ijkq}\sim\kappa^{-(2+2i+k+q+N_k)}. \tag{F.2}
\]

For \(q=0\) this is smaller than the homogeneous solution exactly if \(2j+k<N_k\).

\medskip\noindent \textbf{Lemma F.2 (size).} Let \(hu=bu\) near the origin, \(u\in L^2\), and let \(u\) vanish below \(N\). Then \(I_{ijkq}=O(\kappa^{-(2+2i+k+q+N_k)+1/4})\).

\smallskip\noindent \emph{Proof.} The inequality of Cauchy and Schwarz gives a bound that is too large by a fixed power of \(\kappa\). Equation (F.1) wins a factor \(\kappa^{-2}\) in each step, because a monomial of \(V_0\) raises the exponent by at least the amount by which it changes the order. If \(2j+k<N_k\), we integrate (F.1) from infinity, otherwise from \(\kappa_c\). \hspace*{\fill}$\square$

The same proof is uniform for families \((h+c)v_c=F\) with \(c\to\infty\). The bounds then have a factor \((\kappa/\kappa_c)^{\pm1/4}\). The sign is a plus or a minus, so that the integration from infinity and from \(\kappa_c\) both converge.

\medskip\noindent \textbf{Lemma F.3 (expansion).} An eigenfunction \(u\) is \(\sum_kg_k\) near the origin, with continuous \(g_k\) that are homogeneous of the degree \(k\). Hence \(I_{ijkq}\) has an asymptotic expansion in powers of \(1/\kappa\) with integer exponents. If all moments decay faster than every power, then \(u=0\).

\smallskip\noindent \emph{Proof.} The quadratic map \(\Phi:\mathbb R^4\to\mathbb R^3\) of Kustaanheimo and Stiefel has \(|\Phi(a)|=|a|^2\) and \(\Delta(u\circ\Phi)=4|a|^2(\Delta u)\circ\Phi\). So \(\tilde u=u\circ\Phi\) is bounded and solves
\[
\Delta\tilde u=-8\big(Z+|a|^2(V_0\circ\Phi+b)\big)\tilde u
\]
off the point \(a=0\), hence also across it. The coefficient is analytic, so \(\tilde u\) is analytic. The part of degree \(2k\) of its power series is \(g_k\circ\Phi\). If all moments decay fast, then every \(g_k\) is orthogonal to all polynomials on the sphere, and \(g_k=0\). Hence \(u=0\) near the origin, and everywhere, since \(u\) is analytic off the nuclei. \hspace*{\fill}$\square$

\textbf{Leading coefficients.} By Lemmas F.2 and F.3 the limit
\[
L_{ijkq}(u)=\lim_{\kappa\to\infty}\kappa^{2+2i+k+q+N_k}I_{ijkq}(\kappa;u)
\]
exists for every eigenfunction \(u\) that vanishes below \(N\): the exponents in the expansion are integers, so the loss of \(1/4\) does not matter. The leading terms of \(I'=-I_{q+1}\) and of (F.1) give
\[
\begin{aligned}
L_{ijk,q+1}&=(2+2i+k+q+N_k)L_{ijkq},\\
\tfrac12(2j+k-N_k)L_{ijk0}&=2ij\,L_{i-1,j-1,k,1}+\tfrac12k(k-1)L_{i,j,k-2,1}.
\end{aligned} \tag{F.3}
\]

By induction \(L_{ijkq}=0\) if \(2j+k<N_k\). If \(L_{ijk0}=0\) for all \(i,j,k\) with \(2j+k=N_k\) and \(k\) of one parity, then \(u\) vanishes below the order with this entry raised by \(2\).

\subsubsection{F.1.2\enspace Two relations}

Let all chains of some eigenfunction vanish below \(N\), and let \(u\) be one of these chains, in the level \(b'\). Then
\[
(h-b')\,\partial_\zeta u=(\partial_\zeta V)\,u . \tag{F.4}
\]

For large \(c\) let \(v_c=(h+c)^{-1}\partial_\zeta u\) and \(\phi_c=\partial_\zeta u-(b'+c)v_c\). By (F.4), \((h+c)\phi_c=(\partial_\zeta V)u\): the right side does not depend on \(c\). Since \(\zeta\) is a null vector, \((h+c)(\xi u)=(b'+c)\xi u-\partial_\zeta u\). Therefore \(v_c=(b'+c)(h+c)^{-1}(\xi u)-\xi u\), and this decays exponentially.

\medskip\noindent \textbf{Lemma F.4 (from the levels to \(v_c\)).} \(v_c\) vanishes below \(N\) for all large \(c\). Let
\[
T(w)=\sum_xa_x\lim_{\kappa\to\infty}\kappa^{2(m_x+1)}I_x(\kappa;w)
\]
be a finite sum over \(x=(i,j,k)\), \(q=0\), with \(2j+k=N_k\) and \(m_x=i+j+k\), and let \(T\) be zero on all chains. Then \(T(v_c)\) exists and is zero for all large \(c\).

\smallskip\noindent \emph{Proof.} The argument for \(T\) also shows the first claim: we use it for one monomial with \(2j+k<N_k\) after the other, in the order of \(2j+k\). Thus let \(v_c\) vanish below \(N\). By (F.1) with \(F=\partial_\zeta u\) the derivative of \(\kappa^{2(m+1)}I_{ijk0}(\kappa;v_c)\) is integrable at infinity, so the limits in \(T(v_c)\) exist.

The projection of \(\partial_\zeta u\) to a level is a chain, so \(T\) is zero on it. We take numbers \(c_i\) and \(\alpha_i\) with \(\sum_i\alpha_i(-c_i)^k=0\) for \(0\le k<M\), and put \(u_k=\sum_i\alpha_i(-c_i)^kv_{c_i}\) for \(k\le M\). Then \(hu_k=u_{k+1}\) for \(k<M\), since \(hv_c=\partial_\zeta u-c\,v_c\). These equations and (F.1) show, as in Lemma F.2, that \(|T(u_0)|\le C\sum_{k\le M}\|u_k\|\) with norms in \(L^2\) on a ball, if \(M\) is large enough. The projections \((P_{b''}u_0,\dots,P_{b''}u_M)\) to a level \(b''\) satisfy the same equations, and \(P_{b''}u_0\) is a multiple of a chain. By Theorem E.11 and the theorem of Hahn and Banach, \((u_0,\dots,u_M)\) is on this ball a limit in \(L^2\) of sums of such projections. Hence \(T(u_0)=0\).

This holds for all such \(\alpha\), so the function \(c\mapsto T(v_c)\) is a polynomial. By the uniform form of Lemma F.2 it tends to zero as \(c\to\infty\). So it is zero. \hspace*{\fill}$\square$

\textbf{Relation 1 (one more factor \(\xi\)).} If \(\sum_xa_xL_x(u)=0\) for all chains \(u\), with \(2j+k=N_k\) and \(q=0\) in all terms, then also, for all chains,
\[
\sum_{x=(i,j,k)}\frac{a_x}{2(i+j+k+1)}\,L_{i+1,j,k,0}(u)=0 .
\]

\smallskip\noindent \emph{Proof.} Equation (F.1) for \(u\) and the monomial \(\xi^{i+1}\eta^jt^k\), minus (F.1) for \(\xi u\) and \(\xi^i\eta^jt^k\), is
\[
\kappa I_{i+1,j,k,0}(u)=I_{ijk1}(\partial_\zeta u)+2j\,I_{i,j-1,k,1}(u) .
\]

The last term is of lower order, since \(2(j-1)+k<N_k\). With \(I_{ijk0}'=-I_{ijk1}\) this gives \(\lim\kappa^{2(m+1)}I_{ijk0}(\partial_\zeta u)=L_{i+1,j,k,0}(u)/(2(m+1))\). Hence the sum is \(T(\partial_\zeta u)\). By Lemma F.4 it is \(T(\phi_c)\) for all large \(c\), and \(T(\phi_c)\to0\) as \(c\to\infty\) by the uniform form of Lemma F.2. \hspace*{\fill}$\square$

Let \(\sum w_{abd}\,\xi^a\eta^bt^d\) be the expansion of \(\partial_\zeta V_0\).

\textbf{Relation 2 (balance).} Let \(k\in\{0,1\}\) and \(k<N_k\). For all \(m\) and all chains \(u\) we have
\[
\sum_{b,d\ge0,\;N_{k+d}+d=N_k}w_{0bd}\,L_{m,b,k+d,1}(u)=0 .
\]

\smallskip\noindent \emph{Proof.} The left side is the leading coefficient \(\mu\) of \(I_{m0k1}\big((\partial_\zeta V_0)u\big)\). The other part \(-Z\xi|y|^{-3}u\) of \((\partial_\zeta V)u\) is smaller: \(I_{m,0,k,q+3}(\xi|y|^{-3}u)=I_{m+1,0,k,q}(u)\), and for \(k<N_k\) the two leading coefficients of \(I_{m+1,0,k,q}(u)\) are zero by (F.1). Now \(g=I_{m0k0}(\phi_c)\) solves (F.1) without the last two terms, since \(\xi^mt^k\) is harmonic. With \(\gamma=m+k+1\) and \(s=3+2m+k+N_k\), which is larger than \(2\gamma\),
\[
\tfrac12(\kappa^2-\kappa_c^2)g'+\gamma\kappa g=\mu\kappa^{-s}+E,\qquad |E|\le\delta\,\kappa^{-s}\,\kappa/\kappa_c,\qquad \kappa^{2\gamma}g\to0 .
\]

Here \(E\) consists of \(Zg\), \(I_{m0k1}(V_0\phi_c)\), the part with \(-Z\xi|y|^{-3}u\) and the rest of \(I_{m0k1}((\partial_\zeta V_0)u)\), and \(\delta\to0\) as \(c\to\infty\). If \(|\mu|>\delta s/(s-2\gamma)\), then with a suitable \(w\ge0\) the function \((\kappa^2-\kappa_c^2)^\gamma\big(\mathrm{Re}(\bar\mu g)-w\kappa^{-s}\big)\) is strictly increasing. But it is zero at \(\kappa_c\) and tends to zero at infinity. Therefore \(|\mu|\le\delta s/(s-2\gamma)\) for every \(c\), and \(\mu=0\). \hspace*{\fill}$\square$

\textbf{The coefficients.} On \(\xi=0\) one has \(|y-R|^2=|R|^2\big(1-\mu\eta-\tau t+t^2/|R|^2\big)\) with \(\mu=\xi(R)/|R|^2\) and \(\tau=2t(R)/|R|^2\). With the coefficients \(c_b>0\) of \((1-x)^{-3/2}=\sum c_bx^b\)
\[
w_{0b0}=c_b\sum_{R_a\ne0}\frac{Z_a}{|R_a|}\mu_a^{b+1},\qquad w_{0b1}=(b+1)c_{b+1}\sum_{R_a\ne0}\frac{Z_a}{|R_a|}\mu_a^{b+1}\tau_a . \tag{F.5}
\]

\subsubsection{F.1.3\enspace A higher order}

Let \(N^{(k)}\) be the order with the entry \(k\) at the parity of \(k\) and \(k+1\) at the other: \((0,1),(2,1),(2,3),(4,3),\dots\) To pass from \(N^{(k)}\) to \(N^{(k+1)}\) we need \(L_{ijl0}=0\) for \(2j+l=k\). Since \(t^2=|y|^2-\xi\eta\), it is enough to have this for \(l=\varepsilon\), where \(\varepsilon\in\{0,1\}\) has the parity of \(k\), and \(j=\rho=(k-\varepsilon)/2\). By (F.3), \(L_{m,\rho+s,\varepsilon,0}\) is a positive multiple of \(L_{m-s,\rho,\varepsilon,0}\), and it is zero for \(s>m\).

\textbf{From \(N^{(0)}\) to \(N^{(1)}\).} Let every chain be zero at the origin. Then \(L_{0000}=0\) on all chains. Relation 1 gives \(L_{m000}=0\) for all \(m\), by induction.

\textbf{From \(N^{(k)}\) to \(N^{(k+1)}\), \(k\ge2\).} In Relation 2 with the exponent \(\varepsilon\) of \(t\) only \(d=0\) occurs. Thus for all \(m\)
\[
\sum_{s\le m}(\text{positive number})\;w_{0,\rho+s,0}\;L_{m-s,\rho,\varepsilon,0}=0 .
\]

If \(w_{0,\rho+s,0}\ne0\) for some \(s\), the first such \(s\) gives \(L_{m,\rho,\varepsilon,0}=0\) for all \(m\) by induction. If all of these numbers were zero, then by (F.5) and the determinant of Vandermonde \(\sum Z_a/|R_a|=0\) over the nuclei with the same \(\mu_a\ne0\). This is impossible for positive charges, and \(\mu_a\ne0\) since \(R_a\) is not parallel to \(n\).

Hence if all chains vanish below \(N^{(2)}\), then they vanish below every order, and they are zero by Lemma F.3.

\textbf{At \(N^{(1)}=(2,1)\).} Here Relation 2 with \(k=0\) has the terms \(d=0\) and \(d=1\). Put
\[
\begin{gathered}
\alpha=\sum_m\frac{L_{m100}}{4^mm!(m+1)!}x^m,\qquad \beta=\sum_m\frac{L_{m010}}{4^mm!(m+1)!}x^m,\\
p=\sum_s(s+1)w_{0,s+1,0}\,x^s,\qquad q=\sum_sw_{0s1}x^s .
\end{gathered}
\]

Then Relation 2 is \(p\alpha+q\beta=0\). Relation 1 turns \(\alpha,\beta\) into multiples of their derivatives, so \(p\alpha'+q\beta'=0\) too. Hence \((pq'-p'q)\beta=0\). If \(\beta=0\) for all chains, then all chains vanish below \(N^{(2)}\), and they are zero. Otherwise \(q=Cp\) with a number \(C\), since \(p\ne0\) as above. That is
\[
\sum_{R_a\ne0}\frac{Z_a}{|R_a|}\,\mu_a^{b+1}(\tau_a-C\mu_a)=0\quad\text{for all }b\ge0 .
\]

The \(\mu_a\) are distinct and not zero, so \(2t(R_a)=C\,\xi(R_a)\) for all \(R_a\ne0\). Since \(t(R_a)\ne0\), the vector \(R_b-\frac{t(R_b)}{t(R_a)}R_a\) is annihilated by \(t\) and \(\xi\), so it is zero. This proves:

\medskip\noindent \textbf{Proposition F.5.} If \(u\ne0\) is an eigenfunction and all its chains are zero at the origin, then they vanish below \((2,1)\), some chain \(G\) has \(L_{m010}(G)\ne0\) for some \(m\), and all nuclei lie on one line through the origin.

The property in the theorem with the identity as the symmetry gives such a \(u\). So all nuclei lie on one line through the origin.

\subsubsection{F.1.4\enspace All nuclei on one line}

Let \(e_0\) be a unit vector on the line, and \(e_1,e_2,e_0\) orthonormal, with the coordinates \(\xi_0=(e_1+ie_2)\cdot y\), \(\eta_0=\bar\xi_0\), \(t_0=e_0\cdot y\). Let \(T_\theta\) be the reflection at a plane through the line with \(\xi_0\circ T_\theta=e^{i\theta}\eta_0\) and \(t_0\circ T_\theta=t_0\). It takes every level to itself.

\textbf{The complex reflection.} Each level has finite dimension, so for \(u\) in a level \(u\circ T_\theta=\sum_me^{im\theta}w_m\), a finite sum with \(w_m\) in the level. For a number \(z\ne0\) we put \(\sigma u=\sum_mz^mw_m\): this is the value of \(u\circ T_\theta\) at \(e^{i\theta}=z\). In detail, we take a linear functional \(\Lambda\) on the functions of \(\theta\) with \(\Lambda(e^{im\theta})=z^m\), and \(\sigma u(y)=\Lambda(\theta\mapsto u(T_\theta y))\). Then \(\sigma\) takes levels to levels, \(\sigma^2=1\) on them, and \(\sigma u(0)=u(0)\). Formally \(\sigma\) takes \(\xi_0,\eta_0,t_0\) to \(z\eta_0,z^{-1}\xi_0,t_0\).

\textbf{The choice of \(z\).} We write \(\xi=P\xi_0+Q\eta_0+\zeta_0t_0\). Here \(4PQ+\zeta_0^2=0\), because \(\zeta\) is a null vector, and \(\zeta_0=\zeta\cdot e_0\ne0\), because \(e_0\) is not parallel to \(n\). Hence \(z=Q/P\) is possible, and \(\sigma\) fixes \(\xi\). From \(\zeta\cdot n=0\) one finds that it takes \(t\) to
\[
-t+\frac{2\,n\cdot e_0}{\zeta_0}\,\xi . \tag{F.6}
\]

\textbf{\(S=\tfrac12(1+\sigma)\) is a symmetry.} For real \(\theta\), \(P_{b''}\big((\zeta\cdot T_\theta y)^k\,u\circ T_\theta\big)=\big(P_{b''}(\xi^ku)\big)\circ T_\theta\). Both sides are trigonometric polynomials in \(\theta\), and \(\Lambda\) gives \(P_{b''}(\xi^k\sigma u)=\sigma P_{b''}(\xi^ku)\). By (E.8), \(\sigma\) fixes all chains of \(Su\).

\textbf{A chain \(G\) with \(\sigma G=G\) has \(L_{m010}(G)=0\) at the order \((2,1)\).} We apply \(\Lambda\) to the moment of \(G\circ T_\theta\) with \(\xi^mt\), and move \(T_\theta\) to the monomial. By (F.6)
\[
2\,I_{m010}(\kappa;G)=\frac{2\,n\cdot e_0}{\zeta_0}\,I_{m+1,0,0,0}(\kappa;G) .
\]

By (F.2) the right side is of the size \(\kappa^{-(2m+6)}\), while the left side has the leading term \(2L_{m010}\,\kappa^{-(2m+4)}\).

With the proposition this shows \(SA=0\): otherwise there is \(u\in W_b\) with \(Su\ne0\) whose chains all are zero at the origin, and some chain of \(Su\) has \(L_{m010}\ne0\). Therefore \(\sigma A=-A\).

\textbf{Both null vectors.} The same holds for \(\bar\zeta\), with \(z'=1/\bar z\) and a map \(\sigma'\). Suppose \(|z|=1\), that is \(|P|=|Q|\). We write \(t=\tau\xi_0+\bar\tau\eta_0+(n\cdot e_0)t_0\) and \(X=\tau Q+\bar\tau P\). From \(\zeta\cdot n=0\) we have \(X=-\tfrac12(n\cdot e_0)\zeta_0\), and \(|P|=|Q|\) gives \(X^2\,\bar P\bar Q=|P|^2|X|^2\ge0\). But \(X^2\bar P\bar Q=-\tfrac1{16}(n\cdot e_0)^2|\zeta_0|^4<0\). Thus \(|z|\ne1\), and \(z^m\ne z'^m\) for \(m\ne0\).

\textbf{The end.} \(\sigma A=-A=\sigma'A\) gives \(\sum_m(z^m-z'^m)w_m=0\) with \(A\circ T_\theta=\sum_me^{im\theta}w_m\). We evaluate this at \(T_\theta y\), where \(w_m(T_\theta y)=e^{-im\theta}w_m(T_0y)\): since the \(e^{im\theta}\) are independent, \(w_m=0\) for \(m\ne0\). Hence \(A\circ T_\theta=w_0\) for all \(\theta\). Every \(y\) is fixed by some \(T_\theta\), so \(A=w_0\) and \(\sigma A=A\). Hence \(A=0\), a contradiction. \hspace*{\fill}$\square$

\subsection{F.2\enspace The density of a ground state is positive}

We put the parts together. The density of a ground state has no zero.

\medskip\noindent \textbf{Theorem F.6.} Let \(E_N<E_{N-1}\), \(N\ge1\). Every density of ground states has a representative that is regular, as in Proposition A.6, and positive at every point.

\textbf{The idea.} Suppose that the density is zero at a point. Then a ground state vanishes there. Let its electrons leave one after the other. The others keep the zero, until one electron is left in the field of the nuclei. For one electron the zero passes to all energy levels at once, and this is impossible.

\subsubsection{F.2.1\enspace From the density to a wavefunction}

Let \(\rho=\sum_kw_k\rho_k\) be the regular representative of the density, with ground states \(\Psi_k\) and weights \(w_k\ge0\) of sum one. Suppose \(\rho(p)=0\) for some \(p\). Some \(w_k\) is positive, and this \(\Psi=\Psi_k\) vanishes at \(p\) by Proposition A.6.

By Proposition A.9 \(N\ge3\), and the molecule is not a single nucleus at \(p\). So some nucleus is not at \(p\). By Theorem A.1 \(\Psi\) is a localized eigenstate. A translation moves \(p\) to the origin.

\subsubsection{F.2.2\enspace Electrons leave until one or two stay}

\medskip\noindent \textbf{Lemma F.7 (descent).} Let a localized eigenstate of at least three electrons vanish at \(p\). Then there is a localized eigenstate of at least three electrons that vanishes at \(p\) and has escape data for which one or two electrons stay.

\smallskip\noindent \emph{Proof.} We use induction on the number \(n\) of electrons. We take escape data of the eigenstate (Theorem B.1), and let \(q<n\) be the number of electrons that stay.

\begin{itemize}
\tightlist
\item
  The case \(q=0\) does not occur, because at least two electrons never leave all together (Theorem C.8).
\item
  If \(q\ge3\), the ion at infinity (Lemma B.6) is a localized eigenstate of \(q\) electrons that vanishes at \(p\). We use the induction hypothesis for it.
\item
  If \(q\) is one or two, the eigenstate itself is as claimed. \hspace*{\fill}$\square$
\end{itemize}

\subsubsection{F.2.3\enspace One electron}

By Proposition D.15 the eigenstate of the lemma gives a formal solution at some level \(b<0\) of one electron. This is a series in the inverse distance of the electrons that leave, whose coefficients are functions of the last electron and are zero at the origin. The first coefficient is an eigenfunction of \(h=-\frac12\Delta-V\) with the energy \(b\).

The formal solution leads from the level \(b\) to every other level of \(h\): for an open set of directions there are complex vectors \(\zeta\) and eigenfunctions such that all derivatives along \(\zeta\), each followed by the projection to a level, give functions that are zero at the origin. This is Theorem E.4. If some nucleus is not at the origin, Theorem F.1 shows that this is impossible. Hence \(\rho\) has no zero. \hspace*{\fill}$\square$

\section{Appendix G: The potential of a positive density}\label{app-G}

This appendix proves Theorem 2 and with it the statements of Section 4.

\textbf{Main statement.} Let \(\rho\) be positive and regular, as in Theorem 2. The least kinetic energy of the density matrices with the density \(\rho\) is attained (Theorem G.1). The orbitals of a minimizer satisfy Schrödinger equations with one common potential \(v\) (Theorem G.3), \(v+V\) is bounded on compact sets, and \(v\) is smooth off the nuclei (Theorem G.5). The potential \(v\) lies in \(\mathcal C\), the minimizer is a ground state in \(v\), and every potential in \(\mathcal C\) that represents \(\rho\) equals \(v\) up to a constant (Theorem G.6).

\textbf{Outline of the proof.} In Section G.1 we minimize the kinetic energy at the fixed density and then vary the density by a small relative amount. Mixtures make the least kinetic energy convex, and it stays below one bound for all small variations, so a linear functional touches it from below at \(\rho\). In Section G.2 we exchange small amounts of occupation between orbitals. The functional then gives one equation for all orbitals and a lower bound for the energy of every other orbital, and the sum of the equations turns the functional into an integral against a potential. In Section G.3 the lowest orbital has no zero. Dividing by it, in effect, removes the potential from the equations, and the equations that remain give bounded gradients. In Section G.4 a cutoff carries the lower bound to the closed energy form, so the minimizer is a ground state. Two potentials with the density \(\rho\) share this ground state, and finitely many orbitals, one of them without zeros, show that the potentials differ by a constant.

\subsection{G.1\enspace The least kinetic energy is attained and has a supporting functional}

This appendix goes from a density to its potential, and the interacting electrons do not occur in it. Throughout this section \(\rho\) is a continuous positive function on \(\mathbb R^3\) with integral \(N\ge1\) and \(\sqrt\rho\in H^1\).

A \emph{density matrix} of \(N\) electrons is \(\gamma=\sum_in_i|\varphi_i\rangle\langle\varphi_i|\) with orthonormal functions \(\varphi_i\in L^2(\mathbb R^3)\), the \emph{orbitals}, and occupations \(0\le n_i\le2\) with sum \(N\). Its density is \(\sum_in_i\varphi_i^2\), and its kinetic energy is \(\frac12\sum_in_i\int|\nabla\varphi_i|^2\). An orbital is \emph{occupied} if \(n_i\ne0\). All functions are real here. Section G.4.6 treats complex orbitals.

A \emph{variation} of \(\rho\) is a bounded function \(u\) with a weak gradient and \(\int\rho|\nabla u|^2<\infty\). Its size is \(\|u\|=\|u\|_\infty+(\int\rho|\nabla u|^2)^{1/2}\).

\medskip\noindent \textbf{Theorem G.1.} The least kinetic energy \(T\) of all density matrices with the density \(\rho\) is finite and attained. There is a linear functional \(\ell\) on the variations with \(\ell(1)=0\), \(|\ell(u)|\le C\|u\|\) and
\[
T'\ge T+\ell(u)
\]
for every variation \(u\ge-1\) with \(\int\rho u=0\) and every density matrix with the density \(\rho(1+u)\) and the kinetic energy \(T'\).

\subsubsection{G.1.1\enspace Factors}

Let \(U\) be a function on \(\mathbb R^3\) with values in a Hilbert space \(H\) and
\[
\Big\|\int\kappa\,U\Big\|^2\le2\int\kappa^2\qquad(\kappa\in L^2(\mathbb R^3)). \tag{G.1}
\]

It is a \emph{factor} with the density \(|U|^2\) and the kinetic energy \(\frac12\int|\nabla U|^2\).

\begin{itemize}
\tightlist
\item
  \emph{From \(\gamma\) to a factor.} \(U=(\sqrt{n_i}\,\varphi_i)_i\) is a factor with the density and the kinetic energy of \(\gamma\). After a rotation of \(H\) it is the kernel \(U(x)(y)\) of the square root of \(\gamma\), with \(H=L^2(\mathbb R^3)\). This kernel is symmetric in \(x\) and \(y\).
\item
  \emph{From a factor to \(\gamma\).} The Gram operator \(h\mapsto\int\langle U,h\rangle U\) on \(H\) is compact and symmetric. Let \(b_i\) be an orthonormal basis of eigenvectors. The functions \(\langle b_i,U\rangle\) are orthogonal in \(L^2(\mathbb R^3)\), and by (G.1) the squares of their norms are at most two. After normalization they are the orbitals of a density matrix with the density \(|U|^2\). Its trace is \(\int|U|^2\), and its kinetic energy is that of \(U\).
\item
  \emph{Convex combinations.} For factors \(U\), \(U'\) and \(0\le\lambda\le1\) the pair \((\sqrt\lambda\,U,\sqrt{1-\lambda}\,U')\) is a factor. Its density and its kinetic energy are the convex combinations.
\end{itemize}

\subsubsection{G.1.2\enspace The least kinetic energy is attained}

Let \(U_k\) be symmetric factors with the density \(\rho\) whose kinetic energies tend to the infimum. A subsequence converges weakly in \(H^1\) to some \(U\). For \(p\in L^2(\mathbb R^3)\) the functions \(\langle U_k,p\rangle\) are bounded in \(H^1\) and at most \(\|p\|\sqrt\rho\). Therefore they converge in \(L^2\), by local compactness (Lemma A.2). By the symmetry of the kernels the vector \(\int p\,U_k\) of \(L^2(\mathbb R^3)\) is this function \(\langle U_k,p\rangle\). Thus \(\int p\,U_k\) converges in norm.

Hence the averages of \(U_k\) over small balls converge in norm at every point. As in the proof of local compactness they differ from \(U_k\) little, uniformly in \(k\), and \(|U_k|^2=\rho\) controls what is far away. Hence \(U_k\to U\) in \(L^2\). Therefore \(|U|^2=\rho\) and (G.1) holds for \(U\), and the kinetic energy of \(U\) is at most the infimum. Section G.1.3 with \(u=0\) shows that the infimum is finite.

\subsubsection{\texorpdfstring{G.1.3 Densities close to \(\rho\)}{G.1.3 Densities close to \textbackslash rho}}

\medskip\noindent \textbf{Lemma G.2.} There is \(B\) such that for every variation \(u\) with \(\|u\|\le\frac12\) and \(\int\rho u=0\) some density matrix has the density \(\rho(1+u)\) and a kinetic energy of at most \(B\).

\smallskip\noindent \emph{Proof.} The function \(f=\sqrt{1+u}\,\sqrt\rho\) is in \(H^1\) with a bound that does not depend on \(u\), and \(f^2=\rho(1+u)\). For wave vectors \(k_1,\dots,k_K\) we consider the \(2K\) functions
\[
a_p\in\big\{K^{-1/2}\cos(k_j\cdot x),\ K^{-1/2}\sin(k_j\cdot x)\big\},\qquad\sum_pa_p^2=1 .
\]

The matrix \(\int\rho\,a_pa_{p'}\) has diagonal elements of at most \(N/K\). By the lemma of Riemann and Lebesgue its other elements are as small as we like, if the vectors \(k_j\), their sums and their differences are long. So for large \(K\) and suitable \(k_j\) this matrix is at most one. Then the matrix \(\int f^2a_pa_{p'}\) is at most \(\frac32\), since \(1+u\le\frac32\). Hence \(U=(a_pf)_p\) satisfies (G.1). Its density is \(f^2\), and \(|\nabla U|^2=|\nabla f|^2+f^2\sum_p|\nabla a_p|^2\). \hspace*{\fill}$\square$

\subsubsection{G.1.4\enspace The linear functional}

For a variation \(u\) let \(Pu=u-\frac1N\int\rho u\), so that \(\rho(1+Pu)\) has the integral \(N\). Let \(\mathcal F(u)\) be the set of the kinetic energies of the density matrices with the density \(\rho(1+Pu)\). By Section G.1.1 these sets are convex in \(u\): if \(T_1\in\mathcal F(u_1)\) and \(T_2\in\mathcal F(u_2)\), then some element of \(\mathcal F(\lambda u_1+(1-\lambda)u_2)\) is at most \(\lambda T_1+(1-\lambda)T_2\). The least element of \(\mathcal F(0)\) is \(T\), and by Section G.1.3 every variation \(u\) of small size has an element of \(\mathcal F(u)\) below \(B\). By the extension theorem of M. Riesz a linear functional \(\ell\) satisfies
\[
T'\ge T+\ell(u)\qquad\text{for all }u\text{ and }T'\in\mathcal F(u).
\]

For constants \(c\) we have \(\mathcal F(c)=\mathcal F(0)\), so \(c\,\ell(1)\le0\) for all \(c\) and \(\ell(1)=0\). For small \(\|u\|\) we have \(\ell(\pm u)\le B-T\), so \(|\ell(u)|\le C\|u\|\). \hspace*{\fill}$\square$

\subsection{G.2\enspace The orbitals satisfy one equation with one potential}

Let \(\rho\), \(T\) and \(\ell\) be as in Section G.1, and let \(\gamma=\sum_in_i|\varphi_i\rangle\langle\varphi_i|\) be a density matrix with the density \(\rho\) and the least kinetic energy \(T\). Let \(F\) be the set of the \(i\) with \(n_i=2\). It is finite.

\medskip\noindent \textbf{Theorem G.3.} Let \(\Delta\rho+4V\rho\) be bounded on compact sets. After a rotation of the orbitals \(\varphi_i\), \(i\in F\), there are numbers \(\varepsilon_i\le\mu\) for the occupied orbitals, with \(\varepsilon_i=\mu\) for \(i\notin F\), such that the function
\[
v=\frac1\rho\Big(\tfrac14\Delta\rho-\tau+e\Big),\qquad \tau=\tfrac12\sum_in_i|\nabla\varphi_i|^2,\qquad e=\sum_in_i\varepsilon_i\varphi_i^2
\]
has the following properties. It is locally integrable and bounded above on every compact set. For all bounded \(a\in H^1\) with compact support
\[
\tfrac12\int\nabla a\cdot\nabla\varphi_i+\int v\,a\,\varphi_i=\varepsilon_i\int a\,\varphi_i , \tag{G.2}
\]
\[
\tfrac12\int|\nabla a|^2+\int v\,a^2\ge\mu\int a^2+\sum_{i\in F}(\varepsilon_i-\mu)\Big(\int a\,\varphi_i\Big)^2 . \tag{G.3}
\]

The rotation of the orbitals with occupation two does not change \(\gamma\).

\subsubsection{G.2.1\enspace Changes of finite rank}

\medskip\noindent \textbf{Lemma G.4.} Let \(\mathcal D\subset L^2(\mathbb R^3)\) be a linear space that contains the occupied orbitals of a density matrix \(\gamma\), and let \(q\) be a symmetric bilinear form on \(\mathcal D\). Suppose that \(\sum_kq(a_k,b_k)\ge0\) for every change \(\sum_k(|a_k\rangle\langle b_k|+|b_k\rangle\langle a_k|)\) of finite rank with \(a_k,b_k\in\mathcal D\) that keeps the trace and the bounds \(0\le\gamma\le2\). Then, after a rotation of the orbitals with occupation two, there are numbers \(\varepsilon_i\le\mu\) for the occupied orbitals, with \(\varepsilon_i=\mu\) for \(i\notin F\), such that for all \(a\in\mathcal D\) the following holds.
\[
q(a,\varphi_i)=\varepsilon_i\langle a,\varphi_i\rangle,\qquad
q(a,a)\ge\mu\|a\|^2+\sum_{i\in F}(\varepsilon_i-\mu)\langle a,\varphi_i\rangle^2 . \tag{G.4}
\]

\smallskip\noindent \emph{Proof.} The occupations below two are at most some \(n_*<2\), since their sum is finite. Let \(\varphi\) be an occupied orbital, and let \(a\in\mathcal D\) be orthogonal to all orbitals with occupation two. We consider the change
\[
t\,\big(|a\rangle\langle\varphi|+|\varphi\rangle\langle a|\big)+s\,\big(|a\rangle\langle a|-\|a\|^2|\varphi\rangle\langle\varphi|\big),\qquad s\ge0 .
\]

It keeps the trace if \(t=0\) or \(a\perp\varphi\). It keeps the bounds if \(s\) and \(t^2/s\) are small: the lower bound because the occupation of \(\varphi\) is positive, and the upper bound because \(\gamma\le n_*\) on the vectors orthogonal to the orbitals with occupation two. So
\[
2t\,q(a,\varphi)+s\,\big(q(a,a)-\|a\|^2q(\varphi,\varphi)\big)\ge0 .
\]

With \(s=Kt^2\), \(K\) large and \(t\to0\) from both sides this gives \(q(a,\varphi)=0\) if \(a\perp\varphi\). With \(t=0\) it gives \(q(\varphi,\varphi)\|a\|^2\le q(a,a)\).

We rotate the orbitals with occupation two so that \(q\) is diagonal on them, and put \(\varepsilon_i=q(\varphi_i,\varphi_i)\). Every \(a\in\mathcal D\) is a combination of the orbitals in \(F\), of \(\varphi_i\) and of a vector that is orthogonal to all of them. Therefore the equation in (G.4) follows from what is shown. The inequality for \(a=\varphi_j\), \(j\notin F\), gives \(\varepsilon_i\le\varepsilon_j\) for all occupied \(i\). Thus all \(\varepsilon_j\) with \(j\notin F\) have the same value \(\mu\). If there are none, let \(\mu=\max\varepsilon_i\). In both cases \(\mu\) belongs to an occupied orbital. We write \(a=\sum_{i\in F}\langle a,\varphi_i\rangle\varphi_i+a'\). Then \(q(a',a')\ge\mu\|a'\|^2\), and the lower bound follows. \hspace*{\fill}$\square$

\textbf{The form.} Let \(\mathcal D\) be the space of all functions in \(H^1\) that are bounded by a multiple of \(\sqrt\rho\). It contains the occupied orbitals, since \(n_i\varphi_i^2\le\rho\). For \(a,b\in\mathcal D\) the function \(ab/\rho\) is a variation. Put
\[
q(a,b)=\tfrac12\int\nabla a\cdot\nabla b-\ell(ab/\rho) .
\]

A change of \(\gamma\) as in the lemma gives a density matrix with the density \(\rho(1+u)\), \(u=2\sum_ka_kb_k/\rho\), and the kinetic energy \(T+\sum_k\int\nabla a_k\cdot\nabla b_k\). Its orbitals are in \(H^1\): with the embedding \(J\) of \(H^1\) in \(L^2\) the new matrix is \(J\Theta J^*\) with a trace class operator \(\Theta\) on \(H^1\), and \(J\Theta J^*f=\nu f\) gives \(f=J(\nu^{-1}\Theta J^*f)\). The kinetic energy is a trace with \(\Theta\), so it does not depend on how the matrix is written as a sum. By Theorem G.1 \(T+\ell(u)\) is at most the new kinetic energy, so \(\sum_kq(a_k,b_k)\ge0\). Hence (G.4) holds for \(q\).

\subsubsection{G.2.2\enspace The kinetic energy and the orbital energies}

\emph{Claim:} \(T\le\sum_in_i\varepsilon_i=\int e\).

If all occupations are zero or two, let \(S=F\) and \(m=0\). Otherwise we fix \(j\) with \(0<n_j<2\), and let \(S\) be a finite set that contains \(F\) and \(j\). We remove the orbitals outside \(S\) from \(\gamma\) and add their occupation \(m=\sum_{i\notin S}n_i\) to \(n_j\). For large \(S\) this is a density matrix. Its density is \(\rho(1+u)\) with \(1+u=\big(\sum_{i\in S}n_i\varphi_i^2+m\varphi_j^2\big)/\rho\). By \(\ell(1)=0\) and the equations \(\frac12\int|\nabla\varphi_i|^2-\ell(\varphi_i^2/\rho)=\varepsilon_i\) the inequality of the tangent functional becomes
\[
T\le\sum_{i\in S}n_i\varepsilon_i+m\,\varepsilon_j .
\]

Let \(S\) grow. Then \(m\to0\), and the claim follows.

\subsubsection{G.2.3\enspace The functional as an integral}

Let \(U=(\sqrt{n_i}\varphi_i)_i\), so \(|U|^2=\rho\), \(\frac12|\nabla U|^2=\tau\) and \(\langle\nabla U,U\rangle=\frac12\nabla\rho\).

\textbf{An upper bound.} For every variation \(\theta\)
\[
\ell(\theta^2)\le\int\theta^2(\tau-e)+\tfrac12\int\theta\,\nabla\theta\cdot\nabla\rho . \tag{G.5}
\]

\smallskip\noindent \emph{Proof.} The equation (G.4) for \(a=\theta^2\varphi_i\) gives \(\ell(\theta^2\varphi_i^2/\rho)\) as an integral. The sum over a finite set \(S\) of orbitals is the part of the right side of (G.5) that belongs to them. For the rest let \(t=(\sum_{i\notin S}n_i\varphi_i^2)^{1/2}\) and \(\psi=\theta t\). This function is in \(\mathcal D\), and by (G.4) \(q\) is bounded below by a number \(-c\) times the square of the norm, so
\[
\ell(\psi^2/\rho)=\tfrac12\int|\nabla\psi|^2-q(\psi,\psi)\le\tfrac12\int|\nabla\psi|^2+c\int\psi^2 .
\]

We have \(|\nabla t|^2\le\sum_{i\notin S}n_i|\nabla\varphi_i|^2\) and \(|\nabla\psi|\le|\theta||\nabla t|+|\nabla\theta|\,t\). As \(S\) grows, both integrals tend to zero, the one with \(|\nabla\theta|^2t^2\le|\nabla\theta|^2\rho\) by dominated convergence. \hspace*{\fill}$\square$

\textbf{Equality.} We take \(\theta=1+zu\) with a variation \(u\) and a real number \(z\). The left side of (G.5) is \(2z\,\ell(u)+z^2\ell(u^2)\). The right side is a polynomial in \(z\) whose value at \(z=0\) is \(T-\int e\le0\), by Section G.2.2. Hence this value is zero, and the terms of first order agree:
\[
\ell(u)=\int u\,(\tau-e)+\tfrac14\int\nabla u\cdot\nabla\rho . \tag{G.6}
\]

\subsubsection{G.2.4\enspace The potential}

Let \(u\) have compact support. An integration by parts in (G.6) gives \(\ell(u)=-\int v\rho u\) with the function \(v\) of the theorem. Every bounded \(a\in H^1\) with compact support is in \(\mathcal D\), since \(\rho\) is continuous and positive. For such \(a\) and \(u=a\varphi_i/\rho\) or \(u=a^2/\rho\) the statements (G.4) are (G.2) and (G.3).

On a compact set \(\rho\) is at least a positive number, \(\Delta\rho\le C-4V\rho\le C\), \(\tau\ge0\) and \(e\le\mu\rho\). So \(v\) is bounded above there. It is locally integrable, because \(V\), \(\tau\) and \(e\) are. \hspace*{\fill}$\square$

\subsection{G.3\enspace The potential keeps the poles of the nuclei}

\medskip\noindent \textbf{Theorem G.5.} Let \(\rho>0\) be a density of \(N\ge1\) electrons with the properties shown in Proposition A.6: it is Lipschitz on compact sets, \(\sqrt\rho\in H^1\), \(\Delta\rho+4V\rho\) is bounded on compact sets, and \(\rho\) is smooth off the nuclei. Let \(v\), \(\varphi_i\), \(n_i\), \(\varepsilon_i\) and \(\mu\) be as in Theorem G.3, so that the equations (G.2) and the lower bound (G.3) hold and
\[
 v\rho=\tfrac14\Delta\rho-\tfrac12\sum_in_i|\nabla\varphi_i|^2+\sum_in_i\varepsilon_i\varphi_i^2 . \tag{G.7}
\]

Then \(v+V\) is bounded on compact sets, where \(V(x)=\sum_aZ_a/|x-R_a|\). Off the nuclei \(v\) agrees almost everywhere with a smooth function. Every occupied \(\varphi_i\) is continuous, and one of them has no zero.

\subsubsection{G.3.1\enspace The lowest orbital has no zero}

Let \(\varphi\) be an occupied orbital with the lowest energy \(\varepsilon\). By the lower bound for the form and Bessel's inequality the form \(Q(a)=\frac12\int|\nabla a|^2+\int(v-\varepsilon)a^2\) is not negative on bounded \(a\in H^1\) of compact support. For cutoffs \(\chi_k\to1\) with \(|\nabla\chi_k|\le C/k\),
\[
 Q(\chi_k|\varphi|)\le Q(\chi_k\varphi)=\tfrac12\int|\nabla\chi_k|^2\varphi^2\to0 .
\]

By the Cauchy--Schwarz inequality for \(Q\) the function \(|\varphi|\) solves the equation of \(\varphi\). On a ball \(v\le C\), so \(\Delta|\varphi|\le2(C-\varepsilon)|\varphi|\). Hence it is enough to show the following.

\textbf{A lower bound.} \emph{Let \(g\ge0\) be a locally integrable function on \(\mathbb R^3\) that is not zero almost everywhere, and let \(\Delta g\le C_Bg\) hold in the sense of distributions on every ball \(B\), with a constant \(C_B\ge0\). Then \(g\) has a positive lower bound on every ball.}

\smallskip\noindent \emph{Proof.} Let first \(g\) be smooth, and let \(m(r)\) be its average over the sphere of radius \(r\) about a point of \(B\). Then \((r^2m')'\le Cr^2m\), so \(m(r)\le m(0)+\frac{Cr^2}6\max_{[0,r]}m\). For small \(r\) this gives \(m(r)\le2m(0)\): the average of \(g\) over a small ball is at most twice the value at the center. Averages over smaller balls carry this over to every \(g\), for almost every center. Therefore if \(g\) has a positive integral over every ball about some point, it has a positive lower bound near this point. The set of these points is closed by definition, and by what we have shown it is open. It is not empty, so it is \(\mathbb R^3\). We cover a given ball by finitely many small ones. \hspace*{\fill}$\square$

\subsubsection{G.3.2\enspace An equation without the potential}

Let \(U=(\sqrt{n_i}\,\varphi_i)_i\), with values in a Hilbert space, so that \(|U|^2=\rho\). We put \(u=U/\sqrt\rho\), so \(|u|=1\), and \(W=\sum_a|\partial_au|^2\). The vectors \(e_i\) belong to the coordinates. Let \(D\) be the operator \(\mu+\sum_{i\in F}(\varepsilon_i-\mu)|e_i\rangle\langle e_i|\), where \(F\) is the finite set of orbitals with occupation two. Then \(DU=(\varepsilon_i\sqrt{n_i}\,\varphi_i)_i\). The sum of the orbital equations is \(-\frac12\Delta U+vU=DU\). From \(\langle u,\partial_au\rangle=0\) and (G.7),
\[
 v\rho=\tfrac14\Delta\rho-\tfrac12\big(\rho W+|\nabla\sqrt\rho|^2\big)+\rho\langle Du,u\rangle . \tag{G.8}
\]

We put \(U=\sqrt\rho\,u\) into the equation and use (G.8). The potential and \(\Delta\rho\) drop out:
\[
 -\operatorname{div}(\rho\nabla u)=\rho\,(W-2\langle Du,u\rangle)\,u+2\rho\,Du . \tag{G.9}
\]

It holds against functions \(z\) that are bounded, have compact support and have a gradient in \(L^2\). From here on only \(|u|=1\) and (G.9) are used, and \(\rho\) only has to be positive and Lipschitz on compact sets.

\subsubsection{G.3.3\enspace The strict inequality}

By Section G.3.1 one coordinate \(p=\langle e,u\rangle\), \(|e|\le1\), satisfies \(m\le|p|\le1\) on a given ball, with \(m>0\). We put \(\kappa=m^2\). For \(f\) with values in a Hilbert space and support in the ball we test (G.9) with
\[
 z=|f|^2\,\Phi(p)\,e,\qquad \Phi(p)=\frac p{(1+\kappa)p^2-\kappa} .
\]

On the ball \((1+\kappa)p^2-\kappa\ge\kappa^2\), and \(p\,\Phi(p)\ge1\) because \(p^2\le1\). Thus the term with \(W\) in (G.9) gives at least \(\int\rho W|f|^2\). For the gradient terms we put \(w=(1+\kappa)p^2-\kappa\). Then \(\Phi'(p)=-((1+\kappa)p^2+\kappa)/w^2\), and completing the square in \(|f||\nabla p|\) gives
\[
 2|f||\nabla f|\,\frac{|p|}w|\nabla p|+|f|^2\Phi'(p)|\nabla p|^2\le\frac{p^2}{(1+\kappa)p^2+\kappa}|\nabla f|^2
 \le\frac1{1+\kappa}|\nabla f|^2 .
\]

The result is
\[
 \int\rho W|f|^2\le\frac1{1+\kappa}\int\rho|\nabla f|^2+C\int\rho|f|^2 . \tag{G.10}
\]

The factor of the first integral is less than one. \(\Phi\) is odd, so the sign of \(p\) does not matter.

\subsubsection{G.3.4\enspace Second derivatives}

Let \(u'\) and \(\rho'\) be \(u\) and \(\rho\) moved by \(t\) along a coordinate. They solve (G.9) with the same \(D\) and satisfy (G.10) with the same constants on a smaller ball. Let \(h=u'-u\), and let \(\eta\) be a cutoff. We subtract the two equations, tested with \(\eta^2h\). Since
\[
 \langle h,u'\rangle=\tfrac12|h|^2=-\langle h,u\rangle ,
\]
the squares of the gradients enter only as \(\frac12(\rho W+\rho'W')|\eta h|^2\). By (G.10) this costs at most \(\theta\int\rho|\nabla(\eta h)|^2\), up to a small multiple of it and \(C\int|h|^2\), with \(\theta<1\). The differences of \(\rho\) are at most \(C|t|\), and \(\|h\|\le C|t|\) in \(L^2\). So
\[
 \int|\nabla(\eta h)|^2\le Ct^2 .
\]

A bounded sequence of difference quotients has a weak limit in \(L^2\). Hence all second derivatives of \(u\) are in \(L^2\) on compact sets.

\subsubsection{G.3.5\enspace Bounded gradients}

Now (G.9) holds almost everywhere:
\[
 \Delta u=-\frac{\nabla\rho}\rho\cdot\nabla u-Wu+2\langle Du,u\rangle u-2Du . \tag{G.11}
\]

\(\nabla\rho\) is bounded on compact sets, by Rademacher's theorem. With cutoffs \(\zeta\) and \(\xi\), \(\xi=1\) where \(\zeta\ne0\), and \(T=\sum_a|\partial_au|\) this gives \(|\Delta(\zeta u)|\le C\,(\xi+\xi T)^2\). The function \(\xi+\xi T\) is in \(H^1\) by Section G.3.4. By Hardy's inequality the integrals of \(|\Delta(\zeta u)|/|x-c|^2\) are bounded uniformly in \(c\), and these integrals bound the gradient of \(\zeta u\). So \(\nabla u\) is bounded on compact sets, also at the nuclei.

\textbf{The bound for \(v\).} By (G.8)
\[
 v+V=\frac1\rho\Big(\frac{\Delta\rho+4V\rho}4-\tfrac12\big(\rho W+|\nabla\sqrt\rho|^2\big)+\rho\langle Du,u\rangle\Big),
\]
and every term is bounded on compact sets.

\textbf{The orbitals.} \(\sqrt{n_i}\,\varphi_i=\sqrt\rho\,\langle e_i,u\rangle\) has a bounded gradient on compact sets, so it is continuous after a change on a null set. By Section G.3.1 the absolute value of the orbital with the lowest energy is at least a positive number on every ball. Hence this orbital has no zero.

\subsubsection{G.3.6\enspace Smoothness off the nuclei}

Let \(\Omega\) be the complement of the nuclei. There \(\rho\) is smooth, and (G.11) has the form \(\Delta u=c\cdot\nabla u-Wu+2\langle Du,u\rangle u-2Du\) with smooth \(c\). Let \(\mathcal P\) be the class of all \(f\in L^2\) for which \(\int|f|^2/|x-c|^2\) is bounded uniformly in \(c\). It contains \(H^1\) by Hardy's inequality. Products with bounded functions stay in it. If \(\Delta w\) is in \(\mathcal P\), then \(\nabla w\) is bounded.

Suppose that the cutoffs of \(\nabla u\) on \(\Omega\) have bounded derivatives up to the order \(k\) and derivatives of the order \(k+1\) in \(L^2\). For \(k=0\) this is Section G.3.5. By the product rule the derivatives of \(\Delta u\) of the order \(k+1\) are in \(L^2\). Therefore the derivatives of \(\nabla u\) of the order \(k+2\) are in \(L^2\). Then the derivatives of the order \(k+1\) are in \(H^1\subset\mathcal P\), and (G.11) puts the derivatives of \(\Delta u\) of the order \(k+1\) into \(\mathcal P\). Thus the derivatives of \(\nabla u\) of the order \(k+1\) are bounded. This is the case \(k+1\).

A function with derivatives of all orders in \(L^2\) on compact sets is smooth, because the integrals of its cutoffs against waves decay faster than every power. It is enough to do this for the real functions \(W\) and \(\langle Du,u\rangle\). By (G.8) \(v\) is smooth on \(\Omega\), up to a null set.

\subsection{G.4\enspace The potential represents the density, and it is unique}

Let \(\rho\), \(\gamma\), \(\varphi_i\), \(\varepsilon_i\), \(\mu\) and \(v\) be as in Theorem G.3. By Theorem G.5 \(v+V\) is bounded on compact sets, all occupied orbitals are continuous, and one of them, \(\varphi_*\), has no zero.

For a real locally integrable function \(w\) let \(q_w(f)=\frac12\int|\nabla f|^2+\int w f^2\) for test functions \(f\). The class \(\mathcal C\) consists of the \(w\) for which this form is bounded below and closable in \(L^2\). Its closure is again denoted by \(q_w\). The energy of a density matrix \(\sum_kp_k|a_k\rangle\langle a_k|\) in \(w\) is \(\sum_kp_kq_w(a_k)\), and it is infinite if some occupied \(a_k\) is not in the domain. A \emph{ground state} in \(w\) is a density matrix of \(N\) electrons with the least energy.

\medskip\noindent \textbf{Theorem G.6.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \(v\) is in \(\mathcal C\), and \(\gamma\) is a ground state in \(v\).
\item
  Let \(v'\in\mathcal C\) have a ground state \(\gamma'\) with the density \(\rho\) and finite kinetic energy. Then \(v'-v\) is constant almost everywhere.
\end{enumerate}

Both statements hold also for density matrices with complex orbitals.

\subsubsection{G.4.1\enspace The class}

By (G.3) the form \(q_v\) is bounded below on test functions. For a test function \(b\) the function \(vb\) is in \(L^2\), since \((v+V)b\) is bounded with compact support, and by Hardy's inequality \(Vb\in L^2\). We add a constant \(s\) to \(v\), so that \(q_{v+s}(f)\ge\|f\|^2\). Let the test functions \(f_k\) be a Cauchy sequence for this form with \(f_k\to0\) in \(L^2\). The bilinear form of \(f_k\) and a test function \(b\) is \(\int f_k(-\frac12\Delta b+(v+s)b)\), which tends to zero. Hence the limit of \(f_k\) in the completion is orthogonal to all test functions, and it is zero. Hence \(v\in\mathcal C\).

\textbf{Bounded functions with compact support.} For every \(w\in\mathcal C\) a bounded function \(f\in H^1\) with compact support is in the domain, and \(q_w(f)\) is given by the integral. For the averages of \(f\) over small balls with a smooth density are test functions with a common bound and a common compact support, they converge in \(H^1\), and their integrals against \(w\) converge.

\subsubsection{G.4.2\enspace A ground state}

Let \(\chi_k\) be cutoffs with \(0\le\chi_k\le1\), equal to one on the ball of radius \(k\), with \(|\nabla\chi_k|\le C/k\). For an occupied orbital \(\varphi\) with the energy \(\varepsilon\) and a cutoff \(\chi\) the equation (G.2) with \(a=\chi^2\varphi\) gives
\[
q_v(\chi\varphi)=\varepsilon\|\chi\varphi\|^2+\tfrac12\int|\nabla\chi|^2\varphi^2 .
\]

The same holds for \(\chi=\chi_j-\chi_k\). So \(\chi_k\varphi\) is a Cauchy sequence for the form. Hence \(\varphi\) is in the domain, and \(q_v(\varphi)=\varepsilon\). The energy of \(\gamma\) is \(\sum_in_i\varepsilon_i=\mu N+2\sum_{i\in F}(\varepsilon_i-\mu)\).

The lower bound (G.3) passes to the closed form. Let \(\eta=\sum_kp_k|a_k\rangle\langle a_k|\) be any density matrix of \(N\) electrons with finite energy. The sum of the lower bounds for \(a_k\) with the weights \(p_k\) is
\[
\sum_kp_k\,q_v(a_k)\ge\mu N+\sum_{i\in F}(\varepsilon_i-\mu)\langle\varphi_i,\eta\varphi_i\rangle .
\]

As \(\langle\varphi_i,\eta\varphi_i\rangle\le2\) and \(\varepsilon_i\le\mu\), the right side is at least the energy of \(\gamma\). This proves the first statement.

\subsubsection{G.4.3\enspace One ground state for both potentials}

\medskip\noindent \textbf{Lemma G.7.} Let \(\eta\) and \(\eta'\) be density matrices with the continuous density \(\rho\) and the finite kinetic energies \(T\) and \(T'\). If \(\eta'\) has the energy \(E'\) in \(w\in\mathcal C\), then \(\eta\) has in \(w\) an energy of at most \(E'+T-T'\).

The integral \(\int w\rho\) need not exist. Hence we compare the energies after a cutoff.

\smallskip\noindent \emph{Proof.} Let \(s\) be a constant with \(q_{w+s}(f)\ge\|f\|^2\). We take functions \(\theta_k\) such that \(\cos\theta_k\) has compact support, \(\theta_k=0\) on the ball of radius \(k\), and \(|\nabla\theta_k|^2\le B_k\to0\). On test functions
\[
q_{w+s}(\cos\theta_k\,f)+q_{w+s}(\sin\theta_k\,f)=q_{w+s}(f)+\tfrac12\int|\nabla\theta_k|^2f^2 .
\]

Therefore \(q_{w+s}(\cos\theta_k\,f)\le q_{w+s}(f)+\frac12B_k\|f\|^2\), and this passes to the domain of the closed form. We sum it over the orbitals of \(\eta'\): the energy of the cut orbitals of \(\eta'\) in \(w+s\) is at most \(E'+sN+\frac12B_kN\).

An occupied orbital of \(\eta\) or \(\eta'\) is bounded by a multiple of \(\sqrt\rho\), hence bounded on compact sets. Thus the forms of the cut orbitals are given by integrals. The part with the potential is \(\int(w+s)\cos^2\theta_k\,\rho\) for both matrices. The kinetic energies of the cut orbitals tend to \(T\) and \(T'\). Hence the energy of the cut orbitals of \(\eta\) is at most \(E'+sN+T-T'+o(1)\). The cut orbitals converge to the orbitals in \(L^2\), and the closed form is lower semicontinuous. So the orbitals of \(\eta\) are in the domain, and the energy of \(\eta\) in \(w+s\) is at most \(E'+sN+T-T'\). \hspace*{\fill}$\square$

Let \(E\) and \(E'\) be the least energies in \(v\) and \(v'\), and \(T\) and \(T'\) the kinetic energies of \(\gamma\) and \(\gamma'\). By the lemma the energy of \(\gamma\) in \(v'\) is at most \(E'+T-T'\), and the energy of \(\gamma'\) in \(v\) is at most \(E+T'-T\). The first is at least \(E'\), the second at least \(E\). Hence \(T=T'\), and \(\gamma\) is a ground state in \(v'\) too.

\subsubsection{G.4.4\enspace A finite block of orbitals}

Let \(I\) consist of \(F\) and the index of \(\varphi_*\). A change of finite rank of \(\gamma\) with vectors in the domain of \(q_{v'}\) gives a density matrix with orbitals in this domain, as in Section G.2.1, with the form domain in place of \(H^1\). It does not lower the energy in \(v'\). Therefore Lemma G.4 applies to \(q_{v'}\). It shows that the span of the \(\varphi_i\), \(i\in I\), is invariant: with a constant matrix \(M'\)
\[
q_{v'}(a,\varphi_i)=\sum_{j\in I}M'_{ij}\int a\,\varphi_j
\]
for all \(a\) in the domain. For a test function \(a\) the left side is \(\frac12\int\nabla a\cdot\nabla\varphi_i+\int v'a\varphi_i\). To see this, let \(\chi\) be a cutoff that is one near the support of \(a\). Then \(q_{v'}(a,(1-\chi)\varphi_i)=0\), because \((1-\chi)\varphi_i\) is a weak limit in the form domain of test functions whose supports do not meet that of \(a\). The bound for this is the cutoff inequality of Section G.4.3. And \(\chi\varphi_i\) is bounded with compact support, so Section G.4.1 applies to it. In \(v\) the equation (G.2) holds. We subtract the two:
\[
(v'-v)\,\varphi_i=\sum_{j\in I}M_{ij}\,\varphi_j\quad\text{almost everywhere},\qquad M_{ij}=M'_{ij}-\varepsilon_i\delta_{ij}.
\]

\subsubsection{G.4.5\enspace The difference is constant}

The vector \((\varphi_i(x))_{i\in I}\) is not zero, since \(\varphi_*(x)\ne0\). Thus for almost every \(x\) the number \(v'(x)-v(x)\) is one of the finitely many eigenvalues of \(M\). On the other hand \(v'-v\) agrees almost everywhere with the continuous function \(\frac1{\varphi_*}\sum_jM_{*j}\varphi_j\). A continuous function on \(\mathbb R^3\) with values almost everywhere in a finite set is constant. This proves the second statement.

\subsubsection{G.4.6\enspace Complex orbitals}

A density matrix with real orbitals is one with complex orbitals. Conversely let \(\eta=\sum_kp_k|a_k\rangle\langle a_k|\) have complex orbitals. Its real part is
\[
\sum_k\Big(|\sqrt{p_k}\operatorname{Re}a_k\rangle\langle\sqrt{p_k}\operatorname{Re}a_k|+|\sqrt{p_k}\operatorname{Im}a_k\rangle\langle\sqrt{p_k}\operatorname{Im}a_k|\Big) .
\]

By Bessel's inequality it lies between zero and two. It has the trace and the density of \(\eta\). For a real potential \(w\) we have \(q_w(a)=q_w(\operatorname{Re}a)+q_w(\operatorname{Im}a)\), so the vectors above are in the domain, and the sum of the values of \(q_w\) is the energy of \(\eta\). The argument with \(J\Theta J^*\) in Section G.2.1 gives a density matrix with real orbitals and the same energy, and with finite kinetic energy if that of \(\eta\) is finite. Hence the least energies, the class \(\mathcal C\) and the represented densities are the same for real and for complex orbitals. \hspace*{\fill}$\square$

\section{References}

\begin{itemize}[label={},leftmargin=1.6em,itemindent=-1.6em,labelsep=0pt]\small
\tightlist
\item
  Amin, V. (2026a). Every ideal crystal has a Kohn--Sham potential. Hexagon 2612.12970v1; archived version 1.1.3, doi:10.5281/zenodo.25606981.
\item
  Amin, V. (2026b). Kohn--Sham potentials for molecules with integer and fractional electron numbers: proof and Lean formalization, version 2.0. Zenodo. doi:10.5281/zenodo.25739870.
\item
  Cancès, É., Duez, T., van Gog, J., Lauritsen, A. B., Lewin, M., Oldenburg, J., and Toulouse, J. (2026). Variational and geometric time-dependent density-functional theory of electronic systems. arXiv:2611.21431.
\item
  Carvalho Corso, T. (2026). A maximal Hohenberg--Kohn theorem for non-interacting systems via potential theory. arXiv:2607.12852.
\item
  Deift, P., Hunziker, W., Simon, B., and Vock, E. (1978). Pointwise bounds on eigenfunctions and wave packets in \emph{N}-body quantum systems IV. \emph{Commun. Math. Phys.} 64, 1--34. doi:10.1007/BF01940758.
\item
  de Moura, L., and Ullrich, S. (2021). The Lean 4 theorem prover and programming language. \emph{Automated Deduction -- CADE 28}, 625--635. doi:10.1007/978-3-030-79876-5\_37.
\item
  Filippi, C., Gonze, X., and Umrigar, C. J. (1996). Generalized gradient approximations to density functional theory: comparison with exact results. arXiv:cond-mat/9607046.
\item
  FormalChem Collaboration (2026; supervised by K. Hu). Quantitative Hohenberg--Kohn inversion for three-dimensional Coulomb systems: an essential-spectrum theory of pure-state \emph{v}-representability. aiXiv:2612.09705v3.
\item
  Fournais, S., Hoffmann-Ostenhof, M., Hoffmann-Ostenhof, T., and Sørensen, T. Ø. (2002). The electron density is smooth away from the nuclei. \emph{Commun. Math. Phys.} 228, 401--415. doi:10.1007/s002200200668.
\item
  Fournais, S., Hoffmann-Ostenhof, M., Hoffmann-Ostenhof, T., and Sørensen, T. Ø. (2008). Positivity of the spherically averaged atomic one-electron density. \emph{Math. Z.} 259, 123--130. doi:10.1007/s00209-007-0215-3.
\item
  Fournais, S., and Skibsted, E. (2004). Zero energy asymptotics of the resolvent for a class of slowly decaying potentials. \emph{Math. Z.} 248, 593--633. doi:10.1007/s00209-004-0673-9.
\item
  Fournais, S., and Sørensen, T. Ø. (2021). Estimates on derivatives of Coulombic wave functions and their electron densities. \emph{J. Reine Angew. Math.} 775, 1--38. doi:10.1515/crelle-2020-0047.
\item
  Haycraft, C. (2026). A Kohn--Sham Hamiltonian for the OpenAI three-electron density: a note on representability beyond \(L^{3/2}+L^\infty\). Preprint. doi:10.2139/ssrn.7607180.
\item
  Hohenberg, P., and Kohn, W. (1964). Inhomogeneous electron gas. \emph{Phys. Rev.} 136, B864--B871. doi:10.1103/PhysRev.136.B864.
\item
  Kato, T. (1957). On the eigenfunctions of many-particle systems in quantum mechanics. \emph{Commun. Pure Appl. Math.} 10, 151--177. doi:10.1002/cpa.3160100201.
\item
  Kohn, W. (1983). \emph{v}-Representability and density functional theory. \emph{Phys. Rev.~Lett.} 51, 1596--1598. doi:10.1103/PhysRevLett.51.1596.
\item
  Kohn, W., and Sham, L. J. (1965). Self-consistent equations including exchange and correlation effects. \emph{Phys. Rev.} 140, A1133--A1138. doi:10.1103/PhysRev.140.A1133.
\item
  Levy, M. (1982). Electron densities in search of Hamiltonians. \emph{Phys. Rev.~A} 26, 1200--1208. doi:10.1103/PhysRevA.26.1200.
\item
  Levy, M., Perdew, J. P., and Sahni, V. (1984). Exact differential equation for the density and ionization energy of a many-particle system. \emph{Phys. Rev.~A} 30, 2745--2748. doi:10.1103/PhysRevA.30.2745.
\item
  Lieb, E. H. (1983). Density functionals for Coulomb systems. \emph{Int. J. Quantum Chem.} 24, 243--277. doi:10.1002/qua.560240302.
\item
  Oldenburg, J. (2026). The inverse potential in Coulomb ground-state density functional theory. Hexagon 2612.03834v1.
\item
  OpenAI (2026). A Coulomb ground-state density without Kohn--Sham ensemble representation. Preprint, 25 September 2026, repository openai/math.
\item
  Qian, Z. (2007). Exchange and correlation near the nucleus in density functional theory. \emph{Phys. Rev.~B} 75, 193104. doi:10.1103/PhysRevB.75.193104.
\item
  Ryabinkin, I. G., Kohut, S. V., and Staroverov, V. N. (2015). Reduction of electronic wave functions to Kohn--Sham effective potentials. \emph{Phys. Rev.~Lett.} 115, 083001. doi:10.1103/PhysRevLett.115.083001.
\item
  Shi, Y., and Wasserman, A. (2021). Inverse Kohn--Sham density functional theory: progress and challenges. \emph{J. Phys. Chem. Lett.} 12, 5308--5318. doi:10.1021/acs.jpclett.1c00752.
\item
  Su, Y., and Liu, X. (2026). Local well-posedness of Kohn--Sham inversion on closed manifolds. arXiv:2612.46419.
\item
  The mathlib Community (2020). The Lean mathematical library. \emph{Proc. 9th ACM SIGPLAN Conf. Certified Programs and Proofs}, 367--381. doi:10.1145/3372885.3373824.
\item
  Umrigar, C. J., and Gonze, X. (1994). Accurate exchange-correlation potentials and total-energy components for the helium isoelectronic series. \emph{Phys. Rev.~A} 50, 3827--3837. doi:10.1103/PhysRevA.50.3827.
\item
  Zhislin, G. M. (1960). On the spectrum of the energy operator for many-particle systems (in Russian). \emph{Trudy Moskov. Mat. Obshch.} 9, 81--120.
\end{itemize}
\end{document}